\documentclass[11pt,a4paper,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\DeclareFontFamily{U}{msb}{}
\DeclareFontShape{U}{msb}{m}{n}{<-> msbm10}{}
\DeclareFontFamily{U}{msa}{}
\DeclareFontShape{U}{msa}{m}{n}{<-> msam10}{}
\DeclareMathSizes{10.95}{10.95}{8}{6}
\DeclareMathSizes{10}{10}{8}{6}
\DeclareMathSizes{9}{9}{8}{6}
\DeclareMathSizes{8}{8}{6}{6}
\calclayout
\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Which defects can Pade poles detect? Airy vacancies on slowly receding grids}}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Ai}{\operatorname{Ai}}
\newcommand{\Bi}{\operatorname{Bi}}
\newcommand{\cP}{\mathcal P}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\dist}{dist}

\title[Which defects can Pad\'e poles detect?]{Which defects can Pad\'e poles detect?\\ Airy vacancies on slowly receding grids}

\author{Sean Litsey}
\email{sean.litsey.math@gmail.com}

\date{December 20, 2026}

\begin{document}

\begin{abstract}
Let $F(z)=\sum_{j\ge1}w_j/(1-x_jz)$ with positive weights satisfying $\log w_j=-\beta j+o(j)$, $\beta>0$, and strictly decreasing positive nodes $x_j=g_j(1+\alpha j^{-\sigma}+o(j^{-\sigma}))$, where $g_j=j^{-p}$ or $(\log(j+1))^{-p}$, $p>0$, and $\sigma>1$.
At fixed shift $n\ge0$, the Pad\'e approximants $[n+N-1/N]_F$ have real simple poles.
A constrained equilibrium problem gives a threshold $a$. For each fixed $\epsilon>0$ the errors in the scaled reciprocal poles are exponentially small for $j\le(a-\epsilon)N$, and at fine tolerance a positive fraction of the first $\lfloor vN\rfloor$ sites fails for each fixed $a<v\le1$.
For analytic interpolants of the nodes and weights, two moment equations determine a moving edge $C_N=Na_N+\frac12$.
Near that edge a nonvanishing multiple of the denominator is a lattice-modulated combination of $\mathrm{Ai}$, $\mathrm{Bi}$ and their derivatives.
In the moving Airy coordinate the empty unit cells converge to the zeros of $\mathrm{Ai}$, and the first failure of a fine tolerance lies a distance of order $N^{1/3}(\log N)^{2/3}$ before the edge.
On the reciprocal grid $x_j=1/j$, a nonzero tilt $w_j=e^{-\beta j-\tau j^q}$ with $0<q<1$ moves the edge by order $N^q$.
The original vacancy limit is retained for $q<1/3$, translates for $q=1/3$, and fixed-index crossings leave its window for $q>1/3$.
For positive weight multipliers supported in a fixed compact Airy window $J$, assume weak convergence of the scaled inverse masses to $\mu$ on $J$.
The vacancy marks converge locally to the zeros of a deformed Airy function, and the holes of the same orthogonal polynomial ensemble converge locally to a determinantal process.
The vacancy limit is unchanged exactly for Lebesgue measure on $J$ plus nonnegative atoms at Airy zeros in $J$.
The limiting hole law on $J$ determines $\mu$.
The largest hole converges in law to a deformed Tracy--Widom distribution.
For bounded inverse mass measures, the cells centered at the sites keep their limit exactly when the cells $[j,j+1)$ do and no centered cell contains two reciprocal poles, and the weak limit $\mu$ does not decide this.
Changes of the nodes are tested by inertia counts and by correlations of order at most three.
For analytic nodes and a fixed shift, conversely, the exact local formula with the stated fixed-window analytic bounds holds for all large degrees only for analytic weights.
The version with an additive error $o(1)$ holds exactly when an explicit combination of Hankel determinants of the masses matches the squared Airy profile on a mesh of eighth-integers and one sign condition holds, and it does not require the weights to be within $o(j^{-1/3})$ of an analytic profile.
It holds when the logarithms of the weights differ from an analytic profile by $o(1/\log j)$, and a positive nonincreasing difference of order $1/\log j$ can destroy it.
For shifts with $n/N\to\infty$ on power grids, or $n/(N\log N)\to\infty$ on logarithmic grids, a parameter computed from the data separates a widening Airy edge, a Bessel transition in which the site coordinates of the last reciprocal poles, minus $N$, converge to the zeros of $s\mapsto r^{1-s}J_{s-1}(2r)$, and locking of the last poles to the last sites.
In the Bessel transition the holes of the ensemble near the site $N$ converge to the complement of the discrete Bessel process, translated by one site.
The threshold and the case $\tau=0$ on $x_j=1/j$ first appeared in the original combined Pad\'e paper (Hexagon 2612.05210v1). We include their proofs and extend the local analysis to general analytic data.
\end{abstract}

\maketitle

\tableofcontents

\section{Introduction}\label{se:intro}

Let $x_1>x_2>\cdots>0$ decrease to zero, let $w_j>0$ be summable, and put
\[
F(z)=\sum_{j\ge1}\frac{w_j}{1-x_jz}.
\]
This is a meromorphic function with simple poles at the points $1/x_j$, and it is the Markov function of the discrete measure $\sum_jw_j\delta_{x_j}$.
For a fixed integer $n\ge0$ the Pad\'e approximants $[n+N-1/N]_F$ have real simple poles, and their reciprocals $y_1>\cdots>y_N$ are the zeros of an orthogonal polynomial of degree $N$ for the masses $m_j=w_jx_j^n$.
We call the $y_k$ the reciprocal poles.
As $N\to\infty$ the approximants converge to $F$ off the poles, and one asks how many poles $1/x_j$ the approximant of degree $N$ resolves, and with what precision.

Under the contracting-grid hypotheses of the companion work~\cite[Theorem~1]{PadeGeometric}, the reciprocal poles separate on the scale of the nodes and have an explicit displacement.
Here we study the power and logarithmic profiles of Theorem~\ref{mt:A}, for which $x_{j+1}/x_j\to1$.
Typical examples are the power grids $x_j=j^{-p}$ and the logarithmic grids $x_j=(\log(j+1))^{-p}$, with weights $\log w_j=-\beta j+o(j)$.
Then many nodes compete for each pole, and the question becomes where, on the scale of single sites, the approximants stop resolving the grid.
The final part of the paper asks which changes of the weights the poles can detect at that edge.

\subsection{Results}\label{su:results}

Write $A_N$ and $B_N$ for the scaling in~\eqref{s:eq:profiles}, so that $z_j=-(A_Nx_j+B_N)$ tends to $-f(j/N)$ with $f(u)=u^{-p}$, respectively $f(u)=-\log u$.
The first result locates the threshold to first order.

\begin{mainthm}[Theorems~\ref{th:T} and~\ref{th:reg}]\label{mt:A}
Let $x_j=g_j(1+\alpha j^{-\sigma}+o(j^{-\sigma}))$ be positive and strictly decreasing, with $g_j=j^{-p}$ or $g_j=(\log(j+1))^{-p}$, $p>0$, $\sigma>1$, and let $\log w_j=-\beta j+o(j)$ with $\beta>0$.
Let $\rho$ maximize $\iint\log|f(u)-f(v)|\rho(u)\rho(v)\,du\,dv-\beta\int u\rho(u)\,du$ over densities with $0\le\rho\le1$, $\int\rho=1$ and finite first moment.
Then $\rho$ is unique, equals one on an interval $(0,a)$ with $0<a<1$, has a single band $(a,b)$ with square-root behavior at both ends, and vanishes beyond $b$.
For $j/N\to u\in(0,a)$ exactly one reciprocal pole lies near $x_j$, and $\frac1N\log(A_N(x_j-y_j))$ tends to an explicit negative limit.
For $j/N\to u\in(a,1]$ the scaled error $A_N(x_j-y_j)$ stays bounded below.
\end{mainthm}

The moving edge differs from $aN$ by $o(N)$ sites.
We study windows of $O(N^{1/3})$ sites about the moving edge.
For this we assume that the nodes and the weights are restrictions of functions $X(t)$ and $w(t)$ whose rescalings converge holomorphically on compact sets (Definition~\ref{de:H}).
This holds for $x_j=g_j(1+\alpha j^{-\sigma})$ and $w_j=j^\nu\exp(-\beta j-\sum_kc_kj^{q_k})$ with $0<q_k<1$.
Two moment equations, which involve only the data, determine a finite-degree edge $a_N\to a$ and a slope $\lambda_N\to\lambda>0$ (Proposition~\ref{pr:moving}).
Put $C_N=Na_N+\frac12$ and define the site coordinate $t$ of a point $y$ by $y=X(t)$.
Let $-\alpha_h$ and $-\alpha'_h$ be the zeros of the Airy functions $\Ai$ and $\Bi$.

\begin{mainthm}[Theorems~\ref{th:envelope} and~\ref{th:moving}]\label{mt:B}
For such data there are uniformly bounded analytic functions $F_N$ and $d_N$ on a fixed complex disk about $a$, with $F_N(a_N)=0$ and $F_N'(a_N)=-\lambda_N$, and a nonvanishing function $\Omega_N$, such that near the edge
\[
\begin{split}
\Omega_N(t)\,Q(1/X(t))&=\cos(\pi t)\bigl\{\Ai(\zeta)+N^{-1/3}d_N(u)\Ai'(\zeta)\bigr\}\\
&\quad-\sin(\pi t)\bigl\{\Bi(\zeta)+N^{-1/3}d_N(u)\Bi'(\zeta)\bigr\},
\end{split}
\]
where $u=(t-\frac12)/N$, $\zeta=N^{2/3}F_N(u)$, and $Q$ is the Pad\'e denominator.
The number $d_N(a_N)$ is given by an explicit integral up to $O(N^{-1})$.
Consequently, in a window of size $O(N^{1/3})$, the cell $[j,j+1)$ in the site coordinate contains no reciprocal pole exactly when $j<T_h\le j+1$ for one of the crossings
\[
T_h=C_N+N^{1/3}\alpha_h/\lambda_N+d_N(a_N)/\lambda_N+O(N^{-1/3}),
\]
which are defined exactly by a phase function.
The cells $[j-\frac12,j+\frac12)$ see the zeros $\alpha'_h$ of $\Bi$ instead.
At a fine tolerance $j^\sigma|y/x_j-1|<\epsilon_0$ the first unresolved site lies at $C_N-(1+o(1))N^{1/3}\lambda_N^{-1}(\frac34\log\Xi_N)^{2/3}$, where $\Xi_N$ is of order $N^{\sigma-1}$ up to a logarithm.
\end{mainthm}

On the reciprocal grid everything is explicit.

\begin{mainthm}[Theorems~\ref{th:airy} and~\ref{th:tilt}]\label{mt:C}
Let $x_j=1/j$ and $w_j=\exp(-\beta j-\tau j^q)$ with $\tau\in\R$ and $0<q<1$.
There are explicit constants $a$, $\lambda$, $\chi$ and $\dot a_q>0$, depending on $\beta$, $n$ and $q$, such that the crossings are at
\[
\begin{gathered}
Na(\tau N^{q-1})+N^{1/3}\frac{\alpha_h}{\lambda(\tau N^{q-1})}+\chi+O(N^{-1/3}+N^{q-1}),\\
Na(\tau N^{q-1})=Na+\tau\dot a_qN^q+O(N^{2q-1}),
\end{gathered}
\]
where $a(\vartheta)$ and $\lambda(\vartheta)$ are analytic with $a(0)=a$ and $\lambda(0)=\lambda$.
For $\tau\ne0$ the empty cells at the unperturbed edge keep their Airy limit for $q<1/3$ and are translated for $q=1/3$.
For $\tau\ne0$ and $q>1/3$ every crossing of bounded index leaves every window of size $O(N^{1/3})$ about $Na$, and for $\tau>0$ such a window contains no empty cell, its poles being within $\exp(-cN^{(3q-1)/2})$ of the sites.
\end{mainthm}

All these weights have the ratio limit $w_{j+1}/w_j\to e^{-\beta}$ and the same limiting density $\rho$.
For $\tau=0$ the theorem gives the Airy vacancy law at $Na$ with the absolute correction $\chi=\frac12+\eta_*/\lambda$ of~\eqref{a:eq:chi2}.

The last part compares two observables on the same data.
Freeze the background edge, let $\hbar=\lambda_NN^{-1/3}$, and let $\xi_j=-\lambda_zN^{2/3}(z_j-\mathcal A_N)$, with $\lambda_z=\lambda_NU_N'(\mathcal A_N)$, be the Airy coordinate of the site $j$, so that $\xi_j=-\hbar(j-C_N)+O(N^{-2/3})$ by~\eqref{eq:mesh}.
We use the local observation convention of Section~\ref{su:defsetting}.
Multiply the weights by $r_j>0$, with $r_j=1$ unless $\xi_j$ lies in a fixed compact interval $J$.
Suppose that the inverse mass measures $\hbar\sum_{\xi_j\in J}r_j^{-1}\delta_{\xi_j}$ converge weakly to a measure $\mu$, and put $\nu=\mu-\mathbf 1_J\,dx$.
Let $K$ be the Airy kernel, and let $\Ai_\mu$ and $K_\mu$ solve $\Ai_\mu+K_\nu\Ai_\mu=\Ai$ and $K_\mu+K_\nu K_\mu=K$, where $K_\nu$ is integration against $K(x,y)\,d\nu(y)$.

\begin{mainthm}[Theorems~\ref{th:cells} and~\ref{th:holes}]\label{mt:D}
The empty cells of the Pad\'e denominator of the modified data converge, in the Airy coordinate, to the zeros of $\Ai_\mu$, which are simple.
They have the unperturbed limit if and only if $\Ai\cdot\nu=0$, that is, if and only if $\mu$ is Lebesgue measure on $J$ plus nonnegative atoms at zeros of $\Ai$ in $J$.
The holes of the orthogonal polynomial ensemble of the modified data converge to the determinantal process with kernel $K_\mu$ with respect to $dx+\nu$.
Their law on $J$ is the Airy law if and only if $\nu=0$.
\end{mainthm}

A weight multiplied by $1/(1+c/\hbar)$ at one site near a zero of $\Ai$ is invisible to the empty cells and while the modified site is a hole with limiting probability $cK(z,z)/(1+cK(z,z))$ (Proposition~\ref{pr:atom}).
For either choice of atom, Theorem~\ref{th:fixedseq} realizes the corresponding limits along a subsequence of a single sequence of weights with ratio limit $1/2$, with a separate Airy subsequence.
In the open band, by contrast, the empty cells form, along phase-convergent subsequences, with finite positions deciding ties, a deterministic rotation sequence with an $N$-dependent phase, while the holes have the discrete sine law (Proposition~\ref{pr:band}).

Three further results complete the comparison.
The largest hole coordinate converges in law, with $\mathbb P(M\le t)=\det(I-K_\mu)_{L^2((t,\infty),\omega)}$, the Tracy--Widom law for $\mu=\mathbf 1_J\,dx$ (Theorem~\ref{th:extreme}).
For bounded $\mu_N(J)$ the cells $[j-\frac12,j+\frac12)$ keep their limit exactly when $\Ai\cdot(\mu_N-\mathbf 1_J\,dx)\to0$ and no such cell contains two zeros, a local test on three values per site (Theorem~\ref{th:centered}).
Dividing a single weight near the origin by five changes these cells although it changes neither $\mu$ nor the cells $[j,j+1)$ (Proposition~\ref{pr:centeredcounter}).
For moving nodes, an inertia count and correlations of order at most three decide invisibility (Theorem~\ref{th:nodes}).
For a single moving node the holes are unchanged in the limit exactly when its distance to the nearer neighbor is large compared with $\sqrt\hbar$ sites.
The cells are unchanged in this case and also when the limiting Airy coordinate of the moving node is a zero of $\Ai$ (Proposition~\ref{pr:onenode}).
Motions of all sites by $o(1)$ are invisible to both observables (Corollary~\ref{co:smallmotion}).
In the band, the phase of Proposition~\ref{pr:band} can have any distribution when the sites are chosen freely, and for rounded sites it is a rotation on a torus perturbed by a slowly varying correction (Theorem~\ref{th:bandphase}).
On the reciprocal grid the law is explicit, and every nonzero tilt makes it uniform (Corollary~\ref{co:recphase}).

Growing shifts move the transition.
Put $s_N=N$ for the power profile and $s_N=N\log N$ for the logarithmic profile.

\begin{mainthm}[Theorems~\ref{th:finiteshift} and~\ref{th:divergingshift}]\label{mt:E}
Let the data be analytic and let the shift $n=n_N$ depend on $N$.
If $n/s_N\to\gamma<\infty$, Theorem~\ref{mt:B} holds with limiting field $\beta u+p\gamma\log u$ and the edge and correction computed with the actual degree-dependent field.
If $n/s_N\to\infty$, a number $\mathsf R_N$ computed from the data by~\eqref{eq:shiftR} decides the edge.
If $\mathsf R_N\to r\in(0,\infty)$, the site coordinates of the last poles minus $N$ converge in decreasing order to the zeros of $s\mapsto r^{1-s}J_{s-1}(2r)$, which are real and simple.
If $\mathsf R_N\to0$, the last poles lock to the sites $N,N-1,\dots$.
If $\mathsf R_N\to\infty$, the envelope formula holds at the edge $N-2\mathsf R_N+o(\mathsf R_N)$ on the scale $\mathsf R_N^{1/3}$.
\end{mainthm}

Under the growing-shift hypotheses of Theorem~\ref{mt:E}, along a subsequence with $\mathsf R_N\to r<\infty$, the holes of the orthogonal polynomial ensemble near the site $N$ converge to the complement of the discrete Bessel process of Borodin, Okounkov and Olshanski with parameter $r^2$, translated by one site.
The limiting kernel is $\sum_{k\ge1}J_{x-k}(2r)J_{y-k}(2r)$, the sum of the diagonal translates of $J_{x-1}(2r)J_{y-1}(2r)$, built from the same Bessel function as the limiting zeros (Theorem~\ref{th:besselholes}).

Sections~\ref{se:rough} and~\ref{se:general} give the limits of these statements.
Rough weights allow every microscopic profile of misses (Theorem~\ref{th:nolaw}).
Conversely, given analytic nodes, the exact formula of Theorem~\ref{mt:B} for all large degrees forces analytic weights (Theorem~\ref{th:rigidity}).
Weights whose logarithms differ from an analytic reference by $o(1/\log j)$ keep the formula with an additive error $o(1)$ (Proposition~\ref{pr:additive}).
This is sharp: a positive nonincreasing difference of order $1/\log j$ can change the limit at the half-integers (Proposition~\ref{pr:logsharp}).
There are weights whose logarithms differ from an affine profile by less than every inverse power of $j$ for which the exact formula fails (Proposition~\ref{pr:alternating}).
The additive formula holds exactly when an explicit combination of Hankel determinants matches the squared Airy profile on a mesh of eighth-integers and one sign condition holds at the edge (Theorem~\ref{th:additivecriterion}).
It does not require the weights to be within $o(j^{-1/3})$ of any analytic reference (Proposition~\ref{pr:quarter}).
Close pairs of nodes produce two adjacent misses even far inside the resolved range (Proposition~\ref{s:pr:gap}).
Without positivity the same ratio limits allow spurious poles in a disk of holomorphy (Theorem~\ref{th:W}).
For general data a matrix test measures the distance from any point to the nearest reciprocal pole (Theorem~\ref{th:S}).

\subsection{Background}\label{su:background}

Pad\'e approximants to Markov functions converge by Markov's theorem, and their denominators are orthogonal polynomials~\cite{BakerGM,StahlTotik}.
Gonchar extended convergence to rational perturbations of Markov functions~\cite{Gonchar75}, and Rakhmanov and Gonchar studied convergence for meromorphic functions in general~\cite{Rakhmanov,Gonchar82}.
The survey of Aptekarev, Buslaev, Mart\'inez-Finkelshtein and Suetin describes the connection between Pad\'e approximants, continued fractions and orthogonal polynomials~\cite{ABMS}.
For the functions considered here the measure is discrete with an accumulation point, and the denominators are discrete orthogonal polynomials.

The zero distribution of discrete orthogonal polynomials is governed by an equilibrium problem with an upper constraint, introduced by Rakhmanov~\cite{Rakhmanov96} and developed by Dragnev and Saff~\cite{DragnevSaff} and Kuijlaars and Rakhmanov~\cite{KuijlaarsRakhmanov}.
Where the constraint is active the zeros fill the nodes.
Van Assche and Van Baelen found the zero distribution on positive geometric lattices~\cite{VanAsscheVanBaelen}.

Strong asymptotics come from the Riemann--Hilbert problem of Fokas, Its and Kitaev~\cite{FIK} and the steepest descent method of Deift, Kriecherbauer, McLaughlin, Venakides and Zhou~\cite{DKMVZ,Deift}.
For discrete weights Borodin and Boyarchenko introduced an interpolation problem~\cite{BorodinBoyarchenko}, and Baik, Kriecherbauer, McLaughlin and Miller developed the steepest descent analysis for finite node sets with an analytic density, including the transition between saturated regions and bands and the universality of particles and holes~\cite{BKMM,BKMMbook}.
Bleher and Liechty treated the regular infinite lattice with an analytic varying weight and gave the lattice-modulated Airy formula at a saturated edge~\cite{BleherLiechty}.
Wang and Wong treated Meixner polynomials~\cite{WangWong}, Dai and Yao discrete Laguerre polynomials on a quadratic lattice~\cite{DaiYao}, and Wu, Lin, Xu and Zhao the Tricomi--Carlitz polynomials, whose nodes accumulate at a point~\cite{WLXZ}.

For random point processes, discrete orthogonal polynomial ensembles appear in random growth and random partitions~\cite{Johansson}.
Their edge behavior is described by the Airy kernel of Tracy and Widom~\cite{TracyWidom}, and determinantal processes in general are surveyed by Soshnikov~\cite{Soshnikov}.
Guionnet and Huang proved edge universality for discrete $\beta$-ensembles~\cite{GuionnetHuang}.
Liu proved, in a preprint, a central limit theorem for mesoscopic linear statistics at edges of orthogonal polynomial ensembles, including discrete ones~\cite{Liu}.
In a recent preprint, Ghosal and Silva obtained asymptotics of multiplicative statistics of discrete ensembles near a saturated-to-band transition~\cite{GhosalSilva}.
For a fixed measure, Lubinsky reduced bulk universality to a localization principle~\cite{Lubinsky09}, and Eichinger, Luki\'c and Woracek characterized universality limits by tangent measures~\cite{ELW}.

Changes of a measure by finitely many masses go back to Uvarov~\cite{Uvarov}, and Delgado, Fern\'andez, P\'erez and Pi\~nar studied such modifications for moment functionals in several variables~\cite{DFPP}.
Bogatskiy, Claeys and Its computed the effect of a jump in a Gaussian weight near the soft edge~\cite{BCI}.
Claeys, Glesner, Ruzza and Tarricone expressed the J\'anossy densities of the thinned Airy process through Darboux transformations~\cite{CGRT}.
Claeys and Silva gave sufficient conditions under which deformations of biorthogonal ensembles converge to deformed limiting processes~\cite{ClaeysSilva}.
Their conditions on varying deformations include convergence of the multipliers on bounded sets.

The results carried over from the original combined Pad\'e paper (Hexagon 2612.05210v1) include Theorem~\ref{mt:A}, the finite-degree facts of Section~\ref{se:positive}, the reciprocal-grid law of Theorem~\ref{th:airy} at $\tau=0$ by a direct steepest descent analysis in the site variable, the absence of empty cells near $aN$ for $w_j=e^{-\beta j-\sqrt j}$ (Corollary~\ref{co:smooth}), and Theorem~\ref{th:nolaw} and the examples and nearest-pole test of Section~\ref{se:general}. We give complete proofs of these statements. Theorems~\ref{mt:B}, \ref{mt:D} and~\ref{mt:E}, the case $\tau\neq0$ of Theorem~\ref{mt:C}, the results of Section~\ref{se:examples} and of Subsections~\ref{su:extreme}--\ref{su:nodes}, and Theorems~\ref{th:rigidity} and~\ref{th:additivecriterion} with Propositions~\ref{pr:alternating}, \ref{pr:additive}, \ref{pr:quarter} and~\ref{pr:logsharp} are new.
The limiting process of Theorem~\ref{th:besselholes} is the translated complement of the discrete Bessel process of~\cite{BOO}, and the convergence to it on our grids is new.
Divergence of the full diagonal in a region of holomorphy goes back to Wallin~\cite{Wallin}.

\subsection{What is needed}\label{su:needed}

The grids are infinite and accumulate at a finite point for each degree.
The proof must control the discrete head and the accumulating tail.
The methods of~\cite{BKMMbook} assume a finite node set with an analytic node density, and~\cite{BleherLiechty} assumes a regular lattice.
Neither applies directly.
Moreover the question asks for the edge to a fraction of a site, which requires the finite-degree edge and the absolute correction, not only the limiting endpoint.

For the detection question the cited deformation theorem uses convergence hypotheses on the multiplication factors and describes the random limit through kernels.
Here a single multiplier may tend to zero, and the inverse masses converge only weakly.
Moreover, the empty cells are the zeros of one deterministic polynomial.
A kernel limit does not locate them, and uniform convergence of sampled values does not exclude extra oscillations between samples.
For the cells centered at the sites even the weak limit of the inverse masses is not enough, and for moving nodes there is no inverse mass measure at all.

The inverse question for the formula itself concerns a statement at each degree, while the analytic hypothesis concerns all degrees at once.
Passing from one to the other requires each mass to exponential relative precision and a way to glue the resulting local interpolants.
For growing shifts the transition moves to the last sites, where the band of Theorem~\ref{mt:B} may collapse to a bounded number of sites.

\subsection{New ideas}\label{su:ideas}

\begin{enumerate}
\item \emph{A computable edge.}
The finite-degree edge is defined by two moment equations in the physical coordinate, with the actual first nodes as a discrete head, a continuous fill and a band (equation~\eqref{eq:edge}).
A variation argument with the square-root expansions at both ends shows that their linearization is invertible, so the edge exists, is unique and converges (Proposition~\ref{pr:moving}).
\item \emph{Exact removal of both ends of the grid.}
Across a vertical line in the filled region, the discrete logarithms of the head cancel exactly, and the remaining product over a regular stretch of sites is a ratio of Gamma functions.
Across a vertical line in the void, the residues of the infinite tail are subtracted in the original Cauchy column, where they form divided differences of an analytic function.
This keeps the actual Pad\'e denominator throughout (Lemma~\ref{a:le:zero}).
For $x_j=1/j$, the site-variable proof of the reciprocal-grid law in the original combined Pad\'e paper (Hexagon 2612.05210v1) used the Gamma function to remove the head. The current law is Theorem~\ref{th:airy}.
New here are its use in the physical coordinate for general analytic data and the exact subtraction of the tail residues, which replaces a truncation of the tail.
\item \emph{The Jacobian of the site variable.}
The orthogonality is in the physical coordinate, but the lattice is uniform in the site variable.
The Jacobian enters the outer parametrix and gives the absolute correction $d_N(a_N)/\lambda_N$ (equation~\eqref{eq:DN}).
On the reciprocal grid, the correction reproduces the constant $\chi$ of Theorem~\ref{th:airy} as the sum of the Jacobian term and the response of the edge to lower order terms in the field (Lemma~\ref{le:recedge}).
\item \emph{Paid samples.}
Multiplying the weights by $r_j$ changes the orthogonal polynomial.
The sampled values of the new polynomial, gauged by $(-1)^j$ and multiplied by $r_j$, solve the Fredholm equation $(I+HD_r)g=f$ with the complementary projection $H$ of the old masses (Lemma~\ref{le:change}).
The empty cells are exactly the sign reversals of $g$ after zero samples are deleted, with the mark assigned by the half-open convention of Lemma~\ref{le:counting}.
\item \emph{A dressed Christoffel--Darboux identity.}
The commutator of the deformed kernel with the diagonal of Airy coordinates factors exactly as $g e^t-eg^t$ (Lemma~\ref{le:wedge}).
Its limit is a positive Wronskian of $\Ai_\mu$ and the limit of the second column in the dressed commutator.
Near each zero of $\Ai_\mu$ this makes $g/e$ strictly monotone on the mesh, so each zero carries exactly one empty cell.
\item \emph{Two inverse arguments.}
If the empty cells do not change, the deformed Airy function vanishes at all zeros of $\Ai$ far out on the negative axis, and a moment argument gives $\Ai\cdot\nu=0$.
For the holes, the ratio of the probabilities of exactly one hole and of no hole in $J$ is $\mathcal K(x,x)\mu(dx)$ with a positive odds kernel $\mathcal K$, which recovers $\mu$.
\item \emph{Inertia counts and sign recovery.}
For a finite change of the measure, Haynsworth's inertia additivity~\cite{Haynsworth} gives the change in the number of zeros below a point as a difference of negative indices using an update matrix with at most two columns per changed node (Lemma~\ref{le:inertia}).
This counts empty cells for arbitrary changes of the weights or the nodes (Proposition~\ref{pr:anypositive}, Theorem~\ref{th:nodes}).
For the holes, triangle products of normalized correlations recover the signs of the kernel up to a gauge, so correlations of order three decide the whole law.
\item \emph{Recovering the masses.}
On the filled side the minimal tail cost of a cardinal polynomial gives each mass to exponential relative precision through interpolation quantities of the data, equation~\eqref{eq:massrecovery}.
With the exact formula this gives holomorphic interpolants on disks of radius proportional to $N$, which glue across a geometric sequence of degrees by a Blaschke product estimate and a $\bar\partial$ correction (Theorem~\ref{th:rigidity}).
\item \emph{Cardinal equations at the last sites.}
For growing shifts the partial fraction coefficients of the denominator at the last sites solve $\mathsf x=-\mathsf C^t(\mathsf t+\mathsf C\mathsf x)$ with a Hilbert--Schmidt matrix $\mathsf C$ built from the data, equation~\eqref{eq:cardinal}.
Its limit is identified by a generating function identity for Bessel functions. The limiting zeros are the zeros of a Bessel function in its order, real and simple by a classical theorem of Coulomb~\cite{Coulomb}.
For a widening edge the first $N-\mathsf K$ sites stay in the polynomial and are removed only from the equilibrium problem (Theorem~\ref{th:divergingshift}).
\end{enumerate}

\subsection{Organization and notation}\label{su:organization}

Section~\ref{se:positive} recalls the finite-degree facts for positive data.
Sections~\ref{se:threshold} and~\ref{se:equilibrium} prove Theorem~\ref{mt:A}.
Section~\ref{se:equilibrium} also computes the equilibrium on the reciprocal grid and introduces the finite-degree edge.
Section~\ref{se:edge} proves the envelope formula, and Section~\ref{se:phase} derives the statements about empty cells and fine tolerances.
Section~\ref{se:reciprocal} treats the reciprocal grid.
Section~\ref{se:defects} proves Theorem~\ref{mt:D} and treats the largest hole, the centered cells and moving nodes.
Section~\ref{se:examples} gives the examples and the distribution of the band phase.
Sections~\ref{se:rough} and~\ref{se:general} treat rough weights, the rigidity of the exact formula and general data.
Section~\ref{se:shifts} proves Theorem~\ref{mt:E}.

Throughout, $N$ is the denominator degree and $n\ge0$ the shift of the entries $[n+N-1/N]_F$.
Section~\ref{se:shifts} allows the shift to depend on $N$.
The nodes are $x_j$, the weights $w_j$, and the masses $m_j=w_jx_j^n$.
The reciprocal poles are the zeros $y_k$ of $p_N(y)=y^NQ(1/y)$, where $Q$ is the denominator with $Q(0)=1$.
In Sections~\ref{se:threshold} to~\ref{se:defects} the letter $p$ is the exponent of the profile, except in Proposition~\ref{s:pr:shift}.
The increasing coordinate is $z=-(A_Ny+B_N)$, and $u$ is the site variable divided by $N$; in the microscopic sections $u=(t-\tfrac12)/N$.
Constants $c,C$ may change from line to line.
\section{Positive data and the denominator}\label{se:positive}

This section collects the finite-degree facts used throughout.
Subsection~\ref{su:padeprelim} recalls the Hankel description of a Pad\'e denominator.
Subsection~\ref{su:positive} specializes to positive weights and nodes, where the reciprocal poles are the eigenvalues of a compressed multiplication operator.
A variational test then locates each reciprocal pole relative to the nodes, and a Schur complement gives its displacement.
Lemmas~\ref{le:reduced} and~\ref{le:hankel} and Proposition~\ref{s:pr:positive} collect the finite-degree input from the original combined Pad\'e paper (Hexagon 2612.05210v1).

\subsection{Pad\'e approximants and Hankel determinants}\label{su:padeprelim}

Let $F(z)=\sum_{k\ge0}u_kz^k$ be a power series.
For integers $m,N\ge0$ consider pairs of polynomials $(P,Q)$ with
\begin{equation}\label{eq:padepair}
\deg P\le m,\qquad\deg Q\le N,\qquad Q\ne0,\qquad QF-P=O(z^{m+N+1}).
\end{equation}
Such pairs exist, since there are more unknown coefficients than conditions.
For two pairs the polynomial $PQ'-P'Q=Q(Q'F-P')-Q'(QF-P)$ has degree at most $m+N$ and vanishes to order $m+N+1$, so it is zero.
So all pairs give the same rational function, the Pad\'e approximant $[m/N]_F$~\cite{BakerGM}.
Written in lowest terms with denominator equal to one at $0$, it is the \emph{reduced pair} $(\tilde P,\tilde Q)$.
The poles of $[m/N]_F$ are the zeros of $\tilde Q$, with multiplicity.
A pair with $Q(0)=1$ is called \emph{normalized}.

\begin{lemma}\label{le:reduced}
Every pair has the form $(g\tilde P,g\tilde Q)$ with a polynomial $g$.
If a normalized pair exists, then $(\tilde P,\tilde Q)$ is a normalized pair, and among the normalized pairs it is the only one with denominator of least degree.
\end{lemma}

\begin{proof}
The first statement follows from $P\tilde Q=\tilde PQ$ and coprimality.
For a normalized pair $(g\tilde P,g\tilde Q)$ we have $g(0)\ne0$, and $g\cdot(\tilde QF-\tilde P)=O(z^{m+N+1})$ gives the contact for the reduced pair.
\end{proof}

We consider the entries of type $[n+N-1/N]_F$ with a fixed shift $n\ge0$.
The diagonal entry $[N/N]_F$ is the case $n=1$.
Let $\mathcal L$ be the linear functional on polynomials in an indeterminate $s$ with $\mathcal L(s^k)=u_{n+k}$.
For a polynomial $g$ put
\[
\Delta_l[g]=\det\bigl(\mathcal L(s^{i+k}g)\bigr)_{0\le i,k<l},\qquad\Delta_l=\Delta_l[1].
\]
The coefficient of $z^{n+N+i}$ in $QF$, for $Q=z^Np(1/z)$ with $p(y)=\sum_kp_ky^k$, is $\sum_kp_ku_{n+i+k}=\mathcal L(s^ip(s))$.

\begin{lemma}\label{le:hankel}
Let $N\ge1$ and consider the entries of type $[n+N-1/N]_F$.
\begin{enumerate}
\item[(a)] If $\Delta_N\ne0$, there is a unique monic polynomial $p$ of degree $N$ with $\mathcal L(s^ip(s))=0$ for $0\le i<N$, and
\[
p(y)=\frac{\Delta_N[y-s]}{\Delta_N},\qquad Q(z)=z^Np(1/z)=\frac{\Delta_N[1-zs]}{\Delta_N}.
\]
The normalized pair of type $[n+N-1/N]$ exists and is unique.
Its denominator is $Q$, its numerator is the truncation of $QF$ at degree $n+N-1$, and $QF-P=\sum_{i\ge N}\mathcal L(s^ip(s))z^{n+N+i}$ with $\mathcal L(s^Np(s))=\Delta_{N+1}/\Delta_N$.
\item[(b)] If moreover $\Delta_N[s]\ne0$, then $p(0)=(-1)^N\Delta_N[s]/\Delta_N\ne0$, $\deg Q=N$, and $\gcd(P,Q)=1$.
\item[(c)] If moreover $\Delta_{N+1}\ne0$, the contact has order exactly $n+2N$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The conditions on $p=\sum_kp_ky^k$, $p_N=1$, form a linear system with matrix $H=(\mathcal L(s^{i+k}))_{i,k<N}$.
Let $H_1=(\mathcal L(s^{i+k+1}))_{i,k<N}$.
In the monomial basis, $H^{-1}H_1$ is the matrix of the map sending $\phi$ to the unique polynomial $\tilde\phi$ of degree less than $N$ with $\mathcal L(f\tilde\phi)=\mathcal L(fs\phi)$ for $\deg f<N$.
It sends $s^k$ to $s^{k+1}$ for $k<N-1$ and $s^{N-1}$ to $s^N-p(s)$, so it is a companion matrix with characteristic polynomial $p$.
Hence $\Delta_N[y-s]=\det(yH-H_1)=\Delta_Np(y)$, and similarly for $\Delta_N[1-zs]$.
By the remark before the lemma a polynomial $Q$ of degree at most $N$ with $Q(0)=1$ is the denominator of a normalized pair exactly when its reversal $y^NQ(1/y)$ satisfies the conditions, so the normalized pair is unique.
Replacing the last column of $(\mathcal L(s^{i+k}))_{i,k\le N}$ by $\sum_kp_k$ times column $k$ gives $\Delta_{N+1}=\Delta_N\mathcal L(s^Np(s))$.
(b) $p(0)=(-1)^N\det(H^{-1}H_1)$, so $\deg Q=N$.
A common factor $\varsigma$ of $P$ and $Q$ has $\varsigma(0)\ne0$, and dividing by it gives a normalized pair with a denominator of degree less than $N$, contrary to uniqueness.
(c) follows from (a).
\end{proof}

\subsection{Positive grids}\label{su:positive}

Let $x_1>x_2>\cdots>0$ decrease to zero and let $w_i>0$ be summable.
Put
\begin{equation}\label{eq:F}
F(z)=\sum_{i\ge1}\frac{w_i}{1-x_iz},\qquad u_k=\sum_{i\ge1}w_ix_i^k .
\end{equation}
Then $F$ is meromorphic in $\C$ with simple poles at the points $1/x_i$.
Fix $n\ge0$ and $N\ge1$, let $[n+N-1/N]_F=P/Q$ with $Q(0)=1$, and put
\[
p_N(y)=y^NQ(1/y),\qquad m_i=w_ix_i^n .
\]
The zeros of $p_N$ are the \emph{reciprocal poles}: $y$ is a zero of $p_N$ exactly when $1/y$ is a pole of the approximant.
We work in the Hilbert space $\ell^2(m)$ of functions on the nodes with $\langle \phi,\psi\rangle=\sum_im_i\phi(x_i)\overline{\psi(x_i)}$.
The polynomials of degree less than $N$ form an $N$-dimensional subspace $\Pi_N$, with orthogonal projection $\cP_N$.
Let $\mathsf X$ be multiplication by $x$, so $0\le\mathsf X\le x_1$, and let $\mathsf X_N=\cP_N\mathsf X\cP_N$ on $\Pi_N$.
For $j\le N$ and $x_{j+1}<t\le x_j$ define two $j\times j$ forms by
\begin{equation}\label{s:eq:C}
v^*C_j(t)v=\min_{\substack{f\in\Pi_N\\ f(x_i)=v_i,\ i\le j}}\ \sum_{k>j}m_k(t-x_k)|f(x_k)|^2,
\qquad
\Lambda_j(t)=\operatorname{diag}_{i\le j}\bigl(m_i(x_i-t)\bigr).
\end{equation}
The minimum is a finite linear problem: if $E$ is the matrix of the first $j$ evaluations on $\Pi_N$ and $G$ the Gram matrix of the tail form in the monomial basis, then $C_j(t)=(EG^{-1}E^*)^{-1}$.

\begin{proposition}\label{s:pr:positive}
Let the data be positive as above.
\begin{enumerate}
\item For every $n\ge0$ and $N\ge1$ the normalized pair $(P,Q)$ exists and is unique, $P$ and $Q$ are coprime, $\deg Q=N$, and $QF-P$ vanishes to order exactly $n+2N$.
\item The polynomial $p_N$ is the characteristic polynomial of $\mathsf X_N$ and the monic orthogonal polynomial of degree $N$ in $\ell^2(m)$.
Its zeros $y_1>y_2>\cdots>y_N$ are simple and satisfy $0<y_j<x_j$ for $1\le j\le N$.
\item For $z$ off the poles of the right side,
\begin{equation}\label{s:eq:resolvent}
\frac{P(z)}{Q(z)}=\sum_{k<n}u_kz^k+z^n\bigl\langle(I-z\mathsf X_N)^{-1}1,1\bigr\rangle .
\end{equation}
As $N\to\infty$ with $n$ fixed, $P/Q\to F$ uniformly on compact subsets of $\C\setminus\{1/x_i:i\ge1\}$.
\item For $j\le N$ and $x_{j+1}<t\le x_j$, with $t\ne y_i$ for all $i$,
\begin{equation}\label{s:eq:inertia}
\#\{i:y_i>t\}=\operatorname{ind}_+\bigl(\Lambda_j(t)-C_j(t)\bigr),
\end{equation}
where $\operatorname{ind}_+$ is the number of positive eigenvalues.
In particular $y_j>t$ if and only if $\Lambda_j(t)-C_j(t)$ is positive definite.
\item Fix $0<\eta\le1$.
At $t=x_j$ write $C=C_j(x_j)$, let $I=\{1,\dots,j-1\}$, put $\Lambda_I=\operatorname{diag}_{i<j}m_i(x_i-x_j)$, and let $\Gamma$ be the smaller of the two gaps $x_{j-1}-x_j$ and $x_j-x_{j+1}$, or the second one if $j=1$.
Consider a sequence of data, degrees and indices $j\le N$ along which
\begin{equation}\label{s:eq:isolation}
C_{II}\le(1-\eta)\Lambda_I\quad\text{and}\quad C_{jj}/m_j=o(\Gamma).
\end{equation}
Then eventually $p_N$ has exactly one zero in the disk of radius $\eta\Gamma/4$ about $x_j$.
It is $y_j$, and
\begin{equation}\label{s:eq:S6}
x_j-y_j=\frac{C_{jj}+C_{jI}(\Lambda_I-C_{II})^{-1}C_{Ij}}{m_j}\,(1+o(1)).
\end{equation}
If moreover $C_{II}\le o(1)\Lambda_I$, then $x_j-y_j=(C_{jj}/m_j)(1+o(1))$.
\end{enumerate}
\end{proposition}

Part~(5) is the tool for every pointwise statement on the resolved side.
The tail form retains the whole omitted tail of the grid, and $C_{jj}$ is the least cost of a polynomial of degree less than $N$ that vanishes at the first $j-1$ nodes and equals one at $x_j$.

\begin{proof}
(1) The contact conditions say that $\tilde p(y)=y^NQ(1/y)$ is orthogonal to $\Pi_N$ in $\ell^2(m)$, by the remark before Lemma~\ref{le:hankel}.
No nonzero polynomial vanishes at all nodes, so the Gram matrix of $1,\dots,x^N$ is positive definite and there is a unique monic $p_N$ of degree $N$ orthogonal to $\Pi_N$.
A solution with $\tilde p$ of degree less than $N$ would be orthogonal to itself.
The coefficient of $z^{n+2N}$ in $QF$ is $\langle p_N,p_N\rangle>0$.
By (2), $p_N(0)\ne0$, so $\deg Q=N$, and coprimality follows from uniqueness as in Lemma~\ref{le:hankel}(b).

(2) The vectors $\mathsf X_N^k1=x^k$, $k<N$, span $\Pi_N$, and $\chi(\mathsf X_N)1=\cP_N\chi$ for monic $\chi$ of degree $N$.
By the Cayley--Hamilton theorem the characteristic polynomial is orthogonal to $\Pi_N$, hence equals $p_N$.
A self-adjoint operator with a cyclic vector has simple eigenvalues, and $\mathsf X_N>0$.
For $y_j<x_j$ apply the Courant--Fischer principle to $V=\{f\in\Pi_N:f(x_1)=\dots=f(x_{j-1})=0\}$, of dimension $N-j+1$.
On $V$ the Rayleigh quotient is at most $x_j$, with equality only if $f$ vanishes at all $x_k$, $k>j$, which is impossible.
By compactness of the unit sphere of $V$ the maximum is below $x_j$.

(3) $\langle \mathsf X_N^k1,1\rangle=\sum_im_ix_i^k$ for $k\le2N-1$, by splitting $x^k$ into two factors of degree at most $N-1$ and $N$.
So $\langle(I-z\mathsf X_N)^{-1}1,1\rangle=N_0(z)/Q(z)$ with $\deg N_0<N$ has contact $2N$ with $\sum_im_i/(1-x_iz)$, and uniqueness gives~\eqref{s:eq:resolvent}.
Polynomials are dense in $\ell^2(m)$.
Indeed, on the support $\{0,x_1,x_2,\dots\}$ each indicator of a fixed node $x_i$ is the restriction of a continuous function on $[0,x_1]$, the Weierstrass theorem approximates it uniformly on the support, and the span of the indicators is dense.
So $\cP_N\to I$ strongly, and since $\mathsf X$ is compact, $\mathsf X_N\to\mathsf X$ in norm, which gives the convergence.

(4) By Sylvester's law of inertia the left side is the positive index of $B_t(f)=\sum_im_i(x_i-t)|f(x_i)|^2$ on $\Pi_N$.
Write $B_t(f)=v^*\Lambda_j(t)v-T_t(f)$ with $v=(f(x_i))_{i\le j}$ and $T_t$ positive definite.
Splitting $\Pi_N=U\oplus\ker E$ orthogonally for $T_t$ shows that the minimum in~\eqref{s:eq:C} is attained on $U$ and that $B_t$ is the orthogonal sum of $\Lambda_j(t)-C_j(t)$ on $U\cong\C^j$ and $-T_t$ on $\ker E$.
This proves~\eqref{s:eq:inertia}, and shows that $\Lambda_j(t)-C_j(t)$ is singular exactly at the zeros of $p_N$ in $(x_{j+1},x_j]$.

(5) Let $u=|t-x_j|<\Gamma$.
Since $x_j-x_k\ge\Gamma$ for $k>j$, comparison of the minima gives
\begin{equation}\label{s:eq:compare}
(1-u/\Gamma)\,C\le C_j(t)\le(1+u/\Gamma)\,C ,\qquad
(1-u/\Gamma)\,\Lambda_I\le\operatorname{diag}_{i<j}m_i(x_i-t)\le(1+u/\Gamma)\,\Lambda_I .
\end{equation}
If $j>1$, take $t=x_j+\eta\Gamma/4$.
Using~\eqref{s:eq:inertia} for $j-1$ and the value $f(x_j)=0$ in the minimization, $C_{j-1}(t)\le(1+\eta/4)(1-\eta)\Lambda_I$, so $\Lambda_{j-1}(t)-C_{j-1}(t)\ge(\eta/2)\Lambda_I$ and $y_{j-1}>x_j+\eta\Gamma/4$.
For $t=x_j-u$, $0<u\le\eta\Gamma/4$, write $M(t)=\Lambda_j(t)-C_j(t)$.
Its block $M_{II}\ge(\eta/2)\Lambda_I$, so by Haynsworth's inertia additivity~\cite{Haynsworth} $\operatorname{ind}_+M=(j-1)+\operatorname{ind}_+s(t)$ with the Schur complement
\[
s(t)=m_ju-\mathcal E(t),\qquad
\mathcal E(t)=C_j(t)_{jj}+C_j(t)_{jI}\bigl(\operatorname{diag}_{i<j}m_i(x_i-t)-C_j(t)_{II}\bigr)^{-1}C_j(t)_{Ij}.
\]
Scaling the coordinates by $\Lambda_I^{-1/2}$ and $C_{jj}^{-1/2}$, the scaled $C$ is positive semidefinite with norm at most $2$ and $\tilde C_{II}\le(1-\eta)I$, and~\eqref{s:eq:compare} gives
\begin{equation}\label{s:eq:Eperturb}
\mathcal E(t)=\mathcal E+O_\eta\bigl((u/\Gamma)\,C_{jj}\bigr),\qquad\mathcal E=\mathcal E(x_j).
\end{equation}
With $A=\tilde C_{II}$ and $b=\tilde C_{Ij}$, positivity gives $b^*A^+b\le1$, and $(1-\lambda)^{-1}\le(1-\eta)/(\eta\lambda)$ on $(0,1-\eta]$ gives
\begin{equation}\label{s:eq:Esize}
C_{jj}\le\mathcal E\le C_{jj}/\eta .
\end{equation}
At $u_1=2C_{jj}/(\eta m_j)=o(\Gamma)$ we get $s(x_j-u_1)>0$, so $y_j>x_j-u_1$.
If $j<N$, then also $y_{j+1}<x_{j+1}\le x_j-\Gamma$ by part~(2).
An absent neighbor imposes no restriction.
At $y_j$ the matrix $M$ is singular while $M_{II}$ is not, so $s(y_j)=0$, that is $m_j(x_j-y_j)=\mathcal E(1+o(1))$ by~\eqref{s:eq:Eperturb}.
If $C_{II}\le o(1)\Lambda_I$, then $|b|^2\le\|A\|=o(1)$ and $\mathcal E=C_{jj}(1+o(1))$.
\end{proof}
\section{The resolution threshold}\label{se:threshold}

This section locates, to first order, the index up to which the reciprocal poles resolve the nodes.
The answer is the end $a$ of the saturated interval of a constrained equilibrium problem.
Theorem~\ref{th:T} and Proposition~\ref{s:pr:shift} first appeared as Theorem~39 and Proposition~12.2 of the original combined Pad\'e paper (Hexagon 2612.05210v1).
We give complete proofs, since the microscopic analysis of the later sections rests on the estimates proved here.

\subsection{Power and logarithmic grids}\label{su:Tstatement}

Let $p>0$ and let $g_i$ be one of the two profiles
\begin{equation}\label{s:eq:profiles}
\begin{array}{c|c|c|c}
g_i&A_N&B_N&f(u)\\\hline
i^{-p}&N^p&0&u^{-p}\\
(\log(i+1))^{-p}&(\log N)^{p+1}/p&-(\log N)/p&-\log u
\end{array}
\end{equation}
so that in the increasing coordinate $-(A_Nx+B_N)$ the node with index $i=uN$ tends to $-f(u)$.
Take
\[
x_i=g_i\bigl(1+\alpha i^{-\sigma}+o(i^{-\sigma})\bigr)\ \text{positive and strictly decreasing},\qquad \sigma>1,\ \alpha\in\R,
\]
and $w_i>0$ with $\log w_i=-\beta i+o(i)$ for some $\beta>0$.
Let the shift $n\ge0$ be fixed, and keep the notation of Subsection~\ref{su:positive}.
The equilibrium problem is posed on the class $\mathcal A$ of measurable $\rho$ on $(0,\infty)$ with $0\le\rho\le1$, $\int\rho=1$ and $\int u\rho(u)\,du<\infty$:
\begin{equation}\label{s:eq:J}
\mathcal J(\rho)=\iint\log|f(u)-f(v)|\,\rho(u)\rho(v)\,du\,dv-\beta\int u\rho(u)\,du ,
\end{equation}
which converges absolutely by Lemma~\ref{s:le:fint}.

\begin{theorem}[The transition]\label{th:T}
The functional $\mathcal J$ has a unique maximizer $\rho$ in $\mathcal A$, up to null sets.
Put
\[
H(u)=2\int\log|f(u)-f(v)|\,\rho(v)\,dv-\beta u,
\]
\[
a=\sup\{s:\rho=1\text{ a.e. on }(0,s)\},\qquad \ell=H(a).
\]
Then $0<a<1$, the potential $H$ is continuous, and $H>\ell$ on $(0,a)$.
\begin{enumerate}
\item Let $j/N\to u\in(0,a)$.
For a sufficiently small constant $c>0$, eventually exactly one reciprocal pole lies within $c$ times the smaller gap adjacent to $x_j$.
It is $y_j$, and
\begin{equation}\label{eq:T3}
x_j-y_j\sim\frac{C_j(x_j)_{jj}}{m_j},\qquad
\frac1N\log\bigl(A_N(x_j-y_j)\bigr)\longrightarrow\ell-H(u)<0 .
\end{equation}
\item For each $\epsilon>0$ there is $\kappa>0$ with $A_N(x_j-y_j)\le e^{-\kappa N}$ for all $j\le(a-\epsilon)N$ and all large $N$.
\item If $j/N\to u\in(a,1]$, then $\liminf A_N(x_j-y_j)>0$.
\item Fix $\epsilon_0>0$, and call the slot $j$ passed if some reciprocal pole $y$ satisfies
\begin{equation}\label{eq:T5}
\bigl|j^\sigma(y/g_j-1)-\alpha\bigr|<\epsilon_0 .
\end{equation}
There is $J_0$ such that for every $v<a$ all slots $J_0\le j\le vN$ pass when $N$ is large.
For every $a<v\le1$, at least $\bigl(v-\int_0^v\rho-o(1)\bigr)N$ of the first $\lfloor vN\rfloor$ slots fail.
The largest $e$ such that all slots $J_0\le j\le e$ pass satisfies $e/N\to a$.
\end{enumerate}
\end{theorem}

The ordered poles recover the coefficient $\alpha$ on the first side, and their scaled error stays of the order of the profile on the other.
Part~(4) is a one-sided count that accepts any pole, at a precision finer than the spacing.
Individual decisions beyond $a$ are made by Proposition~\ref{s:pr:positive}(4).
Constrained equilibrium measures go back to Rakhmanov~\cite{Rakhmanov96} and Dragnev and Saff~\cite{DragnevSaff}.
Baik, Kriecherbauer, McLaughlin and Miller proved exponential confinement of zeros in saturated regions for finite discrete weights~\cite[Corollary~2.4]{BKMM}.
Our grids are infinite and their fields are singular at both ends, so we give a direct proof.

Growing shifts enter on two scales: put $s_N=N$ for the power profile and $s_N=N\log N$ for the logarithmic profile.

\begin{proposition}\label{s:pr:shift}
Keep the hypotheses of Theorem~\ref{th:T}, except that the shift $n=n_N$ may depend on $N$.
\begin{enumerate}
\item If $n/s_N\to\gamma\in[0,\infty)$, then Theorem~\ref{th:T} holds after the field $\beta u$ is replaced by $\beta u+p\gamma\log u$ in $\mathcal J$ and in $H$.
\item If $n/s_N\to\infty$, then for $j/N\to u\in(0,1)$ the equivalent $x_j-y_j\sim C_j(x_j)_{jj}/m_j$ holds, with exactly one reciprocal pole within a small fixed fraction of the adjacent gaps, and
\begin{equation}\label{eq:T14}
\log\bigl(A_N(x_j-y_j)\bigr)=n\log\frac{x_{N+1}}{x_j}+O(N)\ \sim\ p\,\frac{nN}{s_N}\,\log u .
\end{equation}
For each $\epsilon>0$ the error $A_N(x_j-y_j)$ is smaller than every power of $N$, uniformly for $j\le(1-\epsilon)N$.
For the test~\eqref{eq:T5} the end $e$ of the initial run of passes satisfies $e/N\to1$.
\end{enumerate}
\end{proposition}

\begin{remark}\label{s:re:sigma}
The hypothesis $\sigma>1$ is used only through the spacing estimate~\eqref{s:eq:spacing} and the disjointness of the test intervals in part~(4).
If $\sigma>0$ and $x_i-x_{i+1}\sim g_i-g_{i+1}$, the same proofs give Theorem~\ref{th:T}(1)--(3) and their finite-shift analogues in Proposition~\ref{s:pr:shift}(1), as well as the displacement and uniform error estimates of Proposition~\ref{s:pr:shift}(2).
The fine-test counts and first-failure statements also use disjoint tolerance intervals.
The gap hypothesis holds for $x_i=g_i(1+\alpha i^{-\sigma})$ with any $\sigma>0$ once $i$ is large.
\end{remark}

\subsection{The equilibrium problem}\label{su:equilibrium}

Put $z_i=-(A_Nx_i+B_N)$ and $u_i=i/N$. The $z_i$ increase strictly in $i$.

\begin{lemma}\label{s:le:grid}
With constants independent of $N\ge2$ and $i\ge1$:
(1) on compact subintervals of $(0,\infty)$, uniformly,
\begin{equation}\label{s:eq:compact}
z_i=-f(u_i)+o(1);
\end{equation}
(2) for every $K$ there is $c_K>0$ with, for large $N$ and $1\le i<k\le KN+1$,
\begin{equation}\label{s:eq:spacing}
z_k-z_i\ge c_K(k-i)/N ;
\end{equation}
(3)
\begin{equation}\label{s:eq:T7}
\log(1+|z_i|)\le C(1+|\log u_i|),\qquad \log m_i=-\beta i+o(i);
\end{equation}
(4) $|z_i|\le CN^{p+1}$ for all $i$.
\end{lemma}

\begin{proof}
Write $x_i=g_i(1+\varepsilon_i)$.
(1) For the power profile $A_Ng_i=u_i^{-p}$, and for the logarithmic profile $\log(i+1)=\log N+\log u_i+o(1)$ gives $A_Ng_i+B_N=-\log u_i+o(1)$. The perturbation is $o(1)$ on compact sets.
(2) The mean value theorem gives $g_i-g_{i+1}\ge cg_i/(i\log(i+1))$, while the perturbation changes the gap by $O(g_ii^{-\sigma})=o(g_i-g_{i+1})$ since $\sigma>1$. Scaling by $A_N$ gives $A_N(x_i-x_{i+1})\ge c_K/N$ for $i\le KN+1$.
(3) For the power profile $0<-z_i\le C(N/i)^p$.
For the logarithmic profile and $i\le N$ the mean value theorem gives $|z_i|\le C(1+\log(N/i))^{p+1}$, and for $i>N$, $z_i\le\log(i+1)-\log N+o(1)$.
Also $n\log x_i=O(\log i)$.
(4) $z_1\le z_i\le-B_N$.
\end{proof}

\begin{lemma}\label{s:le:fint}
For both profiles and all $u,v>0$,
\begin{equation}\label{s:eq:flower}
|f(u)-f(v)|\ge c\,\frac{|u-v|}{(1+u+v)^{p+1}},\qquad
\log(1+|f(u)|)\le C(1+|\log u|),
\end{equation}
and $|f(u)-f(v)|\ge c|u-v|$ for $u,v\le1$.
Consequently, for every $K$, the integrals $\iint|\log|f(u)-f(v)||\rho(u)\rho'(v)\,du\,dv$ are bounded uniformly over measurable $\rho,\rho'$ with values in $[0,1]$, mass at most one and first moment at most $K$.
Also $\sup_u\int_{|v-u|<\eta}|\log|f(u)-f(v)||\,dv\to0$ as $\eta\to0$, uniformly for $u$ in a compact subset of $(0,\infty)$.
\end{lemma}

\begin{proof}
The mean value theorem gives~\eqref{s:eq:flower}, hence $\log^-|f(u)-f(v)|\le C+\log^+(1/|u-v|)+(p+1)(u+v)$ and $\log^+|f(u)-f(v)|\le C(2+|\log u|+|\log v|)$.
Since $\rho'\le1$, $\int\log^+(1/|u-v|)\rho'(v)\,dv\le2$, and $|\log u|$ is integrable against $\rho$.
\end{proof}

For an $N$-element set $S$ of positive integers put
\[
W(S)=\prod_{i\in S}m_i\prod_{\substack{i<k\\ i,k\in S}}|z_i-z_k|^2,\qquad
\nu_S=\frac1N\sum_{i\in S}\delta_{u_i}.
\]
A maximizing set maximizes $W$ among $N$-element sets, possibly avoiding a given index $\phi$.

\begin{lemma}\label{s:le:T8}
There are $C,c>0$ such that for large $N$ and all $N$-element sets $S$,
\begin{equation}\label{s:eq:T8}
\log W(S)\le CN^2-c\sum_{i\in S}i ,
\end{equation}
while $\log W(\{N+1,\dots,2N\})\ge-CN^2$.
So maximizing sets exist, also avoiding one index, and every $S$ with $\log W(S)\ge\max\log W-CN^2$ has $\sum_{i\in S}i\le K_0N^2$.
\end{lemma}

\begin{proof}
Using $\log|z_i-z_k|\le\log(1+|z_i|)+\log(1+|z_k|)$ and~\eqref{s:eq:T7}, the indices $i\le N$ contribute $O(N^2)$ since $\sum_{i\le N}\log(N/i)\le N$, and for $i>N$ the inequality $\log x\le\delta x+\log(1/\delta)$ gives at most $\frac\beta4i+CN$ per index, against $\log m_i\le-\frac34\beta i+C$.
The lower bound follows from~\eqref{s:eq:spacing} and Stirling's formula.
\end{proof}

\begin{lemma}\label{s:le:limit}
\leavevmode
\begin{enumerate}
\item Let $S_N$ be $N$-element sets with $\sum_{i\in S_N}i\le KN^2$.
Then every subsequence has a further subsequence along which $\nu_{S_N}$ converges weakly to a measure $\nu=\rho_\nu(u)\,du$ with $\rho_\nu\in\mathcal A$.
Along it
\[
\limsup\frac1{N^2}\log W(S_N)\le\mathcal J(\rho_\nu).
\]
\item Let $\rho\in\mathcal A$ vanish outside a compact subinterval of $(0,\infty)$, and let $\phi_N$ be any indices.
There are $N$-element sets $S_N\not\ni\phi_N$ with $\nu_{S_N}\to\rho\,du$ weakly and $N^{-2}\log W(S_N)\to\mathcal J(\rho)$.
\item For every $\rho\in\mathcal A$ with $\mathcal J(\rho)>-\infty$ and every $\epsilon>0$ there is $\tilde\rho\in\mathcal A$ vanishing outside a compact subinterval of $(0,\infty)$ with $\mathcal J(\tilde\rho)>\mathcal J(\rho)-\epsilon$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The measures are tight, and $\nu_{S_N}(I)\le|I|+1/N$ for intervals, so every weak limit has a density at most one and first moment at most $K$.
The weight term is $-\beta\int u\,d\nu_{S_N}+o(1)$ and is upper semicontinuous.
For the interaction, the pairs with $u_i$ or $u_k$ outside $[\delta,K']$ contribute at most $\eta(\delta,K')+o(1)$ with $\eta\to0$ as $\delta\to0$, $K'\to\infty$, by~\eqref{s:eq:T7}.
On $[\delta,K']^2$ replace $\log|\cdot|$ by $\max(\log|\cdot|,-M)$, use~\eqref{s:eq:compact} and weak convergence of $\nu_{S_N}\otimes\nu_{S_N}$ off the diagonal (the limit has no atoms), and let $M\to\infty$, $\delta\to0$, $K'\to\infty$ with Lemma~\ref{s:le:fint}.

(2) Let $\rho$ vanish outside $[\delta,K]$, define the quantiles $q_k$ by $\int_0^{q_k}\rho=(k-\frac12)/N$, put $i_k=\lceil Nq_k\rceil$ and shift the indices from $\phi_N$ on by one if needed.
Then $|u_{i_k}-q_k|\le2/N$, and by part~(1) only the lower bound is needed.
Pairs with $|q_k-q_l|\ge\eta$ converge to the corresponding part of the integral, and pairs with $|q_k-q_l|<\eta$ contribute at least $-C\eta(1+|\log\eta|)-o(1)$ by~\eqref{s:eq:spacing}, while the continuum counterpart is small by Lemma~\ref{s:le:fint}.

(3) Restrict $\rho$ to $[\delta,K]$, of mass $b_0$, and dilate by $b_0$. The kernel changes by at most $O(|\log b_0|)$, and dominated convergence applies as $b_0\to1$.
\end{proof}

\begin{lemma}\label{s:le:concave}
Let $\mathsf s=\rho_1-\rho_0$ with $\rho_0,\rho_1\in\mathcal A$ and $\mathsf s\ne0$ on a set of positive measure.
Then
\[
I(\mathsf s)=\iint\log|f(u)-f(v)|\,\mathsf s(u)\mathsf s(v)\,du\,dv<0 .
\]
Consequently $\mathcal J$ is strictly concave on $\mathcal A$.
\end{lemma}

\begin{proof}
Transport $\mathsf s\,du$ by $u\mapsto f(u)$ to a signed measure $\tau\ne0$ of mass zero on $\R$, and then by the Cayley map $\varpi(s)=(s-i)/(s+i)$ to a measure $\hat\tau$ on the circle.
Since $\log|s-t|=\log|\varpi(s)-\varpi(t)|-\log2+\log|s+i|+\log|t+i|$ and $\tau$ has mass zero, $I(\mathsf s)$ is the energy of $\hat\tau$.
For $0<\varsigma<1$, $\iint\log|1-\varsigma e^{i(\theta-\varphi)}|\,d\hat\tau(\theta)\,d\hat\tau(\varphi)=-\sum_{k\ge1}\varsigma^k|c_k|^2/k$ with the Fourier coefficients $c_k$ of $\hat\tau$.
For $\varsigma\ge1/2$ the identity $|1-\varsigma e^{i\theta}|^2=(1-\varsigma)^2+\varsigma|1-e^{i\theta}|^2$ bounds the kernel by a constant plus $|\log|1-e^{i\theta}||$, which is integrable against $|\hat\tau|\otimes|\hat\tau|$ by Lemma~\ref{s:le:fint}.
Dominated convergence as $\varsigma\uparrow1$ gives $I(\mathsf s)=-\sum_k|c_k|^2/k<0$.
Strict concavity follows from $E(\rho_t)=(1-t)E(\rho_0)+tE(\rho_1)-t(1-t)I(\mathsf s)$ for the double integral $E$.
\end{proof}

\begin{proposition}\label{s:pr:equilibrium}
The functional $\mathcal J$ has a unique maximizer $\rho\in\mathcal A$.
Moreover
\begin{equation}\label{s:eq:T9}
\frac1{N^2}\max_S\log W(S)\to\mathcal J(\rho),
\end{equation}
and for any $N$-element sets $S_N$ with $\log W(S_N)\ge\max\log W-o(N^2)$, possibly all avoiding given indices $\phi_N$, the measures $\nu_{S_N}$ converge weakly to $\rho\,du$.
The same holds for the maximum over sets avoiding $\phi_N$.
For each weak neighborhood $\mathcal N$ of $\rho\,du$ and each $K$ there is $c_1>0$ such that, for large $N$, every $S$ with $\nu_S\notin\mathcal N$ and $\sum_{i\in S}i\le KN^2$ satisfies $\log W(S)\le N^2(\mathcal J(\rho)-c_1)$.
\end{proposition}

\begin{proof}
The supremum $\mathcal J^*$ is finite, and by Lemma~\ref{s:le:limit}(2),(3) $\liminf N^{-2}\max\log W\ge\mathcal J^*$, also avoiding $\phi_N$.
For (near) maximizing sets Lemma~\ref{s:le:T8} bounds $\sum i$, and Lemma~\ref{s:le:limit}(1) gives subsequential limits $\rho_\nu$ with $\mathcal J(\rho_\nu)=\mathcal J^*$.
Lemma~\ref{s:le:concave} gives uniqueness, hence convergence and~\eqref{s:eq:T9}.
The last claim follows by the same compactness, since the complement of $\mathcal N$ is closed.
\end{proof}

\begin{lemma}\label{s:le:potential}
The potential $H$ of Theorem~\ref{th:T} is continuous on $(0,\infty)$, tends to $+\infty$ at $0$ and to $-\infty$ at $\infty$.
Let $\mathcal S$ and $\mathcal S'$ be the closed supports in $(0,\infty)$ of the measures $\rho\,du$ and $(1-\rho)\,du$.
Then
\begin{equation}\label{s:eq:T10}
H\ge\ell\ \text{on }\mathcal S,\qquad H\le\ell\ \text{on }\mathcal S'.
\end{equation}
Moreover $0<a<1$, $\rho$ vanishes outside a bounded set, $H(a)=\ell$, $H$ is strictly convex on $(0,a)$, and $H>\ell$ on $(0,a)$.
\end{lemma}

\begin{proof}
Continuity follows from Lemma~\ref{s:le:fint}.
As $u\to0$, $f(u)\to+\infty$ and $H\to+\infty$, the negative part of the kernel staying integrable, and as $u\to\infty$ the term $-\beta u$ dominates.
For bounded sets $A\subset\{\rho>\epsilon\}$ and $B\subset\{\rho<1-\epsilon\}$ of positive measure, the perturbation $\rho+t(\mathbf 1_B/|B|-\mathbf 1_A/|A|)$ shows that the mean of $H$ over $B$ is at most its mean over $A$.
With continuity this gives $H(u)\ge H(w)$ for $u\in\mathcal S$, $w\in\mathcal S'$, and since $\mathcal S\cup\mathcal S'=(0,\infty)$ is connected the two sets meet, which gives~\eqref{s:eq:T10} with a common value.
The behavior at $0$ and $\infty$ gives $a>0$ and bounded support, and $a\in\mathcal S\cap\mathcal S'$ gives $H(a)=\ell$.

For $H''>0$ at $u_0\in(0,a)$ put $c_*=(1+p)^{1/p}$ or $e$, $L=\max(a,c_*u_0)$, and write $H=2\Phi_L+2\Psi_L-\beta u$ with $\Phi_L(u)=\int_0^L\log|f(u)-f(v)|\,dv$ and $\Psi_L$ the integral against $\rho-\mathbf 1_{(0,L)}$.
For $v>u$ the second derivative $k(u,v)$ of the kernel in $u$ is $-p((1+p)\omega-1)/(u^2(\omega-1)^2)$ with $\omega=(u/v)^p$, or $-(\log(u/v)+1)/(u\log(u/v))^2$, which is negative for $v<c_*u$ and positive for $v>c_*u$.
Since $\rho-\mathbf 1_{(0,L)}$ vanishes on $(0,a)$, is nonpositive on $(a,L)$ and nonnegative beyond $L$, $\Psi_L''(u_0)\ge0$.
The substitution $v=us$ gives $\Phi_L'(u)=\mathrm{PV}\int_0^{L/u}\psi(s)\,ds$ with $\psi(s)=ps^p/(1-s^p)$ or $-1/\log s$, so $\Phi_L''(u_0)=-L\psi(L/u_0)/u_0^2>0$.
Strict convexity and $H\ge\ell$ on $(0,a]$ with $H(a)=\ell$ give $H>\ell$ on $(0,a)$.
If $a\ge1$ then $\rho=\mathbf 1_{(0,1)}$ and $H'(u)=2\,\mathrm{PV}\int_0^{1/u}\psi-\beta\to+\infty$ as $u\uparrow1$, since $\psi(s)=(1-s)^{-1}+O(1)$, so $H<\ell$ just left of $1$, a contradiction.
\end{proof}

\subsection{Exchange estimates}\label{su:exchange}

For an $N$-element set $S$ and an index $i$ put
\[
H_S(i)=\frac1N\Bigl(\log m_i+2\sum_{k\in S,\ k\ne i}\log|z_i-z_k|\Bigr).
\]
If $i\in S$ and $k\notin S$, then
\begin{equation}\label{s:eq:exchange}
\log\frac{W(S\setminus\{i\}\cup\{k\})}{W(S)}=N\bigl(H_S(k)-H_S(i)\bigr)-2\log|z_k-z_i| .
\end{equation}

\begin{lemma}\label{s:le:exchange}
Let $S=S_N$ be maximizing sets, or maximizing sets avoiding indices $\phi_N$.
\begin{enumerate}
\item Uniformly for $u_i$ in a compact subset of $(0,\infty)$, whether or not $i\in S$, $H_S(i)=H(u_i)+o(1)$.
\item For every $M$ there is $\delta>0$ with $H_S(i)\ge M$ whenever $u_i\le\delta$, for all large $N$.
\item $H_S(i)\le C-cu_i$ for all $i$ with $u_i\ge1$.
\item Uniformly, $H_S(i)\ge\ell-o(1)$ for $i\in S$, and $H_S(k)\le\ell+o(1)$ for $k\notin S$ with $k\ne\phi_N$.
There is $K_1$ with $S\subset[1,K_1N]$.
\item For each $\epsilon>0$ and large $N$, every index $i\le(a-\epsilon)N$ other than $\phi_N$ lies in $S$.
\item If $u_i$ lies in a compact subset of $(0,\infty)$ and $k\ne i$, then $|\log|z_i-z_k||=O(\log N)$ uniformly.
\end{enumerate}
\end{lemma}

\begin{proof}
(6) follows from~\eqref{s:eq:spacing}, \eqref{s:eq:compact} and Lemma~\ref{s:le:grid}(4).
(1) repeats the truncation of Lemma~\ref{s:le:limit}(1) for one row, with $\nu_S\to\rho\,du$ from Proposition~\ref{s:pr:equilibrium} and Lemma~\ref{s:le:fint} near the diagonal.
(2) At least $(a/4-o(1))N$ indices of $S$ lie in $[a/4,a/2]$ and are at distance at least $f(\delta)-f(a/4)-o(1)$ from $z_i$, while the negative parts of the other terms are bounded by~\eqref{s:eq:spacing}. And $f(0+)=+\infty$.
(3) follows from~\eqref{s:eq:T7} and $\sum_{k\in S}k\le K_0N^2$.
(4) There are $i_N\in S$ and $k_N\notin S$, $k_N\ne\phi_N$, with $u_{i_N},u_{k_N}\to a$, because $\rho=1$ on $(0,a)$ and $\int_a^{a+\epsilon}\rho<\epsilon$.
Maximality and~\eqref{s:eq:exchange} compare every $i\in S$ with $k_N$ and every available $k\notin S$ with $i_N$, with errors $O(\log N/N)$ by (6), and (1) gives $H_S(k_N),H_S(i_N)\to\ell$.
With (3) this bounds $S$.
(5) $\inf_{(0,a-\epsilon]}H=\ell+2\kappa$ with $\kappa>0$, so (1), (2) and (4) exclude every available $k\le(a-\epsilon)N$ from the complement of $S$.
\end{proof}

\subsection{Proof of Theorem~\ref{th:T}}\label{su:Tproof}

The statements about $\rho$, $H$ and $a$ are Proposition~\ref{s:pr:equilibrium} and Lemma~\ref{s:le:potential}.
The zeros of $p_N$ and the quotient $C_j(t)/m_j$ do not change when all masses are multiplied by one constant, and Lagrange cardinal polynomials are unchanged by the affine change from $x$ to $z$.

\emph{Upper bound for the cost.}
Let $S$ be maximizing and $i\le j\le(a-\epsilon)N$, so $[1,(a-\epsilon)N]\subset S$ by Lemma~\ref{s:le:exchange}(5).
Inserting the Lagrange polynomial $l_i$ on the nodes of $S$ in~\eqref{s:eq:C} and using
\begin{equation}\label{s:eq:T12}
\frac{m_k}{m_i}|l_i(x_k)|^2=\frac{W(S\setminus\{i\}\cup\{k\})}{W(S)}=\frac{\exp\{N(H_S(k)-H_S(i))\}}{|z_k-z_i|^2}
\end{equation}
for $k\notin S$, with $|z_k-z_i|\ge c/N$, $z_k-z_j\le CN^{p+1}$, Lemma~\ref{s:le:exchange}(4) for $u_k\le K$ and (3) for $u_k>K$, gives
\begin{equation}\label{s:eq:costupper}
\frac{A_NC_j(x_j)_{ii}}{m_i}\le\exp\bigl\{N\bigl(\ell-H_S(i)+o(1)\bigr)\bigr\}\le e^{-\kappa N/2},
\end{equation}
uniformly for $i\le j\le(a-\epsilon)N$, with $\kappa$ from the proof of Lemma~\ref{s:le:exchange}(5).

\emph{Isolation.}
By~\eqref{s:eq:spacing}, $\tr(\Lambda_I^{-1/2}C_{II}\Lambda_I^{-1/2})\le N^2c^{-1}e^{-\kappa N/2}\to0$, so $C_{II}\le o(1)\Lambda_I$, and $C_{jj}/m_j=o(\Gamma)$ since $A_N\Gamma\ge c/N$.
Proposition~\ref{s:pr:positive}(5) gives the unique pole $y_j$ near $x_j$ with $x_j-y_j=(C_{jj}/m_j)(1+o(1))$.
With~\eqref{s:eq:costupper} and Lemma~\ref{s:le:exchange}(1) this proves part~(2) and the upper bound $\limsup N^{-1}\log(A_N(x_j-y_j))\le\ell-H(u)$ in part~(1).

\emph{Lower bound for the cost.}
Let $j/N\to u\in(0,a)$ and let $S'$ be maximizing among sets avoiding $j$.
Interpolating the minimizer $f$ of $C_j(x_j)_{jj}$ on the nodes of $S'$, with cardinal polynomials $l'_k$, gives $1=\sum_{k\in S',k>j}f(x_k)l'_k(x_j)$, and Cauchy--Schwarz gives
\[
1\le\frac{A_NC_j(x_j)_{jj}}{m_j}\sum_{k\in S',\ k>j}\frac{m_j|l'_k(x_j)|^2}{m_k(z_k-z_j)} .
\]
By~\eqref{s:eq:exchange} for $S'$ and Lemma~\ref{s:le:exchange}(1),(4),(6), each term is at most $N\exp\{N(H(u)-\ell+o(1))\}$, which proves~\eqref{eq:T3}.

\emph{A determinantal ensemble.}
Let $\varphi_0,\dots,\varphi_{N-1}$ be the orthonormal polynomials of $\ell^2(m)$ and $\Phi_{ib}=\sqrt{m_i}\varphi_b(x_i)$, a matrix with orthonormal columns.
For an $N$-element set $S$, $(\det\Phi_S)^2=c_NW(S)$ with a constant $c_N>0$, so by the Cauchy--Binet formula $\mathbb P(S)=W(S)/Z_N$ is a probability measure, and multiplying row $i$ by $\sqrt{1+t}$ gives
\begin{equation}\label{s:eq:occupation}
\mathbb P(i\in S)=\cP_{ii}=\langle \cP_Ne_i,e_i\rangle,\qquad \sum_i\cP_{ii}=N ,
\end{equation}
where $e_i=\mathbf 1_{\{x_i\}}/\sqrt{m_i}$.

\begin{lemma}\label{s:le:ensemble}
For every bounded continuous function $\psi$ on $[0,\infty)$, $\mathbb E\int\psi\,d\nu_S\to\int\psi\rho\,du$.
Consequently, for every bounded continuous function $\chi$ on $\R$,
\[
\frac1N\sum_i\cP_{ii}\chi(z_i)\to\int\chi(-f(u))\rho(u)\,du .
\]
\end{lemma}

\begin{proof}
The sets with $\sum i\le KN^2$ number $e^{O(N\log N)}$, and by Proposition~\ref{s:pr:equilibrium} and $Z_N\ge\max W$ those with $\nu_S\notin\mathcal N$ have probability at most $e^{O(N\log N)-c_1N^2+o(N^2)}$.
By~\eqref{s:eq:T8} the sets with $\sum i>KN^2$ have total weight $o(Z_N)$ for large $K$.
So $\nu_S\to\rho\,du$ in probability, and $\mathbb E\nu_S=\frac1N\sum_i\cP_{ii}\delta_{u_i}$ with~\eqref{s:eq:compact} gives the second claim.
\end{proof}

\begin{lemma}\label{s:le:roots}
The measures $\mu_N=\frac1N\sum_{l=1}^N\delta_{-(A_Ny_l+B_N)}$ converge weakly to the image of $\rho(u)\,du$ under $-f$.
\end{lemma}

\begin{proof}
Let $\mathsf Z$ be multiplication by $z=-(A_Nx+B_N)$ and $B=\cP_N\mathsf Z\cP_N$ on $\Pi_N$, with eigenvalues $-(A_Ny_l+B_N)$.
For nonreal $\zeta$, the block inversion formula shows that $G=\cP_N(\mathsf Z-\zeta)^{-1}\cP_N$ differs from $(B-\zeta)^{-1}$ by an operator of rank at most one and norm at most $2/|\Im\zeta|$, since $(I-\cP_N)\mathsf Z\cP_N$ has rank one.
So the normalized traces differ by at most $2/(N|\Im\zeta|)$, and $\frac1N\tr G=\frac1N\sum_i\cP_{ii}/(z_i-\zeta)$ converges by Lemma~\ref{s:le:ensemble}.
Vague limits of $\mu_N$ therefore have the Stieltjes transform of $(-f)_*(\rho\,du)$, which has mass one.
\end{proof}

\emph{Part~(3).}
Let $j/N\to u\in(a,1]$ and choose $v>u$ with $\int_0^v\rho<u$, possible since $\rho<1$ on a set of positive measure in $(a,u)$.
By Lemma~\ref{s:le:roots}, fewer than $j$ points $-(A_Ny_l+B_N)$ lie below $-f(v)$, so $-(A_Ny_j+B_N)\ge-f(v)$.
Hence $A_N(x_j-y_j)=-(A_Ny_j+B_N)-z_j\ge f(u)-f(v)+o(1)$, and $f(u)>f(v)$.

\emph{Part~(4).}
The test asks for a pole in $\mathcal I_j=(g_j(1+(\alpha-\epsilon_0)j^{-\sigma}),g_j(1+(\alpha+\epsilon_0)j^{-\sigma}))$, of length $o(g_j-g_{j+1})$ since $\sigma>1$.
So for $j\ge J_0$ these intervals are disjoint with decreasing endpoints, and $|j^\sigma(x_j/g_j-1)-\alpha|<\epsilon_0/2$.
For $J_0\le j\le vN$ with $v<a$, part~(2) gives $j^\sigma(x_j-y_j)/g_j\le CN^\sigma e^{-\kappa N}\to0$, so $y_j\in\mathcal I_j$.
For $a<v<v'$, the passing slots $J_0\le j\le vN$ are at most the number of points $-(A_Ny_l+B_N)$ below $-f(v')$, which is $(\int_0^{v'}\rho+o(1))N$ by Lemma~\ref{s:le:roots}. Let $v'\downarrow v$.
These two facts give $e/N\to a$.
\qed

\subsection{Proof of Proposition~\ref{s:pr:shift}}\label{su:shiftproof}

Use the masses $\tilde m_i=w_i(x_i/g_N)^n$, which differ from $m_i$ by a constant factor.

(1) For $i/N\to u>0$, $\frac nN\log(x_i/g_N)\to-p\gamma\log u$, so $N^{-1}\log\tilde m_i\to-(\beta u+p\gamma\log u)$ locally uniformly.
For $i\ge N$ the added term is at most $o(1)$, and for $i\le N$ it lies between $-o(1)$ and $C(1+\log^2(N/i))$ (for the logarithmic profile and $i<\sqrt N$ the crude bound $C\log N\log\log N$ suffices).
Since $\sum_{i\le N}\log^2(N/i)=O(N)$, \eqref{s:eq:T8} and Lemmas~\ref{s:le:limit} and~\ref{s:le:exchange} persist.
The added term $-p\gamma\log u$ in $H$ is convex, tends to $+\infty$ at $0$ and is smooth near $1$, so Lemma~\ref{s:le:potential} and the rest of the proof go through.

(2) Let $n/s_N\to\infty$ and use the Lagrange polynomials $L_i$ on $x_1,\dots,x_N$.
By~\eqref{s:eq:spacing}, $\prod_{l\ne i}|z_i-z_l|\ge e^{-CN}$, and with~\eqref{s:eq:T7}, $|L_i(x_k)|\le e^{CN}(1+|z_k|)^N$ for $k>N$.
Inserting $L_i$ in~\eqref{s:eq:C} gives
\begin{equation}\label{s:eq:shiftupper}
\frac{A_NC_j(x_j)_{ii}}{m_i}\le e^{CN}\Bigl(\frac{x_{N+1}}{x_i}\Bigr)^n\qquad(i\le j\le N).
\end{equation}
For $i\le(1-\epsilon)N$, $(x_{N+1}/x_i)^n\le\exp(-c_\epsilon nN/s_N)$, which beats $e^{CN}$ and every power of $N$, and Proposition~\ref{s:pr:positive}(5) applies as before.
For the reverse bound at $j/N\to u\in(0,1)$, interpolation on $\{1,\dots,N+1\}\setminus\{j\}$ as in the lower bound for the cost gives $A_NC_j(x_j)_{jj}/m_j\ge e^{-CN}(x_{N+1}/x_j)^n$.
This gives~\eqref{eq:T14}, since $n\log(x_{N+1}/x_j)=np(\log u+o(1))$ or $np(\log u+o(1))/\log N$, and $O(N)=o(nN/s_N)$.
All slots $J_0\le j\le(1-\epsilon)N$ pass, and the disjointness of the intervals $\mathcal I_j$ gives $e\le N+J_0$.
\qed
\section{The equilibrium at the edge}\label{se:equilibrium}

The microscopic analysis needs three facts about the equilibrium measure of Theorem~\ref{th:T}.
Its band must be a single interval with square-root behavior at both ends, it must be explicit on the reciprocal grid, and it must have a finite-degree counterpart whose ends are computable.
Subsection~\ref{a:su:reg} proves regularity from two curvature estimates.
Subsection~\ref{a:su:eq} computes the measure for $x_j=1/j$.
Subsection~\ref{su:moving} introduces the finite-degree measure and proves that its ends exist, are unique and converge.

\subsection{Regularity}\label{a:su:reg}

Let $\gamma\ge0$ and $V_0(u)=\beta u+p\gamma\log u$.
By Lemma~\ref{s:le:potential} and Proposition~\ref{s:pr:shift}(1), the functional $\mathcal J$ with the field $\beta u$ replaced by $V_0$ has a unique maximizer $\rho$.

\begin{theorem}[Regularity]\label{th:reg}
For both profiles $f(u)=u^{-p}$ and $f(u)=-\log u$ with $p>0$, the maximizer $\rho$ for the field $V_0$ has a single band $(a,b)$ with $0<a<1<b<\infty$.
It equals one on $(0,a)$, zero on $(b,\infty)$, and lies strictly between zero and one and is real analytic on $(a,b)$.
At $a$ the vacancy density $1-\rho$, and at $b$ the density $\rho$, is the square root of the distance to the endpoint times a real analytic factor that is positive at the endpoint.
\end{theorem}

The case $\gamma>0$ covers the finite rescaled shifts of Proposition~\ref{s:pr:shift}(1).
This regularity theorem first appeared as Theorem~41 of the original combined Pad\'e paper (Hexagon 2612.05210v1).

\begin{proof}
Write $H(u)=2\int\log|f(u)-f(v)|\rho(v)\,dv-V_0(u)$ and $\ell_0$ for its level.
By Lemma~\ref{s:le:potential} and its proof, which hold for $V_0$, the maximizer equals one on $(0,a)$ with $0<a<1$ and has bounded support with right end $b$.
Moreover $H$ is continuous, $H\ge\ell_0$ on the support of $\rho\,du$, $H\le\ell_0$ on the support of $(1-\rho)\,du$, and $H>\ell_0$ on $(0,a)$.
Since $\int\rho=1$ and $\rho\le1$, with $\rho<1$ on a set of positive measure in $(a,1)$, we have $b>1$.
Two curvature bounds exclude degenerate behavior.

(C1) On an open interval where $\rho=1$, $H''>0$, uniformly near a finite positive endpoint.
For any $u_0$ in the interval set $L=c_*u_0$ as in the proof of Lemma~\ref{s:le:potential}.
In the splitting $\rho=\mathbf 1_{(0,L)}+(\rho-\mathbf 1_{(0,L)})$, the difference vanishes near $u_0$.
For $v\ne u_0$, direct differentiation of the logarithm of an absolute value gives $-p[(1+p)\omega-1]/[u_0^2(\omega-1)^2]$, with $\omega=(u_0/v)^p$, in the power case, and $-[\log(u_0/v)+1]/[u_0\log(u_0/v)]^2$ in the logarithmic case.
These formulas hold on both sides of $u_0$, and their sign is nonpositive for $v<L$ and nonnegative for $v>L$.
The difference of densities has the matching signs, so its contribution to $H''(u_0)$ is nonnegative.
Differentiation is valid by separation from $u_0$ and the integrable tails of the explicit differentiated kernels.
The filled part contributes $-2L\psi(c_*)/u_0^2$, which is strictly positive because $\psi(c_*)<0$.
The field contributes $-V_0''=p\gamma/u_0^2\ge0$.
Thus the positive lower bound is uniform as $u_0$ tends to a finite positive endpoint.

(C2) On an open interval where $\rho=0$, in the coordinate $X=f(u)$, the second derivative $H_{XX}$ is negative, uniformly near a finite endpoint.
Indeed the field $\beta X^{-1/p}-\gamma\log X$, respectively $\beta e^{-X}-p\gamma X$, is strictly convex in $X$, and the logarithmic potential is concave off the support.
The logarithmic contribution to $H_{XX}$ is $-2\int(X-f(v))^{-2}\rho(v)\,dv$, and the field contribution is strictly negative, bounded above by a negative constant on a neighborhood of any finite positive endpoint $u$.

\emph{Consequences of the curvature bounds.}
The density is saturated on $(0,a)$ and vanishes to the right of $b$ by the variational inequalities and the end behavior of the potential.
These curvature signs exclude bounded components of the strict inequalities with equal potential at both ends, using $u$ for the saturated component and $X$ for the void component.
Once $H=\ell_0$ on the band, the strict void inequality beyond $b$ follows from concavity in $X$ and the variational upper bound there: an additional zero would force the function above its level between the two zeros.

\emph{A single band.}
A bounded component of $\{H>\ell_0\}$ with endpoints in $(0,\infty)$ is saturated, with $H=\ell_0$ at its ends, which contradicts (C1).
A component of $\{H<\ell_0\}$ inside $(a,b)$ is void, with $H=\ell_0$ at its ends, which contradicts (C2).
So $H=\ell_0$ on $[a,b]$, and $H<\ell_0$ beyond $b$ by (C2).

\emph{The band is regular.}
The log kernel near $u_0>0$ splits into $\log|u-v|$ and a real analytic contribution, by the nonzero diagonal divided difference of $f$.
Contributions with $v$ away from $u_0$ have an analytic extension after taking real parts, with the integrable tails controlled by the same kernel bounds.
In a small upper half-disk we can therefore use $\Phi(z)=2\int_I\log(z-v)\rho(v)\,dv+G_0(z)$, with $G_0$ real on the diameter.
Its boundary values are continuous.
The imaginary boundary derivative is $-2\pi\rho$ in distributions since the imaginary part of the log integral equals $2\pi\int_{v>x}\rho(v)\,dv$.
Continuity up to the diameter and the estimate $O(h(1+|\log h|))$ at any of its interior points follow by splitting the integral into $|v-u_0|\le2h$ and its complement, where $h=|z-u_0|$.
In the first region the integrals of the log magnitudes and the arguments are $O(h(1+|\log h|))$, uniformly even as $z$ approaches the diameter.
In the second region the logarithmic difference is $O(h/|v-u_0|)$.
Reflection across the diameter where $\Re\Phi=\ell_0$ gives a holomorphic extension there, so the boundary density has a real analytic representative on the open band.

At an interior zero of $\rho$ that representative is $O((u-u_0)^2)$.
At an interior zero of $1-\rho$, use the same quadratic bound for the deficit, and subtract the completely filled interval as above.
The differentiated kernel formulas then extend to the point by centered second differences.
Indeed on the interval $|v-u_0|\le2h$ the three log terms of the second difference cancel their common $\log h$ after scaling $v-u_0=hs$.
Their integrals against a density $O(|v-u_0|^2)$ are $O(h^3)$ before division by $h^2$.
On the complement the quotient is bounded locally by $C/|v-u_0|^2$ and converges pointwise to the differentiated kernel.
The separated tails are uniformly integrable.
For the void computation the same argument in $X$ applies, since $f'$ is nonzero and the pushed-forward local density vanishes quadratically.
The corresponding strict curvature contradicts the identity $H=\ell_0$ near the point.
Thus $0<\rho<1$ in the band.

\emph{Square-root edges.}
At $a$ remove the local filled contribution to $\Phi$ and restore its real analytic real potential by its holomorphic extension.
For the constant density on a small interval $I$ around $a$, this real potential is analytic inside $I$, as follows from the primitive $w\log w-w$ at the two ends of $I$.
The resulting function has imaginary boundary derivative $2\pi(1-\rho)$.
At $b$ use $\Phi$ itself.
At either endpoint subtract the endpoint value.
Use $w=\sqrt{z-a}$ at $a$, and $w=\sqrt{b-z}$ at $b$, with $w>0$ on the band.
The upper $z$ half-disk maps to a quadrant.
The function is purely imaginary on its real boundary ray because $H=\ell_0$ on the band.
It is real on the imaginary boundary ray because its imaginary part is constant on the saturated or void side.
By Schwarz reflection across both axes it extends holomorphically across the punctured disk in $w$ and is odd.
The log modulus estimate gives $O(|w|^2(1+|\log|w||))$, so the origin is removable and the linear coefficient is zero.
If the cubic coefficient vanished, the real potential on the off-band side would be $O(|u-e|^{5/2})$ with a convergent series in half-integer powers.
Its second derivative in $u$ would then tend to zero there.
At $a$ this contradicts the saturated curvature bound directly.
At $b$ it also implies the second derivative in $X$ tends to zero, by the chain rule and $f'(b)\ne0$.
Thus the cubic coefficient is nonzero.
Differentiating the imaginary part on the band gives a square root times a real analytic function, for $1-\rho$ at $a$ and for $\rho$ at $b$.
The sign on the open band and the nonzero cubic coefficient make the endpoint values of both analytic factors positive.
\end{proof}

\subsection{The reciprocal grid}\label{a:su:eq}

For $f(u)=1/u$ the kernel of Theorem~\ref{th:T} separates as
\[
\log|f(u)-f(v)|=\log|u-v|-\log u-\log v.
\]
For a probability density $\rho$ the functional of Theorem~\ref{th:T} is therefore
\begin{equation}\label{a:eq:Jsep}
\mathcal J(\rho)=\iint\log|u-v|\,\rho(u)\rho(v)\,du\,dv-\int V(u)\rho(u)\,du,\qquad V(u)=\beta u+2\log u .
\end{equation}
Determine $0<d<1$ and $a,b,\lambda$ by
\begin{equation}\label{eq:airyconst}
\frac\beta2=\operatorname{arcosh}(1/d)-\sqrt{1-d^2},\qquad a=\frac1{1+d},\quad b=\frac1{1-d},\qquad\lambda=\Bigl(\frac{2\sqrt{ab}}{a^2\sqrt{b-a}}\Bigr)^{2/3}.
\end{equation}
The right side of the first equation decreases strictly from $+\infty$ to $0$ as $d$ increases from $0$ to $1$, so $d$ is unique.
We write $g_0(z)=\int_0^b\log(z-v)\rho(v)\,dv$ with the principal logarithm, so that $2\Re g_0(u)-V(u)$ is the potential $H(u)$ of Theorem~\ref{th:T} up to an additive constant.
We denote the level of $2\Re g_0-V$ on the band by $\ell_0$.

\begin{proposition}\label{a:pr:eq}
Define on $(a,b)$ the density
\[
k(v)=\frac{\sqrt{ab}}{\pi v^2\sqrt{(v-a)(b-v)}} ,
\]
and let $\rho(x)=\int_{\max(x,a)}^bk(v)\,dv$ for $0<x<b$, and $\rho=0$ on $[b,\infty)$.
Then $\rho$ is the maximizer of Theorem~\ref{th:T} for $x_j=1/j$, and its band is $(a,b)$.
Let $\Upsilon_0(z)=\sqrt{(z-a)(z-b)}$ be the branch that is analytic off $[a,b]$ and positive on $(b,\infty)$.
Then for $z\notin[a,b]$ with $\Re z>0$,
\begin{equation}\label{a:eq:gpp}
g_0''(z)=-\frac1{z^2}-\frac{\sqrt{ab}}{z^2\Upsilon_0(z)}.
\end{equation}
The function $2\Re g_0-V$ equals $\ell_0$ on $[a,b]$, exceeds $\ell_0$ on $(0,a)$ and is less than $\ell_0$ on $(b,\infty)$.
As $x\downarrow a$ one has $1-\rho(x)=\pi^{-1}\lambda^{3/2}\sqrt{x-a}\,(1+O(x-a))$.
\end{proposition}

\begin{proof}
Put $w=1/v$.
From $1/a=1+d$ and $1/b=1-d$ one finds $(v-a)(b-v)=ab\,(d^2-(w-1)^2)/w^2$.
Hence $k(v)\,|dv|=w\,dw/(\pi\sqrt{d^2-(w-1)^2})$ on $1-d<w<1+d$.
This is $w$ times the arcsine density of $(1-d,1+d)$.
The arcsine density has mean $1$, so $\int k=1$ and $\int vk(v)\,dv=\int(1/w)\,w\,dw/(\pi\sqrt{d^2-(w-1)^2})=1$.
Thus $\rho=1$ on $(0,a]$, $0\le\rho\le1$, and $\int_0^b\rho=\int_a^bvk(v)\,dv=1$.
So $\rho$ is admissible.

Write $\rho(v)=\int_a^b\mathbf 1_{\{v<w\}}k(w)\,dw$.
Then $g_0'(z)=\int\rho(v)\,dv/(z-v)=\log z-\int_a^bk(w)\log(z-w)\,dw$, and
\[
g_0''(z)=\frac1z-\int_a^b\frac{k(v)}{z-v}\,dv .
\]
For $z\notin[a,b]$ we use the arcsine identity
\begin{equation}\label{a:eq:arcsine}
\int_a^b\frac{dv}{\pi(z-v)\sqrt{(v-a)(b-v)}}=\frac1{\Upsilon_0(z)} ,
\end{equation}
which follows by putting $v=\frac{a+b}2+\frac{b-a}2\cos\theta$ and then $\tan(\theta/2)$ as variable.
Partial fractions give $1/(v^2(z-v))=1/(zv^2)+1/(z^2v)+1/(z^2(z-v))$.
Evaluating~\eqref{a:eq:arcsine} and its derivative at $z=0$, where $\Upsilon_0(0)=-\sqrt{ab}$ and $\Upsilon_0'(0)=(a+b)/(2\sqrt{ab})$, gives
\begin{equation}\label{a:eq:arcmoments}
\int_a^b\frac{dv}{\pi v\sqrt{(v-a)(b-v)}}=\frac1{\sqrt{ab}},\qquad
\int_a^b\frac{dv}{\pi v^2\sqrt{(v-a)(b-v)}}=\frac{a+b}{2(ab)^{3/2}} .
\end{equation}
Since $(a+b)/(2ab)=\frac12(1/a+1/b)=1$, we obtain
$\int_a^bk(v)\,dv/(z-v)=1/z+1/z^2+\sqrt{ab}/(z^2\Upsilon_0(z))$.
This proves~\eqref{a:eq:gpp}.

On the band the boundary value $\Upsilon_{0,+}$ is purely imaginary, so $\Re g''_{0,+}(x)=-1/x^2$.
Hence $\Re g'_{0,+}(x)-1/x$ is constant on $(a,b)$.
As $x\to+\infty$ one has $g_0'(x)-1/x\to0$, and on $(b,\infty)$ its derivative is $-\sqrt{ab}/(x^2\Upsilon_0(x))$.
By continuity of $\Re g_0'$ at $b$ the constant is
\[
\int_b^\infty\frac{\sqrt{ab}\,dx}{x^2\Upsilon_0(x)}=\int_0^{1-d}\frac{w\,dw}{\sqrt{(1-w)^2-d^2}}=\operatorname{arcosh}(1/d)-\sqrt{1-d^2}=\frac\beta2 ,
\]
where we put $w=1/x$ and used $(1-aw)(1-bw)=ab((1-w)^2-d^2)$.
The derivative of $2\Re g_0-V$ on the band is $2\Re g'_{0,+}-\beta-2/x=0$.
So $2\Re g_0-V$ is constant on $[a,b]$, and its derivative vanishes at $a$ and $b$ by continuity of $\Re g_0'$ up to the real axis.
Off the band on the positive axis its second derivative is $2g_0''+2/x^2=-2\sqrt{ab}/(x^2\Upsilon_0(x))$.
This is positive on $(0,a)$, where $\Upsilon_0<0$, and negative on $(b,\infty)$.
Hence $2\Re g_0-V>\ell_0$ on $(0,a)$ and $<\ell_0$ on $(b,\infty)$.

These are the variational inequalities, and they imply maximality.
Indeed let $\nu$ be admissible.
Put $\mu=\nu-\rho$, a signed measure of mass zero.
Since $\mathcal J$ is quadratic,
\[
\mathcal J(\nu)-\mathcal J(\rho)=\int(2\Re g_0-V-\ell_0)\,d\mu+\iint\log|u-v|\,d\mu(u)\,d\mu(v).
\]
For mass zero the double integral equals $I(\mu)$ of Lemma~\ref{s:le:concave}, so it is negative unless $\mu=0$.
The single integral is at most zero because $\mu\le0$ on $(0,a)$, where the integrand is positive, the integrand vanishes on $[a,b]$, and $\mu\ge0$ on $(b,\infty)$, where the integrand is negative.
Thus $\rho$ is the unique maximizer.
Finally $1-\rho(x)=\int_a^xk(v)\,dv$ for $a<x<b$, and $k(v)=\frac{\sqrt{ab}}{\pi a^2\sqrt{b-a}}(v-a)^{-1/2}(1+O(v-a))$.
Integration gives the vacancy asymptotic with $\lambda^{3/2}=2\sqrt{ab}/(a^2\sqrt{b-a})$.
\end{proof}

\subsection{The finite-degree edge}\label{su:moving}

From now on the shift $n\ge0$ is fixed.
We work in the increasing coordinate of Section~\ref{su:equilibrium}, with the midpoint convention for the index.
The limiting coordinate is $Z(u)=-f(u)$, that is $Z(u)=-u^{-p}$ for the power profile and $Z(u)=\log u$ for the logarithmic profile.
Let $\rho$, $a$ and $b$ be as in Theorems~\ref{th:T} and~\ref{th:reg}.

\begin{definition}\label{de:H}
Data satisfying the hypotheses of Theorem~\ref{th:T} with $\sigma>1$ and fixed $n$ are \emph{analytic} if there are real functions $X$ and $w$ on $[t_0,\infty)$ with $X(j)=x_j$ and $w(j)=w_j$ for all large $j$, such that the following holds.
Put
\begin{equation}\label{eq:ZV}
Z_N(u)=-A_NX(Nu+\tfrac12)-B_N,\qquad V_N(u)=-\frac1N\log\bigl(w(Nu+\tfrac12)X(Nu+\tfrac12)^n\bigr)+\varkappa_N,
\end{equation}
with the constant $\varkappa_N$ chosen so that $V_N(1)=\beta$.
For every compact interval $K\subset(0,\infty)$ there is a complex neighborhood $\Omega_K$ such that, for large $N$, $Z_N$ and $V_N$ extend holomorphically to $\Omega_K$ and converge there uniformly to $Z$ and $\beta u$.
\end{definition}

Examples are $X(t)=g(t)(1+\alpha t^{-\sigma})$ for large $t$, with $g$ either profile, and $w(t)=t^\nu\exp(-\beta t-\sum_kc_kt^{q_k})$ with real constants and $0<q_k<1$.
For the power profile $A_NX(Nu+\frac12)=(u+\frac1{2N})^{-p}(1+O(N^{-\sigma}))$ on compact sets.
For the logarithmic profile $\log(Nu+\frac32)=\log N+\log(u+\frac3{2N})$ gives $Z_N(u)=\log u+O(1/\log N+N^{-\sigma}\log N)$.
In the normalized field the nonconstant errors are $O(N^{-1}+\sum_kN^{q_k-1})$.
Finitely many of the $x_j$ and $w_j$ may be changed, as long as positivity and strict decrease of the $x_j$ are kept.

The analytic hypothesis forces $\log(w_{j+1}/w_j)\to-\beta$.
Indeed Cauchy estimates give $V_N'\to\beta$ on compact sets, and taking $N=j$ gives the difference of $\log w$ over one site up to $O(1/j)$.
So the hypothesis excludes the weights of Section~\ref{se:rough}, whose logarithms jump by large amounts between adjacent sites.

Write $z_j=-A_Nx_j-B_N$, an increasing sequence, and $u_j=(j-\frac12)/N$, so that $z_j=Z_N(u_j)$ for all large $j$.
Estimates~\eqref{s:eq:compact}--\eqref{s:eq:T7} hold with $u_j$ in place of $j/N$, since the two differ by $1/(2N)$.
Fix $0<c<a$ and put $m=\lfloor Nc\rfloor$ and $c_N=m/N$.
Cauchy estimates give $Z_N'\to Z'>0$ on compact subsets of $(0,\infty)$.
On a sufficiently thin convex neighborhood, $\Re Z_N'$ is bounded below by a positive constant, so the integral of $Z_N'$ along any segment gives injectivity.
Shrinking the neighborhoods, $Z_N$ is univalent on a fixed complex neighborhood of $[c/2,2b]$ with inverse $U_N$, and we put $\mathcal V_N=V_N\circ U_N$.
For $A<D$ in $Z_N((c,2b))$ let
\[
r(x)=\sqrt{(x-A)(D-x)}\ (A<x<D),\qquad\Upsilon(z)=\sqrt{(z-A)(z-D)},
\]
where $\Upsilon$ is analytic off $[A,D]$ with $\Upsilon(z)\sim z$ at infinity.
So $\Upsilon<0$ on $(-\infty,A)$, $\Upsilon>0$ on $(D,\infty)$, and $\Upsilon_\pm=\pm ir$ on $(A,D)$.
The \emph{filled measure} is
\[
S_A=\frac1N\sum_{j\le m}\delta_{z_j}+(Z_N)_\#\bigl(\mathbf 1_{[c_N,U_N(A)]}\,du\bigr).
\]
It consists of a discrete head and a continuous fill whose density in $z$ is $U_N'$.
The \emph{edge equations} are
\begin{equation}\label{eq:edge}
\int\frac{x^k\,dS_A(x)}{\Upsilon(x)}+\frac1{2\pi}\int_A^D\frac{x^k\mathcal V_N'(x)}{r(x)}\,dx=\mathbf 1_{k=1},\qquad k=0,1.
\end{equation}
For the limit we use the same expression with $\frac1N\sum_{j\le m}\delta_{z_j}$ replaced by $Z_\#(\mathbf 1_{(0,c)}du)$, $Z_N$ by $Z$ and $\mathcal V_N$ by $\mathcal V=\beta U$, where $U=Z^{-1}$.

\begin{proposition}[The moving edge]\label{pr:moving}
Let the data be analytic.
For large $N$ the edge equations~\eqref{eq:edge} have a unique solution $(\mathcal A_N,\mathcal D_N)$ in a fixed neighborhood of $(Z(a),Z(b))$, and $\mathcal A_N\to Z(a)$, $\mathcal D_N\to Z(b)$.
Put $a_N=U_N(\mathcal A_N)$, $b_N=U_N(\mathcal D_N)$, and
\[
G_N(z)=\Upsilon(z)\Bigl(\int\frac{dS_{\mathcal A_N}(x)}{\Upsilon(x)(z-x)}+\frac1{2\pi}\int_{\mathcal A_N}^{\mathcal D_N}\frac{\mathcal V_N'(x)\,dx}{r(x)(z-x)}\Bigr)
\]
with $\Upsilon$ and $r$ for $(\mathcal A_N,\mathcal D_N)$.
Then the following hold.
\begin{enumerate}
\item $G_N$ is the Cauchy transform of a probability measure $\mu^{\mathrm{eq}}_N$, which equals $S_{\mathcal A_N}$ on $(-\infty,\mathcal A_N]$ and has a density $\psi_N=-\Im G_{N,+}/\pi$ on $(\mathcal A_N,\mathcal D_N)$.
\item The site density $\rho_N(u)=\psi_N(Z_N(u))Z_N'(u)$ satisfies $0<\rho_N<1$ on $(a_N,b_N)$, and $\rho_N\to\rho$ locally uniformly on $(a,b)$.
Near the ends $1-\rho_N(u)=\sqrt{u-a_N}\,r_{a,N}(u)$ and $\rho_N(u)=\sqrt{b_N-u}\,r_{b,N}(u)$ with real analytic factors converging uniformly on fixed disks to positive limits at the ends.
The number $\lambda_N=\bigl(\pi r_{a,N}(a_N)\bigr)^{2/3}$ tends to $\lambda=(\pi r_a(a))^{2/3}>0$.
\item Let $g_N(z)=\int\log(z-x)\,d\mu^{\mathrm{eq}}_N(x)$ with principal logarithms.
There is a constant $\ell_N$ with $g_{N,+}+g_{N,-}-\mathcal V_N=\ell_N$ on $[\mathcal A_N,\mathcal D_N]$, and $\ell_N$ converges.
For each $c<c'<a$ and $e>b$ there is $\eta>0$ such that for large $N$
\[
\begin{aligned}
2\Re g_N-\mathcal V_N-\ell_N&\ge\eta\,\min\bigl(1,(\mathcal A_N-x)^{3/2}\bigr)&&\text{on }[Z_N(c'),\mathcal A_N],\\
2\Re g_N-\mathcal V_N-\ell_N&\le-\eta\,\min\bigl(1,(x-\mathcal D_N)^{3/2}\bigr)&&\text{on }[\mathcal D_N,Z_N(e)].
\end{aligned}
\]
For the interval ending at $e$, use the analytic extension and inverse on a neighborhood of $[c/2,\max(2b,e)]$.
\end{enumerate}
\end{proposition}

The equations~\eqref{eq:edge} say that $G_N(z)=1/z+O(z^{-2})$ at infinity, so that $\mu^{\mathrm{eq}}_N$ has mass one.
The discrete head avoids evaluating the profile at the origin, where the hypotheses give no control.
Moving the cut $c$ between two fixed interior values changes the two moments by $O(N^{-2})$, by the midpoint rule on the intervening regular segment.
The same midpoint estimate applies to the contribution of the replaced head to $L_A(z)$ on a smaller disk about $A$, since its kernel is $1/(\Upsilon(x)(z-x))$ and the disk is separated from the replaced segment.
Uniform implicit inversion gives the same order for the endpoint errors, and the formula for $\lambda_N^{3/2}$ in Lemma~\ref{le:ends} gives that order for the slope.
So it changes $\mathcal A_N$, $\mathcal D_N$ and $\lambda_N$ by $O(N^{-2})$ and the edge $Na_N$ by $O(N^{-1})$.
A common factor of all masses disappears when $V_N$ is normalized.

The proof uses two expansions at the ends.
For $(A,D)$ near $(Z(a),Z(b))$ let $G_{A,D}$ be defined as $G_N$ with $(A,D)$ in place of $(\mathcal A_N,\mathcal D_N)$, without imposing~\eqref{eq:edge}.
We call such $(A,D)$ a trial pair and $G_{A,D}$ the trial transform.
The trial measure $\mu_{A,D}$ is the possibly signed measure equal to $S_A$ on $(-\infty,A]$ and to $-\Im G_{A,D,+}/\pi$ on $(A,D)$.

\begin{lemma}\label{le:ends}
There are functions $L_A$ and $L_D$, analytic in fixed disks about $A$ and $D$ and depending smoothly on $(A,D)$, uniformly in $N$, such that
\begin{equation}\label{eq:ends}
G_{A,D}=\tfrac12\mathcal V_N'\mp i\pi U_N'+\Upsilon L_A\ \text{near }A,\qquad G_{A,D}=\tfrac12\mathcal V_N'+\Upsilon L_D\ \text{near }D,
\end{equation}
with the upper sign in the upper half-plane.
As $N\to\infty$ they converge, with all derivatives, to the corresponding functions of the limit problem.
At the solution of~\eqref{eq:edge}, $\lambda_N^{3/2}=\sqrt{\mathcal D_N-\mathcal A_N}\,Z_N'(a_N)^{3/2}L_A(\mathcal A_N)$, and $\psi_N(x)=-r(x)L_D(x)/\pi$ near $\mathcal D_N$.
\end{lemma}

\begin{proof}
The arcsine identity~\eqref{a:eq:arcsine} on $[A,D]$ reads $\int_A^Ddx/(\pi r(x)(z-x))=1/\Upsilon(z)$.
Hence the band term equals
\[
\frac{\Upsilon(z)}{2\pi}\int_A^D\frac{\mathcal V_N'(x)\,dx}{r(x)(z-x)}=\frac12\mathcal V_N'(z)-\frac{\Upsilon(z)}{2\pi}\int_A^D\frac{\mathcal V_N'(x)-\mathcal V_N'(z)}{x-z}\,\frac{dx}{r(x)} ,
\]
and the last integral is analytic in $z$ near $[A,D]$.
The part of $S_A$ on $(-\infty,A-\eta]$ contributes an analytic function near $A$ and $D$.
On $[A-\eta,A]$ the density is $U_N'$, and $\Upsilon(x)=-\sqrt{(A-x)(D-x)}$.
With $t=A-x$ and $\varphi(t)=U_N'(A-t)/\sqrt{D-A+t}$, analytic near $t=0$, this part equals
\[
-\int_0^\eta\frac{\varphi(t)\,dt}{\sqrt t\,(z-A+t)}=-\frac{\pi\varphi(A-z)}{\sqrt{z-A}}+\ell_1(z),
\]
where $\ell_1$ is analytic for $|z-A|<\eta$.
Indeed subtract $\varphi(A-z)$ from the numerator, which leaves an analytic divided difference, and extend only the constant integral to infinity, using $\int_0^\infty dt/(\sqrt t(w+t))=\pi/\sqrt w$.
Now $\varphi(A-z)=U_N'(z)/\sqrt{D-z}$, and $\Upsilon(z)/(\sqrt{z-A}\sqrt{D-z})$ is constant in each half of the disk.
The jump of $G_{A,D}$ across $(A-\eta,A)$ is $-2\pi iU_N'$ by the Plemelj formula, which fixes the constants as $\pm i$.
This proves~\eqref{eq:ends}.
All terms are explicit integrals, analytic in $z$ and smooth in $(A,D)$ after the substitutions $t=s^2$ and $x=\frac{A+D}2-\frac{D-A}2\cos\theta$, and they converge with $Z_N$ and $\mathcal V_N$.

On the band near $A$, $\Im G_{N,+}=-\pi U_N'+rL_A$, so $\psi_N=U_N'-rL_A/\pi$ and $1-\rho_N=rL_A/(\pi U_N')$.
Since $r(x)=\sqrt{D-A}\sqrt{x-A}\,(1+O(x-A))$ and $x-\mathcal A_N=Z_N'(a_N)(u-a_N)(1+O(u-a_N))$, this gives the formula for $\lambda_N$.
The formula near $\mathcal D_N$ is read off in the same way.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{pr:moving}]
\emph{The limit problem.}
Let $\mu^{\mathrm{eq}}=Z_\#(\rho\,du)$, $g(z)=\int\log(z-x)\,d\mu^{\mathrm{eq}}(x)$ and $G=g'$.
By Theorem~\ref{th:reg}, $\mu^{\mathrm{eq}}$ has density $U'$ on $(-\infty,A_\infty]$, where $A_\infty=Z(a)$, and a band density on $(A_\infty,D_\infty)$, $D_\infty=Z(b)$, with square-root ends.
The equilibrium relation $H=\ell$ on $[a,b]$ reads $2\int\log|x-y|\,d\mu^{\mathrm{eq}}(y)-\mathcal V(x)=\ell$ on the band, so $G_++G_-=\mathcal V'$ there.
We show that $(A_\infty,D_\infty)$ solves the limiting edge equations and that $G=G_{A_\infty,D_\infty}$.

Consider $\Phi(z)=G(z)/\Upsilon(z)$ minus the two transforms in the definition of $G_{A,D}$ for $(A,D)=(A_\infty,D_\infty)$.
Choose a disk containing the band and both ends of the local filled interval.
The density of the limiting equilibrium is continuous across $A,D$, is H\"older there, and is analytic on each neighboring open interval after removing its square-root term.
Its Cauchy transform is bounded near the ends.
Indeed, on a fixed interval $[e-\eta,e+\eta]$ about an end $e$, extend the density by zero to the void side if needed and subtract its value at $t=\Re z$.
The difference divided by $z-x$ is bounded by $C|x-t|^{\alpha-1}$ for the local H\"older exponent $\alpha>0$.
The constant term integrates to a bounded logarithm difference, since the ends of the fixed interval stay away from $e$.
The same boundedness argument applies to the Cauchy transform of the trial measure, by the endpoint formulas of Lemma~\ref{le:ends}.
The jumps of $G/\Upsilon$ are $-2\pi iU'/\Upsilon$ on the fill and $(G_++G_-)/\Upsilon_+=-i\mathcal V'/r$ on the band.
The two explicit transforms cancel these jumps.
The boundedness of the actual transform and the endpoint formulas for the trial transform give $O(|z-e|^{-1/2})$ for the glued residual, so both isolated singularities are removable.
The filled measure is unbounded, and we control it at infinity as follows.
For a filled point $x$ the term $G(z)/\Upsilon(z)$ contains $1/(\Upsilon(z)(z-x))$, and the filled transform contains $1/(\Upsilon(x)(z-x))$.
Their difference
\[
\frac{1/\Upsilon(z)-1/\Upsilon(x)}{z-x}
\]
is analytic in $z$ across the filled set.
For $q=1/\Upsilon$ the expansion at infinity has the form $q(z)=Q(1/z)$, with $Q$ analytic near zero.
When $|z|,|x|$ are sufficiently large,
\[
\frac{q(z)-q(x)}{z-x}=-\frac1{zx}\,\frac{Q(1/z)-Q(1/x)}{1/z-1/x}.
\]
The last quotient extends analytically at $z=x$ and is bounded on a product of smaller disks.
So the divided difference is $O(1/(|z||x|))$, uniformly along the remote filled ray, since each divided difference of $w^{-k}$ contains at least one inverse power of each variable.
For bounded filled $x$ it is $O((1+|1/\Upsilon(x)|)/|z|)$, integrable at $A$ since $dS_A=U'(x)\,dx$ there and $1/\Upsilon(x)=O((A-x)^{-1/2})$.
This proves the uniform decay and extension across the remote filled ray for the subtracted limiting transform.
The actual compact band transform divided by $\Upsilon$ and the subtracted weighted band transform together are $O(1/|z|)$.
Since $\int d\mu^{\mathrm{eq}}(x)/(1+|x|)<\infty$, $\Phi$ is entire and tends to zero, so $\Phi=0$ and $G=G_{A_\infty,D_\infty}$.
The weighted moments of the trial measure use $q(x)$ and $xq(x)$, which have the same locally integrable singularity and are bounded on the remote head.
To read off the moments, write $\int dM(x)/(z-x)$ for the bracket, where $dM=dS_A/\Upsilon+\mathcal V'(x)\,dx/(2\pi r)$.
Near $A_\infty$ the weights $1/\Upsilon$ and $x/\Upsilon$ are $O((A_\infty-x)^{-1/2})$ and the filled density is bounded, and on the remote fill they are bounded.
Thus $dM$ and $x\,dM$ have finite total variation, by the integrable inverse-square-root ends and the bounded weights on the remote head.
Along the positive real ray $z/(z-x)$ is uniformly bounded on the support, and dominated convergence gives $\int z\,dM/(z-x)\to M_0=\int dM$.
Since $G(z)\to0$ and $\Upsilon(z)/z\to1$, this forces $M_0=0$.
Expand the weighted Cauchy transform as $\int dM/(z-x)=M_0/z+z^{-1}\int x\,dM(x)/(z-x)$.
Then $zG(z)=\Upsilon(z)\int x\,dM(x)/(z-x)$, and dominated convergence gives $zG(z)\to\int x\,dM=M_1$.
Since $\mu^{\mathrm{eq}}$ has mass one, $zG(z)\to1$ and $M_1=1$.

\emph{Invertibility.}
For $(A,D)$ near $(A_\infty,D_\infty)$ write $\Psi(A,D)=(M_0,M_1-1)$ for the limit problem.
Let $(\dot A,\dot D)$ be a null vector of the derivative of $\Psi$ at $(A_\infty,D_\infty)$, and let $\dot G$ be the derivative of $G_{A,D}$ in this direction.
We claim that $G_{A,D}-M_0$ is its Cauchy transform.
For a nearby trial pair, $\Upsilon(z)=z-(A+D)/2+\widetilde Q(1/z)$, with $\widetilde Q$ analytic and vanishing at zero.
The filled part of $G_{A,D}$ minus the Cauchy transform of $S_A$ is $\int dS_A(x)\,(\Upsilon(z)-\Upsilon(x))/(\Upsilon(x)(z-x))$.
The linear part of $\Upsilon$ gives $1$ in the divided difference, and the analytic inverse-variable remainder gives $O(1/(|z||x|))$ when both variables are large.
For bounded $x$ the divided difference is $1+O(1/|z|)$, with a uniform constant, since $\Upsilon(x)$ is bounded there.
Division by $\Upsilon(x)$ is integrable.
So the kernel is analytic in $z$ off $[A,D]$ and equals $1/\Upsilon(x)+O(1/(|z||x|))$ for large $|z|$ and $|x|$, and this part is $\int dS_A/\Upsilon+O(1/|z|)$.
The band part of $G_{A,D}$ is $\frac1{2\pi}\int\mathcal V'\,dx/r+O(1/|z|)$.
Subtract the Cauchy transform of the fill and the compact band Cauchy transform of $-\Im G_{A,D,+}/\pi$.
The jumps cancel, and the endpoint expansions and the H\"older estimate above give removable endpoint singularities.
So $G_{A,D}-M_0$ minus the Cauchy transform of $\mu_{A,D}$ is analytic off $[A,D]$, has no jump on the band by the definition of $\mu_{A,D}$, has removable singularities at $A$ and $D$, and tends to zero.
It is therefore zero.
On the positive ray, by dominated convergence with $x\,dM$,
\[
G_{A,D}=M_0+\frac{M_1-(A+D)M_0/2}{z}+o(1/z).
\]
Hence the mass of $\mu_{A,D}$ is $\lim z(G_{A,D}-M_0)=M_1-\frac12(A+D)M_0$, the numerator of the displayed coefficient, which is the trial mass.
Only the part of $\mu_{A,D}$ on $[A_\infty-\eta,D]$ depends on $(A,D)$, and its Cauchy transform is analytic outside a fixed disk and smooth in $(A,D)$.
Fix an interval containing the variable part of the trial measure and all endpoints in the parameter neighborhood.
Its complement carries a fixed filled measure.
On a fixed large circle the Cauchy transform of the compact part depends continuously differentiably on the endpoints by the endpoint substitutions and the explicit formula for the trial transform.
The coefficients of its convergent exterior Laurent series may therefore be differentiated by Cauchy's formula on that circle.
In a null direction of the two moments both the derivative of $M_0$ and the derivative of the mass vanish.
The fixed tail has zero variation, so $\dot G=O(1/z^2)$ uniformly at infinity.
The function $\dot G$ has no jump on the filled set, where the jump of $G_{A,D}$ is $-2\pi iU'$, and $\dot G_++\dot G_-=0$ on the band, where $G_{A,D,+}+G_{A,D,-}=\mathcal V'$.
Hence $\Upsilon\dot G$ has no jumps.
By~\eqref{eq:ends}, $\Upsilon\dot G=\Upsilon\dot\Upsilon L_A+\Upsilon^2\dot L_A$ near $A$, and $\Upsilon\dot\Upsilon=-\frac12\dot A(z-D)-\frac12\dot D(z-A)$ is bounded.
The same holds near $D$.
So $\Upsilon\dot G$ is entire and $O(1/z)$, hence zero.
Evaluating at $z=A$ gives $\frac12\dot A(D-A)L_A(A)=0$, and $L_A(A)>0$ by Lemma~\ref{le:ends} and Theorem~\ref{th:reg}.
So $\dot A=0$, and similarly $\dot D=0$ since $L_D(D)<0$.

\emph{Convergence of the equations.}
The edge equations for finite $N$ converge to the limit equations in $C^1$ on a fixed neighborhood of $(A_\infty,D_\infty)$.
For the head, the kernels $x^k/\Upsilon(x)$, $k=0,1$, and their derivatives in $(A,D)$ are bounded on $(-\infty,A_\infty-\eta]$.
So the indices $j\le\delta N$ contribute $O(\delta)$, both for the sum and for the limiting integral over $(0,\delta)$.
For $\delta N<j\le m$ we have $z_j=Z_N(u_j)$, and the sums converge to the integrals by the midpoint rule and uniform convergence of $Z_N$ with derivatives on $[\delta,c]$.
The continuous fill and the band converge after the substitutions of Lemma~\ref{le:ends}.
The implicit function theorem, in the form of the contraction argument with the inverse of the limiting derivative, gives a unique solution $(\mathcal A_N,\mathcal D_N)$ near $(A_\infty,D_\infty)$ and its convergence.

\emph{Properties of the solution.}
The argument of the first step, now with a compactly supported filled measure, shows that $G_N$ is the Cauchy transform of $\mu^{\mathrm{eq}}_N$ and that $\mu^{\mathrm{eq}}_N$ has mass one.
On compact subsets of the open band, $G_{N,+}$ converges uniformly to $G_+$, since all terms in its definition converge.
Hence $\rho_N\to\rho$ there.
Near the ends Lemma~\ref{le:ends} and Theorem~\ref{th:reg} give the square-root factors and their positive limits, so $0<\rho_N<1$ on $(a_N,b_N)$ for large $N$.
On the band $G_{N,+}+G_{N,-}=\mathcal V_N'$, which integrates to the constant $\ell_N$.
Its convergence follows by evaluating at an interior band point, using the convergence of the logarithmic potentials proved next.

On the continuous fill near $\mathcal A_N$, \eqref{eq:ends} gives
\[
\frac{d}{dx}(2\Re g_N-\mathcal V_N)=2\Upsilon L_A=-2\sqrt{(\mathcal A_N-x)(\mathcal D_N-x)}\,L_A(x).
\]
Integration from $\mathcal A_N$, where the expression equals $\ell_N$, gives the lower bound near $\mathcal A_N$.
Near $\mathcal D_N$ the same argument with $L_D<0$ gives the upper bound.
Away from the ends we use convergence of $\Re g_N$ to $\Re g$ on $[Z(c'),A_\infty-\eta]$ and $[D_\infty+\eta,Z(e)]$, together with the strict inequalities $H>\ell$ on $(0,a)$ and $H<\ell$ on $(b,\infty)$ of Theorem~\ref{th:reg}.
For this convergence, the head points with $j\le\delta N$ contribute $\frac1N\sum_{j\le\delta N}\log|x-z_j|$.
By~\eqref{s:eq:T7} this is at most $\frac CN\sum_{j\le\delta N}(1+\log(N/j))=O(\delta(1+|\log\delta|))$ in absolute value.
The same bound holds for the limiting integral over $(0,\delta)$.
The remaining head points are separated from $x$ by a fixed distance, so their sum converges by the midpoint rule.
The continuous fill and band have bounded densities, and their logarithmic integrals converge uniformly.
\end{proof}
\section{The denominator at the moving edge}\label{se:edge}

This section proves an exact local formula for the Pad\'e denominator near the moving edge $C_N=Na_N+\frac12$.
The formula expresses a nonvanishing multiple of the denominator through the two Airy functions and the lattice phase.
The proof is a steepest descent analysis of an interpolation problem for the orthogonal polynomial $p_N$ of Proposition~\ref{s:pr:positive}(2), in the spirit of Baik, Kriecherbauer, McLaughlin and Miller~\cite{BKMMbook} and Bleher and Liechty~\cite{BleherLiechty}.
The new difficulty is that the nodes are not a lattice and accumulate at a finite point.
We keep the lattice structure only in the site variable $u$, on a fixed regular interval, and remove the head and the tail of the grid by two exact transformations across vertical lines.

\subsection{Statement}

Let the data be analytic, and let $\mathcal A_N,\mathcal D_N,a_N,b_N,\lambda_N,\mu^{\mathrm{eq}}_N,g_N,\ell_N$ be as in Proposition~\ref{pr:moving}.
For a real number $t$ near $C_N=Na_N+\tfrac12$ write
\[
u=\frac{t-\frac12}N,\qquad X(t)=-\frac{Z_N(u)+B_N}{A_N},
\]
so that $X$ is the interpolant of Definition~\ref{de:H}, decreasing on the relevant range, and $X(j)=x_j$.
We call $t$ the \emph{site coordinate} of the point $y=X(t)$.
A reciprocal pole $y$ near $x_j$ thus has a site coordinate $t$ near $j$, and $Q(1/X(t))=0$ exactly when $X(t)$ is a reciprocal pole.

\begin{theorem}[Envelope formula]\label{th:envelope}
Let the data be analytic.
There are real analytic functions $F_N$ and $d_N$ on a fixed complex disk about $a$, bounded uniformly in $N$, with
\[
F_N(a_N)=0,\qquad F_N'(a_N)=-\lambda_N,
\]
and a real analytic function $\Omega_N$ without zeros for $|t-C_N|<\epsilon N$ for some fixed $\epsilon>0$, such that with $\zeta=N^{2/3}F_N(u)$
\begin{equation}\label{eq:envelope}
\begin{split}
\Omega_N(t)\,Q\bigl(1/X(t)\bigr)&=\cos(\pi t)\bigl\{\Ai(\zeta)+N^{-1/3}d_N(u)\Ai'(\zeta)\bigr\}\\
&\quad-\sin(\pi t)\bigl\{\Bi(\zeta)+N^{-1/3}d_N(u)\Bi'(\zeta)\bigr\}.
\end{split}
\end{equation}
Moreover, with $r(x)=\sqrt{(x-\mathcal A_N)(\mathcal D_N-x)}$,
\begin{equation}\label{eq:DN}
\begin{gathered}
d_N(a_N)=\frac{1+(\mathcal D_N-\mathcal A_N)\theta_N}{\sqrt{(\mathcal D_N-\mathcal A_N)\lambda_N/Z_N'(a_N)}}+O(N^{-1}),\\
\theta_N=-\frac1{2\pi}\int_{\mathcal A_N}^{\mathcal D_N}\frac{\log U_N'(x)-\log U_N'(\mathcal A_N)}{(x-\mathcal A_N)\,r(x)}\,dx .
\end{gathered}
\end{equation}
\end{theorem}

Equation~\eqref{eq:DN} computes the correction from the data up to $O(N^{-1})$, without locating a pole.
The term $\log U_N'$ is the Jacobian of the site variable, and keeping it is what makes~\eqref{eq:DN} accurate to a fraction of a site.

Throughout this section $N$ is large and fixed, and we suppress the index $N$ on $A,D,U,\mathcal V,g,\ell$ and $Z$ when no confusion arises.
The letter $z$ denotes the increasing coordinate, and the nodes are $z_j=-A_Nx_j-B_N$.
They increase to the accumulation point $z_\infty=-B_N$.
We write $\sigma_3=\operatorname{diag}(1,-1)$, $\mathsf U(v)=\bigl(\begin{smallmatrix}1&v\\0&1\end{smallmatrix}\bigr)$ and $\mathsf L(v)=\bigl(\begin{smallmatrix}1&0\\v&1\end{smallmatrix}\bigr)$.

\subsection{The interpolation problem}\label{a:su:rhp}

Put $W_j=e^{-N\varkappa_N}m_j$ with the constant $\varkappa_N$ of~\eqref{eq:ZV}.
Then $W_j=e^{-NV_N(u_j)}=e^{-N\mathcal V(z_j)}$ whenever $z_j=Z_N(u_j)$, that is for all large $j$.
The monic orthogonal polynomial of degree $N$ for the masses $W_j$ at the nodes $z_j$ is
\begin{equation}\label{eq:qN}
q_N(z)=(-A_N)^Np_N\Bigl(-\frac{z+B_N}{A_N}\Bigr),
\end{equation}
since $z\mapsto-(z+B_N)/A_N$ is affine and sends $z_j$ to $x_j$.
Let $q_{N-1}$ be the monic orthogonal polynomial of degree $N-1$ and $s_{N-1}=\sum_jW_jq_{N-1}(z_j)^2>0$.
Let $Y_1=(q_N,\,c\,q_{N-1})^t$ with $c=-2\pi iN/s_{N-1}$, and put
\begin{equation}\label{a:eq:Y}
Y_2(z)=-\frac1{2\pi iN}\sum_{j\ge1}\frac{W_jY_1(z_j)}{z-z_j},\qquad Y=(Y_1,Y_2).
\end{equation}
The sum converges for $z$ off the closure of the nodes, since the nodes are bounded and the weights summable.

\begin{lemma}\label{a:le:Y}
The matrix $Y$ is analytic off $\{z_j\}\cup\{z_\infty\}$, with simple poles at the nodes, where
$\operatorname{res}_{z_j}Y_2=-(2\pi iN)^{-1}W_jY_1(z_j)$.
Its determinant is $1$.
As $z\to\infty$, $Y(z)z^{-N\sigma_3}=I+O(1/z)$.
\end{lemma}

\begin{proof}
The residues are read off from~\eqref{a:eq:Y}.
For $|z|$ larger than twice the bound of the nodes, expand $1/(z-z_j)$ in powers of $z_j/z$.
Orthogonality kills the first $N$ terms for $q_N$ and the first $N-1$ terms for $q_{N-1}$.
The choice of $c$ makes the coefficient of $z^{-N}$ in $Y_{22}$ equal to one.
This gives the behavior at infinity.
The determinant equals $-(2\pi iN)^{-1}\sum_jW_j\,c\,[q_N(z)q_{N-1}(z_j)-q_{N-1}(z)q_N(z_j)]/(z-z_j)$.
Each quotient is a polynomial of degree at most $N-1$ whose coefficients are bounded uniformly in $j$, since the nodes are bounded.
The weights are summable, so the determinant is a polynomial.
It tends to one at infinity, so it is identically one.
\end{proof}

Define
\begin{equation}\label{a:eq:T}
\mathbf T=e^{-N\ell\sigma_3/2}\,Y\,e^{-N(g-\ell/2)\sigma_3}.
\end{equation}
Since $\mu^{\mathrm{eq}}_N$ is a compactly supported probability measure, $e^{Ng}=z^N(1+O(1/z))$ and $\mathbf T=I+O(1/z)$ at infinity.
For real $x$ off the nodes and off the support of $\mu^{\mathrm{eq}}_N$, $\mathbf T_+=\mathbf T_-\operatorname{diag}(\tau,\tau^{-1})$ with $\tau=e^{-N(g_+-g_-)}$ and $g_+-g_-=2\pi i\mu^{\mathrm{eq}}_N((x,\infty))$.
In the head and to the right of $D$ the mass $N\mu^{\mathrm{eq}}_N((x,\infty))$ is an integer, so $\mathbf T$ has no jump there.
On the continuous fill $\mu^{\mathrm{eq}}_N((x,\infty))=1-U(x)$, because $\mu^{\mathrm{eq}}_N((-\infty,x])=m/N+U(x)-c_N$.
So $\tau=e^{2\pi iNU(x)}$ there.

In a fixed complex neighborhood of the regular interval $Z([c/2,2b])$, where $U$ is defined, put for a sign $\nu=\pm1$
\begin{equation}\label{a:eq:kappa}
\kappa_\nu=U'\,e^{N(2g-\mathcal V-\ell)},\qquad d_\nu=-e^{2\pi i\nu NU},\qquad D_\nu=1-d_\nu,
\end{equation}
where $g$ is taken from the half-plane $\nu=\operatorname{sign}\Im z$ and continued analytically across the real axis.
The zeros of $D_\nu$ are the points with $NU\in\Z+\frac12$, that is the nodes $z_j=Z(u_j)$.
At such a node $D_\nu'=-2\pi i\nu NU'(z_j)$, so
\begin{equation}\label{a:eq:res}
\operatorname{res}\frac1{D_\nu}=\operatorname{res}\frac{d_\nu}{D_\nu}=-\frac{\nu}{2\pi iNU'(z_j)},\qquad d_\nu(z_j)=1.
\end{equation}
Continue $\mathbf T$ from the half-plane $\nu$ to a neighborhood of a node.
Its second column has a simple pole with residue $-\kappa_\nu(z_j)/(2\pi iNU'(z_j))$ times the first column.
Indeed the left factor in~\eqref{a:eq:T} does not affect relations between columns, and the residue relation of Lemma~\ref{a:le:Y} is multiplied by $e^{2N(g-\ell/2)}W_j=e^{N(2g-\mathcal V-\ell)}$.

Near the ends we use the phase functions
\begin{equation}\label{a:eq:phi}
\phi_D=\frac{\mathcal V+\ell}2-g,\qquad \phi_A=g-\frac{\mathcal V+\ell}2+i\pi\nu(U-1).
\end{equation}
On the continuous fill $\phi_A$ has no jump, because $g_+-g_-=2\pi i(1-U)$ there, and $2\phi_A=g_++g_--\mathcal V-\ell$.
On the upper side of the band, $\mu^{\mathrm{eq}}_N((-\infty,x])=U(A)+\int_A^x\psi_N$ gives
\begin{equation}\label{eq:phiband}
\phi_{A,+}(x)=i\pi\int_{a_N}^{U(x)}(1-\rho_N),\qquad \phi_{D,+}(x)=-i\pi\int_{U(x)}^{b_N}\rho_N,
\end{equation}
and the lower values are the negatives.
By Proposition~\ref{pr:moving}(2), $\int_{a_N}^u(1-\rho_N)=\frac23r_{a,N}(a_N)(u-a_N)^{3/2}(1+O(u-a_N))$, and similarly at $b_N$.
Hence there are conformal maps $f_A$ and $f_D$ on fixed disks about $A$ and $D$ with
\begin{equation}\label{a:eq:fe}
\phi_e=\tfrac23f_e^{3/2},\qquad f_A'(A)=-\lambda_N U'(A),\qquad f_D'(D)>0,
\end{equation}
where $f_e$ is positive on the side off the band and the powers are principal.
The map $f_A$ sends the upper half of its disk to the lower half-plane, and $f_D$ sends its upper half-disk to the upper half-plane.
The maps converge with $N$, by Lemma~\ref{le:ends}.
We put $F_N=f_A\circ Z_N$, so that $F_N(a_N)=0$ and $F_N'(a_N)=-\lambda_N$.
Finally $\kappa_\nu=U'e^{-2N\phi_D}$, and from $e^{2\pi i\nu N(U-1)}=e^{2\pi i\nu NU}$ we get $\kappa_\nu d_\nu=-U'e^{2N\phi_A}$.

\subsection{Removing the mesh}\label{a:su:lens}

The poles of $\mathbf T$ sit on the real axis, where we also need to factor the jump.
Both tasks are done by one change of the unknown in thin strips about the regular interval.
Fix numbers $c<d<l<a$ and $e>b$, and replace $d,l,e$ by $\lfloor Nd\rfloor/N$, $\lfloor Nl\rfloor/N$ and $\lfloor Ne\rfloor/N$, without changing the notation.
Put $z_L=Z(d)$ and $z_R=Z(e)$.
Between the vertical lines $\Re z=z_L$ and $\Re z=z_R$, in a thin upper and lower strip about the real axis, multiply $\mathbf T$ on the right by the following matrices.
Between the lines and outside the strips leave $\mathbf T$ unchanged.
\begin{equation}\label{a:eq:lens}
\begin{aligned}
&\mathbf X_\nu=\mathsf U\Bigl(-\nu\frac{\kappa_\nu d_\nu}{D_\nu}\Bigr)&&\text{(void)},\\
&\mathbf K_\nu=\begin{pmatrix}1/D_\nu&0\\-\nu/\kappa_\nu&D_\nu\end{pmatrix}&&\text{(fill)},\\
&\mathbf M_\nu=\begin{pmatrix}1/D_\nu&-\nu\kappa_\nu d_\nu/D_\nu\\-\nu/\kappa_\nu&1\end{pmatrix}&&\text{(band)}.
\end{aligned}
\end{equation}
Here void, fill and band refer to regions above and below $(D,z_R)$, $(z_L,A)$ and $(A,D)$, separated as described below.
Call the result $\mathbf S$.
A direct multiplication, using $1+d_\nu/D_\nu=1/D_\nu$ and $d_\nu+D_\nu=1$, gives
\begin{equation}\label{a:eq:fact}
\mathbf M_\nu=\mathbf X_\nu\mathsf L(-\nu/\kappa_\nu)=\mathbf K_\nu\mathsf U(-\nu\kappa_\nu d_\nu).
\end{equation}

\begin{lemma}\label{a:le:nopoles}
$\mathbf S$ has no poles at the nodes between the two lines.
\end{lemma}

\begin{proof}
Write $\mathbf T=(\mathbf T_1,\mathbf T_2)$ near a node, continued from one half-plane.
For $\mathbf X_\nu$ the first column is unchanged and the second becomes $\mathbf T_2-\nu\kappa_\nu(d_\nu/D_\nu)\mathbf T_1$.
By~\eqref{a:eq:res} its residue is $-\frac{\kappa_\nu}{2\pi iNU'}\mathbf T_1+\frac{\nu^2\kappa_\nu}{2\pi iNU'}\mathbf T_1=0$.
For $\mathbf K_\nu$ the second column is $D_\nu\mathbf T_2$, regular since $D_\nu$ vanishes at the node.
The first column is $\mathbf T_1/D_\nu-(\nu/\kappa_\nu)\mathbf T_2$, with residue $-\frac{\nu}{2\pi iNU'}\mathbf T_1+\frac{\nu}{2\pi iNU'}\mathbf T_1=0$.
For $\mathbf M_\nu$ use~\eqref{a:eq:fact}, since $\mathsf L(-\nu/\kappa_\nu)$ and $\mathsf U(-\nu\kappa_\nu d_\nu)$ are regular.
If $A$ or $D$ is itself a node, the same computation applies to bounded sector limits, because $g$ has bounded one-sided derivatives there by~\eqref{a:eq:fe}.
\end{proof}

We now compute the jumps of $\mathbf S$ on the real axis between the lines, oriented from left to right with the upper side as the $+$ side.

\begin{lemma}\label{a:le:realjumps}
On the fill, band and void parts of the real axis between the lines, $\mathbf S_+=\mathbf S_-J$ with
\begin{equation}\label{a:eq:realjumps}
J=\mathsf L\bigl(-U'^{-1}e^{-2N\phi_A}\bigr),\qquad
J=J_{U'}:=\begin{pmatrix}0&U'\\-1/U'&0\end{pmatrix},\qquad
J=\mathsf U\bigl(U'e^{-2N\phi_D}\bigr),
\end{equation}
respectively.
\end{lemma}

\begin{proof}
On the real line $d_-=1/d_+$, so $D_-^{-1}+D_+^{-1}=1$ and $d_-/D_-=-1/D_+$.
On the fill $\tau=e^{2\pi iNU}=-d_+$, so $D_+=1+\tau$ and $D_-=(1+\tau)/\tau$.
Moreover $\kappa_+/\kappa_-=e^{2N(g_+-g_-)}=\tau^{-2}$.
Multiplying out $\mathbf K_-^{-1}\operatorname{diag}(\tau,\tau^{-1})\mathbf K_+$ gives diagonal entries $\tau D_-/D_+=1$ and $D_+/(\tau D_-)=1$, upper entry zero, and lower entry
\[
-\frac\tau{\kappa_-D_+}-\frac1{\tau D_-\kappa_+}=-\frac{\tau+\tau^2}{\kappa_-(1+\tau)}=-\frac\tau{\kappa_-}.
\]
Since $e^{2Ng_-}=e^{N(g_++g_-)}\tau$, we have $\tau/\kappa_-=U'^{-1}e^{-N(g_++g_--\mathcal V-\ell)}=U'^{-1}e^{-2N\phi_A}$.

On the band $2\Re g_\pm-\mathcal V-\ell=0$, hence $\kappa_\pm=U'\tau^{\mp1}$.
With $\mathbf X_\pm=\mathsf U(x_\pm)$, $x_+=-\kappa_+d_+/D_+$ and $x_-=\kappa_-d_-/D_-$, we get
$\mathbf X_-^{-1}\operatorname{diag}(\tau,\tau^{-1})\mathbf X_+=\mathsf U(-x_-)\operatorname{diag}(\tau,\tau^{-1})\mathsf U(x_+)$, whose upper entry is
$\tau x_+-x_-/\tau=-U'd_+/D_+-U'd_-/D_-=U'(1-d_+)/D_+=U'$.
By~\eqref{a:eq:fact} the band jump is
$\mathsf L(-1/\kappa_-)\bigl(\begin{smallmatrix}\tau&U'\\0&\tau^{-1}\end{smallmatrix}\bigr)\mathsf L(-1/\kappa_+)$.
With $1/\kappa_+=\tau/U'$ and $1/\kappa_-=1/(U'\tau)$ a direct multiplication gives $J_{U'}$.
On the void $\tau=1$ and $\kappa_+=\kappa_-=U'e^{-2N\phi_D}$, and the same computation of the upper entry gives $\kappa_+(1-d_+)/D_+=U'e^{-2N\phi_D}$.
\end{proof}

The boundaries between the regions are chosen as follows.
In fixed small disks about $A$ and $D$ the boundary between the $\mathbf K$ and $\mathbf M$ regions, respectively between the $\mathbf X$ and $\mathbf M$ regions, is the preimage under $f_e$ of the rays $\arg f_e=\pm2\pi/3$.
These curves start at $e$ and run into the band side, where $\Re\phi_e<0$ off $e$.
By~\eqref{a:eq:fact} the jumps across them are
\begin{equation}\label{a:eq:lensjumps}
\mathbf K_\nu^{-1}\mathbf M_\nu=\mathsf U(-\nu\kappa_\nu d_\nu)=\mathsf U(\nu U'e^{2N\phi_A}),\qquad
\mathbf X_\nu^{-1}\mathbf M_\nu=\mathsf L(-\nu/\kappa_\nu)=\mathsf L(-\nu U'^{-1}e^{2N\phi_D}).
\end{equation}
Outside the endpoint disks these lens boundaries continue to the edges of the strips.

The strips have piecewise smooth edges independent of $N$ up to the convergence of the conformal maps.
On each edge the multiplier in~\eqref{a:eq:lens} must be exponentially close to the identity.
Write $P_0=\Re(2g-\mathcal V-\ell)$ and $Y_0=2\pi|\Im U|$, so that $|d_\nu|=e^{-NY_0}$.
The edge of a $\mathbf K$ region needs $P_0>0$, that of an $\mathbf X$ region needs $P_0-Y_0<0$, and that of an $\mathbf M$ region needs both.
Over compact parts of the open band, the vertical derivatives at the real axis give
\[
P_0=2\pi U'(x)\rho_N(U(x))|\Im z|+O(|\Im z|^2),\qquad Y_0=2\pi U'(x)|\Im z|+O(|\Im z|^2),
\]
and $0<\rho_N<1$ there, so thin horizontal edges satisfy both inequalities.
Over compact parts of the fill and the void between the lines and the endpoint disks, the strict inequalities of Proposition~\ref{pr:moving}(3) and continuity give the required signs on thin edges.
Near $A$, $P_0=2\Re\phi_A+Y_0$, and near $D$, $P_0-Y_0=-2\Re\phi_D-Y_0$.
In the disk about $e\in\{A,D\}$ use an arc $|f_e|=2r_0$, with $r_0$ small and fixed, on which the absolute value of $\arg f_e$ runs from a small $\alpha>0$ to $\pi-\alpha$.
Up to the lens ray, $2\Re\phi_e=\frac43|f_e|^{3/2}\cos(\frac32\arg f_e)$ is favorable for $|\arg f_e|<\pi/3$.
For $\pi/3\le|\arg f_e|\le2\pi/3$ the term $Y_0$, which is at least a constant times $r_0$ there, dominates the term of order $r_0^{3/2}$.
From the ray toward $\pi-\alpha$ the cosine is negative, which gives the second sign, and its modulus divided by $|\sin\arg f_e|$ stays bounded, while $Y_0\ge cr_0|\sin\arg f_e|$ by conformality.
So both signs hold on the band part of the arc.
Choosing $\alpha$ small, short segments in the same open sign regions join the arcs to the horizontal edges.
On the lens rays outside the endpoint disks, where $|f_e|$ is bounded below on the lens rays, $2\Re\phi_e=-\frac43|f_e|^{3/2}$, so the jumps~\eqref{a:eq:lensjumps} are exponentially small there.
All edges stay a positive distance from the real axis, where $D_\nu=1+O(e^{-cN})$.
Consequently the multipliers~\eqref{a:eq:lens} differ from the identity by $O(e^{-cN})$ on all strip edges, and the same holds for the lens jumps outside the disks and for the real jumps~\eqref{a:eq:realjumps} on the fill and the void outside the disks.

\subsection{The head and the tail}\label{a:su:zero}

To the left of $\Re z=z_L$ the nodes include the discrete head, where no interpolation is available.
To the right of $\Re z=z_R$ they accumulate at $z_\infty$.
We remove both by exact transformations that keep the actual polynomial $q_N$.

\emph{The left half-plane.}
Let $k=Nl$, $P(z)=\prod_{j\le k}(z-z_j)$,
\[
g_L(z)=\frac1N\sum_{j\le m}\log(z-z_j)+\int_{c_N}^{l}\log\bigl(z-Z(v)\bigr)\,dv,\qquad g_R=g-g_L,\qquad \Psi=Pe^{-Ng_L}.
\]
The function $g_R$ is the logarithmic potential of the part of $\mu^{\mathrm{eq}}_N$ beyond $Z(l)$, of mass $1-l$.
On $\Re z<z_L$ we have
\[
\mathbf T\Psi^{-\sigma_3}=e^{-N\ell\sigma_3/2}\,Y\operatorname{diag}\bigl(P^{-1}e^{-N(g_R-\ell/2)},\,Pe^{N(g_R-\ell/2)}\bigr).
\]
The exponentials are single valued there, because $N(1-l)$ is an integer.
The second column is regular, since $P$ vanishes at every node in the half-plane.
At a node $z_j$ with $j\le Nd$ the first column has a simple pole, and its residue equals $c_j$ times the value of the second column, where
\begin{equation}\label{eq:cj}
c_j=\frac{-2\pi iN\,e^{-2N(g_R(z_j)-\ell/2)}}{W_j\,P'(z_j)^2}.
\end{equation}
This follows by taking the residue of $Y_2$ before multiplying by $P$.
On $\Re z<z_L$ we set
\begin{equation}\label{a:eq:Szero}
\mathbf S=\mathbf T\,\Psi^{-\sigma_3}\,\mathsf L\Bigl(-\sum_{j\le Nd}\frac{c_j}{z-z_j}\Bigr),
\end{equation}
which removes every pole, those of the discrete head included.
So $\mathbf S$ is analytic on $\Re z<z_L$.

\emph{The right half-plane.}
On $\Re z>z_R$ put
\[
\mathbf S=\mathbf T\,\mathsf U\Bigl(-\sum_{j>Ne}\frac{b_j}{z-z_j}\Bigr),\qquad b_j=-\frac{W_j\,e^{N(2g(z_j)-\ell)}}{2\pi iN}.
\]
These $b_j$ are exactly the residues of the second column of $\mathbf T$ relative to the first, so the poles cancel.
With $E=e^{N(g-\ell/2)}$ the corrected second column is, up to the constant left factor,
\[
-\frac{E(z)}{2\pi iN}\Bigl[\sum_{j\le Ne}\frac{W_jY_1(z_j)}{z-z_j}+\sum_{j>Ne}W_j\frac{Y_1(z_j)-E(z_j)^2Y_1(z)/E(z)^2}{z-z_j}\Bigr].
\]
The tail nodes and their limit $z_\infty$ lie in a compact subset of $\{\Re z>z_R\}$, and $E$ is analytic and nonzero there.
The terms of the second sum are divided differences of the analytic function $Y_1/E^2$, bounded uniformly on a neighborhood of $z_\infty$, and the weights are summable.
So the series converges normally, and $\mathbf S$ is analytic on $\Re z>z_R$, including at $z_\infty$.
Since $\mathbf T$ has no real jump to the right of $D$, $\mathbf S$ has no jump in this half-plane.

\begin{lemma}\label{a:le:zero}
On the two vertical lines the jump of $\mathbf S$ is $I+\Delta$ with
\[
|\Delta(z)|\le\frac{C}{N(1+|\Im z|)}\ \text{on }\Re z=z_L,\qquad |\Delta(z)|\le\frac{Ce^{-cN}}{1+|\Im z|}\ \text{on }\Re z=z_R,
\]
for constants $C,c>0$ independent of $N$.
\end{lemma}

\begin{proof}
\emph{The residues on the left.}
Let $L_j=\frac1N\sum_{i\le k,i\ne j}\log|z_j-z_i|+\Re g_R(z_j)$, so that $\log|c_j|=\log(2\pi N)-N\bigl(2L_j+N^{-1}\log W_j-\ell\bigr)$.
We claim that $2L_j+N^{-1}\log W_j-\ell\ge\eta>0$ for all $j\le Nd$ and large $N$.
If $j/N\to v\in(0,d]$ along a subsequence, then $L_j\to\int\log|f(v)-f(s)|\rho(s)\,ds$ and $N^{-1}\log W_j\to-\beta v$, so the expression tends to $H(v)-\ell>0$ by Theorem~\ref{th:T}.
For the convergence of $L_j$, the discrete terms with $0<|i-j|\le\delta N$ are bounded below by $\frac1N\sum_{0<|i-j|\le\delta N}\log(c_K|i-j|/N)$, by~\eqref{s:eq:spacing}, which is $-O(\delta(1+|\log\delta|))-O(\log N/N)$.
The continuous counterpart is $O(\delta(1+|\log\delta|))$, and the remaining terms converge by the midpoint rule.
If $j/N\to0$, then $z_j\to-\infty$.
The nodes with $u_i\in[d,l]$ and the measure defining $g_R$ lie in a fixed bounded set, so they contribute at least $(l-d)\log|z_j|-C\to+\infty$.
The negative parts of all other logarithms are bounded by the same spacing sum, uniformly in $j$, and $N^{-1}\log W_j\ge-C$ since $\log w_j=-\beta j+o(j)$ and $\varkappa_N=o(1)$.
So the expression tends to $+\infty$, and the claim follows by a subsequence argument.
Hence $|c_j|\le2\pi Ne^{-\eta N}$.
The line $\Re z=z_L$ has distance at least $c_1/N$ from every node, because $Nd$ is an integer while the nodes sit at the midpoints $u_j$.
So the lower factor in~\eqref{a:eq:Szero} is $I+O(N^3e^{-\eta N}/(1+|\Im z|))$ on the line.

\emph{The factor $\Psi$ on the left.}
The head factors cancel, and
\[
\Psi=\prod_{m<j\le k}(z-z_j)\exp\Bigl\{-N\int_{c_N}^l\log\bigl(z-Z(v)\bigr)\,dv\Bigr\}.
\]
For $z$ in the strip near the line put $w=NU(z)$ and split $z-Z(v)=(U(z)-v)\,\mathcal D(z,v)$, with the divided difference $\mathcal D(z,v)=(Z(U(z))-Z(v))/(U(z)-v)$.
It is an average of $Z'$, so it has positive real part on a thin convex neighborhood, and its logarithm has bounded second derivatives in $v$.
The midpoint rule for $\log\mathcal D$ over the cells $[(j-1)/N,j/N]$, $m<j\le k$, has error $O(N^{-1})$.
For the first factor, with $\gamma_*(s)=\Gamma(s+\frac12)e^s/(\sqrt{2\pi}\,s^s)$ and principal powers,
\begin{equation}\label{a:eq:gamma}
\prod_{m<j\le k}(w-j+\tfrac12)\exp\Bigl\{-\int_m^k\log(w-s)\,ds\Bigr\}=D_\nu\,\gamma_*(w-m)\,\gamma_*(k-w).
\end{equation}
Indeed the product is $\Gamma(w-m+\frac12)/\Gamma(w-k+\frac12)$.
The reflection formula $\Gamma(\frac12+s)\Gamma(\frac12-s)=\pi/\cos(\pi s)$ with $s=w-k$ turns it into $\pi^{-1}\cos(\pi(w-k))\Gamma(w-m+\frac12)\Gamma(k-w+\frac12)$.
Next $\int_m^k\log(w-s)\,ds=(w-m)\log(w-m)-(w-k)\log(w-k)-(k-m)$, and $\log(w-k)=\log(k-w)+i\pi\nu$.
Inserting $\Gamma(s+\frac12)=\sqrt{2\pi}s^se^{-s}\gamma_*(s)$ for $s=w-m$ and $s=k-w$, the powers cancel.
The remaining factor is $2\cos(\pi(w-k))e^{i\pi\nu(w-k)}=1+e^{2\pi i\nu(w-k)}=D_\nu$, since $k$ is an integer.
So $\Psi=D_\nu\gamma_*(N(U-c_N))\gamma_*(N(l-U))(1+O(N^{-1}))$.
Stirling's formula gives $\gamma_*(s)=1+O(1/|s|)$ in the closed right half-plane, and both arguments have real part of order $N$ near the line.
Thus $\Psi/D_\nu=1+O(N^{-1})$.
Moreover $|D_\nu|$ is bounded below on the line.
If $N|\Im z|<1$, then $\Re(NU)=Nd+O(N^{-1})$ is within $O(N^{-1})$ of an integer, so $|D_\nu|\ge1/2$.
If $N|\Im z|\ge1$, then $|d_\nu|\le e^{-2\pi c_2}$ with $c_2>0$ from $|\Im U|\ge c_2|\Im z|$.
Inside the strip, $\mathbf S=\mathbf T\mathbf K_\nu$ to the right of the line, and $\Psi^{\sigma_3}\mathbf K_\nu$ has diagonal entries $\Psi/D_\nu$ and $D_\nu/\Psi$ and lower entry $-\nu/(\Psi\kappa_\nu)$.
The lower entry is exponentially small by Proposition~\ref{pr:moving}(3).
Outside the strip $\mathbf S=\mathbf T$ to the right of the line.
There the second derivative of $\log(z-Z(v))$ in $v$ is $-Z''/(z-Z)-(Z')^2/(z-Z)^2=O((1+|\Im z|)^{-1})$, so the midpoint rule gives $\Psi=1+O(1/(N(1+|\Im z|)))$.
This proves the bound on the left line.

\emph{The right line.}
For $e\le j/N\le K$ the void margin of Proposition~\ref{pr:moving}(3), applied with $K$ in place of $e$, gives $|b_j|\le Ce^{-\eta N}/N$.
For $j/N>K$, \eqref{s:eq:T7} and the bounded averaged logarithmic moment of $\mu^{\mathrm{eq}}_N$ give
\[
2\Re g(z_j)-\ell\le2\log(1+|z_j|)+2\int\log(1+|x|)\,d\mu^{\mathrm{eq}}_N(x)+|\ell|\le C(1+\log(j/N)).
\]
Choose $K$ so large that this is at most $\beta j/(4N)$, and $N$ so large that $\log W_j\le-3\beta j/4$ for $j>KN$.
Then $\sum_{j>KN}|b_j|\le Ce^{-\beta KN/2}/N$.
The line has distance at least $c/N$ from every node, so the sum in the definition of $\mathbf S$ is $O(Ne^{-\eta'N}/(1+|\Im z|))$ there.
In the strip $\mathbf X_\nu-I$ is exponentially small by the void margin, with $|D_\nu|$ bounded below as on the left.
\end{proof}

\subsection{Parametrices}\label{a:su:param}

Away from the ends, $\mathbf S$ is approximated by the solution of a problem with the single jump $J_{U'}$ on the band.
Let
\begin{equation}\label{a:eq:outer}
\Theta(z)=\exp\Bigl\{\frac{\Upsilon(z)}{2\pi i}\int_A^D\frac{\log U'(v)}{\Upsilon_+(v)(v-z)}\,dv\Bigr\},\qquad
\mathbf O(z)=\Theta(\infty)^{\sigma_3}\begin{pmatrix}\mathsf c&\mathsf d\\-\mathsf d&\mathsf c\end{pmatrix}\Theta(z)^{-\sigma_3},
\end{equation}
where $\mathsf c=(v+v^{-1})/2$, $\mathsf d=(v-v^{-1})/(2i)$, and $v(z)=((z-D)/(z-A))^{1/4}$ with $v(\infty)=1$.

\begin{lemma}\label{a:le:outer}
$\mathbf O$ is analytic off $[A,D]$, $\mathbf O(\infty)=I$, $\det\mathbf O=1$ and $\mathbf O_+=\mathbf O_-J_{U'}$ on $(A,D)$.
Near each end $\log\Theta-\frac12\log U'=\Upsilon\,\theta_0$ with $\theta_0$ analytic and bounded uniformly in $N$, and
$\theta_0(A)=\theta_N$ with $\theta_N$ as in~\eqref{eq:DN}.
The entries of $\mathbf O$ and $\mathbf O^{-1}$ are $O(|z-e|^{-1/4})$ near $e=A,D$ and bounded away from the ends, uniformly in $N$.
The number $\Theta(\infty)$ is positive and bounded above and below.
\end{lemma}

\begin{proof}
On the band $\Upsilon_+=ir=-\Upsilon_-$, and the Plemelj formula gives $\log\Theta_++\log\Theta_-=\log U'$.
So $\Theta_+\Theta_-=U'$.
On the band $v_+=iv_-$, which gives $\mathsf c_+=-\mathsf d_-$ and $\mathsf d_+=\mathsf c_-$, so that the middle matrix has jump $J_1=\bigl(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\bigr)$.
Conjugation gives $\Theta_-^{\sigma_3}J_1\Theta_+^{-\sigma_3}=J_{U'}$.
The determinant of the middle matrix is $\mathsf c^2+\mathsf d^2=1$.
From the arcsine identity one gets $\int_A^Ddv/(\Upsilon_+(v)(v-z))=i\pi/\Upsilon(z)$.
Writing $\log U'(v)=\log U'(z)+(\log U'(v)-\log U'(z))$ therefore gives $\log\Theta(z)=\frac12\log U'(z)+\Upsilon(z)\theta_0(z)$ with
\[
\theta_0(z)=\frac1{2\pi i}\int_A^D\frac{\log U'(v)-\log U'(z)}{\Upsilon_+(v)(v-z)}\,dv ,
\]
which is analytic near the ends.
At $z=A$ it equals $\theta_N$.
The bounds on $\mathbf O$ follow because $v^{\pm1}=O(|z-e|^{-1/4})$ and $\Theta^{\pm1}$ is bounded near the ends.
Finally $1/(2\pi i\,\Upsilon_+)$ is real on the band, so $\log\Theta(\infty)$ is real and bounded.
\end{proof}

At the ends we use the Airy model problem.
For $\mathrm F\in\{\Ai,\Bi\}$ write $\mathbf F=(\mathrm F,\mathrm F')^t$, and abbreviate the two vectors by $\mathbf a$ and $\mathbf b$.
Put $\mathbf c_\pm=(i\mathbf b\pm\mathbf a)/2$, so that $\mathbf c_+-\mathbf c_-=\mathbf a$ and $\mathbf c_++\mathbf c_-=i\mathbf b$, and
\[
\mathbf H=\frac1{2\sqrt\pi}\begin{pmatrix}1&i\\-1&i\end{pmatrix},\qquad
\Pi=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
In the $\zeta$-plane let $\epsilon=\operatorname{sign}\Im\zeta$ and define
\begin{equation}\label{a:eq:airymodel}
\mathbf A(\zeta)=[\mathbf a,\mathbf c_\epsilon]\times\begin{cases}I,&|\arg\zeta|<2\pi/3,\\ \mathsf L(-\epsilon),&2\pi/3<|\arg\zeta|<\pi.\end{cases}
\end{equation}

\begin{lemma}\label{a:le:airy}
$\det\mathbf A=i/(2\pi)$.
The jumps $\mathbf A_{\mathrm{below}}^{-1}\mathbf A_{\mathrm{above}}$ are $\mathsf U(1)$ on the positive axis and $J_1$ on the negative axis, and across the rays $\arg\zeta=\pm2\pi/3$ the matrix is multiplied on the right by $\mathsf L(\mp1)$.
Uniformly in the closed sectors, with the boundary values on their edges,
\begin{equation}\label{a:eq:airyasym}
\mathbf A(\zeta)=\zeta^{-\sigma_3/4}\bigl(\mathbf H+O(|\zeta|^{-3/2})\bigr)e^{-\frac23\zeta^{3/2}\sigma_3}\qquad(\zeta\to\infty).
\end{equation}
\end{lemma}

\begin{proof}
The determinant is $\frac i2(\Ai\Bi'-\Ai'\Bi)=i/(2\pi)$ by the Wronskian $\mathcal W\{\Ai,\Bi\}=1/\pi$ \cite[(9.2.7)]{DLMF}.
On the positive axis $[\mathbf a,\mathbf c_+]=[\mathbf a,\mathbf c_-]\mathsf U(1)$.
On the negative axis the jump is $\mathsf L(1)^{-1}\mathsf U(1)\mathsf L(-1)=\mathsf L(-1)\mathsf U(1)\mathsf L(-1)=J_1$.
The ray jumps are read off from~\eqref{a:eq:airymodel}.
For the asymptotics, the connection formula \cite[(9.2.11)]{DLMF} gives, with $\omega=e^{2\pi i/3}$,
\[
\tfrac12(\Ai(\zeta)+i\Bi(\zeta))=-\omega^2\Ai(\omega^2\zeta),\qquad
\tfrac12(i\Bi(\zeta)-\Ai(\zeta))=\omega\Ai(\omega\zeta).
\]
So the first entries of $\mathbf c_+$ and $\mathbf c_-$ are $-\omega^2\Ai(\omega^2\zeta)$ and $\omega\Ai(\omega\zeta)$, and the second entries are their derivatives.
In the two sectors next to the negative axis the first column becomes $\mathbf a\mp\mathbf c_\pm$, that is $-\mathbf c_-$ above and $\mathbf c_+$ below.
Thus every Airy function in $\mathbf A$ is evaluated at an argument with $|\arg|\le2\pi/3$, where
$\Ai(z)=\frac{z^{-1/4}}{2\sqrt\pi}e^{-\frac23z^{3/2}}(1+O(|z|^{-3/2}))$ and $\Ai'(z)=-\frac{z^{1/4}}{2\sqrt\pi}e^{-\frac23z^{3/2}}(1+O(|z|^{-3/2}))$ \cite[\S9.7]{DLMF}.
Substitution gives~\eqref{a:eq:airyasym}.
For instance in $0<\arg\zeta<2\pi/3$ one has $(\omega^2\zeta)^{3/2}=-\zeta^{3/2}$ and $(\omega^2\zeta)^{-1/4}=e^{i\pi/6}\zeta^{-1/4}$, so the first entry of $\mathbf c_+$ is $\frac{i}{2\sqrt\pi}\zeta^{-1/4}e^{\frac23\zeta^{3/2}}(1+O(|\zeta|^{-3/2}))$.
\end{proof}

For $e\in\{A,D\}$ put $P_D=I$, $P_A=\Pi$ and $\zeta_e=N^{2/3}f_e(z)$, so that $\frac23\zeta_e^{3/2}=N\phi_e$.
Use the positive square root of $U'$ on the real axis.
In the endpoint disks define
\begin{equation}\label{a:eq:localparam}
\mathbf E_e=\mathbf O\,U'^{\sigma_3/2}P_e\mathbf H^{-1}\zeta_e^{\sigma_3/4},\qquad
\mathbf P_e=\mathbf E_e\,\mathbf A(\zeta_e)\,e^{N\phi_e\sigma_3}P_eU'^{-\sigma_3/2}.
\end{equation}

\begin{lemma}\label{a:le:local}
$\mathbf E_e$ is analytic in the endpoint disk, with constant determinant $\det(P_e)\cdot2\pi/i$.
The matrices $\mathbf E_eN^{-\sigma_3/6}$ and their inverses are bounded uniformly in $N$, with all fixed derivatives, on smaller concentric disks.
The matrix $\mathbf P_e$ has determinant one and the same jumps as $\mathbf S$ in the endpoint disk, and on its boundary circle
\begin{equation}\label{a:eq:match}
\mathbf P_e\mathbf O^{-1}=I+O(N^{-1}).
\end{equation}
\end{lemma}

\begin{proof}
On the band $(\mathbf OU'^{\sigma_3/2})_+=(\mathbf OU'^{\sigma_3/2})_-J_1$, since $U'^{-\sigma_3/2}J_{U'}U'^{\sigma_3/2}=J_1$.
The matrix $\mathbf M(\zeta)=\zeta^{-\sigma_3/4}\mathbf H$ satisfies $\mathbf M_+=\mathbf M_-J_1$ on the negative $\zeta$-axis.
At $D$ the band is mapped to the negative axis with orientation preserved, so $\mathbf M^{-1}$ has the jump $J_1^{-1}$ from the left and $\mathbf E_D$ has no jump.
At $A$ the upper side of the band corresponds to the lower side of the negative axis.
Then $\mathbf M_{+}=\mathbf M_{-}J_1^{-1}$ in the $z$ orientation, and $\mathbf E_{A,+}=(\mathbf OU'^{\sigma_3/2})_-J_1\Pi J_1\mathbf M_-^{-1}=\mathbf E_{A,-}$, because $\Pi J_1\Pi=J_1^{-1}$.
The isolated singularity at $e$ is at most of order $|z-e|^{-1/2}$, so it is removable.
The determinant is $\det(P_e)\det\mathbf H^{-1}=\det(P_e)\cdot2\pi/i$, and $\det P_A=-1$.
With the second factor $P_e$ and $\det\mathbf A=i/(2\pi)$ the determinant of $\mathbf P_e$ is one.
On the boundary circle $\mathbf E_eN^{-\sigma_3/6}=\mathbf OU'^{\sigma_3/2}P_e\mathbf H^{-1}f_e^{\sigma_3/4}$ is bounded with its inverse uniformly in $N$, so the maximum principle gives the bounds inside, and Cauchy estimates give the derivatives.

The jumps of $\mathbf P_e$ are $U'^{\sigma_3/2}P_e\,e^{-N\phi_{e,-}\sigma_3}J_{\mathrm A}\,e^{N\phi_{e,+}\sigma_3}P_eU'^{-\sigma_3/2}$, where $J_{\mathrm A}$ is the jump of $\mathbf A$ in the $z$ orientation.
At $D$, on the void $e^{-N\phi\sigma_3}\mathsf U(1)e^{N\phi\sigma_3}=\mathsf U(e^{-2N\phi_D})$, which conjugates to $\mathsf U(U'e^{-2N\phi_D})$.
On the band $\phi_{D,+}=-\phi_{D,-}$ and $e^{N\phi_+\sigma_3}J_1e^{N\phi_+\sigma_3}=J_1$, which conjugates to $J_{U'}$.
On the lens boundaries the multiplier $\mathsf L(-\epsilon)$ becomes $\mathsf L(-\epsilon U'^{-1}e^{2N\phi_D})$, which is~\eqref{a:eq:lensjumps} with $\epsilon=\nu$.
At $A$ the orientation is reversed, so the fill jump is the inverse of $\mathsf U(1)$, conjugated by $\Pi$.
This gives $\Pi\mathsf U(-e^{-2N\phi_A})\Pi=\mathsf L(-e^{-2N\phi_A})$ before conjugation by $U'^{\sigma_3/2}$, and $\mathsf L(-U'^{-1}e^{-2N\phi_A})$ after it.
The band jump is again $J_{U'}$, and the lens multipliers give $\mathsf U(\nu U'e^{2N\phi_A})$ with $\epsilon=-\nu$.
These agree with Lemma~\ref{a:le:realjumps} and~\eqref{a:eq:lensjumps}.
On the boundary circle $|\zeta_e|\asymp N^{2/3}$, and~\eqref{a:eq:airyasym} gives
\[
\mathbf P_e\mathbf O^{-1}=\mathbf OU'^{\sigma_3/2}P_e\bigl(I+\mathbf H^{-1}O(N^{-1})\bigr)P_eU'^{-\sigma_3/2}\mathbf O^{-1}=I+O(N^{-1}),
\]
since the powers of $\zeta_e$ cancel before the bounded conjugation.
\end{proof}

\subsection{The error}\label{a:su:error}

Let $\mathbf R=\mathbf S\mathbf P_e^{-1}$ in the two endpoint disks and $\mathbf R=\mathbf S\mathbf O^{-1}$ elsewhere.
Let $\Sigma$ be the contour formed by the two vertical lines, the strip edges and lens boundaries between them outside the endpoint disks, the real fill and void intervals between the lines outside the disks, and the two circles.
The band jump has been canceled by $\mathbf O$ and by $\mathbf P_e$.

\begin{lemma}\label{a:le:error}
$\mathbf R$ is analytic off $\Sigma$, with jumps $I+\Delta$ on $\Sigma$, where
\begin{equation}\label{a:eq:Delta}
\|\Delta\|_{L^2(\Sigma)}+\|\Delta\|_{L^\infty(\Sigma)}=O(N^{-1}).
\end{equation}
Moreover $\mathbf R(z)=I+O_N(1/z)$ as $z\to\infty$, and $\mathbf R=I+O(N^{-1})$ uniformly on compact sets at positive distance from $\Sigma$, with all derivatives, and on the smaller endpoint disks.
\end{lemma}

\begin{proof}
The bound~\eqref{a:eq:Delta} collects Lemma~\ref{a:le:zero}, \eqref{a:eq:match}, and the exponential estimates at the end of Subsection~\ref{a:su:lens}.
On the lines and the real intervals the jumps are conjugated by the bounded matrix $\mathbf O$, which does not affect these bounds.
At infinity, $\mathbf T=I+O(1/z)$, $\Psi=1+O(1/z)$, and the two triangular factors of Subsection~\ref{a:su:zero} are $I+O_N(1/z)$, so $\mathbf R=I+O_N(1/z)$.
For each fixed $N$ the matrix $\mathbf R$ has bounded sector limits at the finitely many junctions, and with the decay on the straight ends this gives $\mathbf R_--I\in L^2(\Sigma)$.

The Cauchy operator $\mathcal C_-$ on $\Sigma$ is bounded on $L^2(\Sigma)$ uniformly in $N$.
On a uniformly $C^2$ arc parametrized by arclength, subtracting the Hilbert kernel leaves a bounded kernel.
Where two arcs meet transversally, the cross kernel is at most $C/(x+y)$ in the distances $x,y$ to the meeting point, which is bounded on $L^2$ by the Schur test with $\int_0^\infty y^{-1/2}(x+y)^{-1}\,dy=\pi x^{-1/2}$.
On the two parallel lines use the Cauchy transform on a line, a Fourier multiplier of modulus at most one.
Compact pieces against the distant lines have square integrable kernels.
These bounds are uniform under the convergence of the conformal maps.

Cauchy's formula on the complement of small circles about the junctions and a large circle, followed by shrinking and expanding them, gives
\[
\mathbf R-I=\mathcal C(\mathbf R_-\Delta),\qquad
\|\mathbf R_--I\|_{L^2}\le C\bigl(\|\Delta\|_{L^2}+\|\Delta\|_{L^\infty}\|\mathbf R_--I\|_{L^2}\bigr).
\]
For large $N$ the second term is absorbed, so $\|\mathbf R_--I\|_{L^2}=O(N^{-1})$.
Inserting this into the Cauchy integral, every differentiated Cauchy kernel at positive distance from $\Sigma$ has bounded $L^2(\Sigma)$ norm, since its tails decay at least like the inverse of the integration variable.
Cauchy--Schwarz gives $\mathbf R=I+O(N^{-1})$ with derivatives there.
The estimates apply on each smaller concentric disk, whose distance from $\Sigma$ is bounded below.
\end{proof}

\subsection{The formula at the edge}\label{a:su:edge}

In a smaller disk about $A$ put
\[
(\mathsf u_N,\mathsf v_N)=(1,0)\,\mathbf R\,\mathbf E_A,\qquad
\mathsf U_N=-iN^{-1/6}\mathsf u_N,\qquad \mathsf V_N=-iN^{1/6}\mathsf v_N .
\]
By Lemmas~\ref{a:le:local} and~\ref{a:le:error} these are analytic and bounded uniformly in $N$, with derivatives.

\begin{lemma}\label{a:le:UV}
On the real diameter near $A$,
\[
\mathsf U_N=-\sqrt\pi\,\Theta(\infty)\,e_1+O(N^{-1}),\qquad
\mathsf V_N=-\sqrt\pi\,\Theta(\infty)\,e_2+O(N^{-1}),
\]
where $e_1,e_2$ are analytic, $e_1(A)=((D-A)\lambda_z)^{1/4}$ and $e_2(A)=(1+(D-A)\theta_N)/((D-A)\lambda_z)^{1/4}$, with $\lambda_z=\lambda_NU'(A)=\lambda_N/Z_N'(a_N)$.
In particular $\Re\mathsf U_N$ is bounded away from zero on a small fixed real interval about $A$, and $\Re\mathsf V_N/\Re\mathsf U_N=e_2(A)/e_1(A)+O(z-A)+O(N^{-1})$.
\end{lemma}

\begin{proof}
A direct computation gives $\Pi\mathbf H^{-1}=\sqrt\pi\bigl(\begin{smallmatrix}-i&-i\\1&-1\end{smallmatrix}\bigr)$.
Put $p_0=\Theta/\sqrt{U'}=\exp(\Upsilon\theta_0)$.
The first row of $\mathbf OU'^{\sigma_3/2}$ is $\Theta(\infty)(\mathsf c/p_0,\mathsf dp_0)$.
Hence the first row of $\mathbf E_AN^{-\sigma_3/6}$ is $-i\sqrt\pi\,\Theta(\infty)(e_1,e_2)$ with
\[
e_1=\Bigl(\frac{v+v^{-1}}{2p_0}+\frac{v-v^{-1}}2p_0\Bigr)f_A^{1/4},\qquad
e_2=\Bigl(\frac{v+v^{-1}}{2p_0}-\frac{v-v^{-1}}2p_0\Bigr)f_A^{-1/4}.
\]
These functions are analytic at $A$ by Lemma~\ref{a:le:local}, so their values at $A$ are limits from the left.
For $x\uparrow A$ one has $v\sim((D-A)/(A-x))^{1/4}$, $f_A\sim\lambda_z(A-x)$, $\Upsilon=-\sqrt{(A-x)(D-x)}$ and
$p_0^{-1}-p_0=2\sqrt{(A-x)(D-A)}\,\theta_0(A)+O((A-x)^{3/2})$.
This expansion holds also when $\theta_0(A)=0$.
It gives the two limits.
Since $\mathbf R=I+O(N^{-1})$ with derivatives, the claims for $\mathsf U_N$ and $\mathsf V_N$ follow.
Both $\Theta(\infty)$ and $e_1(A)$ are positive and bounded below.
\end{proof}

\begin{proposition}\label{a:pr:edge}
On a small fixed real interval about $A$, with $t=NU(z)+\frac12$ and $\zeta_A=N^{2/3}f_A(z)$,
\begin{multline}\label{a:eq:exact}
\frac{(-1)^Nq_N(z)\sqrt{U'(z)}\,e^{-N(\mathcal V(z)+\ell)/2}}{N^{1/6}\,\Re\mathsf U_N(z)}\\
=\cos(\pi t)\bigl\{\Ai(\zeta_A)+\eta_N\Ai'(\zeta_A)\bigr\}-\sin(\pi t)\bigl\{\Bi(\zeta_A)+\eta_N\Bi'(\zeta_A)\bigr\},
\end{multline}
where $\eta_N=N^{-1/3}\Re\mathsf V_N/\Re\mathsf U_N$.
Both sides extend analytically to a fixed complex disk about $A$.
\end{proposition}

\begin{proof}
Take $z$ on the upper side of the real diameter.
The upper half of the disk corresponds to $\Im\zeta_A<0$, that is $\epsilon=-1$.
On the fill side, in the sector $|\arg\zeta_A|<2\pi/3$, we have $\mathbf S=\mathbf T\mathbf K_+=\mathbf R\mathbf P_A$, so
\begin{equation}\label{a:eq:TK}
\mathbf T\mathbf K_+=\mathbf R\,\mathbf E_A[\mathbf a,\mathbf c_-]\,e^{N\phi_A\sigma_3}\Pi U'^{-\sigma_3/2}.
\end{equation}
On the band side $\mathbf S=\mathbf T\mathbf M_+=\mathbf T\mathbf K_+\mathsf U(-\kappa_+d_+)$ and $\mathbf A=[\mathbf a,\mathbf c_-]\mathsf L(1)$.
Since $\kappa_+d_+=-U'e^{2N\phi_A}$, conjugation gives $e^{N\phi_A\sigma_3}\Pi U'^{-\sigma_3/2}\mathsf U(\kappa_+d_+)(e^{N\phi_A\sigma_3}\Pi U'^{-\sigma_3/2})^{-1}=\mathsf L(-1)$.
So~\eqref{a:eq:TK} holds on the band side too.
The first column of $\mathbf K_+^{-1}$ is $(D_+,1/\kappa_+)^t$.
Applying~\eqref{a:eq:TK} to it, and using $1/\kappa_+=-d_+e^{-2N\phi_A}/U'$, the first column of $\mathbf T$ is
\[
\mathbf T_1=U'^{-1/2}e^{-N\phi_A}\,\mathbf R\mathbf E_A\bigl(D_+\mathbf c_--d_+\mathbf a\bigr)=U'^{-1/2}e^{-N\phi_A}\,\mathbf R\mathbf E_A\bigl(\mathbf c_--d_+\mathbf c_+\bigr).
\]
Since $d_+=-e^{2\pi iNU}$,
\[
\begin{aligned}
e^{-i\pi NU}(\mathbf c_--d_+\mathbf c_+)&=\cos(\pi NU)(\mathbf c_++\mathbf c_-)+i\sin(\pi NU)(\mathbf c_+-\mathbf c_-)\\
&=i\bigl(\sin(\pi NU)\mathbf a+\cos(\pi NU)\mathbf b\bigr).
\end{aligned}
\]
From~\eqref{a:eq:T}, $q_N=e^{Ng_+}\mathbf T_{11}$.
By~\eqref{a:eq:phi}, $g_+-\phi_{A,+}+i\pi U=(\mathcal V+\ell)/2+i\pi$, so $e^{Ng_+}e^{-N\phi_A}e^{i\pi NU}=(-1)^Ne^{N(\mathcal V+\ell)/2}$.
Hence
\[
\begin{aligned}
(-1)^Nq_N\sqrt{U'}\,e^{-N(\mathcal V+\ell)/2}
&=i\,\mathsf u_N\bigl(\sin(\pi NU)\Ai+\cos(\pi NU)\Bi\bigr)\\
&\quad+i\,\mathsf v_N\bigl(\sin(\pi NU)\Ai'+\cos(\pi NU)\Bi'\bigr),
\end{aligned}
\]
with the Airy functions evaluated at $\zeta_A$.
Insert $\mathsf u_N=iN^{1/6}\mathsf U_N$, $\mathsf v_N=iN^{-1/6}\mathsf V_N$, $\sin(\pi NU)=-\cos(\pi t)$ and $\cos(\pi NU)=\sin(\pi t)$.
The right side becomes
\[
N^{1/6}\bigl[\cos(\pi t)(\mathsf U_N\Ai+N^{-1/3}\mathsf V_N\Ai')-\sin(\pi t)(\mathsf U_N\Bi+N^{-1/3}\mathsf V_N\Bi')\bigr].
\]
The left side is real on the real diameter, and so are $\zeta_A$ and the Airy functions.
Taking real parts and dividing by $N^{1/6}\Re\mathsf U_N$ gives~\eqref{a:eq:exact}.
The real parts of $\mathsf U_N$ and $\mathsf V_N$ on the diameter have analytic extensions to a smaller disk, obtained by averaging with the reflected conjugate functions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:envelope}]
Put $d_N(u)=(\Re\mathsf V_N/\Re\mathsf U_N)(Z_N(u))$, extended analytically, and $F_N=f_A\circ Z_N$.
By~\eqref{eq:qN}, $Q(1/y)=y^{-N}p_N(y)=y^{-N}(-A_N)^{-N}q_N(z)$ for $y=X(t)$ and $z=Z_N(u)$.
So~\eqref{a:eq:exact} is~\eqref{eq:envelope} with
\[
\Omega_N(t)=\frac{(-1)^N(-A_N)^NX(t)^N\sqrt{U'(z)}\,e^{-N(\mathcal V(z)+\ell)/2}}{N^{1/6}\,\Re\mathsf U_N(z)},
\]
which has no zeros by Lemma~\ref{a:le:UV}.
Formula~\eqref{eq:DN} is Lemma~\ref{a:le:UV} at $z=A$.
\end{proof}
\section{Vacancies and precision at the moving edge}\label{se:phase}

This section reads off the zeros of the denominator from Theorem~\ref{th:envelope}.
A phase function counts them, assigns their ranks, and decides which unit cells are empty.
On the filled side the ratio of the two Airy envelopes decays like $\exp(-\frac43\zeta^{3/2})$, which locates the first failure of a fine tolerance.

Let $0<\alpha_1<\alpha_2<\cdots$ be the numbers with $\Ai(-\alpha_h)=0$, and $0<\alpha'_1<\alpha'_2<\cdots$ those with $\Bi(-\alpha'_h)=0$.
For $L>0$ define the continuous function
\begin{equation}\label{a:eq:delta}
\delta_L(s)=\frac1\pi\arg\bigl\{\Bi(-Ls)+i\Ai(-Ls)\bigr\},\qquad \delta_L(s)\to0\ (s\to-\infty).
\end{equation}
It is well defined because $\Ai$ and $\Bi$ have no common zero.
The Wronskian gives
\begin{equation}\label{eq:deltaprime}
\delta_L'(s)=\frac{L}{\pi^2\bigl(\Ai(-Ls)^2+\Bi(-Ls)^2\bigr)}>0 .
\end{equation}
Since $\Ai$ and $\Bi$ are positive on $[0,\infty)$, $\delta_L(s)\in(0,\frac12)$ for $s\le0$, and $\delta_L(0)=\frac16$.
The equation $\delta_L(s)=h$ with $h\ge1$ an integer holds exactly at $s=\alpha_h/L$, and $\delta_L(s)=h-\frac12$ exactly at $s=\alpha'_h/L$.

In the setting of Theorem~\ref{th:envelope} put $C_N=Na_N+\frac12$, and for a real $t$ write $s_t=(t-C_N)/N^{1/3}$.
For an integer $j$ we write $s_j$ accordingly.
Then $u=(t-\frac12)/N=a_N+N^{-2/3}s_t$ exactly.
Let $\mathsf A_N(s)$ and $\mathsf B_N(s)$ be the two braces in~\eqref{eq:envelope} as functions of $s=s_t$.
The reciprocal poles $y_1>y_2>\cdots>y_N$ near the edge have site coordinates $t_k$ with $X(t_k)=y_k$.
Finally put
\[
\Xi_N=(aN)^\sigma\Bigl|\frac{X'(aN)}{X(aN)}\Bigr|,\qquad\text{so that}\qquad \Xi_N\sim p(aN)^{\sigma-1}\ \text{or}\ \Xi_N\sim\frac{p(aN)^{\sigma-1}}{\log(aN)}
\]
for the power and the logarithmic profile, since $|X'/X|=Z_N'(u)/(N|Z_N(u)+B_N|)$.
In both cases $\Xi_N\to\infty$ because $\sigma>1$.

\begin{theorem}[Vacancies at the moving edge]\label{th:moving}
Let the data be analytic and fix a compact interval $I\subset\R$.
\begin{enumerate}
\item[(i)] (Phase.)
The function $\delta_N=\pi^{-1}\arg(\mathsf B_N+i\mathsf A_N)$ can be chosen continuous on $I$ with
\begin{equation}\label{a:eq:shift}
\delta_N(s)=\delta_{\lambda_N}\bigl(s-N^{-1/3}d_N(a_N)/\lambda_N\bigr)+O(N^{-2/3})
\end{equation}
in $C^1(I)$.
The reciprocal poles with $s_t\in I$ are exactly the points $X(t)$ with
\begin{equation}\label{a:eq:phase}
t-\delta_N(s_t)\in\Z,
\end{equation}
and $t_k=k+\delta_{\lambda_N}(s_k)+O(N^{-1/3})$ uniformly on each compact subinterval of the interior of $I$.
\item[(ii)] (Empty cells.)
Fix $c\in\R$ and consider the cells $[j+c,j+1+c)$ in the site coordinate, so that a pole at an endpoint belongs to the cell that it opens.
Take the phase on a compact interval $I'$ that contains $I$ in its interior.
Let $\delta_{\lambda_N}(s_{0,N})=h+c$ with $h\in\Z$ and $s_{0,N}$ in the interior of $I'$.
The equation $\delta_N(s_t)=h+c$ has a unique solution $T_{h,c,N}$ near $C_N+N^{1/3}s_{0,N}$, and
\begin{equation}\label{a:eq:cross}
T_{h,c,N}=C_N+N^{1/3}s_{0,N}+\frac{d_N(a_N)}{\lambda_N}+O(N^{-1/3}).
\end{equation}
For $s_j\in I$ the cell $[j+c,j+1+c)$ contains no pole exactly when an exact crossing $T_{h,c,N}$ lies in $(j+c,j+1+c]$, that is, when $j=\lceil T_{h,c,N}-c\rceil-1$.
For $c=0$ the numbers $s_{0,N}$ are $\alpha_h/\lambda_N$, and for $c=-\frac12$ they are $\alpha'_h/\lambda_N$, $h\ge1$.
Consequently the point measure with an atom at $s_j$ for each empty cell $[j,j+1)$ converges vaguely on $\R$ to $\sum_{h\ge1}\delta_{\alpha_h/\lambda}$, and for the cells $[j-\frac12,j+\frac12)$ the limit is $\sum_{h\ge1}\delta_{\alpha'_h/\lambda}$.
\item[(iii)] (Distance to the nearest pole.)
Uniformly for $s_j$ in each compact subinterval of the interior of $I$,
\begin{equation}\label{a:eq:resol}
\min_{t:\,Q(1/X(t))=0}|t-j|=\dist(\delta_{\lambda_N}(s_j),\Z)+O(N^{-1/3}),
\end{equation}
and $\min_y|y/x_j-1|=|X'(j)/X(j)|\bigl(\dist(\delta_{\lambda_N}(s_j),\Z)+O(N^{-1/3})\bigr)$, the minimum over reciprocal poles $y$.
\item[(iv)] (Fine tolerance.)
Fix $\epsilon_0>0$ and call the site $j$ resolved if some reciprocal pole $y$ has $j^\sigma|y/x_j-1|<\epsilon_0$.
On $\{j:s_j\in I\}$ every resolved site lies within $O(1+N^{1/3}/\Xi_N)$ sites of one of the points $C_N+N^{1/3}\alpha_h/\lambda_N$.
Along $s_j\to\alpha_h/\lambda$,
\begin{equation}\label{a:eq:fine}
j^\sigma\min_y\Bigl|\frac y{x_j}-1\Bigr|=\bigl(\delta_\lambda'(\alpha_h/\lambda)+o(1)\bigr)\,\Xi_NN^{-1/3}\,|j-T_{h,0,N}|,
\end{equation}
including when the right side vanishes.
The first site $j_*$ that is not resolved, among all sites $j\ge1$ and not only those with $s_j\in I$, satisfies
\begin{equation}\label{a:eq:firstmiss}
C_N-j_*\sim L_N:=\frac{N^{1/3}}{\lambda_N}\Bigl(\frac34\log\Xi_N\Bigr)^{2/3}.
\end{equation}
The measures $N^{-1/3}\sum\delta_{s_j}$ over all sites $j\ge1$ that are not resolved converge vaguely to Lebesgue measure.
The last two statements also hold for the test~\eqref{eq:T5} of Theorem~\ref{th:T}, counting from a sufficiently large fixed index.
\end{enumerate}
\end{theorem}

In the site coordinate the poles occupy every cell before the moving transition window.
There they begin to slip behind the sites, and each zero of $\Ai$ marks one missing cell.
The first site missed at a tolerance $j^{-\sigma}$ lies a factor $(\log\Xi_N)^{2/3}$ farther to the left.
The cells $[j-\frac12,j+\frac12)$ centered at the sites see the zeros of $\Bi$ instead.

\begin{proof}
\emph{The envelopes.}
On compact $s$-sets, $\zeta=N^{2/3}F_N(a_N+N^{-2/3}s)=-\lambda_Ns+O(N^{-2/3})$ with derivatives, since $F_N$ is uniformly bounded and analytic.
Also $N^{-1/3}d_N(u)=N^{-1/3}d_N(a_N)+O(N^{-1})$.
So $(\mathsf A_N,\mathsf B_N)(s)=(\Ai,\Bi)(-\lambda_Ns)+O(N^{-1/3})$ with derivatives.
A Taylor expansion of $\Ai(\zeta+N^{-1/3}d_N(a_N))$ and $\Bi(\zeta+N^{-1/3}d_N(a_N))$ gives
\[
(\mathsf A_N,\mathsf B_N)(s)=(\Ai,\Bi)\bigl(-\lambda_N(s-N^{-1/3}d_N(a_N)/\lambda_N)\bigr)+O(N^{-2/3})
\]
in $C^1$.

\emph{The phase.}
By~\eqref{eq:deltaprime} the vector $(\mathsf B_N,\mathsf A_N)$ stays away from zero on the compact window for large $N$, so $\delta_N$ exists, is continuous, satisfies~\eqref{a:eq:shift}, and has $\delta_N'>0$.
Writing $\mathsf B_N+i\mathsf A_N=|\mathsf B_N+i\mathsf A_N|e^{i\pi\delta_N}$, the right side of~\eqref{eq:envelope} equals $|\mathsf B_N+i\mathsf A_N|\sin(\pi(\delta_N(s_t)-t))$.
This proves~\eqref{a:eq:phase}.
The function $G_0(t)=t-\delta_N(s_t)$ has derivative $1-N^{-1/3}\delta_N'=1+O(N^{-1/3})$, in particular between zero and one.
Each integer in the range of $G_0$ is taken exactly once.

\emph{The ranks.}
We show that the solution of $G_0(t)=k$ is the site coordinate $t_k$ of the $k$-th reciprocal pole.
Let $\eta>0$ be small.
On $a_N-\eta\le u\le a_N$ we have $\zeta\ge0$.
By the Airy expansions and positivity, the logarithmic derivatives of $\Ai$ and $\Bi$ on $[0,\infty)$ are bounded in modulus by $C(1+\sqrt\zeta)$.
Since $N^{-1/3}|d_N|(1+\sqrt\zeta)\le C(N^{-1/3}+\sqrt\eta)$, both braces are positive there and lie within factors $\frac12$ and $\frac32$ of $\Ai(\zeta)$ and $\Bi(\zeta)$ for $\eta$ small.
Let $\mathcal R_N(t)$ be the ratio of the $\Ai$ brace to the $\Bi$ brace.
Uniformly on this range,
\begin{equation}\label{a:eq:ratio}
\mathcal R_N(t)\asymp\exp\bigl(-\tfrac43\zeta^{3/2}\bigr).
\end{equation}
For bounded $\zeta$ this is compactness, and for large $\zeta$ it follows from the exponential expansions of $\Ai$ and $\Bi$, in which the powers of $\zeta$ cancel.
On this range $Q(1/X(t))=0$ is equivalent to $\tan(\pi t)=\mathcal R_N(t)$.
Since $\mathcal R_N$ is positive and finite, the equation $\tan(\pi(t-j))=\mathcal R_N(t)$ has a solution in $(j,j+\frac12)$ whenever $[j,j+\frac12]$ lies in this range.

Now fix an integer $j_0$ with $s_{j_0}$ close to a fixed negative number to the left of the window.
Every interval $(x_{j+1},x_j]$ with $j<j_0$ contains a reciprocal pole.
For $j\le(a-\eta/2)N$ this follows from Theorem~\ref{th:T}(2), since $A_N(x_j-y_j)\le e^{-\kappa N}$, $y_j<x_j$ and $A_N(x_j-x_{j+1})\ge c/N$ by~\eqref{s:eq:spacing}.
For the remaining $j<j_0$ it follows from the tangent equation.
Since $y_k<x_k$ for every $k$ by Proposition~\ref{s:pr:positive}(2), at most $k$ reciprocal poles exceed $x_{k+1}$.
So the pole in $(x_{j+1},x_j]$ is $y_j$ for every $j<j_0$.
At $j_0$ the phase $\delta_N$ lies in $(0,\frac12)$.
So the next integer reached by the increasing function $G_0$ is $j_0$, and the labels on the window follow.
The mean value theorem then gives $t_k=k+\delta_N(s_{t_k})=k+\delta_{\lambda_N}(s_k)+O(N^{-1/3})$.

\emph{Statement~(ii).}
The function $G_0$ is increasing, and by~\eqref{a:eq:phase} the poles are the points where it takes integer values.
The number of poles in $[j+c,j+1+c)$ is $\lceil G_0(j+1+c)\rceil-\lceil G_0(j+c)\rceil$, which equals
\[
1-\bigl(\lfloor\delta_N(s_{j+1+c})-c\rfloor-\lfloor\delta_N(s_{j+c})-c\rfloor\bigr).
\]
Since $0<G_0(j+1+c)-G_0(j+c)\le1$, this is zero or one.
It is zero exactly when $\delta_N(s_t)-c$ takes an integer value at some $t\in(j+c,j+1+c]$.
For $s_j\in I$ these points lie in the enlarged window, where $\delta_N$ is defined.
By~\eqref{a:eq:shift} and~\eqref{eq:deltaprime}, the equation $\delta_N(s_t)=h+c$ has the unique solution~\eqref{a:eq:cross} near $C_N+N^{1/3}s_{0,N}$.
The condition $j+c<T_{h,c,N}\le j+1+c$ means $j=\lceil T_{h,c,N}-c\rceil-1$.
This rounding uses the exact crossing, also in a near tie.
The values of $s_{0,N}$ for $c=0$ and $c=-\frac12$ were identified after~\eqref{eq:deltaprime}.
Since $\lambda_N\to\lambda$ and $I$ is arbitrary, the point measures converge vaguely.

\emph{Statement~(iii).}
Taking the nearest integer in~\eqref{a:eq:phase} and applying the mean value theorem to $G_0$ gives~\eqref{a:eq:resol}.
For bounded $|t-j|$ we have $X(t)-x_j=X'(j)(t-j)(1+O(N^{-1}))$, because $|X''/X'|=|Z_N''|/(NZ_N')=O(N^{-1})$.
Farther poles cannot give a smaller value of $|y/x_j-1|$, by monotonicity of $X$ on each side of $j$.

\emph{Statement~(iv).}
For $j/N$ near $a$ the factor $j^\sigma|X'(j)/X(j)|$ is comparable to $\Xi_N$, and it is asymptotic to $\Xi_N$ when $j/N\to a$.
So by~(iii) a resolved site with $s_j\in I$ has $\dist(\delta_N(s_j),\Z)=O(1/\Xi_N+N^{-1/3})$.
Since $\delta_N'$ is bounded below on $I$, $s_j$ lies within $O(1/\Xi_N+N^{-1/3})$ of the solution of $\delta_N(s)=h$ for some $h$.
By~\eqref{a:eq:cross} this is within $O(1+N^{1/3}/\Xi_N)$ sites of $C_N+N^{1/3}\alpha_h/\lambda_N$.

For~\eqref{a:eq:fine} let $s_j\to\alpha_h/\lambda$.
The nearest integer to $G_0(j)$ is $j-h$.
The mean value theorem for $\delta_N$ between $s_j$ and $s_{T_{h,0,N}}$ gives $\delta_N(s_j)-h=(\delta_\lambda'(\alpha_h/\lambda)+o(1))N^{-1/3}(j-T_{h,0,N})$.
The mean value theorem for $G_0$, whose derivative is $1+O(N^{-1/3})$, transfers this to the distance from $j$ to the pole with label $j-h$.
This distance is $o(1)$, so the same pole minimizes $|y/x_j-1|$.
Multiplying by $j^\sigma|X'(j)/X(j)|\sim\Xi_N$ gives~\eqref{a:eq:fine}.
The estimate is relative, so it remains valid when the distance tends to zero arbitrarily fast.

For~\eqref{a:eq:firstmiss} fix $0<\xi<1$.
Sites $j\le(a-\eta/2)N$ are resolved, because $j^\sigma(x_j-y_j)/x_j\le j^\sigma e^{-\kappa N}/(A_Nx_j)$ by Theorem~\ref{th:T}(2), and $A_Nx_j=-z_j-B_N$ is bounded below by a positive constant.
In the overlap of~\eqref{a:eq:ratio} the pole in $(j,j+\frac12)$ satisfies $t_j-j=\pi^{-1}\arctan\mathcal R_N(t_j)\asymp e^{-4\zeta(t_j)^{3/2}/3}$.
For $j=C_N-(1\pm\xi)L_N+O(1)$ we have $a_N-u=(C_N-t)/N\to0$ and
\[
\frac43\zeta(t_j)^{3/2}=\frac43\lambda_N^{3/2}\frac{(C_N-t_j)^{3/2}}{\sqrt N}\bigl(1+O(L_N/N)\bigr)=\bigl((1\pm\xi)^{3/2}+o(1)\bigr)\log\Xi_N .
\]
For the plus sign the statistic of this pole is at most $C\,\Xi_N^{1-(1+\xi)^{3/2}+o(1)}=o(1)$.
The same holds for every earlier site in the overlap, since $F_N$ decreases there and $\zeta$ is larger.
For the minus sign the same pole costs at least $c\,\Xi_N^{1-(1-\xi)^{3/2}+o(1)}\to\infty$.
The preceding pole lies below $j-\frac12$ and the following one beyond $j+1$, so every other pole costs at least a constant times $\Xi_N$.
Hence $C_N-(1+\xi)L_N-O(1)\le j_*\le C_N-(1-\xi)L_N+O(1)$.
Letting $\xi\downarrow0$ proves~\eqref{a:eq:firstmiss}, since $L_N\to\infty$.

On each compact set only finitely many crossings contribute resolved sites, altogether $O(1+N^{1/3}/\Xi_N)=o(N^{1/3})$.
Since $N^{-1/3}\sum_j\delta_{s_j}$ over all sites converges to Lebesgue measure, subtracting the resolved sites proves the last claim.

For the test~\eqref{eq:T5} the exact signed identity
\[
j^\sigma\Bigl(\frac y{g_j}-1\Bigr)-\alpha=\Bigl[j^\sigma\Bigl(\frac{x_j}{g_j}-1\Bigr)-\alpha\Bigr]+\frac{x_j}{g_j}\,j^\sigma\Bigl(\frac y{x_j}-1\Bigr)
\]
holds, and the bracket tends to zero.
So beyond a fixed index the bracket is below $\epsilon_0/4$ in modulus.
This preserves the hit bound, the first-failure squeeze and the Lebesgue limit, though not the relative formula~\eqref{a:eq:fine}.
\end{proof}

\begin{remark}\label{re:oldcentre}
If $N^{2/3}(a_N-a)\to0$, then $C_N-Na=o(N^{1/3})$, and the vague limits in~(ii) and the Lebesgue limit in~(iv) hold for the atoms $(j-Na)/N^{1/3}$ as well.
Along a subsequence where $N^{2/3}(a_N-a)\to d$, the vacancy measures in the old coordinate have limits translated by $d$.
The Lebesgue limit is invariant under translation.
Section~\ref{se:reciprocal} shows that a sublinear tilt of the weights can move the edge by much more than $N^{1/3}$ sites even though the adjacent weight ratios keep their limit.
\end{remark}
\section{The reciprocal grid}\label{se:reciprocal}

On the grid $x_j=1/j$ the moving edge can be computed explicitly.
The reason is that the reciprocal map turns the physical problem into a problem on the uniform lattice of sites with a logarithmic field.
This section carries out the computation.
It gives the Airy law at the unperturbed edge with an absolute correction $\chi$, and it shows how a sublinear tilt of the weights moves the edge.

\subsection{The site problem}\label{su:site}

Let $a,b,\lambda$ be the constants~\eqref{eq:airyconst} and $V(u)=\beta u+2\log u$.
Fix a complex neighborhood $\Omega_0$ of $[a/2,2b]$ in the right half-plane.
For a function $W$ that is real on the real axis and analytic on $\Omega_0$, consider the \emph{site equations} for $a'<b'$ near $(a,b)$,
\begin{equation}\label{eq:site}
\int_0^{a'}\frac{v^k\,dv}{\Upsilon(v)}+\frac1{2\pi}\int_{a'}^{b'}\frac{v^kW'(v)}{r(v)}\,dv=\mathbf 1_{k=1},\qquad k=0,1,
\end{equation}
with $r$ and $\Upsilon$ formed with $(a',b')$ as in Subsection~\ref{su:moving}.
These are the edge equations~\eqref{eq:edge} for the identity coordinate, with continuous fill from $0$ and field $W$.

\begin{lemma}\label{le:site}
\begin{enumerate}
\item For $W=V$ the unique solution near $(a,b)$ is $(a,b)$, and the associated measure is $\rho(u)\,du$ of Proposition~\ref{a:pr:eq}.
\item There is $\epsilon_1>0$ such that for $\sup_{\Omega_0}|W-V|<\epsilon_1$ the site equations have a unique solution $(a[W],b[W])$ near $(a,b)$, depending analytically on $W$.
The associated measure has density one on $(0,a[W])$ and a band density in $(0,1)$ on $(a[W],b[W])$ with square-root ends.
Its slope $\lambda[W]$, defined as in Proposition~\ref{pr:moving}(2), depends analytically on $W$, and $\lambda[V]=\lambda$.
\item The derivative of $a[W]$ at $W=V$ in a direction $W_1$ is
\begin{equation}\label{eq:response}
\dot a[W_1]=\frac1{\pi\lambda^{3/2}\sqrt{b-a}}\int_a^bW_1'(v)\sqrt{\frac{b-v}{v-a}}\,dv=-\frac{\sqrt{b-a}}{\lambda^{3/2}}\,\theta[W_1],
\end{equation}
where $\theta[W_1]=-\frac1{2\pi}\int_a^b\frac{W_1(v)-W_1(a)}{(v-a)\sqrt{(v-a)(b-v)}}\,dv$.
\end{enumerate}
\end{lemma}

\begin{proof}
Parts~(1) and~(2) follow as in the proof of Proposition~\ref{pr:moving}, with the identity coordinate and a bounded filled set.
Part~(1) uses the explicit measure of Proposition~\ref{a:pr:eq}, whose band relation $2\Re g_0-V=\ell_0$ gives $G_++G_-=V'$ on $(a,b)$.
The edge expansions of Lemma~\ref{le:ends} hold with $U'=1$, and $L_a(a)>0>L_b(b)$ by the square-root behavior in Proposition~\ref{a:pr:eq}.
The left side of~\eqref{eq:site} is affine in $W$ for fixed $(a',b')$, so the implicit function theorem gives analytic dependence.

For~(3) let $W_\epsilon=V+\epsilon W_1$, let $G_\epsilon$ be the Cauchy transform of the associated probability measure, and let $\dot G$ be its derivative at $\epsilon=0$.
The total mass is one for all $\epsilon$ and the supports are uniformly bounded, so $\dot G=O(z^{-2})$.
On $(0,a)$ the jump of $G_\epsilon$ is $-2\pi i$, so $\dot G$ has no jump there.
On the band $G_{\epsilon,+}+G_{\epsilon,-}=W_\epsilon'$, so $\dot G_++\dot G_-=W_1'$.
Hence $\Upsilon\dot G$ has the jump $\Upsilon_+(\dot G_++\dot G_-)=irW_1'$ on the band and no other jump.
By Lemma~\ref{le:ends}, near $a$,
\[
\Upsilon\dot G=\tfrac12\Upsilon W_1'+\Upsilon\dot\Upsilon L_a+\Upsilon^2\dot L_a,\qquad \Upsilon\dot\Upsilon=-\tfrac12\dot a(z-b)-\tfrac12\dot b(z-a),
\]
which is bounded, and similarly near $b$.
Since $\Upsilon\dot G=O(1/z)$, the Plemelj formula gives
\[
\Upsilon(z)\dot G(z)=\frac1{2\pi}\int_a^b\frac{r(v)W_1'(v)}{v-z}\,dv .
\]
Letting $z\to a$ gives $\frac12\dot a(b-a)L_a(a)=\frac1{2\pi}\int_a^bW_1'(v)\sqrt{(b-v)/(v-a)}\,dv$.
By Lemma~\ref{le:ends}, $\lambda^{3/2}=\sqrt{b-a}\,L_a(a)$, which gives the first formula.
For the second put $\varsigma(v)=\sqrt{(b-v)/(v-a)}$, so that $\varsigma'(v)=-(b-a)/(2(v-a)r(v))$.
Integration by parts against $W_1-W_1(a)$, whose boundary terms vanish at both ends, gives $\int_a^bW_1'\varsigma\,dv=-\pi(b-a)\theta[W_1]$.
\end{proof}

For example $W_1(v)=v$ gives $\dot a[v]=\sqrt{b-a}/(2\lambda^{3/2})$, and $W_1(v)=v^q$ with $0<q<1$ gives $\dot a[v^q]>0$.
A constant $W_1$ gives zero.

\subsection{The edge of the reciprocal grid}\label{su:recedge}

Let $x_j=1/j$ and $w_j=\exp(-\beta j-\tau j^q)$ with $\beta>0$, $\tau\in\R$ and $0<q<1$, including the case $\tau=0$.
Put $\kappa=1/(2N)$ and $\vartheta_N=\tau N^{q-1}$.
With $X(t)=1/t$ and $w(t)=\exp(-\beta t-\tau t^q)$ the data are analytic, and
\[
Z_N(u)=-\frac1{u+\kappa},\qquad V_N(u)=\beta u+\vartheta_N(u+\kappa)^q+\frac nN\log(u+\kappa)+\mathrm{const}.
\]
The site coordinate of a reciprocal pole $y$ is $t=1/y$, the position of the pole $1/y$ of the approximant, so the sites are the integers.
For small real $\vartheta$ let $a(\vartheta)=a[V+\vartheta v^q]$ and $\lambda(\vartheta)=\lambda[V+\vartheta v^q]$, analytic in $\vartheta$ with $a(0)=a$ and $\lambda(0)=\lambda$.
Define
\begin{equation}\label{a:eq:chi}
H_\infty(x)=(1-n)\log x-\frac1x-\frac\beta2,\qquad
d_*=-\frac1{2\pi}\int_a^b\frac{H_\infty(x)-H_\infty(a)}{(x-a)\sqrt{(x-a)(b-x)}}\,dx,
\end{equation}
\begin{equation}\label{a:eq:chi2}
\eta_*=\frac{1+(b-a)d_*}{\sqrt{(b-a)\lambda}},\qquad \chi=\frac12+\frac{\eta_*}{\lambda}.
\end{equation}

\begin{lemma}\label{le:recedge}
In this setting
\[
Na_N=Na(\vartheta_N)+\dot a[W]+O(|\vartheta_N|+N^{-1}),\qquad \lambda_N=\lambda(\vartheta_N)+O(N^{-1}),
\]
with $W(v)=n\log v+1/v$, and
\[
\frac{d_N(a_N)}{\lambda_N}+\dot a[W]=\frac{\eta_*}{\lambda}+O(|\vartheta_N|+N^{-1}).
\]
Consequently $C_N+d_N(a_N)/\lambda_N=Na(\vartheta_N)+\chi+O(|\vartheta_N|+N^{-1})$.
\end{lemma}

\begin{proof}
\emph{Reduction to the site problem.}
Let $K(x)=x^k/\Upsilon(x)$.
In the edge equations~\eqref{eq:edge} the head sum $\frac1N\sum_{j\le m}K(z_j)$ is a midpoint sum of $v\mapsto K(Z_N(v))$ over the cells $[(j-1)/N,j/N]$.
This function is a smooth function of $1/Z_N(v)=-(v+\kappa)$, with derivatives in $v$ and in $(A,D)$ bounded uniformly in $N$, because $K$ is smooth in $1/x$ near $1/x=0$.
The kernel of $L_A$ extends in the same way, since it is $1/[\Upsilon(x)(z-x)]$ with $z$ on the fixed local disk separated from the head.
So replacing the head by the continuous fill $(Z_N)_\#(\mathbf 1_{[0,c_N]}du)$ changes the equations by $O(N^{-2})$ in $C^1$.
The same midpoint estimate applies to the contribution of the replaced head to $L_A(z)$ on a smaller disk about $A$, since its kernel is $1/(\Upsilon(x)(z-x))$ and the disk is separated from the replaced segment.
Uniform implicit inversion gives the same order for the endpoint errors, and the formula for $\lambda_N^{3/2}$ in Lemma~\ref{le:ends} gives that order for the slope.
The modified equations describe, by the argument of Proposition~\ref{pr:moving} with a bounded filled set, a probability measure $\mu^{\mathrm{eq}}$ on the line whose pull-back $\nu$ to the site variable has density one on $(0,a')$ and a band on $(a',b')$, with $2\int\log|Z_N(u)-Z_N(v)|\,d\nu(v)-V_N(u)$ constant on the band.
The identity
\[
\log|Z_N(u)-Z_N(v)|=\log|u-v|-\log(u+\kappa)-\log(v+\kappa)
\]
and $\nu(\R)=1$ show that this is the band relation of the site problem with field $V_N^\natural(u)=V_N(u)+2\log(u+\kappa)$.
Conversely, a solution of the site problem gives a solution of the modified edge equations.
Both systems have uniformly invertible derivatives at the base point, so $a_N$, $b_N$ and $\lambda_N$ equal $a[V_N^\natural]$, $b[V_N^\natural]$ and $\lambda[V_N^\natural]$ up to $O(N^{-2})$.

\emph{Expansion of the field.}
Up to a constant the exact site field is $V_N^\natural(u)=\beta u+(2+n/N)\log(u+\kappa)+\vartheta_N(u+\kappa)^q$.
On $\Omega_0$,
\[
V_N^\natural(u)=V(u)+\vartheta_Nu^q+\frac{W(u)}N+O\bigl(N^{-2}+|\vartheta_N|N^{-1}\bigr)+\mathrm{const},
\]
since $2\log(u+\kappa)=2\log u+1/(Nu)+O(N^{-2})$, $\frac nN\log(u+\kappa)=\frac nN\log u+O(N^{-2})$ and $\vartheta_N(u+\kappa)^q=\vartheta_Nu^q+O(|\vartheta_N|/N)$.
By the analytic dependence in Lemma~\ref{le:site}(2), $a[V_N^\natural]=a(\vartheta_N)+N^{-1}\dot a[W]+O(N^{-2}+|\vartheta_N|N^{-1})$, where the response at $V+\vartheta_Nv^q$ differs from $\dot a[W]$ by $O(|\vartheta_N|)$.
The $O(N^{-2})$ endpoint comparison in site coordinates becomes $O(N^{-1})$ in $Na_N$.
This gives the first two claims.

\emph{The correction.}
Here $U_N(z)=-1/z-\kappa$ and $U_N'(z)=z^{-2}$.
The right side of~\eqref{eq:DN} is a smooth function of $a_N+\kappa$, $b_N+\kappa$ and $\lambda_N$, which equal $a$, $b$ and $\lambda$ up to $O(|\vartheta_N|+N^{-1})$.
So it suffices to evaluate it for $Z(u)=-1/u$ at $(a,b,\lambda)$.
Write $L=b-a$ and $\theta[\cdot]$ as in Lemma~\ref{le:site}(3).
Under $x=-1/v$ we have $dx=dv/v^2$, $x-A=(v-a)/(av)$ and $\sqrt{(x-A)(D-x)}=r(v)/(v\sqrt{ab})$, where $A=-1/a$, $D=-1/b$ and $r(v)=\sqrt{(v-a)(b-v)}$.
Also $\log U'(x)=2\log v$.
Hence $\theta_N\to2a\sqrt{ab}\,\theta[\log]$, $D-A=L/(ab)$ and $\lambda/Z'(a)=a^2\lambda$, so that
\[
\frac{d_N(a_N)}{\lambda_N}=\frac{\sqrt{b/a}+2L\theta[\log]}{\sqrt L\,\lambda^{3/2}}+O(|\vartheta_N|+N^{-1}).
\]
By~\eqref{eq:response}, $\dot a[W]=-\sqrt L\,\theta[W]/\lambda^{3/2}$.
Moreover~\eqref{eq:response} with $W_1=\log$ and~\eqref{a:eq:arcmoments} give
\[
-\pi L\,\theta[\log]=\int_a^b\frac{b-v}{v\,r(v)}\,dv=\pi\Bigl(\sqrt{\frac ba}-1\Bigr),
\]
so $\sqrt{b/a}+L\theta[\log]=1$.
Therefore
\[
\frac{d_N(a_N)}{\lambda_N}+\dot a[W]=\frac{1+L\bigl(\theta[\log]-\theta[W]\bigr)}{\sqrt L\,\lambda^{3/2}}+O(|\vartheta_N|+N^{-1}).
\]
Since $\log-W=H_\infty$ up to a constant, $\theta[\log]-\theta[W]=\theta[H_\infty]=d_*$, and the right side is $\eta_*/\lambda$.
The last claim follows from $C_N=Na_N+\frac12$.
\end{proof}

The Jacobian $U_N'$ in~\eqref{eq:DN} contributes the term $2L\theta[\log]$, which is not zero.
Without it the absolute position of the crossings would be wrong by a bounded number of sites.

\subsection{The Airy vacancy law}\label{su:airy}

Take $\tau=0$, so $w_j=e^{-\beta j}$.
For instance $\beta=\log2$ gives $w_j=2^{-j}$.
We write $t$ for the variable of $Q$, so that a pole of the approximant is a zero of $Q(t)$ and the sites $1/x_j=j$ are the integers.
Put $\tilde s_t=(t-Na)/N^{1/3}$.

\begin{theorem}[Airy vacancy law]\label{th:airy}
The equilibrium density of Theorem~\ref{th:T} for $x_j=1/j$ and $\log w_j=-\beta j+o(j)$ equals one on $(0,a)$ and zero on $(b,\infty)$, and on the only band $(a,b)$ it is
\[
\rho(x)=\int_x^b\frac{\sqrt{ab}\,dv}{\pi v^2\sqrt{(v-a)(b-v)}}.
\]
In particular $1-\rho(x)\sim\lambda^{3/2}\sqrt{x-a}/\pi$ as $x\downarrow a$.
Let $w_j=e^{-\beta j}$ and fix a compact interval $I\subset\R$.
For large $N$ there is a real analytic function $\Omega_N$ without zeros on $\{t:\tilde s_t\in I\}$ such that
\begin{equation}\label{a:eq:main}
\Omega_N(t)Q(t)=\cos(\pi t)\,\mathsf A_N(\tilde s_t)-\sin(\pi t)\,\mathsf B_N(\tilde s_t),\qquad
(\mathsf A_N,\mathsf B_N)(s)=(\Ai,\Bi)(-\lambda s)+O(N^{-1/3}),
\end{equation}
uniformly on $I$ with derivatives of every fixed order.
The function $\tilde\delta_N=\pi^{-1}\arg(\mathsf B_N+i\mathsf A_N)$ can be chosen continuous on $I$ with
\begin{equation}\label{a:eq:shiftrec}
\tilde\delta_N(s)=\delta_\lambda(s-\chi N^{-1/3})+O(N^{-2/3})
\end{equation}
in $C^1(I)$, and the zeros of $Q$ with $\tilde s_t\in I$ are exactly the solutions of $t-\tilde\delta_N(\tilde s_t)\in\Z$.
The $k$-th zero of $Q$ in increasing order satisfies $t_k=k+\delta_\lambda(\tilde s_k)+O(N^{-1/3})$ uniformly on each compact subinterval of the interior of $I$.
Moreover the following hold.
\begin{enumerate}
\item[(i)] (Missing intervals.)
Fix $c\in\R$, take the phase on a compact interval $I'$ containing $I$ in its interior, and let $\delta_\lambda(s_0)=h+c$ with $h\in\Z$ and $s_0$ in the interior of $I'$.
The equation $\tilde\delta_N(\tilde s_t)=h+c$ has a unique solution $T_{h,c,N}$ near $Na+N^{1/3}s_0$, and
\[
T_{h,c,N}=Na+N^{1/3}s_0+\chi+O(N^{-1/3}).
\]
For $\tilde s_j\in I$, $[j+c,j+1+c)$ contains no zero of $Q$ exactly when $j=\lceil T_{h,c,N}-c\rceil-1$ for some such crossing.
For $c=0$ the numbers $s_0$ are $\alpha_h/\lambda$, and for $c=-\frac12$ they are $\alpha'_h/\lambda$, $h\ge1$.
The point measure with an atom at $\tilde s_j$ for each empty interval $[j,j+1)$ converges vaguely on $\R$ to $\sum_{h\ge1}\delta_{\alpha_h/\lambda}$, and for the intervals $[j-\frac12,j+\frac12)$ the limit is $\sum_{h\ge1}\delta_{\alpha'_h/\lambda}$.
\item[(ii)] (Resolution.)
Uniformly for $\tilde s_j$ in each compact subinterval of the interior of $I$,
\[
\min_{Q(t)=0}|t-j|=\dist(\delta_\lambda(\tilde s_j),\Z)+O(N^{-1/3}),
\]
and the same holds for $j\min_{Q(1/y)=0}|jy-1|$.
\item[(iii)] (Fine tolerance.)
Fix $\sigma>1$ and $\epsilon_0>0$, and call the site $j$ resolved if some zero $1/y$ of $Q$ has $|j^\sigma(jy-1)|<\epsilon_0$.
On $\{j:\tilde s_j\in I\}$ every resolved site lies within $O(1+N^{4/3-\sigma})$ sites of one of the points $Na+N^{1/3}\alpha_h/\lambda$.
Along $\tilde s_j\to\alpha_h/\lambda$,
\[
j^\sigma\min_{Q(1/y)=0}|jy-1|=\bigl(a^{\sigma-1}\delta_\lambda'(\alpha_h/\lambda)+o(1)\bigr)N^{\sigma-4/3}|j-T_{h,0,N}|.
\]
The first site $j_*$ that is not resolved satisfies
\[
Na-j_*\sim\frac{N^{1/3}}{\lambda}\Bigl(\frac{3(\sigma-1)}4\log N\Bigr)^{2/3}.
\]
\end{enumerate}
\end{theorem}

Theorem~\ref{th:airy} first appeared as Theorem~40 of the original combined Pad\'e paper (Hexagon 2612.05210v1), with a direct steepest-descent proof in the site variable.
Here it is a corollary of Theorems~\ref{th:envelope} and~\ref{th:moving}.

\begin{proof}
The density statement is Proposition~\ref{a:pr:eq}.
The data are analytic, and Lemma~\ref{le:recedge} with $\vartheta_N=0$ gives $C_N=Na+\frac12+\dot a[W]+O(N^{-1})$, $\lambda_N=\lambda+O(N^{-1})$ and $C_N+d_N(a_N)/\lambda_N=Na+\chi+O(N^{-1})$.
Since $X(t)=1/t$, the formula~\eqref{eq:envelope} reads $\Omega_N(t)Q(t)=\cos(\pi t)\mathsf A_N(s_t)-\sin(\pi t)\mathsf B_N(s_t)$, and $s_t=\tilde s_t-(C_N-Na)N^{-1/3}$.
In the fixed $\tilde s$-window the change from $s_t$ to $\tilde s_t$ is $O(N^{-1/3})$, and replacing $\lambda_N$ by $\lambda$ costs $O(N^{-1})$, in every fixed $C^k$ norm.
Together with the envelope expansion in the proof of Theorem~\ref{th:moving} this gives~\eqref{a:eq:main}.
Inserting $s_t$ into~\eqref{a:eq:shift} gives
\[
\tilde\delta_N(\tilde s)=\delta_{\lambda_N}\bigl(\tilde s-N^{-1/3}(C_N-Na+d_N(a_N)/\lambda_N)\bigr)+O(N^{-2/3})=\delta_\lambda(\tilde s-\chi N^{-1/3})+O(N^{-2/3}),
\]
which is~\eqref{a:eq:shiftrec}.
The combined center in the first expression is $\chi+O(N^{-1})$, so its replacement costs $O(N^{-4/3})$ in $C^1$, while replacing the slope costs $O(N^{-1})$.
Fix $h\in\mathbb Z$, $c\in\mathbb R$, and $s_0$ interior to the enlarged compact phase window with $\delta_\lambda(s_0)=h+c$.
The Airy Wronskian gives a positive lower bound for $\delta_\lambda'$ on a neighborhood of $s_0$, and the $C^1$ estimate ensures that the exact phase is strictly increasing there for large $N$.
The intermediate value theorem and the mean value theorem give the unique nearby crossing $\tilde s=s_0+\chi N^{-1/3}+O(N^{-2/3})$, so an $O(N^{-2/3})$ phase error gives an $O(N^{-1/3})$ error in sites.
Hence $T_{h,c,N}=Na+N^{1/3}s_0+\chi+O(N^{-1/3})$ in sites.
The phase equation, the labels, (i) and (ii) are Theorem~\ref{th:moving}(i)--(iii), with $T_{h,c,N}=C_N+N^{1/3}s_0\lambda/\lambda_N+d_N(a_N)/\lambda_N+O(N^{-1/3})$.
The labels and the nearest-distance estimate use the same exact phase and $\delta_{\lambda_N}(s_j)=\delta_\lambda(\tilde s_j)+O(N^{-1/3})$.
Round the exact crossing to $j=\lceil T_{h,c,N}-c\rceil-1$, which assigns a tie to the preceding empty cell.
For (ii) note that $|y/x_j-1|=|jy-1|$ and $|X'(j)/X(j)|=1/j$.
For the nearest reciprocal pole, $j|j/t-1|=(j/t)|t-j|$ with $j/t=1+O(N^{-1})$ on a bounded site offset.
Along $\tilde s_j\to\alpha_h/\lambda$ the nearest pole has rank $j-h$.
Applying the mean value theorem to the exact phase and to $t-\tilde\delta_N(\tilde s_t)$ preserves the multiplicative distance estimate, including a vanishing distance, and the exact $T_{h,0,N}$ is retained in the distance factor.
For (iii), $X(t)=1/t$ gives the fine-tolerance multiplier $\Xi_N=(aN)^\sigma|X'(aN)/X(aN)|=(aN)^{\sigma-1}$, so the relative coefficient is $\bigl(a^{\sigma-1}\delta_\lambda'(\alpha_h/\lambda)+o(1)\bigr)N^{\sigma-4/3}$.
Finally $N^{1/3}/\Xi_N=O(N^{4/3-\sigma})$, $\log\Xi_N=(\sigma-1)\log N+O(1)$, and $C_N-Na=O(1)$, so the resolved-site radius and the first-miss asymptotic also transfer.
Theorem~\ref{th:moving}(iv) then gives the three statements.
\end{proof}

The interpolation of a lattice and an Airy edge appears in earlier work.
Bleher and Liechty give a lattice-modulated formula with $\Ai$, $\Bi$ and derivative terms at a saturated edge on the full line, for an external field analytic in a strip~\cite{BleherLiechty}.
Wang and Wong treat Meixner weights on a half line~\cite{WangWong}, and Dai and Yao treat a discrete Laguerre weight on a quadratic grid, with both $\Ai$ and $\Bi$ at the edge between saturated region and band~\cite{DaiYao}.
Wu, Lin, Xu and Zhao treat the Tricomi--Carlitz polynomials, whose nodes accumulate at a point, by a related Riemann--Hilbert analysis~\cite{WLXZ}.
None of these covers the infinite slow grids here. Theorem~\ref{th:airy} gives the constant $\chi$ and the exact cell and fine-tolerance statements on $x_j=1/j$.

\subsection{Tilted weights}\label{su:tilt}

Now let $\tau\ne0$.
The tilt $\tau j^q$ is $o(j)$, and $\log(w_{j+1}/w_j)\to-\beta$, so the weights satisfy every hypothesis of Theorem~\ref{th:T} with the same limiting density.
They nevertheless move the edge by many sites.
Write $\dot a_q=\dot a[v^q]>0$ and $\ddot a_q$ for the second derivative of $a(\vartheta)$ at $\vartheta=0$.

\begin{theorem}[The tilt transition]\label{th:tilt}
Let $x_j=1/j$ and $w_j=\exp(-\beta j-\tau j^q)$ with $\tau\ne0$ and $0<q<1$.
\begin{enumerate}
\item[(i)] Theorem~\ref{th:moving} applies, and the crossings of~\eqref{a:eq:cross} satisfy
\[
T_{h,c,N}=Na(\vartheta_N)+N^{1/3}s_0(\vartheta_N)+\chi+O(N^{-1/3}+N^{q-1}),\qquad\delta_{\lambda(\vartheta_N)}(s_0(\vartheta_N))=h+c,
\]
where $Na(\vartheta_N)=Na+\tau\dot a_qN^q+O(N^{2q-1})$.
\item[(ii)] If $q<1/3$, the vague limits of Theorem~\ref{th:airy}(i) hold for the atoms $(j-Na)/N^{1/3}$.
If $q=1/3$, they hold after translation by $\tau\dot a_q$.
If $q>1/3$, then for every fixed $h$ the crossing $T_{h,0,N}$ satisfies $|T_{h,0,N}-Na|/N^{1/3}\to\infty$.
\item[(iii)] If $q>1/3$ and $\tau>0$, then for every $C>0$, uniformly for $|j-Na|\le CN^{1/3}$, the $j$-th pole $t_j$ satisfies
\[
t_j-j=\exp\Bigl\{-\tfrac43(\lambda\tau\dot a_q)^{3/2}N^{(3q-1)/2}(1+o(1))\Bigr\},
\]
and no cell $[j,j+1)$ in this range is empty.
\item[(iv)] If $q=1/2$, then $T_{h,c,N}=Na+\tau\dot a_q\sqrt N+\frac12\tau^2\ddot a_q+N^{1/3}s_0+\chi+o(1)$ with $\delta_\lambda(s_0)=h+c$.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) By Lemma~\ref{le:recedge}, $C_N+d_N(a_N)/\lambda_N=Na(\vartheta_N)+\chi+O(|\vartheta_N|+N^{-1})$ and $\lambda_N=\lambda(\vartheta_N)+O(N^{-1})$.
With $s_{0,N}=x_0/\lambda_N$ and $s_0(\vartheta_N)=x_0/\lambda(\vartheta_N)$, where $\delta_1(x_0)=h+c$, we get $N^{1/3}(s_{0,N}-s_0(\vartheta_N))=O(N^{-2/3})$.
Insert these into~\eqref{a:eq:cross}.
The expansion of $Na(\vartheta_N)$ is Taylor's formula, with $a'(0)=\dot a_q$ by Lemma~\ref{le:site}(3).

(ii) Relative to $Na$, the drift in units of $N^{1/3}$ is $\tau\dot a_qN^{q-1/3}+O(N^{2q-4/3})$, and $s_0(\vartheta_N)=s_0+O(N^{q-1})$.
It tends to zero for $q<1/3$, to $\tau\dot a_q$ for $q=1/3$ and to $\pm\infty$ for $q>1/3$.

(iii) Let $\tau>0$ and $q>1/3$.
For $|j-Na|\le CN^{1/3}$ we have $a_N-u=\tau\dot a_qN^{q-1}(1+o(1))$, since $N^{-2/3}=o(N^{q-1})$.
So the sites lie in the overlap $a_N-\eta\le u\le a_N$ of the proof of Theorem~\ref{th:moving}, and
\[
\zeta=\lambda_NN^{2/3}(a_N-u)(1+O(a_N-u))=\lambda\tau\dot a_qN^{q-1/3}(1+o(1)).
\]
By~\eqref{a:eq:ratio} and the tangent equation, the pole in $(j,j+\frac12)$ satisfies $t_j-j\asymp\exp(-\frac43\zeta^{3/2})$, and the ranks were identified in that proof.
This gives the formula, and each cell $[j,j+1)$ contains $t_j$.

(iv) For $q=1/2$, $Na(\vartheta_N)=Na+\tau\dot a_q\sqrt N+\frac12\tau^2\ddot a_q+O(N^{-1/2})$ and $N^{1/3}(s_0(\vartheta_N)-s_0)=O(N^{-1/6})$.
\end{proof}

The smooth weights $w_j=e^{-\beta j-\sqrt j}$ have ratio limit $e^{-\beta}$ and the same limiting density as $e^{-\beta j}$.
Theorem~\ref{th:tilt}(iii) with $q=\frac12$ and $\tau=1$ gives the following.

\begin{corollary}\label{co:smooth}
On $x_j=1/j$ take $w_j=\exp(-\beta j-\sqrt j)$, and let $a$ be as in~\eqref{eq:airyconst}.
For every fixed $C$ there is $c>0$ such that all sites with $|j-aN|\le CN^{1/3}$ satisfy $0<x_j-y_j\le\exp(-cN^{1/4})$ for large $N$.
In particular every site of this window passes every fixed tolerance of Theorem~\ref{th:airy}(iii).
\end{corollary}

\begin{proof}
By Theorem~\ref{th:tilt}(iii), $0<t_j-j\le e^{-c'N^{1/4}}$, and $x_j-y_j=1/j-1/t_j\le(t_j-j)/j^2$.
\end{proof}

The special case in Corollary~\ref{co:smooth} appeared in Section~12 of the original combined Pad\'e paper (Hexagon 2612.05210v1), proved by a one-sided monotone comparison of the weights.
Theorem~\ref{th:tilt} identifies the exponent and locates the new edge.

The tilt is a specific family.
The following criterion gives a sufficient condition for the unperturbed edge to stay correct on the microscopic scale.

\begin{corollary}\label{co:oldcentre}
Let $x_j=1/j$ and $w_j=e^{-\beta j+\omega(j)}$, where $\omega$ is real analytic on $[t_0,\infty)$, $\omega(j)=o(j)$, and for every compact $K\subset(0,\infty)$ there is a complex neighborhood $\Omega_K$ with
\[
\sup_{u\in\Omega_K}\bigl|\omega(Nu+\tfrac12)-\omega(N+\tfrac12)\bigr|=o(N^{1/3}).
\]
Then $N^{2/3}(a_N-a)\to0$, and the vague limits of Theorem~\ref{th:airy}(i) and the Lebesgue limit of Theorem~\ref{th:moving}(iv) hold for the atoms $(j-Na)/N^{1/3}$.
\end{corollary}

\begin{proof}
The data are analytic, with $V_N(u)=\beta u+\frac nN\log(u+\kappa)-N^{-1}(\omega(Nu+\frac12)-\omega(N+\frac12))+\mathrm{const}$.
By Cauchy estimates the last term and its derivatives are $o(N^{-2/3})$ on a neighborhood of $[a/2,2b]$.
The proof of Lemma~\ref{le:recedge} then gives $a_N=a+N^{-1}\dot a[W]+o(N^{-2/3})$.
Remark~\ref{re:oldcentre} concludes.
\end{proof}

The criterion is sufficient, not necessary.
The tilts with $q>1/3$ show that ratio convergence alone does not imply it.
\section{Which defects the poles detect}\label{se:defects}

We now change the weights in a window of the Airy scale and ask which changes the poles see.
Two observables are compared on the same data.
The first is the set of empty cells of the actual Pad\'e denominator.
The second is the set of holes of the orthogonal polynomial ensemble built on the same masses.
Both limits are expressed through one deformed Airy operator.
The empty cells see the change only through a deformed Airy function, and they miss every change concentrated on zeros of $\Ai$.
The holes see every change.

\subsection{Setting and results}\label{su:defsetting}

Let the data be analytic, and keep the background interpolants, physical coordinates, edge, slope and normalization of Sections~\ref{se:equilibrium}--\ref{se:phase} for the unmodified data, which we call the background.
These background quantities are frozen: they do not change when the weights are changed below.
Put
\[
\hbar=\lambda_NN^{-1/3},\qquad \lambda_z=\lambda_NU_N'(\mathcal A_N),\qquad \xi_j=-\lambda_zN^{2/3}(z_j-\mathcal A_N).
\]
Since $u_j-a_N=(j-C_N)/N$ and $\lambda_zZ_N'(a_N)=\lambda_N$, Taylor's formula gives, for $\xi_j$ in a fixed compact set,
\begin{equation}\label{eq:mesh}
\xi_j=-\hbar(j-C_N)+O(N^{-2/3}),\qquad \xi_j-\xi_{j+1}=\hbar\bigl(1+O(N^{-2/3})\bigr).
\end{equation}
So $\hbar$ times counting measure on the points $\xi_j$ converges to Lebesgue measure on compact sets.
The Airy variable of Theorem~\ref{th:envelope} satisfies $\zeta=\xi+O(N^{-2/3})$ there, and the filled side is $\xi>0$.

Fix a compact interval $J\subset\R$ of positive length.
For each $N$ let $r_j>0$, with $r_j=1$ whenever $\xi_j\notin J$, and let $E=E_N$ be the finite set of $j$ with $\xi_j\in J$.
The \emph{modified data} have weights $r_jw_j$, hence masses $r_jm_j$, at the same nodes.
Put
\[
\mu_N=\hbar\sum_{j\in E}r_j^{-1}\delta_{\xi_j},\qquad \omega_N=\hbar\sum_jr_j^{-1}\delta_{\xi_j}.
\]
Thus $\mu_N$ is the restriction of $\omega_N$ to $J$, and $\omega_N$ is $\hbar$ times counting measure off $J$.
We call $\mu_N$ the \emph{inverse mass measure} of the change.
No smoothness and no pointwise bound on the $r_j$ is assumed.

Let $K(x,y)=\int_0^\infty\Ai(x+s)\Ai(y+s)\,ds$ be the Airy kernel.
For a finite signed measure $\nu$ on $J$ write $K_\nu v(x)=\int_JK(x,y)v(y)\,d\nu(y)$.
For a positive finite measure $\mu$ on $J$ put $\nu=\mu-\mathbf 1_J\,dx$ and $\omega=dx+\nu$.
By Lemma~\ref{le:deformed} below there are unique continuous solutions on $\R$ of
\begin{equation}\label{eq:deformed}
\Ai_\mu+K_\nu\Ai_\mu=\Ai,\qquad K_\mu(\cdot,y)+K_\nu K_\mu(\cdot,y)=K(\cdot,y).
\end{equation}
For $\mu=\mathbf 1_J\,dx$ they are $\Ai$ and $K$.

\emph{Observables.}
Let $\tilde p_N$ be the monic orthogonal polynomial of degree $N$ for the modified masses, so that its zeros are the reciprocal poles of the modified approximant $[n+N-1/N]$.
We call the cell $(x_{j+1},x_j]$ \emph{empty} if it contains no zero of $\tilde p_N$, and we place a mark at $\xi_j$ for each empty cell.
On the retained window and for large $N$, in the site coordinate of the background this cell is $[j,j+1)$.
The \emph{ensemble} with the modified masses is the probability measure on $N$-element sets $S$ of indices proportional to $\prod_{i<k\in S}(z_i-z_k)^2\prod_{i\in S}r_im_i$.
Its \emph{holes} are the indices not in $S$, forming the set $\mathcal H$, and we place a point at $\xi_j$ for each hole $j$.
At each fixed degree the grid accumulates at $z_\infty$, where infinitely many cells are empty and infinitely many indices are holes.
We therefore keep only the indices with $|u_j-a_N|\le\epsilon$, for a fixed small $\epsilon>0$.
This retains every fixed compact set of the $\xi$-line for large $N$ and does not change the polynomial or the ensemble.

\begin{theorem}[Empty cells]\label{th:cells}
Let $\mu_N\to\mu$ weakly on $J$.
The marks converge vaguely on $\R$ to the sum of unit atoms at the real zeros of $\Ai_\mu$, and every real zero of $\Ai_\mu$ is simple.
The limit equals the unperturbed limit $\sum_{h\ge1}\delta_{-\alpha_h}$ if and only if $\Ai\cdot\nu=0$ as a measure, that is, if and only if $\mu$ is Lebesgue measure on $J$ plus nonnegative atoms at zeros of $\Ai$ in $J$.
\end{theorem}

\begin{remark}
The converse in the second statement of Theorem~\ref{th:cells} uses observations arbitrarily far along the negative axis, each within a fixed compact window.
\end{remark}

\begin{theorem}[Holes]\label{th:holes}
Let $\mu_N\to\mu$ weakly on $J$.
The holes converge in law to the determinantal point process with kernel $K_\mu$ with respect to the reference measure $\omega$.
The holes at the indices in $E$ converge in law to a point process on $J$, and this limit equals the restriction to $J$ of the Airy process, the case $\mu=\mathbf 1_J\,dx$, if and only if $\nu=0$.
\end{theorem}

\begin{corollary}\label{co:bounded}
Assume only $\sup_N\mu_N(J)<\infty$.
The marks converge vaguely to $\sum_{h\ge1}\delta_{-\alpha_h}$ if and only if $\Ai\cdot(\mu_N-\mathbf 1_J\,dx)\to0$ weakly.
The holes at the indices in $E$ converge to the restriction of the Airy process if and only if $\mu_N\to\mathbf 1_J\,dx$ weakly.
\end{corollary}

The two converses are of different kinds.
The empty cells give one deterministic configuration, and the theorem identifies exactly the changes that leave it invariant.
The holes give a law, and the restriction of the law to the window determines $\mu$.

\begin{proof}[Proof of Corollary~\ref{co:bounded}]
Bounded positive measures on $J$ are weakly sequentially relatively compact, and multiplication by $\Ai$ is weakly continuous.
If the criterion holds, every subsequence has a further subsequence along which $\mu_N\to\mu$ with $\Ai\cdot\nu=0$, respectively $\nu=0$, and Theorems~\ref{th:cells} and~\ref{th:holes} give the unperturbed limit along it.
If the criterion fails, a continuous test separates a subsequence from the criterion, and a further subsequence converges to some $\mu$ that violates it.
The theorems then give a different limit along that subsequence.
\end{proof}

The proofs occupy the rest of this section.
Subsection~\ref{su:projection} computes the complementary projection at the edge.
Subsection~\ref{su:change} records exact identities for the change of measure.
Subsection~\ref{su:stability} solves the deformed equations and proves that the finite problems converge.
Subsections~\ref{su:holesproof}--\ref{su:converse} prove the two theorems.
Subsection~\ref{su:extreme} gives the law of the largest hole, Subsection~\ref{su:centered} characterizes the changes that leave the centered cells invariant, and Subsection~\ref{su:nodes} treats changes of the nodes.

\subsection{The complementary projection}\label{su:projection}

Let $\cP$ be the orthogonal projection in the counting space $\ell^2(\mathbb N)$ onto the vectors $(\sqrt{m_j}\,P(x_j))_j$ with $\deg P<N$, for the background masses.
It is the projection $\cP_N$ of Subsection~\ref{su:positive} conjugated by the unitary map $\phi\mapsto(\sqrt{m_j}\phi(x_j))_j$.
Let $\mathsf G$ be the diagonal matrix with entries $(-1)^j$, and put
\[
H=\mathsf G(I-\cP)\mathsf G,\qquad L=H/\hbar .
\]
Let $\gamma_N$ be the real constant
\[
\gamma_N=\frac{(-1)^N(-A_N)^N\,e^{-N(\varkappa_N+\ell_N)/2}\sqrt{U_N'(\mathcal A_N)}}{N^{1/6}\,\Re\mathsf U_N(\mathcal A_N)}
\]
with $\mathsf U_N$ from Subsection~\ref{a:su:edge}, and define the \emph{gauged samples} $f_j=\gamma_N(-1)^j\sqrt{m_j}\,p_N(x_j)$.

\begin{proposition}\label{pr:projection}
Uniformly for $\xi_i,\xi_j$ in each compact set, including $i=j$ and adjacent indices,
\begin{equation}\label{eq:Lkernel}
L_{ij}=K(\xi_i,\xi_j)+O(N^{-1/3}),\qquad f_j=\Ai(\xi_j)+O(N^{-1/3}).
\end{equation}
Moreover $Hf=f$.
\end{proposition}

\begin{proof}
\emph{The Christoffel--Darboux form.}
Use the masses $W_j$ and the matrix $Y$ of Subsection~\ref{a:su:rhp}.
A common factor of the masses does not change $\cP$.
With $s_l=\sum_jW_jq_l(z_j)^2$, the projection has entries $\sqrt{W_iW_j}\sum_{l<N}q_l(z_i)q_l(z_j)/s_l$.
Multiplication by $z$ in the monic basis has upper coefficient one and lower coefficient $s_l/s_{l-1}$, so telescoping gives the Christoffel--Darboux formula $\sum_{l<N}q_l(z)q_l(w)/s_l=(q_N(z)q_{N-1}(w)-q_{N-1}(z)q_N(w))/(s_{N-1}(z-w))$.
Since $Y_1=(q_N,-2\pi iNq_{N-1}/s_{N-1})^t$,
\[
\cP_{ij}=\frac{\det[\mathbf y(z_i),\mathbf y(z_j)]}{-2\pi iN(z_i-z_j)},\qquad\mathbf y(z)=e^{-N\ell\sigma_3/2}\sqrt{W(z)}\,Y_1(z),
\]
where $W(z)=e^{-N\mathcal V(z)}$, so that $W(z_j)=W_j$ near the edge, and the left factor has determinant one.
On the diagonal $\cP_{ii}=\det[\mathbf y'(z_i),\mathbf y(z_i)]/(-2\pi iN)$, because the derivative of the scalar $\sqrt W$ contributes a determinant of two proportional columns.

\emph{The column at the edge.}
In the proof of Proposition~\ref{a:pr:edge} we found
\[
\mathbf T_1=U'^{-1/2}e^{-N\phi_A}M(\mathbf c_--d_+\mathbf c_+),\qquad \mathbf c_--d_+\mathbf c_+=-ie^{i\pi NU}\bigl(\cos(\pi t)\mathbf a-\sin(\pi t)\mathbf b\bigr)
\]
on the upper side of the real diameter near $A$, where $M=\mathbf R\mathbf E_A$ and $t=NU+\frac12$.
Since $e^{-N\ell\sigma_3/2}Y_1=\mathbf T_1e^{N(g_+-\ell/2)}$ and $g_+-\phi_A+i\pi U=(\mathcal V+\ell)/2+i\pi$,
\begin{equation}\label{eq:column}
\mathbf y(z)=(-1)^N(-i)\,U'(z)^{-1/2}M(z)\bigl[\cos(\pi t)\mathbf a(\zeta)-\sin(\pi t)\mathbf b(\zeta)\bigr],\qquad\zeta=N^{2/3}f_A(z).
\end{equation}
Here $\det M=\det\mathbf E_A=-2\pi/i=2\pi i$, since $\det\mathbf R=1$.
By Lemmas~\ref{a:le:local} and~\ref{a:le:error}, $M=M_0N^{\sigma_3/6}$ on a smaller disk, with $M_0$, $M_0^{-1}$ and $M_0'$ bounded uniformly.
Hence
\begin{equation}\label{eq:Mvar}
\|M(z)^{-1}M(w)-I\|\le CN^{1/3}|z-w| .
\end{equation}

\emph{Off the diagonal.}
At a node $t=j$, so $\cos(\pi t)=(-1)^j$ and $\sin(\pi t)=0$.
Factoring $M(z_i)$ out of the determinant,
\[
(\mathsf G\cP\mathsf G)_{ij}=\frac{\det[\mathbf a(\zeta_i),\mathbf a(\zeta_j)]+\det[\mathbf a(\zeta_i),(M(z_i)^{-1}M(z_j)-I)\mathbf a(\zeta_j)]}{N\sqrt{U'(z_i)U'(z_j)}\,(z_i-z_j)} .
\]
The Airy vectors are bounded on the window, so by~\eqref{eq:Mvar} the second term contributes $O(N^{-2/3})$, uniformly down to adjacent indices.
The Airy equation gives $\frac{d}{ds}\det[\mathbf a(x+s),\mathbf a(y+s)]=(y-x)\Ai(x+s)\Ai(y+s)$, and the determinant vanishes at $s=+\infty$, so
\begin{equation}\label{eq:airyCD}
\det[\mathbf a(x),\mathbf a(y)]=(x-y)K(x,y).
\end{equation}
Since $f_A'=-\lambda_z+O(N^{-2/3})$ on the window, $(\zeta_i-\zeta_j)/(z_i-z_j)=-\lambda_zN^{2/3}(1+O(N^{-2/3}))$.
Also $U'(z)=U'(A)+O(N^{-2/3})$, $\lambda_z/U'(A)=\lambda_N$, $\zeta=\xi+O(N^{-2/3})$, and $K$ has bounded derivatives.
So $(\mathsf G\cP\mathsf G)_{ij}=-\hbar K(\xi_i,\xi_j)+O(N^{-2/3})$, and $L_{ij}=K(\xi_i,\xi_j)+O(N^{-1/3})$ for $i\ne j$.

\emph{On the diagonal.}
Differentiating~\eqref{eq:column} at $z_i$, the derivative of $U'^{-1/2}$ gives a multiple of $\mathbf y$ and drops out.
The derivative of $M$ costs $O(N^{-2/3})$ after division by $N$, by~\eqref{eq:Mvar}.
The derivative of the bracket at $t=i$ is $(-1)^i\bigl(-\pi NU'\mathbf b(\zeta_i)+\zeta'\mathbf a'(\zeta_i)\bigr)$.
Since $\det[\mathbf b,\mathbf a]=-1/\pi$, the first part contributes
\[
\frac{(-1)\,U'^{-1}\det M\,\det[-\pi NU'\mathbf b,\mathbf a]}{-2\pi iN}=\frac{-U'^{-1}\cdot2\pi i\cdot NU'}{-2\pi iN}=1
\]
to $\cP_{ii}$.
The second part contributes $U'^{-1}\zeta'\det[\mathbf a',\mathbf a]/N$, and $\det[\mathbf a'(x),\mathbf a(x)]=\Ai'(x)^2-x\Ai(x)^2=K(x,x)$.
As before this is $-\hbar K(\xi_i,\xi_i)+O(N^{-1})$.
So $\cP_{ii}=1-\hbar K(\xi_i,\xi_i)+O(N^{-2/3})$, and $H_{ii}=1-\cP_{ii}$ gives the diagonal case.
The identity part cancels exactly before the division by $\hbar$.

\emph{The samples.}
Taking real parts as in Proposition~\ref{a:pr:edge}, the first component of~\eqref{eq:column} at $z_j$ is
\[
e^{-N\ell/2}\sqrt{W_j}q_N(z_j)=(-1)^{N+j}U'(z_j)^{-1/2}N^{1/6}\bigl(\Re\mathsf U_N\Ai(\zeta_j)+N^{-1/3}\Re\mathsf V_N\Ai'(\zeta_j)\bigr).
\]
With $\sqrt{W_j}=e^{-N\varkappa_N/2}\sqrt{m_j}$ and~\eqref{eq:qN} this gives
\[
f_j=\Bigl(\frac{U'(A)}{U'(z_j)}\Bigr)^{1/2}\frac{\Re\mathsf U_N(z_j)}{\Re\mathsf U_N(A)}\bigl(\Ai(\zeta_j)+O(N^{-1/3})\bigr)=\Ai(\xi_j)+O(N^{-1/3}),
\]
since $\Re\mathsf U_N$ is bounded below with bounded derivative and $|z_j-A|=O(N^{-2/3})$.
Finally the vector $(\sqrt{m_j}p_N(x_j))_j$ is orthogonal to the range of $\cP$, so $(I-\cP)$ fixes it, and conjugation by $\mathsf G$ gives $Hf=f$.
\end{proof}

\subsection{The exact change of measure}\label{su:change}

Let $D_r$ be the diagonal matrix with entries $r_j^{-1}-1$, supported on $E$, and $B=\hbar D_r$.
Define the gauged samples of the modified data with the same constant and the background masses, $\tilde f_j=\gamma_N(-1)^j\sqrt{m_j}\,\tilde p_N(x_j)$, and the \emph{paid samples} $g_N=r\tilde f$.

\begin{lemma}\label{le:change}
\begin{enumerate}
\item $(I+HD_r)g_N=f$, and $\tilde f_j=g_N(j)/r_j$ has the sign of $(-1)^j\gamma_N\tilde p_N(x_j)$.
\item The number $\det(I+HD_r)$, computed on any finite set containing $E$, is positive.
For a finitely supported function $v>-1$ on the indices, the expectation of $\prod_{j\in\mathcal H}(1+v_j)$ in the modified ensemble is
\begin{equation}\label{eq:genfun}
\det\bigl(I+R_N\operatorname{diag}(\hbar v/r)\bigr),\qquad R_N=(I+HD_r)^{-1}L=(I+LB)^{-1}L,
\end{equation}
computed on any finite set containing $E$ and the support of $v$.
\item On such a set $R_N$ is symmetric and positive semidefinite.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The difference $\tilde p_N-p_N$ has degree less than $N$, so $\tilde f-f$ lies in $\mathsf G$ times the range of $\cP$, and $H(\tilde f-f)=0$.
With $Hf=f$ this gives $H\tilde f=f$.
Orthogonality for the modified masses says that $(r_j\sqrt{m_j}\tilde p_N(x_j))_j$ is orthogonal to the range of $\cP$, so $Hg_N=g_N$.
Substituting $\tilde f=g_N+D_rg_N$ into $H\tilde f=f$ gives the identity.
The sign statement holds because $r_j>0$.

(2) Choose an orthonormal basis of the range of $\cP$ and let $V$ be the matrix with these $N$ columns, so $\cP=VV^t$.
By the Vandermonde formula the squared $N\times N$ minors $\det(V_S)^2$ are proportional to $\prod_{i<k\in S}(z_i-z_k)^2\prod_{i\in S}m_i$, and by the Cauchy--Binet formula they sum to $\det(V^tV)=1$.
So the background ensemble is $\mathbb P_1(S)=\det(V_S)^2$.
For finitely supported $v$, Cauchy--Binet gives $\mathbb E_1\prod_{i\in S}(1+v_i)=\det(V^t\operatorname{diag}(1+v)V)=\det(I+\operatorname{diag}(v)\cP)$, a determinant on the support of $v$.
For $v>-1$, writing $\prod_{i\notin S}(1+v_i)=\prod_{\supp v}(1+v_i)\prod_{i\in S}(1+v_i)^{-1}$ gives $\mathbb E_1\prod_{i\notin S}(1+v_i)=\det(I+\operatorname{diag}(v)(I-\cP))=\det(I+H\operatorname{diag}(v))$.
This is a polynomial identity in $v$, and the conjugation by $\mathsf G$ does not change the determinant.
Since $r=1$ off $E$, $\prod_{i\in S}r_i=\prod_Er_i\cdot\prod_{i\in E\setminus S}r_i^{-1}$.
So the modified ensemble has density $\prod_{i\in\mathcal H}r_i^{-1}$ relative to $\mathbb P_1$, up to normalization.
Its normalizer is $\mathbb E_1\prod_{i\in\mathcal H}r_i^{-1}=\det(I+HD_r)>0$, and
\[
\mathbb E_r\prod_{i\in\mathcal H}(1+v_i)=\frac{\det\bigl(I+H\operatorname{diag}(r^{-1}(1+v)-1)\bigr)}{\det(I+HD_r)}=\det\bigl(I+(I+HD_r)^{-1}H\operatorname{diag}(v/r)\bigr),
\]
which is~\eqref{eq:genfun}.
On a finite set $\mathcal F$ containing $E$, the block structure of $I+HD_r$ shows that the $\mathcal F\times\mathcal F$ block of $(I+HD_r)^{-1}H$ is $(I+H_{\mathcal F}D_r)^{-1}H_{\mathcal F}$, where $H_{\mathcal F}$ is the compression.

(3) On $\mathcal F$ we have $0\le H_{\mathcal F}\le I$, and with $m_r=\min(1,\min_Er_j^{-1})>0$ we have $D_r\ge(m_r-1)I$.
So $I+H_{\mathcal F}^{1/2}D_rH_{\mathcal F}^{1/2}\ge m_rI$, and
\[
\hbar R_N=(I+H_{\mathcal F}D_r)^{-1}H_{\mathcal F}=H_{\mathcal F}^{1/2}\bigl(I+H_{\mathcal F}^{1/2}D_rH_{\mathcal F}^{1/2}\bigr)^{-1}H_{\mathcal F}^{1/2},
\]
which is symmetric and positive semidefinite.
\end{proof}

\subsection{The deformed Airy operators}\label{su:stability}

Let $\varphi_x(s)=\Ai(x+s)$ for $s\ge0$.
For $x$ in a compact subset of $\C$ the function $\varphi_x$ decays like $e^{-cs^{3/2}}$, so the map $x\mapsto\varphi_x$ is holomorphic into the complexified $L^2(0,\infty)$.
For holomorphic continuation use the complex bilinear extension of the real inner product.
We have $K(x,y)=\langle\varphi_x,\varphi_y\rangle$.
Let $F:L^2(0,\infty)\to L^2(J)$ be the operator $(Fv)(x)=\langle\varphi_x,v\rangle$, so that $FF^*$ is the integral operator $K_J$ with kernel $K$ on $L^2(J,dx)$ and $F^*F=\int_J\varphi_y\otimes\varphi_y\,dy$.

\begin{lemma}\label{le:deformed}
\begin{enumerate}
\item $\|FF^*\|<1$.
\item For a positive finite measure $\mu$ on $J$ and $\nu=\mu-\mathbf 1_J\,dx$, the operator $T=I+\int_J\varphi_y\otimes\varphi_y\,d\nu(y)$ on $L^2(0,\infty)$ satisfies $T\ge(1-\|FF^*\|)I$.
\item For every continuous $b$ on $\R$ the equation $u+K_\nu u=b$ has a unique continuous solution, given by $u(x)=b(x)-\langle\varphi_x,T^{-1}\int_J\varphi_yb(y)\,d\nu(y)\rangle$.
In particular $K_\mu(x,y)=\langle\varphi_x,T^{-1}\varphi_y\rangle$, which is symmetric and positive semidefinite with $K_\mu(x,x)\ge K(x,x)/\|T\|>0$.
Both $\Ai_\mu$ and $K_\mu$ extend analytically in each variable.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The Airy transform $\mathcal Av(x)=\int_\R\Ai(x+s)v(s)\,ds$ is unitary on $L^2(\R)$.
Indeed, by the integral representation of $\Ai$~\cite[(9.5.1)]{DLMF}, for Schwartz functions the Fourier transform with kernel $e^{-ikx}$ gives $\widehat{\mathcal Av}(k)=e^{ik^3/3}\hat v(-k)$, and Plancherel extends the isometry.
Applying the formula twice shows $\mathcal A^2=I$, so $\mathcal A$ is unitary.
Extending $v\in L^2(0,\infty)$ by zero, $Fv$ is the restriction of $\mathcal Av$ to $J$, so $\|F\|\le1$.
The operator $FF^*$ is compact, since $\int_JK(x,x)\,dx<\infty$.
If $\|FF^*\|=1$ there is $w\in L^2(J)$ of norm one with $FF^*w=w$, so $\|F^*w\|=1$.
Now $F^*w$ is the restriction to $(0,\infty)$ of $\mathcal A(w\mathbf 1_J)$, which has norm one on all of $\R$.
So $\mathcal A(w\mathbf 1_J)$ vanishes on $(-\infty,0)$.
It is an entire function of its argument, since $J$ is compact, so it vanishes identically, and $w=0$ by unitarity, a contradiction.

(2) $T=I-F^*F+\int_J\varphi_y\otimes\varphi_y\,d\mu(y)\ge I-F^*F\ge(1-\|FF^*\|)I$, the integral converging in operator norm since $y\mapsto\varphi_y$ is continuous.

(3) With $w=T^{-1}\int_J\varphi_yb(y)\,d\nu(y)$ and $u$ as stated, $\int_J\varphi_yu(y)\,d\nu(y)=\int_J\varphi_yb\,d\nu-(T-I)w=w$, so $K_\nu u(x)=\langle\varphi_x,w\rangle=b(x)-u(x)$.
If $u+K_\nu u=0$, then $w'=\int_J\varphi_yu\,d\nu$ satisfies $u(x)=-\langle\varphi_x,w'\rangle$, hence $w'=-(T-I)w'$, so $Tw'=0$, $w'=0$ and $u=0$.
For $b=K(\cdot,y)=\langle\varphi_\cdot,\varphi_y\rangle$ the formula gives $K(x,y)-\langle\varphi_x,T^{-1}(T-I)\varphi_y\rangle=\langle\varphi_x,T^{-1}\varphi_y\rangle$.
The lower bound follows from $\langle\varphi_x,T^{-1}\varphi_x\rangle\ge\|\varphi_x\|^2/\|T\|$, and $\|\varphi_x\|^2=K(x,x)>0$ because $\Ai$ does not vanish on any half-line.
\end{proof}

The discrete problems converge to these equations.
Put $\nu_N=\sum_{j\in E}\hbar(r_j^{-1}-1)\delta_{\xi_j}$, so that $\nu_N\to\nu$ weakly and $\|\nu_N\|\le\mu_N(J)+\hbar\#E\le C$.
In this notation $(I+HD_r)u(i)=u(i)+\int L(i,\cdot)u\,d\nu_N$, with mesh values under the integral.

\begin{lemma}\label{le:stability}
\begin{enumerate}
\item For large $N$ the matrix $(I+HD_r)$ restricted to $E$ has an inverse bounded on $\ell^\infty(E)$ uniformly in $N$.
\item Let $b_N$ be vectors with $b_N(i)\to b(\xi_i)$ uniformly on mesh points in compact sets, with $b$ continuous, and let $u_N=(I+HD_r)^{-1}b_N$.
Then $u_N(i)\to u(\xi_i)$ uniformly on mesh points in compact sets, where $u+K_\nu u=b$.
\item Consequently $g_N(i)=\Ai_\mu(\xi_i)+o(1)$ and $R_N(i,j)=K_\mu(\xi_i,\xi_j)+o(1)$, uniformly on compact sets.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Otherwise, along a subsequence, there are $u_N$ on $E$ with $\|u_N\|_\infty=1$ and residual $(I+HD_r)u_N\to0$ in maximum norm.
By~\eqref{eq:Lkernel},
\[
u_N(i)=v_N(\xi_i)+o(1),\qquad v_N(x)=-\int K(x,y)u_N\,d\nu_N(y),
\]
the error being bounded by the residual plus $\sup|L-K|\cdot\|\nu_N\|$.
The functions $v_N$ and their derivatives on $J$ are bounded by the variation bound times the suprema of $K$ and $\partial_xK$.
So a subsequence converges uniformly on $J$ to a continuous $v$, and $\|v\|_\infty=1$ because the mesh becomes dense.
Replacing $u_N$ by the values of $v$ costs $o(1)$, and weak convergence $\nu_N\to\nu$, uniform over the compact family $\{K(x,\cdot)v:x\in J\}$, gives $v=-K_\nu v$.
This contradicts Lemma~\ref{le:deformed}(3).

(2) Substitute the values of $u$ into the discrete equations on $E$.
The residual is bounded by the input error, by $\sup|L-K|\cdot\|u\|_\infty\|\nu_N\|$, and by the weak error on the compact family $\{K(x,\cdot)u:x\in J\}$.
All tend to zero, so (1) gives convergence on $E$.
At mesh points in a larger compact set the equation expresses $u_N(i)$ through $b_N(i)$ and the values on $E$, which adds at most $\sup|L|\cdot\|\nu_N\|$ times the error already controlled, together with the input error and the uniform weak-measure and kernel errors on the larger compact, estimated as in the preceding sentence.

(3) For $g_N$ use $b_N=f$ and Proposition~\ref{pr:projection}.
For the columns of $R_N$ use $b_N=L(\cdot,j)$, which tends to $K(\cdot,y)$ when $\xi_j\to y$, uniformly in $y$ on compact sets by continuity.
\end{proof}

\subsection{The holes}\label{su:holesproof}

\begin{proof}[Proof of Theorem~\ref{th:holes}]
The measures $\omega_N$ converge vaguely to $\omega$, by~\eqref{eq:mesh} off $J$ and by the hypothesis on $J$, with uniformly bounded mass on compact sets.
Let $\psi\ge0$ be continuous with compact support, and let $I$ be a compact interval containing $J$ and the support of $\psi$ in its interior.
Take $v=e^{-\psi}-1$ in~\eqref{eq:genfun}.
Expanding the finite determinant, the Laplace functional of the holes is
\[
\mathbb E_r\exp\Bigl(-\sum_{j\in\mathcal H}\psi(\xi_j)\Bigr)=\sum_{k\ge0}\frac1{k!}\int_{I^k}\det\bigl[R_N(i_p,i_q)\bigr]_{p,q\le k}\prod_{p=1}^kv(\xi_{i_p})\,d\omega_N^{\otimes k},
\]
where the integration variables run over the mesh points $\xi_{i_p}$ and repeated indices give zero.
By Lemma~\ref{le:change}(3) and Hadamard's inequality the determinant is at most $\prod_pR_N(i_p,i_p)\le C^k$, so the $k$-th term is at most $(C\|v\|_\infty\omega_N(I))^k/k!$.
By Lemma~\ref{le:stability}(3) and weak convergence of $\omega_N^{\otimes k}$, each term converges to the corresponding integral with $K_\mu$ and $\omega$.
This includes collisions of mesh points at atoms of $\omega$.
The limit is the Fredholm expansion of $\det(I+K_\mu v)$ on $L^2(\omega)$.

The expected number of holes in $I$ is $\int_IR_N(i,i)\,d\omega_N\le C\omega_N(I)$, so the hole processes are tight, and every subsequential limit has the Laplace functional just computed.
So they converge in law.
The same series bound for positive constant multiples of $v$ gives uniform exponential moments, and expanding in the test parameters identifies the factorial moment measures with $\det[K_\mu(x_p,x_q)]\,d\omega^{\otimes k}$.
These densities vanish when two arguments coincide, so the limit is simple even at atoms of $\omega$.
Hence the limit is the determinantal process with kernel $K_\mu$ and reference measure $\omega$.

For the restriction to $J$ use the indices in $E$, whose reference measure is exactly $\mu_N$, and the generating functionals of Subsection~\ref{su:converse}.
If $\nu=0$, then $K_\mu=K$ and $\omega=dx$, which is the Airy process.
The converse is proved in Subsection~\ref{su:converse}.
\end{proof}

\subsection{The empty cells}\label{su:cellsproof}

\begin{lemma}\label{le:wedge}
Let $\mathcal F$ be a finite set of indices containing $E$ and an index $k$ with $|\xi_k|\le\hbar$, and let $X_d=\operatorname{diag}(\xi_i)_{i\in \mathcal F}$.
There is a vector $d$ on $\mathcal F$ with $d_k=0$ such that, on $\mathcal F$,
\begin{equation}\label{eq:wedge}
[X_d,L]=fd^t-df^t,\qquad (\xi_i-\xi_j)R_N(i,j)=g_N(i)e_N(j)-e_N(i)g_N(j),
\end{equation}
where $e_N=(I+LB)^{-1}d$.
As $N\to\infty$, $d_i\to d_0(\xi_i)$ uniformly on compact sets, with $d_0(x)=\Ai'(x)-\Ai'(0)\Ai(x)/\Ai(0)$, and $e_N(i)\to e(\xi_i)$ with $e+K_\nu e=d_0$.
\end{lemma}

\begin{proof}
By the Christoffel--Darboux form, for $i\ne j$ the entry $(\xi_i-\xi_j)L_{ij}$ is a constant multiple of $(-1)^{i+j}\sqrt{W_iW_j}\,(q_N(z_i)q_{N-1}(z_j)-q_{N-1}(z_i)q_N(z_j))$, because $\xi_i-\xi_j$ is a constant multiple of $z_i-z_j$ and the identity part of $H$ is diagonal.
This is a wedge of the vectors $((-1)^i\sqrt{W_i}q_N(z_i))_i$, a multiple of $f$, and $((-1)^i\sqrt{W_i}q_{N-1}(z_i))_i$.
Both sides vanish on the diagonal.
Since $f_k\to\Ai(0)>0$, we may subtract a multiple of $f$ from the second vector to make it vanish at $k$, and then the $(i,k)$ entry gives $d_i=-(\xi_i-\xi_k)L_{ik}/f_k$.
By~\eqref{eq:Lkernel} and~\eqref{eq:airyCD}, $d_i\to-xK(x,0)/\Ai(0)=d_0(x)$ for $\xi_i\to x$.

Since $B$ and $X_d$ are diagonal, they commute, and
\[
(I+LB)[X_d,R_N](I+BL)=(I+LB)X_dL-LX_d(I+BL)=[X_d,L]+L(BX_d-X_dB)L,
\]
and the last term vanishes.
Here $R_N=(I+LB)^{-1}L=L(I+BL)^{-1}$, and the $\mathcal F\times\mathcal F$ blocks are computed as in Lemma~\ref{le:change}.
Since $L$ and $B$ are symmetric, $d^t(I+BL)^{-1}=((I+LB)^{-1}d)^t$, and $(I+LB)^{-1}f=g_N$ by Lemma~\ref{le:change}(1).
This gives the second identity.
The convergence of $e_N$ is Lemma~\ref{le:stability}(2).
\end{proof}

\begin{lemma}\label{le:counting}
Let $\tilde p_N$ be as above.
Each closed interval $[x_{j+1},x_j]$ contains at most one zero of $\tilde p_N$, and two zeros of $\tilde p_N$ never lie at adjacent nodes.
If $g_N(j)$ and $g_N(j+1)$ are nonzero, the cell $(x_{j+1},x_j]$ is empty if and only if they have opposite signs.
If $g_N(j)=0$, then $g_N(j\pm1)\ne0$, the cell $(x_{j+1},x_j]$ is occupied, the cell $(x_j,x_{j-1}]$ is empty, and $g_N(j-1)$ and $g_N(j+1)$ have opposite signs.
\end{lemma}

\begin{proof}
The zeros of $\tilde p_N$ are real and simple by Proposition~\ref{s:pr:positive}(2) applied to the modified data.
Let $y<y'$ be consecutive zeros and suppose no node lies strictly between them.
Set $q(x)=\tilde p_N(x)/((x-y)(x-y'))$, a polynomial.
Orthogonality of $\tilde p_N$ to $q$ gives
\[
0=\sum_ir_im_i(x_i-y)(x_i-y')q(x_i)^2.
\]
Every term is nonnegative, and infinitely many are positive, a contradiction.
So a node lies strictly between any two consecutive zeros, which gives the first two claims.
For nonzero $g_N(j)$ and $g_N(j+1)$ the cell contains zero or one zeros, and one exactly when $\tilde p_N(x_j)\tilde p_N(x_{j+1})<0$.
By Lemma~\ref{le:change}(1) and the factor $(-1)^j$, this means that $g_N(j)$ and $g_N(j+1)$ have the same sign.
If $\tilde p_N(x_j)=0$, the zero $x_j$ lies in $(x_{j+1},x_j]$, and by the first claim the open intervals $(x_{j+1},x_j)$ and $(x_j,x_{j-1})$ contain no zero and $x_{j\pm1}$ are not zeros.
So $(x_j,x_{j-1}]$ is empty, and $\tilde p_N$ changes sign exactly once between $x_{j+1}$ and $x_{j-1}$.
With the factor $(-1)^j$ this means that $g_N(j-1)$ and $g_N(j+1)$ have opposite signs.
\end{proof}

So the marks are in one-to-one correspondence with the sign reversals of the sequence $g_N$ after its zero entries are deleted.
A reversal between consecutive nonzero entries $j,j+1$ marks $\xi_j$, and a zero entry at $j$ gives one reversal between $j-1$ and $j+1$ and marks $\xi_{j-1}$.

\begin{proof}[Proof of Theorem~\ref{th:cells}, first part]
Apply Lemma~\ref{le:wedge} on finite sets $\mathcal F$ exhausting the retained compact windows.
Along mesh pairs the second identity in~\eqref{eq:wedge} converges to $(x-y)K_\mu(x,y)=\Ai_\mu(x)e(y)-e(x)\Ai_\mu(y)$.
Both sides are analytic, so the identity holds for all real $x,y$, and differentiating in $x$ at $y=x$ gives
\begin{equation}\label{eq:wronskmu}
\Ai_\mu'(x)e(x)-e'(x)\Ai_\mu(x)=K_\mu(x,x)>0 .
\end{equation}
Hence $\Ai_\mu$ is not identically zero, its real zeros are isolated and simple, and $e\ne0$ at each of them.

Let $[\alpha,\beta]$ be a compact interval with $\Ai_\mu(\alpha)\Ai_\mu(\beta)\ne0$.
Around each zero $x_0$ of $\Ai_\mu$ in $(\alpha,\beta)$ choose a closed interval $I_0$ on which $e$ has constant nonzero sign, $K_\mu>0$ on $I_0\times I_0$, and $\Ai_\mu$ has opposite nonzero signs at the two ends and no other zero.
On the mesh points of $I_0$ the values $e_N$ have the sign of $e$ and $R_N>0$ for large $N$, by Lemma~\ref{le:stability}.
By~\eqref{eq:wedge} the divided difference of $g_N/e_N$ between two mesh points of $I_0$ is $R_N(i,j)/(e_N(i)e_N(j))>0$.
So $g_N/e_N$ is strictly monotone in $\xi$ on $I_0$, with endpoint values of opposite signs.
Hence $g_N$ has exactly one sign reversal on $I_0$, possibly through one exact zero.
On the closure of the complement of these intervals in $[\alpha,\beta]$, $|\Ai_\mu|$ is bounded below, so $g_N$ has no sign reversal there for large $N$.
Overlapping the intervals slightly at their ends covers all pairs of consecutive mesh points.
By Lemma~\ref{le:counting} the marks in $[\alpha,\beta]$ are exactly one in each $I_0$.
Shrinking the intervals $I_0$ proves vague convergence.
\end{proof}

\subsection{The converses}\label{su:converse}

\begin{proof}[Proof of Theorem~\ref{th:cells}, second part]
Suppose the marks converge to $\sum_h\delta_{-\alpha_h}$.
Then the real zeros of $\Ai_\mu$ are exactly the zeros $-\alpha_h$ of $\Ai$.
For each zero $\alpha=-\alpha_h$ outside $J$, the equation~\eqref{eq:deformed} at $\alpha$ and~\eqref{eq:airyCD}, which gives $K(\alpha,y)=-\Ai'(\alpha)\Ai(y)/(\alpha-y)$, yield
\[
\int_J\frac{\Ai(y)\Ai_\mu(y)}{\alpha-y}\,d\nu(y)=0,
\]
since $\Ai'(\alpha)\ne0$.
There are infinitely many such $\alpha$, tending to $-\infty$.
The function $\mathsf m(s)=\int_J\Ai(y)\Ai_\mu(y)(1-sy)^{-1}\,d\nu(y)$ is analytic for $|s|<(1+\max_J|y|)^{-1}$ and vanishes at $s=1/\alpha$ for all these $\alpha$.
So $\mathsf m=0$, all moments of the measure $\Ai\cdot\Ai_\mu\cdot\nu$ vanish, and this measure is zero since polynomials are dense in $C(J)$.
Off the common zero set of $\Ai$ and $\Ai_\mu$ the factor $\Ai_\mu$ is nonzero, so $\Ai\cdot\nu=0$ there, and on the zero set it holds trivially.
Hence $\nu$ is supported on the finitely many zeros of $\Ai$ in $J$, and its atoms are nonnegative because $\mu\ge0$ and $dx$ has no atoms.
Conversely, if $\Ai\cdot\nu=0$ then $K_\nu\Ai=0$, so $\Ai_\mu=\Ai$ by uniqueness, and the first part gives the unperturbed limit.
\end{proof}

For the holes on $J$ we use the odds kernel
\[
\mathcal K(x,y)=\langle\varphi_x,(I-F^*F)^{-1}\varphi_y\rangle,\qquad x,y\in J,
\]
which is the continuous kernel of $K_J(I-K_J)^{-1}=\sum_{n\ge1}K_J^n=F(I-F^*F)^{-1}F^*$, and satisfies $\mathcal K(x,x)\ge K(x,x)>0$.

\begin{lemma}\label{le:odds}
For every continuous $s\ge0$ on $J$, the expectation of $\prod s(\xi_j)$ over the holes $j\in E$ in the modified ensemble converges to
\[
\frac{\sum_k\frac1{k!}\int_{J^k}\det[\mathcal K(x_p,x_q)]\prod_ps(x_p)\,d\mu^{\otimes k}}{\sum_k\frac1{k!}\int_{J^k}\det[\mathcal K(x_p,x_q)]\,d\mu^{\otimes k}} .
\]
\end{lemma}

\begin{proof}
Let $H_E$ be the compression of $H$ to $E$.
The matrix $I-H_E$ is $I+HD$ restricted to $E$ for $D=-1$ on $E$, which corresponds to the inverse mass measure zero and $\nu=-\mathbf 1_J\,dx$.
Lemma~\ref{le:stability} applies, since its proof uses only the uniqueness in Lemma~\ref{le:deformed}(3), and $T=I-F^*F$ is invertible.
So $I-H_E$ is invertible for large $N$, and $\mathcal K_N=(I-H_E)^{-1}H_E/\hbar$ converges uniformly to $\mathcal K$, since $(I-F^*F)^{-1}$ gives the solution of the corresponding column equations.
The matrices $\mathcal K_N$ are positive semidefinite by spectral calculus, since $0\le H_E\le I$.
By the proof of Lemma~\ref{le:change}(2) with $v=s-1$ on $E$, the expectation equals
\[
\frac{\det(I-H_E+H_E\operatorname{diag}(s/r))}{\det(I-H_E+H_E\operatorname{diag}(1/r))}=\frac{\det(I+\mathcal K_N\operatorname{diag}(\hbar s/r))}{\det(I+\mathcal K_N\operatorname{diag}(\hbar/r))}.
\]
The reference measure of $\operatorname{diag}(\hbar/r)$ on $E$ is $\mu_N$.
The Hadamard bound and the convergence $\mu_N\to\mu$, including atoms, give convergence of both series, and the denominator is at least one.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:holes}, restriction to $J$]
By Lemma~\ref{le:odds} the holes at indices in $E$ converge in law, and the limit has empty probability $1/Z$ and exactly-one-point distribution $\mathcal K(x,x)\mu(dx)/Z$, where $Z$ is the denominator in Lemma~\ref{le:odds}.
Their ratio $\mathcal K(x,x)\mu(dx)$ determines $\mu$, because $\mathcal K(x,x)$ is continuous and positive.
For $\mu=\mathbf 1_J\,dx$ the limit is the restriction of the Airy process.
So the restricted limit equals the restricted Airy process exactly when $\mu=\mathbf 1_J\,dx$, that is when $\nu=0$.
\end{proof}

\begin{remark}\label{re:conditioning}
If $\mu=0$, the limiting holes avoid $J$ almost surely, and on the whole line the limit is the Airy process conditioned to have no point in $J$.
Indeed the generating determinant with factors zero on $E$ and $e^{-\psi}$ elsewhere factors as in~\eqref{eq:genfun} with $D_r=-1$ on $E$.
The empty probability of $J$ for the Airy process is positive, by the odds formula of Lemma~\ref{le:odds} at $\mu=dx$.
For example $r_j^{-1}=\hbar$ on $E$ gives $\mu_N(J)=\hbar^2\#E\to0$.
\end{remark}

\subsection{The largest hole}\label{su:extreme}

Theorem~\ref{th:holes} describes the holes on compact windows of the Airy scale.
The hole of smallest index has the largest Airy coordinate, and its law needs control of the filled side outside every compact window.
Put
\[
M_N=\max\{\xi_j:j\in\mathcal H\},
\]
the maximum over all holes of the infinite grid.
It is attained at the least hole index, because the set of hole indices is nonempty and the Airy coordinates decrease strictly with the index.

\begin{theorem}\label{th:extreme}
Let $\mu_N\to\mu$ weakly on $J$.
Then $M_N$ converges in law to a finite random variable $M$ with
\[
\mathbb P(M\le t)=\det(I-K_\mu)_{L^2((t,\infty),\omega)}\qquad(t\in\R),
\]
and $\mathbb P(M_N\le t)$ converges to this value at every $t$ that is not an atom of $\nu$.
For $\mu=\mathbf 1_J\,dx$ the limit is the Tracy--Widom distribution $F_2(t)=\det(I-K)_{L^2(t,\infty)}$ of~\cite{TracyWidom}.
\end{theorem}

The restriction of $K_\mu$ to $(t,\infty)$ is a continuous positive semidefinite kernel with integrable diagonal, shown in the proof, so the Fredholm determinant is defined.
The proof rests on an estimate of the background complementary projection deep in the filled region.

\begin{lemma}\label{le:deephead}
For each $\epsilon>0$ there is $c>0$ with $H_{jj}\le e^{-cN}$ for all $j\le(a-\epsilon)N$ and all large $N$.
\end{lemma}

\begin{proof}
The diagonal entry $H_{jj}=1-\cP_{jj}$ is the squared distance from the $j$-th coordinate vector to the range of $\cP$.
Let $S$ be a maximizing set as in Lemma~\ref{s:le:exchange}, so that $[1,(a-\epsilon/2)N]\subset S$ for large $N$, and let $l_j$ be the cardinal polynomial of degree $N-1$ on the nodes of $S$.
The vector $(\sqrt{m_k/m_j}\,l_j(x_k))_k$ lies in the range of $\cP$, has entry one at $j$ and vanishes on $S\setminus\{j\}$.
By~\eqref{s:eq:T12},
\[
H_{jj}\le\sum_{k\notin S}\frac{m_k}{m_j}|l_j(x_k)|^2=\sum_{k\notin S}\frac{e^{N(H_S(k)-H_S(j))}}{|z_k-z_j|^2}.
\]
Every $k\notin S$ exceeds $j$, so $|z_k-z_j|\ge c_1/N$ by~\eqref{s:eq:spacing} and the monotonicity of the $z_k$.
By Lemma~\ref{s:le:exchange}(1) and~(2) and the strict inequality $H>\ell$ on $(0,a)$, there is $\kappa>0$ with $H_S(j)\ge\ell+2\kappa$ for $j\le(a-\epsilon)N$ and large $N$.
For $u_k\le K$ Lemma~\ref{s:le:exchange}(4) gives $H_S(k)\le\ell+o(1)$, so these at most $KN$ terms contribute $O(N^3e^{-(2\kappa-o(1))N})$.
For $u_k>K$ part~(3) gives $H_S(k)\le C-cu_k$, and the terms form a geometric series bounded by $e^{N(C-cK-\ell)}$, which is smaller than $e^{-\kappa N}$ once $K$ is large.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:extreme}]
\emph{The filled side of the background.}
We first show
\begin{equation}\label{eq:filledtail}
\lim_{T\to\infty}\limsup_{N\to\infty}\sum_{j:\,\xi_j>T}H_{jj}=0 .
\end{equation}
Take the disk about $\mathcal A_N$ on which~\eqref{eq:column} and~\eqref{eq:Mvar} hold, and choose $\epsilon>0$ so small that $z_j$ lies in a smaller concentric disk whenever $|u_j-a_N|\le2\epsilon$.
By Lemma~\ref{le:deephead} the indices $j\le(a-\epsilon)N$ contribute at most $Ne^{-cN}$.
For the remaining indices of the filled side we compute $\cP_{jj}$ from~\eqref{eq:column}, as in the proof of Proposition~\ref{pr:projection}, but now without restricting $\zeta_j=N^{2/3}f_A(z_j)$ to a compact set.
Write $\mathbf y=(-1)^N(-i)U'^{-1/2}M\mathbf v$ with $\mathbf v=\cos(\pi t)\mathbf a(\zeta)-\sin(\pi t)\mathbf b(\zeta)$.
The derivative of the scalar factor drops out of $\det[\mathbf y',\mathbf y]$, and $\det M=2\pi i$, so
\[
\cP_{jj}=\frac{\det[\mathbf y'(z_j),\mathbf y(z_j)]}{-2\pi iN}=\frac{\det[\mathbf v',\mathbf v]+\det[M^{-1}M'\mathbf v,\mathbf v]}{NU'}\Big|_{z=z_j}.
\]
At a node $\mathbf v=(-1)^j\mathbf a(\zeta_j)$ and $\mathbf v'=(-1)^j\bigl(-\pi NU'\mathbf b(\zeta_j)+\zeta'\mathbf a'(\zeta_j)\bigr)$.
With $\det[\mathbf b,\mathbf a]=-1/\pi$ and $\det[\mathbf a',\mathbf a]=K(\zeta,\zeta)$ this gives
\[
H_{jj}=1-\cP_{jj}=-\frac{\zeta'K(\zeta_j,\zeta_j)+\det[M^{-1}M'\mathbf a(\zeta_j),\mathbf a(\zeta_j)]}{NU'(z_j)} .
\]
Here $U'$ is bounded below, $|\zeta'|\le CN^{2/3}$ and $\|M^{-1}M'\|\le CN^{1/3}$ by~\eqref{eq:Mvar}, so
\[
H_{jj}\le CN^{-1/3}K(\zeta_j,\zeta_j)+CN^{-2/3}\|\mathbf a(\zeta_j)\|^2 .
\]
On the filled side $\zeta_j\ge0$, and $\zeta_j$ is comparable to $\xi_j$, because $f_A(z)/(\mathcal A_N-z)$ is bounded above and below on the real diameter.
The expansions of $\Ai$ and $\Ai'$ on $[0,\infty)$ bound both $K(\zeta,\zeta)$ and $\|\mathbf a(\zeta)\|^2$ by $C(1+\zeta)^{1/2}e^{-\frac43\zeta^{3/2}}$.
Hence $H_{jj}\le C\hbar e^{-c\xi_j^{3/2}}$ for these indices.
The spacing of the points $\xi_j$ in the disk is comparable to $\hbar$, so the sum over $\xi_j>T$ is at most a constant times $\int_{T-1}^\infty e^{-cx^{3/2}}\,dx$.
This proves~\eqref{eq:filledtail}.

\emph{The modified data.}
Let $j\notin E$ and $\mathcal F=E\cup\{j\}$.
By~\eqref{eq:genfun} the probability that $j$ is a hole is $\hbar R_N(j,j)$, and by Lemma~\ref{le:change}(3)
\[
\hbar R_N=H_{\mathcal F}^{1/2}\bigl(I+H_{\mathcal F}^{1/2}D_rH_{\mathcal F}^{1/2}\bigr)^{-1}H_{\mathcal F}^{1/2}\quad\text{on }\mathcal F.
\]
Since $D_r\ge-\mathbf 1_E$, the middle matrix is at least $I-H_{\mathcal F}^{1/2}\mathbf 1_EH_{\mathcal F}^{1/2}$, and the norm of the subtracted matrix is $\|H_E\|$.
So the probability that $j$ is a hole is at most $H_{jj}/(1-\|H_E\|)$.
Let $I_i$ be the interval between the midpoints of $\xi_{i-1},\xi_i$ and of $\xi_i,\xi_{i+1}$.
The matrix $H_E$ is unitarily equivalent, up to a relative error $O(N^{-2/3})$ in its entries, to the integral operator with the step kernel $L_{ik}$ on $I_i\times I_k$.
By~\eqref{eq:Lkernel} this kernel converges in $L^2(\R^2)$ to the zero extension of $K\,\mathbf 1_{J\times J}$, so $\|H_E\|\to\|K_J\|<1$ by Lemma~\ref{le:deformed}(1).
With~\eqref{eq:filledtail}, and since $E$ lies in the compact window, the expected number of holes of the modified data with $\xi_j>T$ satisfies
\begin{equation}\label{eq:filledtail2}
\lim_{T\to\infty}\limsup_{N\to\infty}\mathbb E_r\#\{j\in\mathcal H:\xi_j>T\}=0 .
\end{equation}
No bound on the individual ratios $r_j$ is needed for this.

\emph{The limit process.}
By Lemma~\ref{le:deformed}(3), $K_\mu(x,x)\le\|T^{-1}\|K(x,x)$, and $K(x,x)$ decays like $e^{-cx^{3/2}}$ as $x\to+\infty$.
Since $\nu$ has compact support, $\int_t^\infty K_\mu(x,x)\,d\omega(x)<\infty$ for every $t$.
In the other direction $K_\mu(x,x)\ge K(x,x)/\|T\|$, and $K(-s,-s)\sim\sqrt s/\pi$ as $s\to\infty$ by the oscillatory expansions of $\Ai$ and $\Ai'$~\cite[(9.7.9), (9.7.10)]{DLMF}.
So the expected number of points in $(-s,t)$ tends to infinity with $s$.
For a bounded set $B$ the two-point correlation gives $\operatorname{Var}\#B=\int_BK_\mu\,d\omega-\iint_{B\times B}K_\mu^2\,d\omega\,d\omega\le\mathbb E\#B$.
By Chebyshev's inequality the probability of no point in $(-s,t)$ is at most $1/\mathbb E\#(-s,t)\to0$.
Hence the limit process has almost surely a point, finitely many points in $(t,\infty)$, and a finite largest point $M$.
The event $\{M\le t\}$ is the event of no point in $(t,\infty)$.
Exhausting $(t,\infty)$ by bounded intervals, the gap probabilities are Fredholm series whose terms are dominated by Hadamard's inequality through the integrable diagonal.
Dominated convergence gives $\mathbb P(M\le t)=\det(I-K_\mu)_{L^2((t,\infty),\omega)}$.

\emph{Convergence.}
Let $t<T$ be points that are not atoms of $\nu$.
The limiting intensity vanishes at $t$ and $T$, so Theorem~\ref{th:holes} gives convergence of the probability of no hole in $(t,T]$ to $\det(I-K_\mu)_{L^2((t,T],\omega)}$.
By~\eqref{eq:filledtail2} the probability of a hole with $\xi_j>T$ is small uniformly in large $N$ when $T$ is large, and the limiting determinants converge as $T\to\infty$.
Hence $\mathbb P(M_N\le t)\to\mathbb P(M\le t)$ at every such $t$.
The atoms of $\nu$ form a countable set, so this convergence on a dense set gives convergence in law.
At an atom of $\nu$ a limiting point may approach $t$ from either side, which is why such $t$ are excluded.
For $\mu=\mathbf 1_J\,dx$ we have $\nu=0$, $K_\mu=K$ and $\omega=dx$.
\end{proof}

\subsection{Centered cells}\label{su:centered}

For the background, Theorem~\ref{th:moving}(ii) treats every cell convention, and the cells $[j-\frac12,j+\frac12)$ centered at the sites see the zeros $-\alpha'_h$ of $\Bi$.
Theorem~\ref{th:cells} uses the signs of the paid samples at the nodes, and so it treats only the cells $[j,j+1)$.
We now ask which changes of the weights leave the centered cells invariant.
The answer differs from Theorem~\ref{th:cells}: the weak limit $\mu$ does not decide it.

Let $t$ be the site coordinate of the background, as in Section~\ref{se:edge}, and call $[j-\frac12,j+\frac12)$ the \emph{centered cell} of $j$.
In the physical coordinate it is $(X(j+\frac12),X(j-\frac12)]$, so a zero at an end belongs to the cell that it opens, as in Theorem~\ref{th:moving}(ii).
We place a \emph{centered mark} at $\xi_j$ for each centered cell that contains no zero of $\tilde p_N$.
For real $t$ let $\mathsf s(t)\in\{\pm1\}$ be the sign of $\tilde p_N(X(t))$, and if $\tilde p_N(X(t))=0$ the sign of $\tilde p_N(X(t'))$ for $t'<t$ close to $t$.
This is well defined because the zeros are simple.
Let $\cP_N(y,x)$ be the reproducing kernel of $\Pi_N$ in $\ell^2(m)$.
Reproducing $\tilde p_N-p_N\in\Pi_N$ and using the orthogonality of $\tilde p_N$ for the masses $r_km_k$ gives the exact formula
\begin{equation}\label{eq:evaluation}
\begin{split}
\tilde p_N(y)&=p_N(y)+\sum_{k\in E}(1-r_k)\,m_k\,\tilde p_N(x_k)\,\cP_N(y,x_k)\\
&=p_N(y)+\sum_{k\in E}\frac{(r_k^{-1}-1)(-1)^k\sqrt{m_k}\,g_N(k)}{\gamma_N}\,\cP_N(y,x_k).
\end{split}
\end{equation}
So $\mathsf s(t)$ is computed from the background and the paid samples, without locating a zero.

\begin{theorem}\label{th:centered}
Let $\sup_N\mu_N(J)<\infty$.
The centered marks converge vaguely to $\sum_{h\ge1}\delta_{-\alpha'_h}$ if and only if both of the following hold.
\begin{enumerate}
\item $\Ai\cdot(\mu_N-\mathbf 1_J\,dx)\to0$ weakly.
\item For every compact set of the $\xi$-line, for large $N$ there is no index $j$ with $\xi_j$ in that set and
\[
\mathsf s(j-\tfrac12)\ne\mathsf s(j)\quad\text{and}\quad\mathsf s(j)\ne\mathsf s(j+\tfrac12).
\]
\end{enumerate}
Condition~(2) says that no centered cell contains two zeros, and it suffices to impose it on one fixed compact neighborhood of $J$.
\end{theorem}

Condition~(1) is the criterion of Corollary~\ref{co:bounded} for the cells $[j,j+1)$.
Condition~(2) is a local test on three values of~\eqref{eq:evaluation} per site.
Proposition~\ref{pr:centeredcounter} below shows that it cannot be dropped, and that no condition on the weak limit of $\mu_N$ alone decides the centered cells.

Put $\xi(t)=-\lambda_zN^{2/3}(Z_N(\frac{t-1/2}N)-\mathcal A_N)$, so that $\xi(j)=\xi_j$, and $\xi^*_j=\xi(j+\frac12)$.
With the interpolated mass $m(t)=w(t)X(t)^n$ define the \emph{half-site samples}
\[
f^*_j=-(-1)^j\gamma_N\sqrt{m(j+\tfrac12)}\;\tilde p_N\bigl(X(j+\tfrac12)\bigr).
\]

\begin{lemma}\label{le:halfsite}
There are real functions $\mathsf D_N$ with $\mathsf D_N\to\mathsf D$ in $C^2$ on compact subsets of $\R^2$, where $\mathsf D(x,y)=\det[\mathbf b(x),\mathbf a(y)]$, such that, uniformly for $\xi^*_j$ in compact sets,
\begin{equation}\label{eq:halfsite}
f^*_j=\Bi(\xi^*_j)+O(N^{-1/3})-\sum_{k\in E}\frac{\mathsf D_N(\xi^*_j,\xi_k)}{\xi^*_j-\xi_k}\,g_N(k)\,\nu_N\{\xi_k\}.
\end{equation}
In particular $\mathsf D(x,x)=-1/\pi$.
\end{lemma}

\begin{proof}
Multiply~\eqref{eq:evaluation} at $y=X(j+\frac12)$ by $-(-1)^j\gamma_N\sqrt{m(j+\frac12)}$.
For the first term use~\eqref{a:eq:exact} at $t=j+\frac12$, where $\cos(\pi t)=0$ and $\sin(\pi t)=(-1)^j$.
With~\eqref{eq:qN} and the definition of $\gamma_N$ it gives $(U'(\mathcal A_N)/U'(z))^{1/2}(\Re\mathsf U_N(z)/\Re\mathsf U_N(\mathcal A_N))(\Bi(\zeta)+\eta_N\Bi'(\zeta))$, which is $\Bi(\xi^*_j)+O(N^{-1/3})$ exactly as for the samples in Proposition~\ref{pr:projection}.
For the sum, the Christoffel--Darboux form in the proof of Proposition~\ref{pr:projection} holds at every point $z$, not only at nodes:
\[
\sqrt{m(t)m_k}\,\cP_N(X(t),x_k)=\frac{\det[\mathbf y(z),\mathbf y(z_k)]}{-2\pi iN(z-z_k)},\qquad z=Z_N\bigl(\tfrac{t-1/2}N\bigr).
\]
Insert~\eqref{eq:column}, where the bracket is $-(-1)^j\mathbf b(\zeta)$ at $t=j+\frac12$ and $(-1)^k\mathbf a(\zeta_k)$ at $z_k$.
Factoring $M(z)$ out of the determinant and using $\det M=2\pi i$ leaves
\[
-(-1)^{j+k}\,\frac{\det[\mathbf b(\zeta),M(z)^{-1}M(z_k)\mathbf a(\zeta_k)]}{N\sqrt{U'(z)U'(z_k)}\,(z-z_k)} .
\]
Since $1/(N(z-z_k))=-\hbar U'(\mathcal A_N)/(\xi(t)-\xi_k)$, this is $(-1)^{j+k}\hbar\,\mathsf D_N(\xi(t),\xi_k)/(\xi(t)-\xi_k)$ with
\[
\mathsf D_N(x,y)=\frac{U'(\mathcal A_N)}{\sqrt{U'(z)U'(w)}}\det\bigl[\mathbf b(\zeta_x),M(z)^{-1}M(w)\mathbf a(\zeta_y)\bigr],
\]
where $z,w$ are the points with Airy coordinates $x,y$, and $\zeta_x=N^{2/3}f_A(z)$.
This function is real for real arguments, since the left side is.
By~\eqref{eq:Mvar} on smaller complex disks and Cauchy estimates in the scaled variables, $\mathsf D_N\to\mathsf D$ in $C^2$.
Collecting the factors, $(r_k^{-1}-1)\hbar=\nu_N\{\xi_k\}$ and the signs give~\eqref{eq:halfsite}.
Finally $\mathsf D(x,x)=\Bi\Ai'-\Bi'\Ai=-1/\pi$ by the Wronskian.
\end{proof}

The half-site sample $\xi^*_j$ is never a node, so no denominator in~\eqref{eq:halfsite} vanishes.
Each half $[j-\frac12,j)$ and $[j,j+\frac12)$ of a centered cell contains at most one zero, because two zeros need a node strictly between them by Lemma~\ref{le:counting}.
So a centered cell contains at most two zeros, and the sign convention gives the following rules.
The cell of $j$ contains two zeros exactly when $\mathsf s(j-\frac12)\ne\mathsf s(j)$ and $\mathsf s(j)\ne\mathsf s(j+\frac12)$.
Its number of zeros is odd exactly when $f^*_{j-1}$ and $f^*_j$ have the same sign in the convention of $\mathsf s$, because $\mathsf s(j+\frac12)\mathsf s(j-\frac12)$ is minus the product of these two signs.

\begin{proof}[Proof of Theorem~\ref{th:centered}]
\emph{Necessity of~(1).}
Suppose the centered marks converge to $\sum_h\delta_{-\alpha'_h}$, and pass to a subsequence along which $\mu_N\to\mu$.
By Lemma~\ref{le:stability}(3), $g_N\to\Ai_\mu$ uniformly on the mesh points of $J$, and $\nu_N\to\nu$ weakly with bounded variation.
For $x$ in a compact set disjoint from $J$ the kernels in~\eqref{eq:halfsite} converge uniformly, so $f^*_j=v(\xi^*_j)+o(1)$ uniformly there, with
\[
v(x)=\Bi(x)-\int_J\frac{\mathsf D(x,y)\,\Ai_\mu(y)}{x-y}\,d\nu(y).
\]
If $v(x_0)\ne0$ at some $x_0\notin J$, the half-site samples near $x_0$ eventually have the sign of $v(x_0)$, every centered cell there contains exactly one zero, and there is no centered mark near $x_0$.
So $v$ vanishes at every zero $b$ of $\Bi$ outside $J$.
There $\mathsf D(b,y)=-\Bi'(b)\Ai(y)$ with $\Bi'(b)\ne0$, so
\[
\int_J\frac{\Ai(y)\Ai_\mu(y)}{b-y}\,d\nu(y)=0
\]
for infinitely many $b\to-\infty$.
As in the proof of the second part of Theorem~\ref{th:cells}, this gives $\Ai\cdot\Ai_\mu\cdot\nu=0$.
So $\Ai_\mu\nu$ is carried by the zeros $a_1,\dots,a_q$ of $\Ai$ in $J$, where $\nu$ has atoms $c_i=\mu\{a_i\}\ge0$.
Evaluating $\Ai_\mu+K_\nu\Ai_\mu=\Ai$ at these points gives $(I+[K(a_i,a_l)]\operatorname{diag}(c))(\Ai_\mu(a_l))_l=0$.
Multiplying by $\operatorname{diag}(\sqrt c)$ turns the matrix into the identity plus a positive semidefinite matrix, so $c_i\Ai_\mu(a_i)=0$ for all $i$.
Hence $\Ai_\mu\nu=0$, so $K_\nu\Ai_\mu=0$, $\Ai_\mu=\Ai$, and $\Ai^2\nu=0$, that is $\Ai\cdot\nu=0$.
Since this holds on every convergent subsequence, (1) follows by compactness.

\emph{Consequences of~(1).}
Assume~(1).
Along every subsequence with $\mu_N\to\mu$ we have $\Ai\cdot\nu=0$, hence $\Ai_\mu=\Ai$, so $g_N\to\Ai$ uniformly on compact mesh sets and $g_N\nu_N\to\Ai\cdot\nu=0$ weakly, with bounded variation.
We claim that for every smooth compactly supported $\chi$,
\begin{equation}\label{eq:halfmeasure}
\hbar\sum_j\chi(\xi^*_j)f^*_j\longrightarrow\int\chi(x)\Bi(x)\,dx .
\end{equation}
The first term of~\eqref{eq:halfsite} gives a Riemann sum.
For the sum over $k$ it suffices to show that $S_N(y)=\hbar\sum_j\chi(\xi^*_j)\mathsf D_N(\xi^*_j,y)/(\xi^*_j-y)$, at $y=\xi_k$, converges uniformly in $k\in E$ to the continuous function $S(y)=\mathrm{PV}\int\chi(x)\mathsf D(x,y)(x-y)^{-1}\,dx$.
Then the pairing of $S_N$ with $g_N\nu_N$ tends to zero.
Use the uniform coordinate $s=-\hbar(t-C_N)$ and write $\xi(t)=\phi_N(s)$, so that $\phi_N(s)=s+O(N^{-2/3})$ in $C^3$ on compact sets by~\eqref{eq:mesh}.
In this coordinate the points $\xi^*_j$ and $\xi_k$ come from the lattices $s^*_j=-\hbar(j+\frac12-C_N)$ and $s_k=-\hbar(k-C_N)$.
Absorb the factor $(s-s_k)/(\phi_N(s)-\phi_N(s_k))$ into the numerator $n_N(s;s_k)=\chi(\phi_N(s))\mathsf D_N(\phi_N(s),\phi_N(s_k))(s-s_k)/(\phi_N(s)-\phi_N(s_k))$, which converges in $C^2$ uniformly in $s_k$.
Fix an even smooth cutoff $\theta$ equal to one near zero and subtract $n_N(s_k;s_k)\theta(s-s_k)$ from the numerator.
The subtracted lattice sum $\hbar\sum_j\theta(s^*_j-s_k)/(s^*_j-s_k)$ vanishes, because the points $s^*_j-s_k=-\hbar(j-k+\frac12)$ come in opposite pairs, and its principal value integral vanishes as well.
The remaining quotients are equicontinuous and converge uniformly on a common compact set, so their Riemann sums converge uniformly.
This proves~\eqref{eq:halfmeasure}.
Testing with nonnegative bumps, on every open interval where $\Bi$ has a strict sign there is, for large $N$, a half-site sample of that sign.

On a compact interval $I$ disjoint from $J$ more is true.
By~\eqref{eq:evaluation}, \eqref{a:eq:exact} and~\eqref{eq:column} at a general real $t$ with $\xi(t)\in I$,
\[
\gamma_N\sqrt{m(t)}\,\tilde p_N(X(t))=\cos(\pi t)\,\alpha_N(\xi(t))-\sin(\pi t)\,\beta_N(\xi(t)),
\]
where $\alpha_N$ and $\beta_N$ collect the two braces of~\eqref{a:eq:exact} and the corresponding parts of the sum.
The kernels of these parts are smooth on $I\times J$, so their pairings with $g_N\nu_N$ tend to zero in $C^1(I)$.
Hence $\alpha_N\to\Ai$ and $\beta_N\to\Bi$ in $C^1(I)$, and the proof of Theorem~\ref{th:moving}(i)--(ii) applies on $I$.
On $I$ each unit cell of every convention contains at most one zero, and the centered marks converge to the zeros of $\Bi$ in $I$.

\emph{Counting.}
Fix cut indices $l<r$ with $\xi_l$ and $\xi_r$ in compact intervals disjoint from $J$ on its two sides, converging to points that are zeros of neither $\Ai$ nor $\Bi$.
Let $n_j$, $n^{\rm al}_j$ and $n^+_j$ be the numbers of zeros of $\tilde p_N$ in $[j-\frac12,j+\frac12)$, in $[j,j+1)$ and in $[j+\frac12,j+1)$, in the site coordinate.
Then $n_j=n^+_{j-1}+n^{\rm al}_j-n^+_j$, and summing,
\begin{equation}\label{eq:centeredcount}
\#\{l\le j\le r:n_j=0\}-\#\{l\le j\le r:n_j=2\}=\sum_{j=l}^r(1-n^{\rm al}_j)+n^+_r-n^+_{l-1}.
\end{equation}
The two boundary terms eventually agree with those of the background, by the phase description on the separated intervals and the choice of the cuts.
The aligned cells contain at most one zero each, and under~(1) Corollary~\ref{co:bounded} shows that the sum eventually equals its background value.
Hence the right side of~\eqref{eq:centeredcount} eventually equals its background value.
The background has no centered cell with two zeros, so this value is the number of zeros of $\Bi$ between the limits of $\xi_r$ and $\xi_l$.

\emph{Necessity of~(2).}
If the centered marks converge to $\sum_h\delta_{-\alpha'_h}$, then~(1) holds, and the number of empty centered cells between the cuts eventually equals the number of zeros of $\Bi$ there.
By~\eqref{eq:centeredcount} there is eventually no centered cell with two zeros between the cuts.
The cuts are arbitrary, so~(2) holds.

\emph{Sufficiency.}
Assume~(1), and~(2) on a fixed compact neighborhood of $J$.
Outside that neighborhood the separated description excludes cells with two zeros, so none occur between the cuts.
Let $b$ be a zero of $\Bi$ between the limits of the cuts and $\eta>0$ small.
Since the zero is simple, \eqref{eq:halfmeasure} gives half-site samples of opposite strict signs in $(b-\eta,b)$ and in $(b,b+\eta)$ for large $N$.
Between them two consecutive half-site samples have opposite signs, so some centered cell with mark within $\eta+\hbar$ of $b$ contains an even number of zeros, that is none.
By~\eqref{eq:centeredcount} the number of empty centered cells between the cuts equals the number of zeros of $\Bi$ there.
So there is exactly one centered mark near each such zero and none elsewhere between the cuts.
Exhausting the line by cuts proves vague convergence.
\end{proof}

\begin{proposition}\label{pr:centeredcounter}
Let $0$ be an interior point of $J$, let $k$ be an index with $\xi_k\to0$, and put $r_k^{-1}=5$ and $r_j=1$ for $j\ne k$.
Then $\mu_N\to\mathbf 1_J\,dx$, the limit of the unchanged data, and condition~(1) of Theorem~\ref{th:centered} holds.
For large $N$ the centered cell of $k$ is empty and the centered cell of $k+1$ contains two zeros.
So the centered marks acquire an additional limiting point at $0$, where $\Bi$ does not vanish.
\end{proposition}

\begin{proof}
Here $\nu_N=4\hbar\,\delta_{\xi_k}\to0$, so $\mu_N\to\mathbf 1_J\,dx$, $\Ai_\mu=\Ai$, and $g_N(j)\to\Ai(0)>0$ for every fixed offset $j-k$ by Lemma~\ref{le:stability}.
For fixed $m$ we have $\xi^*_{k+m}-\xi_k=-\hbar(m+\frac12)(1+o(1))$ and $\mathsf D_N\to-1/\pi$ near the origin, so~\eqref{eq:halfsite} gives
\[
f^*_{k+m}\to\Bi(0)-\frac{4\Ai(0)}{\pi(m+\frac12)}=\Ai(0)\Bigl(\sqrt3-\frac8{\pi(2m+1)}\Bigr),
\]
using $\Bi(0)=\sqrt3\Ai(0)$.
The value is positive for $m=-1$ and for $m=1$, since $\pi>3$, and negative for $m=0$, since $8/\pi>2>\sqrt3$.
Let $\varsigma$ be the sign of $\gamma_N$.
By Lemma~\ref{le:change}(1) the node values have $\mathsf s(j)=(-1)^j\varsigma$ for $j=k,k+1$, and by definition $\mathsf s(j+\frac12)=-(-1)^j\varsigma\operatorname{sign}f^*_j$.
So $\mathsf s(k-\frac12)=\mathsf s(k)=\mathsf s(k+\frac12)=(-1)^k\varsigma$, and the centered cell of $k$ is empty.
For the cell of $k+1$ the three signs are $(-1)^k\varsigma$, $-(-1)^k\varsigma$ and $(-1)^k\varsigma$, so it contains two zeros.
\end{proof}

A single site whose weight is divided by five is invisible to the inverse mass measure and to the cells $[j,j+1)$, yet it moves a centered vacancy to a point where the background has none.

The bounded class covers changes whose inverse mass measures have weak limits.
For arbitrary positive changes the weak limits may not exist, and we use a finite criterion instead.
It rests on an inertia count for finite rank changes of the measure, which we also use for moving nodes in Subsection~\ref{su:nodes}.
Let $\mathbf q(z)\in\R^N$ be the column of values at $z$ of an orthonormal basis of the polynomials of degree less than $N$ in $z$ for the background masses, let $a_i=\sqrt{m_i}\,\mathbf q(z_i)$, and put $\mathcal Z=\sum_im_iz_i\mathbf q(z_i)\mathbf q(z_i)^t$.
So $a_i$ is the $i$-th row of the isometry $V$ of Lemma~\ref{le:change}, and $\mathcal Z$ is the compression of multiplication by $z$.
For a symmetric matrix write $\operatorname{ind}_-$ for its number of negative eigenvalues.

\begin{lemma}\label{le:inertia}
Let positive masses $\hat m_i$ at strictly increasing nodes $\hat z_i$ agree with the background outside a finite set of indices, and let $\hat q_N$ be their monic orthogonal polynomial of degree $N$ in $z$.
Suppose that for real $t$
\[
\sum_i\hat m_i(\hat z_i-t)\,\mathbf q(\hat z_i)\mathbf q(\hat z_i)^t=\mathcal Z-tI+\mathcal U\mathcal S_t\,\mathcal U^t
\]
with a real matrix $\mathcal U$ and an invertible diagonal matrix $\mathcal S_t$.
If $\mathcal Z-tI$ is invertible, the number of zeros of $\hat q_N$ below $t$ is
\[
\operatorname{ind}_-(\mathcal Z-tI)+\operatorname{ind}_-\bigl(-\mathcal S_t^{-1}-\mathcal U^t(\mathcal Z-tI)^{-1}\mathcal U\bigr)-\operatorname{ind}_-\bigl(-\mathcal S_t^{-1}\bigr).
\]
\end{lemma}

\begin{proof}
By Proposition~\ref{s:pr:positive}(2) in the coordinate $z$, the zeros of $\hat q_N$ are the eigenvalues of the compression of multiplication by $z$ to the polynomials of degree less than $N$ in $\ell^2(\hat m)$.
In the basis $\mathbf q$ this compression has the Gram matrix $\mathcal G=\sum_i\hat m_i\mathbf q(\hat z_i)\mathbf q(\hat z_i)^t$, which is positive definite because no nonzero polynomial vanishes at the infinitely many unchanged nodes.
The form of $z-t$ is the left side of the hypothesis.
By Sylvester's law of inertia, conjugation by $\mathcal G^{-1/2}$ shows that its negative index is the number of eigenvalues below $t$.
The symmetric block matrix with diagonal blocks $\mathcal Z-tI$ and $-\mathcal S_t^{-1}$ and off-diagonal blocks $\mathcal U$ and $\mathcal U^t$ has, by Haynsworth's inertia additivity~\cite{Haynsworth}, negative index $\operatorname{ind}_-(-\mathcal S_t^{-1})+\operatorname{ind}_-(\mathcal Z-tI+\mathcal U\mathcal S_t\mathcal U^t)$ when the second block is eliminated, and $\operatorname{ind}_-(\mathcal Z-tI)+\operatorname{ind}_-(-\mathcal S_t^{-1}-\mathcal U^t(\mathcal Z-tI)^{-1}\mathcal U)$ when the first is.
\end{proof}

For a change of the weights, $\hat z_i=z_i$ and $\hat m_i=r_im_i$, take for $\mathcal U$ the columns $a_i$ with $r_i\ne1$ and $\mathcal S_t=\operatorname{diag}((r_i-1)(z_i-t))$.
Fix $c\in\R$ and the cells $[j+c,j+1+c)$ of the background site coordinate.
Let $\mathsf z_j$ be the point $Z_N((j+c-\frac12)/N)$, the opening end of the cell of $j$ in the coordinate $z$.
Define $S_j$ as the left limit at $\mathsf z_j$ of the difference of the last two indices in Lemma~\ref{le:inertia}, and put
\[
M^0_j=j-\operatorname{ind}_-(\mathcal Z-(\mathsf z_j-0)I),\qquad D_j=M^0_j-S_j .
\]
The left limits exist because the indices are piecewise constant with finitely many jumps near $\mathsf z_j$.

\begin{proposition}\label{pr:anypositive}
Let $r_j>0$ be arbitrary on $E$, with $r_j=1$ off $E$.
Take a countable dense set of cut points on the $\xi$-line, none of them a zero of $\Ai\cos(\pi c)-\Bi\sin(\pi c)$, and for two cuts let $l<r$ be the indices of the first sites with $\xi_j$ at most the larger and the smaller cut.
The marks of the empty cells $[j+c,j+1+c)$ converge vaguely to the zeros of $\Ai\cos(\pi c)-\Bi\sin(\pi c)$ if and only if, for each pair of cuts, eventually
\begin{equation}\label{eq:anypositive}
\frac12\Bigl(D_r-D_l+\sum_{j=l}^{r-1}|D_{j+1}-D_j|\Bigr)=M^0_r-M^0_l .
\end{equation}
\end{proposition}

\begin{proof}
By Lemma~\ref{le:inertia} the number of zeros of $\tilde p_N$, in the coordinate $z$, below $\mathsf z_j$ is $\operatorname{ind}_-(\mathcal Z-(\mathsf z_j-0)I)+S_j$, so $D_j$ is $j$ minus this number.
Hence $D_{j+1}-D_j$ is one minus the number of zeros in the cell of $j$.
The cell contains at most two zeros, since two zeros need a node strictly between them, so the positive part of $D_{j+1}-D_j$ is one for an empty cell and zero otherwise.
The left side of~\eqref{eq:anypositive} is the sum of these positive parts, the number of empty cells with index in $[l,r)$.
For the background, Theorem~\ref{th:moving}(i) shows that each cell on a fixed window contains at most one zero, so $M^0_r-M^0_l$ is the number of empty background cells there.
By Theorem~\ref{th:moving}(ii) the background marks converge to the zeros of $\Ai\cos(\pi c)-\Bi\sin(\pi c)$, the points where the limiting phase equals $c$ modulo one.
Integer counts on intervals whose ends are not limit points converge exactly when they are eventually equal, and counts on a dense family of such intervals determine vague convergence.
\end{proof}

In the bounded class Theorem~\ref{th:centered} replaces the variation test~\eqref{eq:anypositive} for $c=-\frac12$ by a weak limit condition and a local prohibition.

\subsection{Moving the nodes}\label{su:nodes}

Theorems~\ref{th:cells} and~\ref{th:holes} change the weights at fixed nodes.
We now move the nodes in the window and keep the weights.
For $i\in E$ replace $z_i$ by $\hat z_i$, so that the whole sequence of nodes stays strictly increasing, keep $w_i$, and use the mass $\hat m_i=w_i\hat x_i^n$ at the corresponding physical node $\hat x_i$.
Outside $E$ nothing changes, and the edge, the scale $\hbar$ and the Airy map of the background stay frozen.
No bound on the sizes or the separations of the motions is assumed.
Let $\hat q_N$ be the new monic orthogonal polynomial in $z$.
A cell is now an interval $[\hat z_j,\hat z_{j+1})$ between consecutive nodes, and it is empty if it contains no zero of $\hat q_N$.
The holes are those of the ensemble with the new nodes and masses.
We use one of two conventions for the marks throughout: the \emph{physical marks} $\hat\xi_j=-\lambda_zN^{2/3}(\hat z_j-\mathcal A_N)$, or the \emph{label marks} $\xi_j$.
They differ by at most the largest Airy displacement of a node.
A motion is \emph{invisible to the cells} if the marks of the empty cells converge vaguely to $\sum_h\delta_{-\alpha_h}$, and \emph{invisible to the holes} if the hole marks converge in law to the Airy process.

Let $\mathbf q$, $a_i$ and $\mathcal Z$ be as before Lemma~\ref{le:inertia}, and put $\hat a_i=\sqrt{\hat m_i}\,\mathbf q(\hat z_i)$, so that $\hat a_i=a_i$ for every unchanged index.
Let $\mathcal U$ be the matrix whose columns are $a_i$ and $\hat a_i$ for the moved indices $i$, and let $\mathcal S$ and $\mathcal S_t$ be the diagonal matrices with the corresponding entries $-1,+1$ and $-(z_i-t),\hat z_i-t$.
The new Gram matrix of the basis $\mathbf q$ is $I+\mathcal U\mathcal S\mathcal U^t$, and the form of $z-t$ is $\mathcal Z-tI+\mathcal U\mathcal S_t\mathcal U^t$.
So Lemma~\ref{le:inertia} applies.
Let $\hat n(t)$ be the expression of that lemma, extended to all $t$ by left limits, and $n^0(t)=\operatorname{ind}_-(\mathcal Z-(t-0)I)$.

For a real cut $s$ let $k=k_N(s)$ be the first index whose mark is at most $s$, and $k^0=k^0_N(s)$ the first index with $\xi_{k^0}\le s$.
Put
\begin{equation}\label{eq:nodecells}
\mathsf n_N(s)=k-k^0-\bigl(\hat n(\hat z_k)-n^0(z_{k^0})\bigr).
\end{equation}
For the holes let $\hat H$ be the complementary projection of the new data in the counting space,
\[
\hat H_{ij}=\delta_{ij}-\hat a_i^t\hat a_j+\hat a_i^t\,\mathcal U(\mathcal S^{-1}+\mathcal U^t\mathcal U)^{-1}\mathcal U^t\hat a_j ,
\]
by the inversion formula for $I+\mathcal U\mathcal S\mathcal U^t$.
The inverse exists, since $\det(I+\mathcal U\mathcal S\mathcal U^t)=\det\mathcal S\det(\mathcal S^{-1}+\mathcal U^t\mathcal U)$ and the left side is positive.
Put $\mathsf p_i=\hat H_{ii}$, which is positive because no polynomial of degree less than $N$ is supported at one node, and $\mathsf r_{ij}=\hat H_{ij}/\sqrt{\mathsf p_i\mathsf p_j}$.
For the Airy kernel put $\mathsf p(x)=K(x,x)$ and $\mathsf r(x,y)=K(x,y)/\sqrt{\mathsf p(x)\mathsf p(y)}$.
For a closed bounded interval $I$ of positive length let $\mathsf P_N=\sum\mathsf p_i\delta_{\eta_i}$ over the indices whose marks $\eta_i$ (either $\hat\xi_i$ or $\xi_i$, using the selected convention throughout) lie in $I$, and $\mathsf P=\mathsf p(x)\,dx$ on $I$.

\begin{theorem}\label{th:nodes}
\begin{enumerate}
\item The motion is invisible to the cells if and only if, for a countable dense set of cuts avoiding the zeros of $\Ai$ and some fixed cut $s_0$ in it, $\mathsf n_N(s)=\mathsf n_N(s_0)$ for all large $N$, for each cut $s$.
\item The motion is invisible to the holes if and only if, for every such interval $I$, $\mathsf P_N\to\mathsf P$ weakly and
\begin{equation}\label{eq:nodeholes}
\min_{\varsigma_i=\pm1}\ \sum_{i,j}\mathsf p_i\mathsf p_j\bigl|\varsigma_i\varsigma_j\mathsf r_{ij}-\mathsf r(\eta_i,\eta_j)\bigr|^2\longrightarrow0,
\end{equation}
the sum over the indices with marks in $I$.
In the presence of $\mathsf P_N\to\mathsf P$, condition~\eqref{eq:nodeholes} is equivalent to the weak convergence of the two sign-free measures
\begin{equation}\label{eq:nodeholes2}
\mathsf r_{ij}^2\,d\mathsf P_N^{\otimes2}\to\mathsf r(x,y)^2\,d\mathsf P^{\otimes2},\qquad \mathsf r_{ij}\mathsf r_{jk}\mathsf r_{ki}\,d\mathsf P_N^{\otimes3}\to\mathsf r(x,y)\mathsf r(y,z)\mathsf r(z,x)\,d\mathsf P^{\otimes3}.
\end{equation}
\end{enumerate}
\end{theorem}

The tests use the old orthonormal basis, the new nodes and matrices of order at most twice the number of moved nodes.
Test~(1) asks for the constancy of an integer function, without evaluating $\hat q_N$ or locating a zero.
Test~(2) involves correlations of order at most three, however many nodes move.
For the restricted question, the same hole criterion applies with sums over the indices in $E$ and target measure $K(x,x)\,dx|_J$.
In the physical convention use all marks of those indices, including any that approach an endpoint of $J$ from outside.

\begin{proof}
(1) By Lemma~\ref{le:inertia}, $\hat n(\hat z_k)$ is the number of zeros of $\hat q_N$ below $\hat z_k$.
All zeros lie above $\hat z_1$ by Proposition~\ref{s:pr:positive}(2), and each cell contains at most one zero, by the argument of Lemma~\ref{le:counting}.
So the cells of index less than $k$ contain $\hat n(\hat z_k)$ zeros, and $k-1-\hat n(\hat z_k)$ of them are empty.
The same holds for the background, so $\mathsf n_N(s)$ is the number of empty cells of index less than $k_N(s)$ minus the corresponding background number.
For cuts $s<s'$ the difference $\mathsf n_N(s)-\mathsf n_N(s')$ is therefore the number of marks in $(s,s']$ minus the number of background marks there.
The background marks converge to the zeros of $\Ai$, by Theorem~\ref{th:cells} with $\mu=\mathbf 1_J\,dx$.
Integer counts on intervals with ends off the limit set converge exactly when they are eventually equal, and a dense family of such intervals determines vague convergence.

(2) The new ensemble has, by the proof of Lemma~\ref{le:change}(2) applied to the new data, the hole generating function $\det(I+\hat H\operatorname{diag}(v))$ for finitely supported $v>-1$.
The matrix $\hat H$ is the orthogonal projection onto the complement of the range of the new isometry, so $\mathsf r_{ij}$ is the scalar product of the unit vectors $\hat He_i/\sqrt{\mathsf p_i}$ and $\hat He_j/\sqrt{\mathsf p_j}$.
Likewise $\mathsf r(x,y)$ is the scalar product of the unit vectors $\varphi_x/\|\varphi_x\|$ and $\varphi_y/\|\varphi_y\|$ of Subsection~\ref{su:stability}.

\emph{Necessity.}
Suppose the holes converge to the Airy process and fix $I$.
The counts $\#I$ of holes with marks in $I$ are tight.
Their variance $\sum\mathsf p_i-\sum\hat H_{ij}^2$ is at most their mean $\mathsf P_N(I)$, so by Chebyshev's inequality the means are bounded.
For $\theta>0$ the generating function gives $\mathbb Ee^{\theta\#I}=\det(I+(e^\theta-1)\hat H_I)\le\exp((e^\theta-1)\mathsf P_N(I))$, since $0\le\hat H_I\le I$.
These exponential moments make the factorial moment measures of orders one to three uniformly integrable, and the Airy limit has no point at the ends of $I$, so they converge weakly to $\det[K(x_p,x_q)]\,dx^{\otimes k}$.
The factorial moment measure of order $k$ is the sum over all index tuples of $\det[\hat H_{i_pi_q}]_{p,q\le k}$ times the point mass at the marks, since the terms with a repeated index vanish.
Expanding the determinants of orders one, two and three in the variables $\mathsf p$ and $\mathsf r$ gives $\mathsf P_N\to\mathsf P$ and~\eqref{eq:nodeholes2}.

\emph{From~\eqref{eq:nodeholes2} to~\eqref{eq:nodeholes}.}
Assume $\mathsf P_N\to\mathsf P$ and~\eqref{eq:nodeholes2}, and write $v_i$ for the unit vector of index $i$.
We first show
\begin{equation}\label{eq:absrr}
\sum_{i,j}\mathsf p_i\mathsf p_j\bigl(|\mathsf r_{ij}|-|\mathsf r(\eta_i,\eta_j)|\bigr)^2\to0 .
\end{equation}
Partition $I$ into finitely many intervals of length at most $\delta$, each of positive $\mathsf P$-measure, and put $\omega(\delta)=\sup_{|x-y|\le\delta}(1-\mathsf r(x,y)^2)$, which tends to zero with $\delta$.
In a bin $I_\alpha$ the $\mathsf p$-weighted mean of $1-\mathsf r_{ij}^2$ over pairs tends to the corresponding mean of $1-\mathsf r^2$, which is at most $\omega(\delta)$.
So some index $a$ of the bin has $\mathsf p$-weighted mean of $1-\mathsf r_{ia}^2$ over $i$ in the bin at most $\omega(\delta)+o(1)$.
With the sign $\varsigma_i$ of $\mathsf r_{ia}$ we have $\|\varsigma_iv_i-v_a\|^2=2(1-|\mathsf r_{ia}|)\le2(1-\mathsf r_{ia}^2)$.
For bins $I_\alpha,I_\beta$ with chosen indices $a,b$, the triangle inequality for scalar products bounds $\bigl||\mathsf r_{ij}|-|\mathsf r_{ab}|\bigr|$ by $\|\varsigma_iv_i-v_a\|+\|\varsigma_jv_j-v_b\|$.
So in weighted root mean square over the bin pair, $|\mathsf r_{ij}|$ is within $2\sqrt{2\omega(\delta)}+o(1)$ of the constant $|\mathsf r_{ab}|$.
By~\eqref{eq:nodeholes2} the weighted root mean square of $|\mathsf r_{ij}|$ over the bin pair converges to that of $|\mathsf r|$, which differs from each value of $|\mathsf r|$ on the bin pair by at most its oscillation there.
Hence $|\mathsf r_{ab}|$ is within $O(\sqrt{\omega(\delta)})+\mathrm{osc}+o(1)$ of every $|\mathsf r(\eta_i,\eta_j)|$ on the bin pair.
Summing over bin pairs with their bounded masses, letting $N\to\infty$ and then $\delta\to0$, proves~\eqref{eq:absrr}.

Write $\varsigma_{ij}=\operatorname{sign}(\mathsf r_{ij}\mathsf r(\eta_i,\eta_j))$, with sign $+1$ at zero, and $T(x,y,z)=\mathsf r(x,y)\mathsf r(y,z)\mathsf r(z,x)$.
By~\eqref{eq:absrr} and $|\mathsf r_{ij}|\le1$, the absolute triangle products $|\mathsf r_{ij}\mathsf r_{jk}\mathsf r_{ki}|$ differ from $|T(\eta_i,\eta_j,\eta_k)|$ in $L^1(\mathsf P_N^{\otimes3})$ by $o(1)$.
Testing the second measure of~\eqref{eq:nodeholes2} against the continuous function $T$ gives $\int\mathsf r_{ij}\mathsf r_{jk}\mathsf r_{ki}T\,d\mathsf P_N^{\otimes3}\to\int T^2\,d\mathsf P^{\otimes3}$, while $\int|\mathsf r_{ij}\mathsf r_{jk}\mathsf r_{ki}||T|\,d\mathsf P_N^{\otimes3}$ has the same limit.
Where $T\ne0$ the product $\mathsf r_{ij}\mathsf r_{jk}\mathsf r_{ki}T$ equals $\varsigma_{ij}\varsigma_{jk}\varsigma_{ki}|\mathsf r_{ij}\mathsf r_{jk}\mathsf r_{ki}||T|$.
Hence $\int(1-\varsigma_{ij}\varsigma_{jk}\varsigma_{ki})T^2\,d\mathsf P_N^{\otimes3}\to0$.
The zero set of $T$ is $\mathsf P^{\otimes3}$-null, because the analytic kernel $K$ is positive on the diagonal and so has isolated zeros in each variable.
For $\epsilon>0$ the closed set $\{T^2\le\epsilon\}$ has $\mathsf P^{\otimes3}$-measure tending to zero with $\epsilon$, and weak convergence bounds the $\limsup$ of its $\mathsf P_N^{\otimes3}$-measure by that measure.
So $\int(1-\varsigma_{ij}\varsigma_{jk}\varsigma_{ki})\,d\mathsf P_N^{\otimes3}\to0$.
Averaging over $k$, some index $k$ has $\sum_{i,j}\mathsf p_i\mathsf p_j(1-\varsigma_{ij}\varsigma_{jk}\varsigma_{ki})=o(1)$.
With $\varsigma_i=\varsigma_{ik}$ the pairs with $\varsigma_i\varsigma_j\ne\varsigma_{ij}$ have total weight $o(1)$.
On the other pairs $|\varsigma_i\varsigma_j\mathsf r_{ij}-\mathsf r(\eta_i,\eta_j)|=\bigl||\mathsf r_{ij}|-|\mathsf r(\eta_i,\eta_j)|\bigr|$, so~\eqref{eq:absrr} gives~\eqref{eq:nodeholes}.

\emph{Sufficiency.}
Assume $\mathsf P_N\to\mathsf P$ and~\eqref{eq:nodeholes}, and let $\psi\ge0$ be continuous with support in the interior of $I$.
With $v=e^{-\psi}-1$ the Laplace functional of the holes is
\[
\sum_{k\ge0}\frac1{k!}\int\det\bigl[\varsigma_{i_p}\varsigma_{i_q}\mathsf r_{i_pi_q}\bigr]_{p,q\le k}\prod_{p=1}^kv(\eta_{i_p})\,d\mathsf P_N^{\otimes k},
\]
since the signs cancel from principal minors.
Expand both this determinant and $\det[\mathsf r(\eta_{i_p},\eta_{i_q})]$ by permutations and telescope the products, using that all entries are at most one in modulus and that the diagonal entries are one.
By Cauchy--Schwarz, \eqref{eq:nodeholes} and the bounded mass of $\mathsf P_N$, the integrated difference of the two determinants tends to zero for each $k$.
Both determinants are Gram determinants of unit vectors, hence at most one in modulus, so the series are dominated by the exponential series in $\|v\|_\infty\mathsf P_N(I)$.
By $\mathsf P_N\to\mathsf P$ and continuity of $\mathsf r$, the Laplace functional converges to $\det(I+Kv)_{L^2(I)}$, the Laplace functional of the Airy process.
The means $\mathsf P_N(I)$ are bounded, which gives tightness, so the holes converge in law on each $I$, hence on the line.
Since necessity gives~\eqref{eq:nodeholes2}, the two forms of the test are equivalent.
\end{proof}

The criteria become explicit for one moving node.
Move only the node $k$, with $\xi_k\to y$ in the interior of $J$, to the point of background site coordinate $k+\delta_N$, where $-1<\delta_N<1$, and keep the weight $w_k$.
Put
\[
\mathsf k_N=\frac{1-|\delta_N|}{\sqrt\hbar}.
\]

\begin{proposition}\label{pr:onenode}
The motion is invisible to the holes if and only if $\mathsf k_N\to\infty$.
It is invisible to the cells if and only if $\mathsf k_N\to\infty$ or $\Ai(y)=0$.
\end{proposition}

So the distance from the moved node to its neighbor matters on the scale $\sqrt\hbar$ of the site spacing.
If $k$ is nearest the first zero of $\Ai$ and $\delta_N=1-\sqrt\hbar$, the motion is invisible to the cells and visible to the holes.
At $y=0$ the same motion is visible to both, and a fixed motion by half a site is invisible to both.

\begin{proof}
Write $t=k+\delta_N$, let $b=\sqrt{m(t)}\,\mathbf q(Z_N(\frac{t-1/2}N))$ be the evaluation column with the background mass at the new point, and $\varpi=w_k/w(t)$, so that $\hat a_k=\sqrt\varpi\,b$.
Multiply $a_k$ and $b$ by $(-1)^k$ and each unchanged column $a_i$ by $(-1)^i$, which does not affect the projections, and write $a=a_k$.
Take $\mathcal U=[a,b]$ and $\mathcal S=\operatorname{diag}(-1,\varpi)$, and put
\[
\mathsf h=1-a^ta,\qquad\mathsf s=a^tb,\qquad\mathsf d=\varpi^{-1}+b^tb,\qquad
(\mathcal S^{-1}+\mathcal U^t\mathcal U)^{-1}=\frac1{\mathsf h\mathsf d+\mathsf s^2}\begin{pmatrix}-\mathsf d&\mathsf s\\\mathsf s&\mathsf h\end{pmatrix}.
\]
By Definition~\ref{de:H} and Cauchy estimates, $\varpi\to e^{\beta\delta}$ along $\delta_N\to\delta$.
By Proposition~\ref{pr:projection}, $\mathsf h=H_{kk}=\hbar(K(y,y)+o(1))$.

\emph{Products of columns.}
The Christoffel--Darboux form of Lemma~\ref{le:halfsite} with~\eqref{eq:column} at the points $t$ and $k$ gives $b^tb=1+O(\hbar)$ and
\[
\mathsf s=\frac{\sin(\pi\delta_N)}{\pi\delta_N}+O(\hbar).
\]
Indeed, freezing the Airy argument and the matrix $M$ at $z_k$, the constant Wronskian gives the determinant $\sin(\pi\delta_N)/\pi$, and $N(z(t)-z_k)\sqrt{U'(z(t))U'(z_k)}=\delta_N(1+O(N^{-1}))$.
The Airy argument moves by $O(\hbar|\delta_N|)$ and $M^{-1}(z_k)M(z(t))-I=O(N^{-2/3}|\delta_N|)$ by~\eqref{eq:Mvar}, and the division by a quantity comparable to $|\delta_N|$ leaves $O(\hbar)$.
At $\delta_N=0$ the same holds by continuity.
For an unchanged index $i$ with $\xi_i$ in a fixed compact set, the same freezing gives $|a_i^tb|\le C(\hbar+\min(1,|i-k|^{-1}))$, and $a_i^tb=O(\hbar)$ when $\xi_i$ stays at positive distance from $y$.
Proposition~\ref{pr:projection} gives $a_i^ta=-\hbar(K(\xi_i,y)+o(1))$.

\emph{Holes.}
By the inversion formula, first removing $a$ and then adding $\varpi bb^t$, the probability that $k$ is a hole is
\[
\frac{1}{1+\varpi(b^tb+\mathsf s^2/\mathsf h)}=\frac{\varpi^{-1}\mathsf h}{\mathsf h\mathsf d+\mathsf s^2} .
\]
If $\mathsf k_N$ is bounded along a subsequence, then $\mathsf s^2=O(\hbar)$, since $\sin(\pi\delta)/(\pi\delta)=(1-|\delta|)(1+o(1))$ as $|\delta|\to1$, and this probability is bounded below.
The mark of $k$ tends to $y$, so the holes put mass bounded below into every fixed closed neighborhood of $y$, which is impossible for the diffuse Airy limit as the neighborhood shrinks.
If $\mathsf k_N\to\infty$, then $\mathsf s^2/\hbar\to\infty$ and the probability tends to zero.
On a compact window $W$ of unchanged indices the new complementary projection differs from the old one by $[c_1,c_2](\mathcal S^{-1}+\mathcal U^t\mathcal U)^{-1}[c_1,c_2]^t$ with $c_1=(a_i^ta)_{i\in W}$ and $c_2=(a_i^tb)_{i\in W}$.
Here $\|c_1\|=O(\sqrt\hbar)$ and $\|c_2\|=O(1)$, so the trace norm of the difference is
\[
O\Bigl(\frac{\hbar+|\mathsf s|\sqrt\hbar}{\hbar+\mathsf s^2}\Bigr)=o(1).
\]
For $0\le A,B\le I$ we have $|\det(I-A)-\det(I-B)|\le\|A-B\|_1$, by ordering the eigenvalues.
Applied to the compressions sandwiched by $\operatorname{diag}(\sqrt{1-e^{-\psi}})$, this shows that the Laplace functionals of the holes on $W$ converge to those of the background, hence to those of the Airy process.
Together with the vanishing hole probability at $k$ this proves the first assertion.

\emph{Cells.}
Let $f_a=f_k$ and $f_b=(-1)^k\gamma_N\sqrt{m(t)}\,p_N(X(t))$ be the background samples, so $f_a\to\Ai(y)$ and $f_b=O(1)$.
Solving the new orthogonality for the correction of degree less than $N$, exactly as for~\eqref{eq:evaluation}, the new gauged sample at an unchanged index is
\[
f_i-(a_i^ta,\,a_i^tb)(\mathcal S^{-1}+\mathcal U^t\mathcal U)^{-1}(f_a,f_b)^t .
\]
Along $\mathsf k_N\to\mathsf k\in[0,\infty]$ and $\delta_N\to\delta$, on compact sets at positive distance from $y$ it converges uniformly to
\begin{equation}\label{eq:onenodelimit}
\Ai(x)-\frac{\mathsf d_\infty\Ai(y)K(x,y)}{\mathsf d_\infty K(y,y)+\mathsf k^2},\qquad\mathsf d_\infty=1+e^{-\beta\delta},
\end{equation}
with the correction read as zero for $\mathsf k=\infty$.
Indeed $\mathsf s^2/\hbar\to\mathsf k^2$, and the terms containing $a_i^tb$ are $O(\hbar|\mathsf s|/(\hbar+\mathsf s^2))+O(\hbar^2/(\hbar+\mathsf s^2))=O(\sqrt\hbar)$.
If $\Ai(y)\ne0$ and $\mathsf k<\infty$, the limit~\eqref{eq:onenodelimit} equals $-\mathsf d_\infty\Ai(y)K(x_0,y)/(\mathsf d_\infty K(y,y)+\mathsf k^2)\ne0$ at every zero $x_0\ne y$ of $\Ai$, by~\eqref{eq:airyCD}.
Near such $x_0$ the gauged samples have no sign reversal, so there is no empty cell, and the motion is visible.
If $\Ai(y)=0$ or $\mathsf k_N\to\infty$, move the node continuously from $k$ to $k+\delta_N$.
Every intermediate position is at least as far from the neighbors as the final one, so the limit~\eqref{eq:onenodelimit} is $\Ai$ along every sequence of intermediate positions.
At cut nodes tending to fixed points away from $y$ and from the zeros of $\Ai$, the samples therefore stay away from zero during the whole motion.
The zeros depend continuously on the motion, since the Gram matrix does, so the number of zeros between two cut nodes is constant, and so is the number of nodes.
Since each cell contains at most one zero, the number of empty cells between the cuts keeps its background value.
These cuts are dense, which proves invisibility.
\end{proof}

Small motions of every site are invisible, with no rate relative to $\hbar$.

\begin{corollary}\label{co:smallmotion}
Let every $j\in E$ move to the point of background site coordinate $j+\delta_j$, with $\epsilon_N=\max_E|\delta_j|\to0$.
Then the motion is invisible to the cells and to the holes, for both conventions of marks.
\end{corollary}

\begin{proof}
Interpolate the motion by $s\in[0,1]$, moving $j$ to $j+s\delta_j$.
Let $V_s$ be the matrix whose rows are the new columns $\hat a_j(s)^t$, without parity factors, so that $V_0=V$.

\emph{The rows.}
Let $b(t)=\sqrt{m(t)}\,\mathbf q(Z_N(\frac{t-1/2}N))$.
By~\eqref{eq:column}, freezing as in the proof of Proposition~\ref{pr:onenode}, uniformly on the window and on fixed small complex disks about real points,
\begin{equation}\label{eq:sinckernel}
b(t)^tb(t')=\frac{\sin\pi(t-t')}{\pi(t-t')}+O(\hbar).
\end{equation}
The error has a factor $t-t'$ before division, so it holds on the diagonal as well, and Cauchy estimates allow one derivative in each variable with the same error.
The matrix of the errors on $E$ has norm $O(\hbar\#E)=O(1)$.
The leading kernel is the Gram matrix of the functions $e^{i\theta(j+s\delta_j)}$ in $L^2([-\pi,\pi],d\theta/2\pi)$.
Expanding $e^{i\theta s\delta_j}$ in powers and applying Parseval to each power bounds the synthesis operator by $\sum_k(\pi\epsilon_N)^k/k!$, and by $\pi$ times this for the derivatives.
The actual rows carry the factor $\sqrt{w_j/w(j+s\delta_j)}=1+O(\epsilon_N)$, whose $s$-derivative is $O(\epsilon_N)$ by Definition~\ref{de:H}.
So $\|\partial_sV_s\|\le C\epsilon_N$ in operator norm.

\emph{Holes.}
Put $\Delta_s=V_s-V$, supported in the rows of $E$, with $\|\Delta_s\|=O(\epsilon_N)$, and $H_0=I-VV^t$.
The range of $V_s$ is $T_s$ applied to the range of $V$, with $T_s=I+\Delta_sV^t$, and its orthogonal complement is $T_s^{-t}$ applied to the range of $H_0$.
Since $\|\mathbf 1_EH_0\|_{\mathrm{HS}}^2=\sum_{j\in E}H_{jj}=O(1)$,
\[
\|(T_s^{-t}-I)H_0\|_{\mathrm{HS}}=\|T_s^{-t}V\Delta_s^t\mathbf 1_EH_0\|_{\mathrm{HS}}=O(\epsilon_N).
\]
Let $H_s$ be the projection onto the complement.
Then $\|(I-H_s)H_0\|_{\mathrm{HS}}$ is at most the displayed norm, and $\|H_s(I-H_0)\|_{\mathrm{HS}}=\|(I-H_s)H_0\|_{\mathrm{HS}}$ because $I-H_s$ and $I-H_0$ have the same finite rank $N$.
So $\|H_s-H_0\|_{\mathrm{HS}}=O(\epsilon_N)$.
On a compact window $I$ the factorization $\mathbf 1_IH_s\mathbf 1_I=(\mathbf 1_IH_s)(\mathbf 1_IH_s)^t$ gives trace-norm convergence of the compressions, and the determinant bound in the proof of Proposition~\ref{pr:onenode} gives the hole assertion.
The physical marks differ from the label marks by $O(\hbar\epsilon_N)$, which affects no limit.

\emph{Cells.}
Let $f_s$ be the vector of values of the old monic $p_N$ at the moved nodes, multiplied by $\gamma_N$ and by the new square roots of the masses, without parity factors.
Theorem~\ref{th:envelope} with its first-row factor gives $\|\mathbf 1_Ef_s\|_2=O(\hbar^{-1/2})$ and $\|\partial_sf_s\|_2=O(\epsilon_N\hbar^{-1/2})$, since in the site variable the amplitude and its derivative are bounded and only the entries in $E$ change.
The corresponding vector of the new monic is
\[
\hat f_s=f_s-V_s(V_s^tV_s)^{-1}V_s^tf_s ,
\]
where $(V_s^tV_s)^{-1}$ is bounded with derivative $O(\epsilon_N)$.
Since $V^tf_0=0$ and $\partial_sV_s$ is supported in the rows of $E$, both $V_s^tf_s$ and its derivative have norm $O(\epsilon_N\hbar^{-1/2})$, and so does $\partial_s\hat f_s$.
Hence
\[
\sum_i\sup_{0\le s\le1}|\hat f_s(i)-\hat f_0(i)|^2\le\int_0^1\|\partial_s\hat f_s\|^2\,ds=O(\epsilon_N^2/\hbar).
\]
In a fixed interval of positive length away from the zeros of $\Ai$ the background values $|\hat f_0(i)|$ are bounded below at a number of indices comparable to $1/\hbar$, by Proposition~\ref{pr:projection}.
So at least one of these indices keeps a strict sign during the whole motion.
Taking such indices as cuts in small neighborhoods of any finite set of points away from the zeros of $\Ai$, no zero crosses a cut, the numbers of nodes between cuts are fixed, and Lemma~\ref{le:counting} keeps the numbers of empty cells.
Squeezing with cuts on both sides of each point proves invisibility.
\end{proof}
\section{Examples}\label{se:examples}

This section makes Theorems~\ref{th:cells} and~\ref{th:holes} concrete.
A single deep defect already separates the two observables.
A taper of the same defect realizes the separation on one fixed sequence of weights whose adjacent ratios converge.
In the open band, by contrast, the empty cells form a deterministic rotation sequence, while the holes have sine-kernel statistics.
The last subsection determines how the phase of that rotation is distributed as the degree varies.

\subsection{Oscillating and vanishing changes}\label{su:controls}

Let $r_j^{-1}=1+\epsilon(-1)^j$ on $E$ with $|\epsilon|<1$.
Pairing adjacent indices, the integral of a continuous test against $\mu_N-\hbar\sum_E\delta_{\xi_j}$ is bounded by $O(|J|+\hbar)$ times the modulus of continuity of the test at $2\hbar$, plus $O(\hbar)$ times its supremum.
So $\mu_N\to\mathbf 1_J\,dx$, and both observables keep their unperturbed limits, although every weight in the window changes by a fixed factor.
If instead $r_j^{-1}=\hbar$ on $E$, then $\mu_N\to0$, and Remark~\ref{re:conditioning} applies.

\subsection{One atom}\label{su:atom}

\begin{proposition}\label{pr:atom}
Let $c>0$ and $z\in J$.
For each $N$ let $k\in E$ with $\xi_k\to z$, and put $r_k^{-1}=1+c/\hbar$ and $r_j=1$ for $j\ne k$.
Then $\nu=c\delta_z$,
\[
\Ai_\mu(x)=\Ai(x)-\frac{c\,\Ai(z)K(x,z)}{1+cK(z,z)},\qquad K_\mu(x,y)=K(x,y)-\frac{c\,K(x,z)K(z,y)}{1+cK(z,z)},
\]
and the probability that $k$ is a hole tends to $cK(z,z)/(1+cK(z,z))\in(0,1)$.
\begin{enumerate}
\item If $z$ is a zero of $\Ai$, the empty cells keep their unperturbed limit, while the holes do not.
\item If $z=0$, both limits change, and the unpaid sample satisfies $\tilde f_k\sim c\Ai(0)/(\hbar(1+cK(0,0)))\to\infty$.
\end{enumerate}
\end{proposition}

\begin{proof}
Here $\mu_N=\hbar\sum_E\delta_{\xi_j}+c\delta_{\xi_k}\to\mathbf 1_J\,dx+c\delta_z$.
Evaluating~\eqref{eq:deformed} at $z$ gives $\Ai_\mu(z)(1+cK(z,z))=\Ai(z)$, and substitution gives the formula for $\Ai_\mu$.
The kernel is obtained in the same way.
By~\eqref{eq:genfun}, the probability that $k$ is a hole is $R_N(k,k)\hbar/r_k$, which tends to $cK_\mu(z,z)=cK(z,z)/(1+cK(z,z))$.
If $\Ai(z)=0$, then $\Ai_\mu=\Ai$, and Theorem~\ref{th:holes} shows that the hole law changes.
If $z=0$, then $\Ai\cdot\nu=c\Ai(0)\delta_0\ne0$, so the empty cells change by Theorem~\ref{th:cells}.
Finally $g_N(k)\to\Ai_\mu(0)=\Ai(0)/(1+cK(0,0))>0$ and $\tilde f_k=g_N(k)/r_k$.
\end{proof}

An atom at an Airy zero is a defect that is detected with probability $cK(z,z)/(1+cK(z,z))$ by the holes, while no limiting empty cell moves.
This holds although the paid sample $g_N(k)$ at the defect tends to $\Ai(z)=0$.

For the atom at $0$ the change of the empty cells cannot be undone by recentering.
Write the zeros of $\Ai$ as $-t_l$ with $0<t_1<t_2<\cdots$.

\begin{proposition}\label{pr:translation}
In Proposition~\ref{pr:atom} with $z=0$, the zero set of $\Ai_\mu$ is not a translate of the zero set of $\Ai$.
Consequently no bounded sequence of recenterings of the marks restores the unperturbed limit.
\end{proposition}

\begin{proof}
Put $\gamma=c\Ai(0)/(1+cK(0,0))$, so that $\Ai_\mu=\Ai-\gamma K(\cdot,0)$.
By~\eqref{eq:airyCD}, $xK(x,0)=\Ai(x)\Ai'(0)-\Ai'(x)\Ai(0)$, so a zero $x$ of $\Ai_\mu$ satisfies
\[
\bigl(x-\gamma\Ai'(0)\bigr)\Ai(x)=-\gamma\Ai(0)\Ai'(x).
\]
At a sufficiently negative zero, $\Ai'(x)\ne0$, since otherwise $\Ai(x)=0$ as well, which is impossible for a nonzero solution of the Airy equation.
So $\Ai(x)/\Ai'(x)=O(1/|x|)$.
With $t=-x$ and $\theta(t)=\frac23t^{3/2}+\frac\pi4$, the oscillatory expansions~\cite[(9.7.9), (9.7.10)]{DLMF} give $\sqrt\pi\,t^{1/4}\Ai(-t)=\sin\theta+O(t^{-3/2})$ and $-\sqrt\pi\,t^{-1/4}\Ai'(-t)=\cos\theta+O(t^{-3/2})$.
The zero relation gives $\sin\theta=O(t^{-1/2})$, so $|\cos\theta|$ is bounded below and $\tan\theta=-\gamma\Ai(0)t^{-1/2}+O(t^{-3/2})$.
In particular $\dist(\theta(t),\pi\Z)=O(t^{-1/2})$.
At the zeros of $\Ai$ the same expansions give $\dist(\theta(t_l),\pi\Z)=O(t_l^{-3/2})$, and $t_l\asymp l^{2/3}$ with $t_{l+1}-t_l=O(t_l^{-1/2})$~\cite[\S9.9]{DLMF}.

Suppose the zero set of $\Ai_\mu$ were the zero set of $\Ai$ translated by $s$.
Then $-t_l+s$ is a zero of $\Ai_\mu$ for all large $l$.
Since $\theta'(t)=\sqrt t$ and $\theta''(t)=O(t^{-1/2})$,
\[
\theta(t_l-s)=\theta(t_l)-s\sqrt{t_l}+O_s(t_l^{-1/2}),
\]
so $\dist(s\sqrt{t_l}/\pi,\Z)=O_s(t_l^{-1/2})$.
If $s\ne0$, the successive differences $s(\sqrt{t_{l+1}}-\sqrt{t_l})/\pi=O(1/t_l)$ tend to zero, so the nearest integers to $s\sqrt{t_l}/\pi$ are eventually constant, which contradicts $s\sqrt{t_l}\to\pm\infty$.
If $s=0$, the zero sets coincide, which Theorem~\ref{th:cells} excludes since $\Ai\cdot\nu\ne0$.
For bounded recenterings, along a convergent subsequence the translated tests converge uniformly on an enlarged support, and the local mark counts are bounded.
If the recentered marks converged to the unperturbed configuration, any convergent subsequence of the shifts would therefore identify the deformed limit with a translate of that configuration.
\end{proof}

\subsection{One sequence of weights}\label{su:fixedseq}

The changes in Proposition~\ref{pr:atom} depend on $N$.
A taper realizes them along subsequences of a single sequence of weights.

\begin{theorem}\label{th:fixedseq}
Let $x_j=1/j$, let $c>0$, and let $z\in\R$.
Let $C_N$, $\lambda_N$ and $\xi_j$ be the background quantities of $x_j=1/j$ and $w_j^0=2^{-j}$.
There are weights $w_j=2^{-j}\varrho_j$ with $0<\varrho_j\le1$ and $w_{j+1}/w_j\to\frac12$, and two increasing sequences of degrees, with the following properties.
Along the first, the marks converge to $\sum_h\delta_{-\alpha_h}$ and the holes to the Airy process.
Along the second, the marks converge to the zeros of $\Ai-c\Ai(z)K(\cdot,z)/(1+cK(z,z))$, and the holes to the determinantal process of Proposition~\ref{pr:atom} with $J$ any compact interval containing $z$ in its interior.
For $z=0$ the vacancy limit differs from the unperturbed one, and for $z=-\alpha_1$ it is the same while the hole law differs.
\end{theorem}

The weights satisfy the hypotheses of Theorem~\ref{th:T}, with $\beta=\log2$ and the same limiting density, and their adjacent ratios converge.
So ratio convergence does not determine the vacancies at the correct background edge.

\begin{proof}
\emph{The taper.}
At degree $N$ let $k$ be an index with $\xi_k$ nearest to $z$, let $M=\lfloor\hbar^{-1/2}\rfloor$, and put
\[
r_j^{-1}=\exp\bigl\{D\,(1-|j-k|/M)_+\bigr\},\qquad \hbar\sum_j(r_j^{-1}-1)=c .
\]
The sum is continuous and strictly increasing in $D$ from zero to infinity, so $D$ is unique, and its central term gives $0<D\le\log(1+c/\hbar)$.
All changes lie within $O(\hbar+M\hbar)=o(1)$ of $z$ on the $\xi$-line, and the excess $\nu_N=\hbar\sum(r_j^{-1}-1)\delta_{\xi_j}$ has mass $c$.
So $\nu_N\to c\delta_z$, and the taper has the same two limits as the single atom.
The largest change of $\log r_j$ between adjacent indices is at most $D/M=O(\hbar^{1/2}\log(1/\hbar))=o(1)$.

\emph{Tests.}
Fix a countable family of nonnegative continuous piecewise linear functions with compact support and rational data, containing functions equal to one on $[-l,l]$ for every $l$, and closed under nonnegative rational linear combinations.
Convergence of the integrals of the marks against this family implies vague convergence, since the cutoffs bound the local masses.
Convergence of the Laplace functionals of the holes on this family implies convergence in law.
Indeed for a count $Z$ on a compact set and a cutoff $\chi\ge1$ there, $\mathbb P(Z>M_0)\le(1-\mathbb Ee^{-t\langle\chi,\cdot\rangle})/(1-e^{-tM_0})$, which gives tightness by choosing $t$ small and then $M_0$ large.
On bounded counts, uniform approximation of tests controls the Laplace functionals.

\emph{Stages.}
We alternate stages with a new taper and stages without one.
Before each stage finitely many weights have been decreased.
These data are a finite change of $1/j$, $2^{-j}$, so they are analytic with the same interpolants.
For large degrees all past changes lie in the discrete head, where the edge equations~\eqref{eq:edge} use only the nodes.
So the edge, the scale and the coordinates $\xi_j$ are those of the background.
By Theorems~\ref{th:cells} and~\ref{th:holes}, as the candidate degree tends to infinity the first $l$ tests at stage $l$ converge to their values for the desired limit, unperturbed or deformed.
Choose a degree $N_l$ with errors less than $1/l$, larger than all earlier protection cutoffs, with the new taper, if any, separated from all earlier changes by at least two unchanged indices.
We impose one more requirement on $N_l$.
For each of the first $l$ tests choose a compact enlargement of its support by at least one on each side, with endpoints away from the limiting marks.
By the proof of Theorem~\ref{th:cells}, the number of marks there is eventually bounded by a constant $C_l$ common to these tests.
Require the mesh there to be at most $2\hbar<\frac12$ and $C_l$ times each modulus of continuity at $2\hbar$ to be less than $1/l$.

\emph{Protection.}
Freeze the chosen row.
Later stages only decrease weights, and only at indices beyond a cutoff $T$.
Any such decreases change the moments $u_k$, $k\le2N_l$, of the chosen row by at most $\sum_{j>T}2^{-j}$, since $x_j\le1$.
The Hankel matrix of the row is positive definite, so the monic coefficients depend continuously on the moments by Cramer's rule.
Around each simple zero of the chosen $\tilde p_{N_l}$ take a small interval with opposite signs at its ends, inside its open gap, or inside the two neighboring gaps together with the node if the zero is at a node.
These finitely many sign conditions persist for large $T$, and they trap exactly one zero each, by degree.
So a mark can move only at a zero sitting at a node, and then by one cell, and distinct such zeros are not adjacent by Lemma~\ref{le:counting}.
A moved mark that affects a test lies in its enlargement, so the total change of the tests is less than $1/l$ by the mesh requirement.
For the ensemble, let $p_T$ be the probability that the chosen row selects an index beyond $T$.
It tends to zero, because the selected set is finite almost surely.
The later likelihood factors lie in $(0,1]$ and equal one on the complement of this event.
So after normalization the total variation distance is at most $p_T+p_T/(1-p_T)$.
Choose the protection cutoff of stage $l$ so large that both changes are less than $1/l$.
These bounds hold for arbitrary later decreases, including all of them at once.

\emph{Conclusion.}
The final weights are $2^{-j}$ times disjoint tapers, so $0<\varrho_j\le1$.
Their adjacent ratios tend to $\frac12$ by the taper estimate, including at the boundaries of the tapers.
Along the stages without taper the first $l$ tests are within $2/l$ of their unperturbed values, and along the stages with taper within $2/l$ of their deformed values.
The final weights are not required to satisfy the analytic hypothesis.
The last statement follows from Proposition~\ref{pr:atom}.
\end{proof}

\subsection{The open band}\label{su:band}

Inside the band the denominator oscillates with the local density $\rho$, and the empty cells are determined by a phase.
Let the data be analytic, let $u_*\in(a,b)$, let $j_N$ be integers with $u_{j_N}\to u_*$, and write $\rho_*=\rho(u_*)\in(0,1)$.

\begin{proposition}\label{pr:band}
Along a subsequence there is $\theta\in[0,1)$ such that, for every compact set of offsets $s$, the poles of the background approximant with site coordinates in $j_N+[s_1,s_2]$ are within $o(1)$ of the points $j_N+(k-\theta)/\rho_*$, $k\in\Z$, one for each point, when $s_1$ and $s_2$ avoid these points.
The occupied cells $[j_N+m,j_N+m+1)$ are those with $m=\lfloor(k-\theta)/\rho_*\rfloor$ for some $k$, when no point is an integer.
The holes of the background ensemble at the indices $j_N+m$ converge in law to the determinantal process on $\Z$ with kernel $\sin(\pi(1-\rho_*)(m-m'))/(\pi(m-m'))$ and diagonal $1-\rho_*$.
\end{proposition}

So the empty cells form a deterministic rotation sequence of density $1-\rho_*$, whose phase depends on $N$, while the holes have the discrete sine law of the same density.

\begin{proof}
Choose the endpoint disks of Section~\ref{se:edge} so small that a closed neighborhood of $Z(u_*)$ lies in the open band outside them.
There $\mathbf S=\mathbf T\mathbf M_+$ on the upper side, and the first column of $\mathbf M_+^{-1}$ is $(1,1/\kappa_+)^t$.
On the band $2\Re g_+=\mathcal V+\ell$, so with $\Phi=N\Im g_+$ we have $\kappa_+=U'e^{2i\Phi}$ and $e^{N(g_+-\ell/2)}=W^{-1/2}e^{i\Phi}$.
Hence the weighted column $\mathbf y$ of~\eqref{eq:column} is
\[
\mathbf y=e^{-N\ell\sigma_3/2}\sqrt WY_1=\mathbf R\mathbf O_+\begin{pmatrix}e^{i\Phi}\\U'^{-1}e^{-i\Phi}\end{pmatrix}.
\]
Here $\mathbf R=I+O(N^{-1})$ with bounded derivatives, and $\mathbf O_+$ and its inverse have bounded derivatives on the interior interval, as seen by subtracting $\log U'(z)$ inside the integral defining $\Theta$.
On the band $|\Theta_+|^2=\Theta_+\Theta_-=U'$, and the upper boundary value of $v$ has argument $\pi/4$, so $\mathsf d_+=\overline{\mathsf c_+}$.
So $\mathbf O_{12,+}/U'=\overline{\mathbf O_{11,+}}$, and the first component is $2\Re(\mathbf O_{11,+}e^{i\Phi})+O(N^{-1})$.
Also $|\mathsf c_+|^2=(|v|^2+|v|^{-2})/4\ge\frac12$, so the amplitude is bounded below.

For $t=j_N+s$ and $z=Z((t-\frac12)/N)$, the band jump gives $\Im g_+(x)=\pi\mu^{\mathrm{eq}}_N((x,\infty))$, so $d\Phi/ds=-\pi\rho_N((t-\frac12)/N)\to-\pi\rho_*$ uniformly on bounded $s$.
Freezing $\mathbf O_{11,+}$ at $s=0$ costs $O(N^{-1})$ in $C^1$, since $dz/ds=O(N^{-1})$.
So the first component divided by $2|\mathbf O_{11,+}(z_{j_N})|$ is $\cos(\Phi(0)+\arg\mathbf O_{11,+}(z_{j_N})-\pi\rho_*s)+o(1)$ in $C^1$.
Choose a subsequence along which $\frac12-(\Phi(0)+\arg\mathbf O_{11,+})/\pi$ converges modulo one to $\theta$.
Up to a sign the limit is $\sin(\pi(\rho_*s+\theta))$, whose zeros are simple.
By $C^1$ convergence each zero of the limit attracts exactly one zero of the denominator and there are no others on the compact set.
The cell statement follows, and at an exact tie the finite position decides, with the convention of Theorem~\ref{th:moving}(ii).

For the holes freeze the prefactor in the Christoffel--Darboux form at the first argument.
Since $\mathbf R\mathbf O_+$ has determinant one and bounded derivatives, the error after division by $N(z-w)$ is $O(N^{-1})$.
The remaining numerator is $2i\sin(\Phi(z)-\Phi(w))/U'(z)+O(|z-w|)$.
Since $NU'(z)(z-w)=(s-s')(1+O(N^{-1}))$ and $\Phi(z)-\Phi(w)=-\pi\rho_*(s-s')+o(1)$, the projection at integer offsets tends to $\sin(\pi\rho_*(m-m'))/(\pi(m-m'))$, with diagonal $\rho_*$.
Subtracting from the identity and conjugating by $(-1)^m$ gives the stated kernel, since $-(-1)^{m}\sin(\pi\rho_*m)=\sin(\pi(1-\rho_*)m)$ for integers $m$.
Principal minors determine the finite-window laws.
\end{proof}

The comparison shows that a phase-free deterministic description of the empty cells by sine statistics is not available.
The deterministic cells depend on the subsequential phase $\theta$, which carries arithmetic information about $N$.

\subsection{The distribution of the band phase}\label{su:bandphase}

The proof of Proposition~\ref{pr:band} identifies the phase.
Let $R_N(u)=\int_u^{b_N}\rho_N(v)\,dv$ be the site mass of the finite-degree equilibrium to the right of $u$, so that $N\Im g_{N,+}(Z_N(u))=\pi NR_N(u)$, and put
\begin{equation}\label{eq:bandphase}
\theta_N=\tfrac12-NR_N(u_{j_N})-\pi^{-1}\arg\mathbf O_{11,+}(z_{j_N})\pmod 1 .
\end{equation}
Proposition~\ref{pr:band} holds along every subsequence on which $\theta_N\to\theta$, and these are all its subsequential phases.
We now ask how $\theta_N$ is distributed as $N$ varies.
We use empirical distributions $\frac1L\sum_{N\le L}\delta_{\theta_N}$ on the circle $\mathbb T=\R/\Z$, and a finite number of initial degrees is irrelevant.
Fourier coefficients are $\hat\sigma(m)=\int e^{2\pi imx}\,d\sigma(x)$.

For rounded sites $j_N=\lfloor Nu_*+c\rfloor$, with $c\in\R$, put
\[
R=\int_{u_*}^b\rho(v)\,dv,\qquad d^*_N=N\bigl(R_N(u_*)-R\bigr),\qquad C_0=\tfrac12+\rho_*\bigl(c-\tfrac12\bigr)-\pi^{-1}\arg\mathbf O^\infty_{11,+}(Z(u_*)),
\]
where $\mathbf O^\infty$ is the matrix~\eqref{a:eq:outer} of the limit problem.
Let $G\subset\mathbb T^2$ be the closed subgroup of pairs $(x,y)$ with $kx+ly\in\Z$ whenever $k,l\in\Z$ satisfy $ku_*+lR\in\Z$.
It is the closure of the multiples of $(u_*,R)$.
Let $m_G$ be its Haar probability measure and $\sigma$ the image of $m_G$ under
\begin{equation}\label{eq:phasemap}
(x,y)\longmapsto C_0-y-\rho_*\{x+c\}\pmod1 ,
\end{equation}
where $\{\cdot\}$ is the fractional part.

\begin{theorem}\label{th:bandphase}
Let the data be analytic and $u_*\in(a,b)$.
\begin{enumerate}
\item For every probability measure on $\mathbb T$ there are integers $j_N$ with $u_{j_N}\to u_*$ whose phases have empirical distributions converging to it.
There are also integers $j_N$ with $u_{j_N}\to u_*$ for which the empirical distributions do not converge.
\item For $j_N=\lfloor Nu_*+c\rfloor$ the empirical distributions differ weakly by $o(1)$ from
\begin{equation}\label{eq:phaselaw}
\sigma*\frac1L\sum_{N\le L}\delta_{-d^*_N}.
\end{equation}
They converge if and only if, for every $m\in\Z$ with $\hat\sigma(m)\ne0$, the averages $\frac1L\sum_{N\le L}e^{-2\pi imd^*_N}$ converge.
If $\sigma$ is uniform, for instance if $1,u_*,R$ are rationally independent, or if $u_*$ is rational and $R$ irrational, the phases are uniformly distributed.
\end{enumerate}
\end{theorem}

Part~(1) shows that the phase carries no information unless the sites are prescribed.
Part~(2) shows that for rounded sites it is a rotation on a torus, perturbed by the slowly varying correction $d^*_N$, which is computed from the edge equations.

\begin{lemma}\label{le:slowcorrection}
In the setting of Theorem~\ref{th:bandphase}(2), $N(R_{N+1}(u_*)-R_N(u_*))\to0$, so $d^*_{N+1}-d^*_N\to0$.
\end{lemma}

\begin{proof}
Write the edge equations~\eqref{eq:edge} in the site variable.
The fill contributes $\int_{c_N}^{a'}k(Z_N(v))\,dv$ and the band contributes $\frac1{2\pi}\int_{a'}^{b'}Z_N(v)^kV_N'(v)/r(Z_N(v))\,dv$, where $(a',b')$ are site endpoints and $k(x)=x^k/\Upsilon(x)$.
The density $\rho_N$, and so $R_N(u_*)$, is given by the same kind of integrals with the kernels $1/(\Upsilon(x)(z-x))$ for $z$ near the band, and an integration near $b_N$ after the substitution of Lemma~\ref{le:ends}.
We compare degrees $N$ and $N+1$.

\emph{The compact part.}
On a compact complex neighborhood of the regular interval, $Z_{N+1}-Z_N=o(1/N)$ and $V_{N+1}'-V_N'=o(1/N)$, with derivatives.
For the power profile $Z_{N+1}(v)=(1+\frac1N)^pZ_N((1+\frac1N)v)$, and the first-order change vanishes in the limit because $pZ+vZ'=0$ for $Z(v)=-v^{-p}$.
For the logarithmic profile $Z_{N+1}(v)=\alpha_NZ_N((1+\frac1N)v)+(\log(N+1)-\alpha_N\log N)/p$ with $\alpha_N=(\log(N+1)/\log N)^{p+1}=1+o(1/N)$.
The constant is $-1/N+o(1/N)$, and the first-order change vanishes because $vZ'=1$ for $Z=\log v$.
For the field, $V_{N+1}(v)-\beta=\frac N{N+1}\bigl(V_N((1+\frac1N)v)-V_N(1+\frac1N)\bigr)$ by the normalization $V_N(1)=\beta$, and the first-order change vanishes because $V_N'\to\beta$.
Taylor expansion with the holomorphic convergence of Definition~\ref{de:H} gives the claims.

\emph{The head.}
Compare the two degrees at the common head length $m=\lfloor cN\rfloor$.
Moving the cut by one site costs $O(N^{-3})$ by the midpoint rule on one regular cell.
At degree $N+1$ each head node is $z_i'=(1+\frac1N)^pz_i$, respectively $z_i'=\alpha_Nz_i+(\log(N+1)-\alpha_N\log N)/p$.
For each of the kernels above, $k$ and $(1+|x|)^lk^{(l)}(x)$, $l=1,2$, are bounded on the head.
So $N$ times the change of the head sum, $\frac1{N+1}\sum_{i\le m}k(z_i')-\frac1N\sum_{i\le m}k(z_i)$, equals $\frac1N\sum_{i\le m}[-k(z_i)+Nk'(z_i)(z_i'-z_i)]+O(N^{-1})$.
Here $N(z_i'-z_i)$ tends to $pZ(v)=-vZ'(v)$, respectively $-1=-vZ'(v)$, at a positive limiting site $v$, and the first $\delta N$ terms contribute $O(\delta)$.
So this tends to
\[
\int_0^c\bigl[-k(Z(v))-vZ'(v)k'(Z(v))\bigr]\,dv=-c\,k(Z(c)).
\]
At degree $N+1$ the continuous fill starts at $m/(N+1)$ instead of $m/N$, which adds $c\,k(Z(c))/N+o(1/N)$, and its other changes are $o(1/N)$.
So the head and fill together change by $o(1/N)$, uniformly for nearby endpoints and for $z$ in the band neighborhoods.

\emph{Conclusion.}
The edge equations of the two degrees differ by $o(1/N)$, uniformly near the base point, and their derivatives are uniformly invertible.
So the site endpoints change by $o(1/N)$.
The same comparison applied to the formula for $\rho_N$, with the square-root substitution at $b_N$, gives $R_{N+1}(u_*)-R_N(u_*)=o(1/N)$.
Finally $d^*_{N+1}-d^*_N=N(R_{N+1}(u_*)-R_N(u_*))+(R_{N+1}(u_*)-R)$, and $R_N(u_*)\to R$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:bandphase}]
\emph{The phase at a shifted site.}
Replacing $j_N$ by $j_N+l$ for a fixed integer $l$ changes $NR_N(u_{j_N})$ by $-\rho_*l+o(1)$, since $R_N'=-\rho_N\to-\rho$, and changes the outer argument by $O(l/N)$.
So $\theta_N(j_N+l)=\theta_N(j_N)+l\rho_*+o(1)$ for each fixed $l$.

\emph{Part~(1).}
It suffices to show that any prescribed sequence $\phi_N\in\mathbb T$ can be tracked, that is, there are $j_N$ with $u_{j_N}\to u_*$ and $\theta_N-\phi_N\to0$.
Indeed, apply the quantile function of the prescribed measure to the uniformly distributed sequence $N\sqrt2\bmod1$.
By monotonicity the interval discrepancies tend to zero, so the empirical distributions converge to the measure.
For nonconvergence alternate between the constants $0$ and $\frac12$ on blocks whose lengths grow so fast that each block dominates the preceding ones.
If $\rho_*$ is irrational, for each $\epsilon>0$ there is $M_\epsilon$ such that the points $l\rho_*$, $|l|\le M_\epsilon$, form an $\epsilon$-net of $\mathbb T$.
By the shift formula, for $N$ beyond some threshold every $\phi\in\mathbb T$ is within $2\epsilon$ of a phase $\theta_N(j^0_N+l)$ with $|l|\le M_\epsilon$, where $j^0_N$ is a site nearest $Nu_*$.
Using successively smaller $\epsilon$ after successively larger thresholds gives the tracking.
If $\rho_*=p_0/q_0$ is rational, note that $\rho$ is analytic and not constant on the band, since $\rho(a)=1$ and $\rho(b)=0$.
So there are closed intervals $I_\nu\subset(u_*,u_*+1/\nu)$ on which $\rho-\rho_*$ has a fixed strict sign and $0<\kappa_\nu\le|\rho-\rho_*|\le\epsilon_\nu$ with $\epsilon_\nu\to0$.
A step of $q_0$ sites changes $NR_N$ by $-p_0-N\int(\rho_N-\rho_*)$ over the step, and the outer argument by $O(q_0/N)$.
For fixed $\nu$ and large $N$ the phase increments of these steps inside $I_\nu$ therefore have a fixed sign, modulus at most $2q_0\epsilon_\nu$, and total modulus at least $N|I_\nu|\kappa_\nu/2>1$.
So the phases at the sites of $I_\nu$ reach every point of $\mathbb T$ within $2q_0\epsilon_\nu$, and a diagonal choice of thresholds gives the tracking.
Small errors in the phases do not change limits of empirical distributions.

\emph{Part~(2).}
Here $u_{j_N}=u_*+(c-\frac12-\{Nu_*+c\})/N$.
With $R_N'=-\rho_N$ and the convergence of the outer matrix, \eqref{eq:bandphase} becomes
\[
\theta_N=C_0-NR-\rho_*\{Nu_*+c\}-d^*_N+o(1).
\]
The outer argument converges because the subtracted integral defining $\Theta$ converges and $\mathbf O_{11,+}$ is bounded away from zero on the band.
Let $\varphi$ be continuous on $\mathbb T$ and put $h_d(x,y)=\varphi(C_0-y-\rho_*\{x+c\}-d)$.
Split $[1,L]$ into consecutive blocks of a fixed length $M$, and freeze $d^*_N$ at its value at the start of each block.
By Lemma~\ref{le:slowcorrection} this costs an amount tending to zero in Ces\`aro mean.
On a block the pairs $(Nu_*,NR)\bmod\Z^2$ run through an orbit of the rotation by $(u_*,R)$ on $G$.
This rotation is uniquely ergodic, because the multiples of $(u_*,R)$ are dense in $G$.
So the block averages of a continuous function on $G$ converge to its $m_G$-integral uniformly in the starting point as $M\to\infty$.
The function $h_d$ is continuous on $G$ when $u_*$ is rational, because then $G$ is a finite union of closed slices with fixed first coordinate.
When $u_*$ is irrational the first marginal of $m_G$ is Lebesgue measure, so the discontinuity set $\{x+c\in\Z\}$ is $m_G$-null, and $h_d$ is squeezed between continuous functions with arbitrarily close integrals, uniformly in $d$.
In both cases
\[
\frac1L\sum_{N\le L}\varphi(\theta_N)=\frac1L\sum_{N\le L}\int\varphi(s-d^*_N)\,d\sigma(s)+o(1),
\]
which is~\eqref{eq:phaselaw}.
The Fourier coefficients of~\eqref{eq:phaselaw} are $\hat\sigma(m)\frac1L\sum_{N\le L}e^{-2\pi imd^*_N}$, and convergence of measures on $\mathbb T$ is convergence of all Fourier coefficients.
If $1,u_*,R$ are rationally independent then $G=\mathbb T^2$, and if $u_*$ is rational and $R$ irrational then $G$ is a finite union of circles $\{x\}\times\mathbb T$.
In both cases the second coordinate of $m_G$ is uniform given the first, so $\sigma$ is uniform.
\end{proof}

On the reciprocal grid the correction $d^*_N$ is explicit.
Let $R[W](u)$ be the mass to the right of $u$ of the measure of the site equations~\eqref{eq:site} with field $W$, and put
\[
\Delta=\frac{d}{d\epsilon}R\bigl[V+\epsilon(n\log v+1/v)\bigr](u_*)\Big|_{\epsilon=0},\qquad \phi_*=\arccos\frac{1/u_*-1}d ,
\]
with $d$ from~\eqref{eq:airyconst}.

\begin{corollary}\label{co:recphase}
Let $x_j=1/j$, $w_j=\exp(-\beta j-\tau j^q)$ with $0<q<1$, and $j_N=\lfloor Nu_*+c\rfloor$ with $u_*\in(a,b)$.
\begin{enumerate}
\item If $\tau=0$, the phases have the limiting distribution $\sigma*\delta_{-\Delta}$, the image of $m_G$ under $(x,y)\mapsto C_0-\Delta-y-\rho_*\{x+c\}$, including the resonant cases.
Here
\begin{equation}\label{eq:recRrho}
\rho_*=\frac{\pi-\phi_*-d\sin\phi_*}\pi,\qquad R=\frac{(1-u_*)(\pi-\phi_*)+u_*d\sin\phi_*}\pi .
\end{equation}
For $u_*=1$ and $c=0$ the phase is the rotation $\theta_N=C_0-\Delta-Nd/\pi+o(1)$.
For example $d=\frac12$ gives the uniform distribution, and $d=\pi/4$ gives four equal atoms.
\item If $\tau\ne0$, the phases are uniformly distributed for every $u_*\in(a,b)$.
\end{enumerate}
\end{corollary}

At an atom of the phase distribution, ties in the assignment of a cell are decided by the exact finite positions, as in Proposition~\ref{pr:band}.

\begin{proof}
\emph{The correction.}
By the reduction in the proof of Lemma~\ref{le:recedge}, $R_N(u_*)$ equals $R[V_N^\natural](u_*)$ up to $O(N^{-2})$.
Indeed the replaced head enters $\rho_N$ through kernels that are smooth functions of $1/Z_N$, and the same midpoint estimate and implicit inversion apply.
The map $W\mapsto R[W](u_*)$ is analytic near $V$, by Lemma~\ref{le:site}(2), the formula for the band density, and the square-root substitution at the right end.
Put $\mathsf M(\vartheta)=R[V+\vartheta v^q](u_*)$, so that $\mathsf M(0)=R$.
The expansion of the site field in the proof of Lemma~\ref{le:recedge} gives
\[
d^*_N=N\bigl(\mathsf M(\vartheta_N)-\mathsf M(0)\bigr)+\Delta+o(1),\qquad\vartheta_N=\tau N^{q-1}.
\]

(1) For $\tau=0$, $d^*_N\to\Delta$, and Theorem~\ref{th:bandphase}(2) gives the law.
For~\eqref{eq:recRrho} use the variable $w=1/v=1+d\cos t$ of Proposition~\ref{a:pr:eq}, in which $k(v)\,|dv|=(1+d\cos t)\,dt/\pi$ and $t$ runs from $\phi_*$ to $\pi$ as $v$ runs from $u_*$ to $b$.
Then $\rho_*=\int_{u_*}^bk$ and $R=\int_{u_*}^b(v-u_*)k(v)\,dv$ give~\eqref{eq:recRrho}, since $v(1+d\cos t)=1$.
The point $u_*=1$ lies in $(a,b)=((1+d)^{-1},(1-d)^{-1})$, and there $\phi_*=\pi/2$, $R=d/\pi$ and $\{N\}=0$.
The number $1/(2\pi)$ is irrational, and $d=\pi/4<1$ gives the rotation by $-\frac14$.
Every $d\in(0,1)$ occurs for some $\beta>0$ by~\eqref{eq:airyconst}.

(2) Let $\tau\ne0$ and put $f(t)=t(\mathsf M(\tau t^{q-1})-\mathsf M(0))$.
We show below that $\mathsf M'(0)<0$.
Then $f'(t)\sim q\tau\mathsf M'(0)t^{q-1}$ and $f''(t)\sim q(q-1)\tau\mathsf M'(0)t^{q-2}$, so $f'$ is eventually monotone and nonzero.
For a nonzero integer $m$ the sum $\sum_{N\le L}e^{-2\pi imf(N)}$ differs from the corresponding integral by at most $2\pi|m|\sum_{N\le L}|f'(N)|=O(1+L^q)$.
Integration by parts with the monotone $f'$ bounds the integral by $O(1+L^{1-q})$.
So $\frac1L\sum_{N\le L}e^{-2\pi imd^*_N}\to0$ for every $m\ne0$, and by~\eqref{eq:phaselaw} the phases are uniform.

\emph{The sign of $\mathsf M'(0)$.}
Write $W_1(v)=v^q$ and let $r$, $\Upsilon$ refer to $(a,b)$.
The derivative of $\mathsf M$ is the integral over $(u_*,b)$ of the derivative $\dot\rho$ of the band density, since $\rho(b)=0$ and $\dot\rho$ is integrable at $b$.
The proof of Lemma~\ref{le:site}(3) gives $\Upsilon\dot G=\frac1{2\pi}\int_a^br(v)W_1'(v)(v-z)^{-1}\,dv$, and the boundary value on the band gives
\[
\mathsf M'(0)=\frac1{2\pi^2}\int_{u_*}^b\frac{dx}{r(x)}\ \mathrm{PV}\!\int_a^b\frac{r(v)W_1'(v)}{v-x}\,dv .
\]
We reverse the order of integration.
The inner transform $I(v)=\mathrm{PV}\int_{u_*}^bdx/(r(x)(v-x))$ is negative for almost every $v\in(a,b)$.
For $v<u_*$ the integrand is negative.
For $v>u_*$ the full transform over $(a,b)$ vanishes by~\eqref{a:eq:arcsine}, since $1/\Upsilon_+$ is purely imaginary on the band, so $I(v)=-\int_a^{u_*}dx/(r(x)(v-x))<0$.
To justify the reversal, replace $1/(v-x)$ by $\Re(1/(v-x-i\epsilon))$, for which Fubini's theorem applies, and let $\epsilon\to0$ in both orders.
Integrating first in $v$, subtract the value at $x$ of the H\"older numerator $r(v)W_1'(v)$.
The difference is bounded by $C|v-x|^{-1/2}$, and the constant part by $C(1+|\log(x-a)|+|\log(b-x)|)$, which is integrable against $dx/r(x)$.
Integrating first in $x$, for $v<u_*$ the integral is $O(1+|\log(u_*-v)|)$.
For $v>u_*$ write it as the full arcsine transform, bounded by $C/r(v)$, minus the part over $(a,u_*)$, bounded by $C(1+|\log(v-u_*)|)$.
These bounds are integrable against $r(v)W_1'(v)\,dv$, so dominated convergence gives the reversed formula.
Since $W_1'>0$, $\mathsf M'(0)<0$.
\end{proof}
\section{Rough weights}\label{se:rough}

The hypotheses of Theorem~\ref{th:T} fix the limiting density but not the microscopic behavior.
This section shows that without the analytic hypothesis of Definition~\ref{de:H} no microscopic law holds near $aN$, even on the exact grids and with fixed shift.
The constructions prescribe the weights on blocks of sites and change their logarithms by large amounts between adjacent sites.
Theorem~\ref{th:fixedseq} shows that a different failure occurs even under ratio convergence.
Subsection~\ref{su:between} shows that the exact formula of Theorem~\ref{th:envelope} in fact forces analytic weights, while an additive version holds under a pointwise condition and is characterized by a test on a mesh.

\begin{theorem}\label{th:nolaw}
Let $g_j=j^{-p}$ or $g_j=(\log(j+1))^{-p}$ with $p>0$, let $x_j=g_j$, fix $n\ge0$ and $\beta>0$, and let $a$ be the end of the saturated interval for the field $\beta u$.
\begin{enumerate}
\item[(i)] (Alternating behavior.)
There are weights $w_j>0$ with $\log w_j=-\beta j+o(j)$, given by the explicit formula~\eqref{a:eq:weights}, and $c>0$, with the following property.
Along one subsequence of degrees $N$, every site $j$ with $|j-aN|\le N^{1/2}$ has a reciprocal pole within $\exp(-cN^{3/4})$ of $x_j$.
Along another subsequence, the closed interval between the extreme sites of the window, enlarged at each end by one quarter of the adjacent gap, contains at most one reciprocal pole.
\item[(ii)] (All profiles.)
Fix $\sigma>1$, $\epsilon_0>0$, and $L_N\to\infty$ with $L_N=o(N)$.
Call the site $j$ failing if no reciprocal pole $y$ has $|j^\sigma(y/g_j-1)|<\epsilon_0$, and place mass $1/L_N$ at $(j-aN)/L_N$ for each failing site.
As the weights range over the class of Theorem~\ref{th:T}, the vague subsequential limits of these measures are exactly the measures $h(s)\,ds$ with $h$ measurable and $0\le h\le1$.
\end{enumerate}
\end{theorem}

Part~(ii) applies with $L_N=N^{1/3}$, the scale of Theorem~\ref{th:moving}.
So under the hypotheses of Theorem~\ref{th:T} alone nothing can be said about the fraction of fine misses near $aN$ on any sublinear scale.
The constructions use only the freedom in the weights and keep the exact grid.
The constructions in Theorem~\ref{th:nolaw} first appeared in Section~12 of the original combined Pad\'e paper (Hexagon 2612.05210v1).

\subsection{Weights prescribed on blocks}\label{a:su:presc}

Let $m_i^0=e^{-\beta i}x_i^n$, and let $z_i=-(A_Nx_i+B_N)$ be the increasing coordinate of Section~\ref{su:equilibrium}.
The degrees used are $N=N_l=2^{2^l}$, so that $N_{l+1}=N_l^2$.
At such a degree choose a block $I_N$ of consecutive integers centered at $aN$ with half-width $o(N)$, partitioned into high indices $I_N^+$ and low indices $I_N^-$.
For part~(i) the half-width is $\lfloor\sqrt N\rfloor$, and all indices are high for even $l$ and low for odd $l$.
A block is discarded if it is not contained in $[aN/2,2aN]$, has at least $N/2$ elements, or $N\le8/a$.
For all sufficiently large retained degrees the retained blocks are disjoint, and no later block meets $[1,N^2]$ except possibly the next, which lies in $[aN^2/2,2aN^2]$.

Let $S_N$ be the lexicographically first maximizer of
\[
W^0(S)=\prod_{i\in S}m_i^0\prod_{\substack{i<k\\i,k\in S}}|z_i-z_k|^2
\]
over $N$-element subsets of $\{1,\dots,N^2\}$ containing every high index and no low index, and let $l_i$ be the cardinal polynomials on the nodes of $S_N$.
Define, with an empty maximum taken as zero,
\begin{equation}\label{a:eq:EF}
E_N=\max\Bigl\{\log^+\Bigl(\frac{m_k^0}{m_i^0}|l_i(x_k)|^2\Bigr):i\in S_N,\ k\le N^2,\ k\notin S_N,\ i\in I_N^+\text{ or }k\in I_N^-\Bigr\},
\end{equation}
$F_N=\min\{E_N+4N^{3/4},\ \beta aN/8\}$, and
\begin{equation}\label{a:eq:weights}
w_j=e^{-\beta j}\times\begin{cases}e^{F_N},&j\in I_N^+,\\ e^{-F_N},&j\in I_N^-,\\ 1,&j\text{ in no retained block}.\end{cases}
\end{equation}
Each $w_j$ is a finite computation once $a$ is known, and no subsequence is chosen from the poles being tested.
The cap gives $w_j\le e^{-3\beta j/4}$ for all $j$.

\subsection{The cost is sublinear}\label{a:su:cost}

We show $E_N=o(N)$, so that the cap is eventually inactive and $\log w_j=-\beta j+o(j)$.
We use the estimates of Section~\ref{se:threshold} for the exact grid and the masses $m_i^0$.

\emph{The constrained maximum.}
Start from the rounded quantile sets of Lemma~\ref{s:le:limit}(2), insert the $o(N)$ high indices, delete the low ones, and adjust the size by free points in a fixed compact index interval.
All changed indices lie in a fixed compact site interval.
For each changed index the sum of negative log distances to the other $N-1$ indices is $O(N)$ by~\eqref{s:eq:spacing} and Stirling's formula.
The positive part and log weight are $O(N)$ by compactness.
So the constrained maximum is within $o(N^2)$ of the unconstrained one, and $\nu_{S_N}\to\rho\,du$ with bounded first moments by Proposition~\ref{s:pr:equilibrium}.

\emph{One-row estimates and exchanges.}
Put $H_N(i)=N^{-1}(\log m_i^0+2\sum_{v\in S_N,v\ne i}\log|z_i-z_v|)$.
As in Lemma~\ref{s:le:exchange}, $H_N(i)=H(i/N)+o(1)$ on compact sets of $i/N$, $H_N(i)\to+\infty$ as $i/N\to0$, and $H_N(i)\le C-ci/N$.
By Theorem~\ref{th:reg} every interval $(a,a+\epsilon)$ has positive limiting mass and vacancy, so there are occupied and unoccupied free indices with ratio tending to $a$.
Maximality of $S_N$ under an exchange of free indices, with the change of log weight
\begin{equation}\label{a:eq:exchange}
N\bigl(H_N(k)-H_N(i)\bigr)-2\log|z_k-z_i| ,
\end{equation}
gives $H_N(i)\ge\ell-o(1)$ for free $i\in S_N$ and $H_N(k)\le\ell+o(1)$ for free $k\notin S_N$.
For the prescribed indices both bounds follow from $H(a)=\ell$.
So $S_N\subset[1,KN]$.
Each term of~\eqref{a:eq:EF} equals the positive part of the exchange expression in~\eqref{a:eq:exchange}, with one index in the block and the logarithm $O(\log N)$, so it is $o(N)$.

\subsection{Interpolation estimates and the alternating behavior}\label{a:su:interp}

Let $m_i=w_ix_i^n$ be the actual masses.

\begin{lemma}\label{a:le:interp}
For all large block degrees $N$,
\begin{equation}\label{a:eq:interp}
\sum_{k\notin S_N}\frac{m_k}{m_i}|l_i(x_k)|^2\le e^{-2N^{3/4}}\quad(i\in I_N^+),\qquad
\sum_{i\in S_N}\frac{m_k}{m_i}|l_i(x_k)|^2\le e^{-2N^{3/4}}\quad(k\in I_N^-).
\end{equation}
\end{lemma}

\begin{proof}
For $k<aN^2/2$, earlier blocks change the weights by $e^{O(\sqrt N)}$, and the present block contributes the favorable factor $e^{-F_N}$.
So each term is at most $e^{E_N-F_N+O(\sqrt N)}=e^{-4N^{3/4}+O(\sqrt N)}$, with at most $N^2$ terms.
For $k\ge aN^2/2$ only the first sum has terms.
There $|l_i(x_k)|\le e^{CN\log N}$, $m_i^{-1}\le e^{CN}$ on $S_N\subset[1,KN]$ and $m_k\le Ce^{-3\beta k/4}$, which bound their sum by $e^{-cN^2}$.
\end{proof}

Let $\mathcal Y$ be the space of vectors $(\sqrt{m_i}\,P(x_i))_{i\ge1}$ for polynomials $P$ of degree less than $N$, and $\mathsf X$ multiplication by $x_i$.
The compression of $\mathsf X$ to $\mathcal Y$ has the reciprocal poles $y_1>\cdots>y_N$ as eigenvalues, by Proposition~\ref{s:pr:positive}(2).

\begin{proof}[Proof of Theorem~\ref{th:nolaw}(i)]
For $i\in I_N^+$ the vector $c_i=(\sqrt{m_k/m_i}\,l_i(x_k))_k\in\mathcal Y$ has $i$-th entry one and differs from the unit vector $e_i$ by at most $e^{-N^{3/4}}$.
So $\|\cP_{\mathcal Y}(\mathsf X-x_i)c_i\|\le2e^{-N^{3/4}}$, with $\cP_{\mathcal Y}$ the orthogonal projection onto $\mathcal Y$, and the spectral theorem gives an eigenvalue within $2e^{-N^{3/4}}$ of $x_i$.
High sites are more than $N^{-C}$ apart, so they give distinct eigenvalues, which proves the first assertion with any $c<1$.
If the window is low, Cauchy--Schwarz and~\eqref{a:eq:interp} give $|v_k|\le e^{-N^{3/4}}\|v\|$ for $v\in\mathcal Y$ and $k\in I_N^-$.
Removing the low coordinates is injective on $\mathcal Y$, commutes with $\mathsf X$, and changes Rayleigh quotients by at most $4\epsilon_N^2$ with $\epsilon_N=\sqrt{|I_N|}e^{-N^{3/4}}$.
By the minimax principle the ordered eigenvalues are within $4\epsilon_N^2$ of the zeros of the orthogonal polynomial for the measure without the low masses.
That polynomial has at most one zero in each gap of its support, since otherwise orthogonality against the quotient by two root factors fails, as in Lemma~\ref{le:counting}.
The run of low sites, enlarged by a quarter of each outward gap, lies in such a gap with margins at least $N^{-C}\gg\epsilon_N^2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:nolaw}(ii)]
Sites carry mass $1/L_N$ at spacing $1/L_N$, so vague limits are at most Lebesgue measure.
Conversely let $0\le h\le1$ be measurable.
Use the prescription with half-width $\lfloor\sqrt{NL_N}\rfloor$, and split the block into runs of $M_N=\max(1,\lfloor\sqrt{L_N}\rfloor)$ sites.
In each run mark as low an initial segment whose length is the integer nearest to $L_N\int_{\mathcal U}h$, where $\mathcal U$ is the union of the scaled cells of the run.
The rest of the run is high.
Every high site passes, by the first part of the proof of~(i).
The tolerance intervals of distinct sites are disjoint subsets of the enlarged intervals of~(i), so at most one low site per run passes, by the second part of that proof applied to each run.
On compact sets the rounding, the exceptional low sites and the boundary runs contribute $O(1/M_N+1/L_N+M_N/L_N)\to0$, and runs have scaled length $M_N/L_N\to0$.
So the measures converge vaguely to $h(s)\,ds$.
\end{proof}

\subsection{Between analytic and rough weights}\label{su:between}

Theorem~\ref{th:envelope} assumes analytic interpolation of the nodes and of the weights, and Theorem~\ref{th:nolaw} shows that some regularity is needed.
We now show that for the exact formula~\eqref{eq:envelope} nothing weaker than analyticity of the weights suffices.
On a fixed sequence of weights, the exact formula with the uniform bounds of Theorem~\ref{th:envelope} forces the analytic hypothesis of Definition~\ref{de:H}.
An additive version of the formula, by contrast, survives when the logarithms of the weights differ from an analytic reference by $o(1/\log j)$.
This condition is sharp for the size of the difference, but it is not necessary.
Theorem~\ref{th:additivecriterion} below characterizes the weights that keep the additive version.

\begin{theorem}\label{th:rigidity}
Let the nodes have an interpolant $X$ as in Definition~\ref{de:H}, fix $n\ge0$, and let $w_j>0$ be one sequence with $\log w_j=-\beta j+o(j)$, $\beta>0$.
Let $a$ be the threshold of Theorem~\ref{th:T}.
Suppose that for all large $N$ there are numbers $a_N\to a$ and $\lambda_N\to\lambda>0$, real analytic functions $F_N$ and $d_N$ on a fixed complex disk about $a$, bounded uniformly in $N$, with $F_N(a_N)=0$ and $F_N'(a_N)=-\lambda_N$, and a real analytic function $\Omega_N$ without zeros for $|t-C_N|<\epsilon N$, where $C_N=Na_N+\frac12$, such that~\eqref{eq:envelope} holds there.
Then there is a real function $w$ on some $[t_0,\infty)$ with $w(j)=w_j$ for large $j$ for which the data satisfy Definition~\ref{de:H}.
\end{theorem}

With Theorem~\ref{th:envelope} this is an equivalence: given analytic nodes, the exact envelope formula with these bounds holds for all large degrees exactly when the weights are analytic.
The statement concerns one sequence of weights and all large degrees.
It says nothing about a leading-order formula, about a shrinking disk, or about a sparse sequence of degrees.

\begin{proof}
\emph{Step 1: recovering the masses.}
Take a short closed interval $I\subset[a-2\delta,a-\delta]$, with $\delta>0$ fixed below, choose $\sup I<l<a$ and put $L=\lfloor lN\rfloor$.
For $u_j\in I$ write $d_j=z(y_j)-z_j>0$, where $z(y)=-(A_Ny+B_N)$ and $y_j$ is the $j$-th reciprocal pole.
Let
\[
P_L(z)=\prod_{i\le L}(z-z_i),\qquad d\sigma=\sum_{k>L}m_kP_L(z_k)^2\,\delta_{z_k},
\]
and let $q$ be the monic orthogonal polynomial of degree $N-L$ for $\sigma$.
We claim that, uniformly for $u_j\in I$,
\begin{equation}\label{eq:massrecovery}
m_jd_j=\frac{\int q(v)^2(v-z_j)^{-1}\,d\sigma(v)}{P_L'(z_j)^2\,q(z_j)^2}\,\bigl(1+O(e^{-cN})\bigr).
\end{equation}
For real $t<z_{L+1}$ let $C(t)$ be the $L\times L$ matrix of the minimal tail form
\[
v^tC(t)v=\min\Bigl\{\sum_{k>L}m_k(z_k-t)f(z_k)^2:\ \deg f<N,\ f(z_i)=v_i\ (i\le L)\Bigr\}.
\]
At $t=z(y_j)$ the tail weights $z_k-t$ are bounded below by a constant, because $z_{L+1}$ is a fixed distance to the right of $z_j$ and $d_j\le e^{-\kappa N}$ by Theorem~\ref{th:T}(2).
The argument of Proposition~\ref{s:pr:positive}(4) splits the form $\sum_im_i(t-z_i)f(z_i)^2$ on $\Pi_N$ into $\operatorname{diag}(m_i(t-z_i))_{i\le L}-C(t)$ and a negative definite part.
Since $t$ is a zero, the first matrix is singular.
Let $D_m=\operatorname{diag}(m_i)_{i\le L}$ and $T=D_m^{-1/2}C(t)D_m^{-1/2}\ge0$.
The cardinal polynomial of a maximizing set containing $[1,L]$, as in the proof of Lemma~\ref{le:deephead}, is a competitor with values $\delta_{ik}$ on the first $L$ nodes.
With $z_k-t\le CN^{p+1}$ from Lemma~\ref{s:le:grid}(4) it gives $T_{ii}\le e^{-cN}$ for all $i\le L$, so $\|T\|\le\tr T\le e^{-c'N}$.
For $i\ne j$ we have $|t-z_i|\ge c_0/N$ by~\eqref{s:eq:spacing}, so $\operatorname{diag}(t-z_i)_{i\ne j}-T_{\hat j\hat j}$, with $\hat j$ denoting the indices other than $j$, has an inverse of norm $O(N)$, whatever its signature.
The Schur complement at $j$ vanishes:
\[
t-z_j=T_{jj}+T_{j\hat j}\bigl(\operatorname{diag}(t-z_i)_{i\ne j}-T_{\hat j\hat j}\bigr)^{-1}T_{\hat jj}.
\]
Since $\sum_iT_{ij}^2\le\|T\|T_{jj}$, this gives $d_j=T_{jj}(1+O(N\|T\|))=T_{jj}(1+O(e^{-cN}))$.
Replacing $t$ by $z_j$ in the tail weights changes them by the relative amount $O(d_j)$, so $m_jd_j=C(z_j)_{jj}(1+O(e^{-cN}))$.
A competitor for $C(z_j)_{jj}$ vanishes at $z_i$ for $i\le L$, $i\ne j$, and equals one at $z_j$, so it has the form
\[
f(v)=\frac{P_L(v)}{(v-z_j)P_L'(z_j)}\,\mathsf g(v),\qquad\deg\mathsf g\le N-L,\quad\mathsf g(z_j)=1,
\]
with cost $P_L'(z_j)^{-2}\int\mathsf g^2(v-z_j)^{-1}\,d\sigma$.
The admissible variations are $(v-z_j)s(v)$ with $\deg s<N-L$, so the minimizer is orthogonal to these polynomials in $L^2(\sigma)$, that is $\mathsf g=q/q(z_j)$.
Here $q(z_j)\ne0$ because the zeros of $q$ lie in the convex hull of the support of $\sigma$.
This proves~\eqref{eq:massrecovery}.

\emph{Step 2: local logarithms.}
On a fixed complex neighborhood of $I$, with $z=Z_N(u)$, the logarithm of the right side of~\eqref{eq:massrecovery} without its error has a real holomorphic interpolation $h_N(u)$ with derivative $O(N)$ on a smaller neighborhood.
For the numerator, $\Re(1/(v-z))>0$ and $|v-z|^{-2}\le C\Re(1/(v-z))$ for $v$ in the support of $\sigma$ and $z$ near $I$, so the integral does not vanish and its logarithmic derivative is bounded.
For $q$ the logarithmic derivative is a sum of $N-L$ terms $1/(z-\zeta)$ over separated zeros $\zeta$, hence $O(N)$.
For $P_L'$ split off the factors with $i\le m=\lfloor c_0N\rfloor$, where $0<c_0<\inf I$.
These are separated from $z$ and contribute $O(N)$ to the logarithmic derivative.
For $m<i\le L$ write $z_j-z_i=(u_j-u_i)\mathcal D_N(u_j,u_i)$ with the divided difference $\mathcal D_N$ of $Z_N$, and interpolate
\begin{multline*}
\log\Bigl|\prod_{m<i\le L,\,i\ne j}(z_j-z_i)\Bigr|=\log\Gamma(t-m)+\log\Gamma(L-t+1)-(L-m-1)\log N\\
+\sum_{m<i\le L}\log\mathcal D_N(u,u_i)-\log Z_N'(u)
\end{multline*}
at $t=Nu+\frac12=j$.
On a thin convex neighborhood $\Re\mathcal D_N$ is bounded below by a positive constant, so the logarithms are holomorphic with bounded derivatives.
The derivatives of the two gamma terms in $t$ combine to $\log((t-m)/(L-t+1))+O(1/N)$, since the terms $\log N$ cancel.
So the derivative in $u$ is $O(N)$.

\emph{Step 3: the displacement.}
Uniform bounds on the fixed disk, $F_N(a_N)=0$ and $F_N'(a_N)=-\lambda_N$ put $F_N$ in a narrow sector about the positive axis, with modulus comparable to $\delta$, on a fixed complex neighborhood of $I$.
Let $\mathcal R_N$ be the ratio of the $\Ai$ brace to the $\Bi$ brace in~\eqref{eq:envelope}.
The expansions of $\Ai$, $\Ai'$, $\Bi$ and $\Bi'$ in the sector $|\arg\zeta|<\pi/3$~\cite[\S9.7]{DLMF} give
\[
\mathcal R_N(u)=\frac12e^{-\frac43NF_N(u)^{3/2}}\,\frac{1-d_N(u)\sqrt{F_N(u)}+O_\delta(N^{-1})}{1+d_N(u)\sqrt{F_N(u)}+O_\delta(N^{-1})} .
\]
Choose $\delta$ so small that $|d_N\sqrt{F_N}|<\frac13$.
Then $\mathcal R_N$ is holomorphic and nonzero, and $\log\mathcal R_N$ is $O(N)$ with derivative $O(N)$ on a smaller neighborhood.
Since $\Omega_N$ has no zeros, the zeros of the denominator near the site $j$ solve $\tan(\pi t)=\mathcal R_N((t-\frac12)/N)$.
The pole $y_j$ has site coordinate $j+\epsilon_j$ with $0<\epsilon_j\le CNe^{-\kappa N}$, by Theorem~\ref{th:T}(2), and $\tan(\pi\epsilon_j)=\mathcal R_N(u_j+\epsilon_j/N)$.
Taylor expansion of $\log\mathcal R_N$ and of $Z_N$ gives
\[
d_j=\frac{Z_N'(u_j)}{\pi N}\,\mathcal R_N(u_j)\bigl(1+O(e^{-cN})\bigr).
\]

\emph{Step 4: a local interpolant.}
Combining Steps 1--3 with $\log w_j=\log m_j-n\log X(j)$, the real holomorphic function
\[
\mathcal L_N(u)=h_N(u)-\log Z_N'(u)+\log(\pi N)-\log\mathcal R_N(u)-n\log X(Nu+\tfrac12)
\]
satisfies $\mathcal L_N(u_j)=\log w_j+O(e^{-cN})$ for $u_j\in I$, and its derivative is $O(N)$ on a smaller neighborhood.
The logarithm of $X$ is holomorphic there, since $|Z_N+B_N|$ is bounded below on the neighborhood.
We claim that, on a fixed complex disk about an interior point $u_0$ of $I$,
\begin{equation}\label{eq:localinterp}
\mathcal L_N(u)+\beta(Nu+\tfrac12)=o(N)
\end{equation}
uniformly.
Indeed $|\mathcal L_N|\le CN$ there, since one sample value is $O(N)$ and the derivative is $O(N)$.
Every subsequential limit of $\mathcal L_N/N$ is holomorphic, and at every real point of $I$ it equals $-\beta u$, because the samples satisfy $\log w_j=-\beta j+o(j)$ and the derivative bound controls the values between samples.
So $\mathcal L_N/N\to-\beta u$ uniformly on a smaller disk.

\emph{Step 5: gluing.}
In the variable $t=Nu+\frac12$ put $\mathcal G_N(t)=\mathcal L_N(u)+\beta t$, holomorphic on a disk of radius $r_1N$ about $t_N=Nu_0+\frac12$, with $\mathcal G_N(j)=\log w_j+\beta j+O(e^{-cN})$ and $\mathcal G_N=o(N)$.
Choose $r<r_1$ with $\pi r<c/2$.
Subtract the sum of the errors at the integers $j$ of the disk $|t-t_N|<rN$ times $\sin(\pi(t-j))/(\pi(t-j))$.
This correction is $O(Ne^{-cN/2})$ on that disk, and the result $\tilde{\mathcal G}_N$ interpolates $\log w_j+\beta j$ exactly at these integers and is $o(N)$.
Use the degrees $N_k=\lfloor(1+\epsilon)^k\rfloor$, with $\epsilon>0$ so small that consecutive centers are closer than $rN_k/10$.
For a real point $x$ between consecutive centers the disk of radius $rN_k/2$ about $x$ lies in both disks.
The difference $\tilde{\mathcal G}_{N_{k+1}}-\tilde{\mathcal G}_{N_k}$ is $o(N_k)$ there and vanishes at the integers of the concentric disk of radius $rN_k/8$.
Divide by the Blaschke product of the larger disk with these zeros.
The quotient keeps the bound $o(N_k)$, and on the smaller disk each factor has modulus at most $(\frac14+\frac14)/(1-\frac1{16})=\frac8{15}$.
There are at least $cN_k$ factors, so the difference is $O(e^{-c_1N_k})$ on the smaller disk.
Hence on the strip between consecutive centers, within $|\Im t|<\eta\Re t$ for a small fixed $\eta$, the difference is $O(e^{-c_1\Re t})$.
Blend the two functions by a smooth cutoff in $\Re t$ that is constant near both centers and has derivative $O(1/N_k)$.
The result $\mathcal G$ is smooth on a truncated sector, equals $\log w_j+\beta j$ at every large integer, is $o(|t|)$, and satisfies $\bar\partial\mathcal G=O(e^{-c_1\Re t})$.
The difference of consecutive functions vanishes at the integers, so its quotient by $\sin\pi t$ is holomorphic and, by the maximum principle on circles of radius $\frac14$ about the integers, obeys the same bound on a slightly thinner sector.
So $\mathsf f=e^{c_1t/2}\bar\partial\mathcal G/\sin(\pi t)$, extended by zero outside that sector, is bounded and integrable on $\C$.
Its Cauchy transform $\mathsf V(t)=\pi^{-1}\int\mathsf f(\zeta)(t-\zeta)^{-1}\,d^2\zeta$ is bounded and continuous, by splitting the integral at distance one, and $\bar\partial\mathsf V=\mathsf f$ in the sense of distributions.
Then $\mathcal G(t)-e^{-c_1t/2}\sin(\pi t)\mathsf V(t)$ is holomorphic on the sector and interpolates the same values.
On the thinner sector $\pi|\Im t|<c_1\Re t/4$ the correction is exponentially small.
Average with the reflected conjugate function and subtract $\beta t$.
The exponential of the result is a positive real interpolant $w$ of the weights whose logarithm is $-\beta t+o(|t|)$ uniformly in a sector.
For each compact $K\subset(0,\infty)$ the points $Nu+\frac12$ with $u$ in a thin complex neighborhood of $K$ lie in this sector, so $-\frac1N\log w(Nu+\frac12)\to\beta u$ there, while $\frac nN\log X(Nu+\frac12)\to0$.
After normalization this is Definition~\ref{de:H}.
\end{proof}

The next example shows that the exact formula fails for weights whose logarithms differ from an affine function by less than every power of the site index.

\begin{proposition}\label{pr:alternating}
Let $x_j=1/j$ and $\log w_j=-\beta j+(-1)^je^{-\sqrt j}$.
The weights satisfy the hypotheses of Theorem~\ref{th:T}, and $\log w_j+\beta j=O(j^{-K})$ for every $K$.
There are no functions $F_N$, $d_N$, $\Omega_N$ as in Theorem~\ref{th:rigidity}.
\end{proposition}

\begin{proof}
By Theorem~\ref{th:rigidity} it suffices to show that no interpolant satisfies Definition~\ref{de:H}.
Suppose $w$ is one, and put $\varphi(t)=\log w(t)+\beta t$.
Taking the degree $j$ in Definition~\ref{de:H}, $\varphi$ is holomorphic on the disk of radius $rj$ about a large integer $j$, for a fixed $r>0$, and its oscillation there is $O(j)$.
Let $k=\lfloor\epsilon j\rfloor$ with $0<\epsilon<r/8$.
The $k$-th forward difference of $\varphi$ at $j$ is the integral of $\varphi^{(k)}$ over $k$ unit steps, and Cauchy's estimate on disks of radius $rj/2$ bounds it by $Cj\,k!\,(2/(rj))^k\le Cj(2\epsilon/r)^k\le Cj\,4^{-k}$.
The actual difference is
\[
\Bigl|\sum_{i=0}^k\binom ki(-1)^{k-i}(-1)^{j+i}e^{-\sqrt{j+i}}\Bigr|=\sum_{i=0}^k\binom kie^{-\sqrt{j+i}}\ge2^ke^{-\sqrt{j+k}} .
\]
For large $j$ this exceeds $Cj4^{-k}$, since $k$ is comparable to $j$.
\end{proof}

Algebraic accuracy on blocks of any size therefore does not give the exact formula.
An additive version of the formula holds under a pointwise condition relative to an analytic reference.

\begin{proposition}\label{pr:additive}
Let $(x_j,w^0_j)$ be analytic data, and let $w_j>0$ satisfy $\log w_j-\log w^0_j=o(1/\log j)$.
Let $C_N$, $\lambda_N$, $F_N$, $d_N$ and $\Omega_N$ be those of Theorem~\ref{th:envelope} for the reference weights $w^0$, and let $\tilde Q$ be the Pad\'e denominator for the weights $w$.
Then, uniformly for $(t-C_N)/N^{1/3}$ in each compact set, and with any fixed number of derivatives in $t$,
\[
\begin{split}
\Omega_N(t)\tilde Q(1/X(t))&=\cos(\pi t)\bigl\{\Ai(\zeta)+N^{-1/3}d_N(u)\Ai'(\zeta)\bigr\}\\
&\quad-\sin(\pi t)\bigl\{\Bi(\zeta)+N^{-1/3}d_N(u)\Bi'(\zeta)\bigr\}+o(1).
\end{split}
\]
More precisely, fix $0<c<a$ and put $\epsilon_N=\sup_{j>cN}|\log w_j-\log w^0_j|$.
There is $\kappa>0$ such that the error term and each of its fixed derivatives are $O(\epsilon_N\log N+e^{-\kappa N})$ on each such set.
If $\log w_j-\log w^0_j=O(j^{-\alpha})$ with $\alpha>0$, the error is therefore $O(N^{-\alpha}\log N)$.
In particular, if $\log w_j-\log w^0_j=O(j^{-1/3-\epsilon})$ with $\epsilon>0$, the error is $O(N^{-\epsilon})$.
One may take the affine reference $\log w^0_j=-\beta j$, with $\beta$ the input slope, provided $\log w_j+\beta j=o(1/\log j)$.
\end{proposition}

The slope alone is not enough: $\log w_j=-\beta j+\sqrt j$ has the input slope $\beta$ and fails the hypothesis for the affine reference.
The weights of Proposition~\ref{pr:alternating} satisfy it with every $\alpha>0$ for the affine reference.
So an additive error smaller than every power of $N$ is consistent with the failure of the exact formula.
Proposition~\ref{pr:logsharp} below shows that the condition $o(1/\log j)$ cannot be replaced by $O(1/\log j)$, even for positive nonincreasing perturbations.

\begin{proof}
We use the notation of Section~\ref{se:defects} with the reference data as the background.
So $m^0_i=w^0_ix_i^n$, the projection is $\cP=VV^t$ with rows $a_i^t$ of $V$, and $F=\mathsf Gf$ is the vector of ungauged samples $F_i=\gamma_N\sqrt{m^0_i}\,p_N(x_i)$.
For the new weights let $\tilde p_N(y)=y^N\tilde Q(1/y)$, the monic orthogonal polynomial for the masses $w_ix_i^n$, and put $\tilde F_i=\gamma_N\sqrt{m^0_i}\,\tilde p_N(x_i)$.
Let $D=\operatorname{diag}(w_i/w^0_i)$ and $\mathsf E=D-I$.
Then $D$ and $D^{-1}$ are bounded, and $|\mathsf E_{ii}|\le C\epsilon_N$ for $i>cN$.
Moreover $\epsilon_N\log N\to0$, since $\log j\ge\log(cN)$ for $j>cN$.
Constants may depend on the data, the weights $w$, $c$, the window and the number of derivatives, and $\kappa>0$ may decrease from line to line.

\emph{Two exact identities.}
The difference $\tilde p_N-p_N$ has degree less than $N$, so $\tilde F-F$ lies in the range of $\cP$.
Orthogonality for the two sets of masses gives $V^tF=0$ and $V^tD\tilde F=0$, hence $V^t\tilde F=-V^t\mathsf E\tilde F$.
Let $b(t)$ be as in the proof of Corollary~\ref{co:smallmotion}, with the reference mass $m^0(t)$, and put $\cP(t,j)=b(t)^ta_j$, so that $\cP(i,j)=\cP_{ij}$.
Put $\mathsf e_N(t)=\gamma_N\sqrt{m^0(t)}\,\tilde p_N(X(t))$ and $\mathsf e^0_N(t)=\gamma_N\sqrt{m^0(t)}\,p_N(X(t))$.
The polynomial $\gamma_N(\tilde p_N-p_N)$ has the coefficient vector $V^t(\tilde F-F)=-V^t\mathsf E\tilde F$ in the orthonormal basis $\mathbf q$, so
\begin{equation}\label{eq:addexact}
\tilde F=F-\cP\mathsf E\tilde F,\qquad\mathsf e_N(t)-\mathsf e^0_N(t)=-\sum_j\cP(t,j)\,\mathsf E_{jj}\tilde F_j .
\end{equation}
This is the exact change, including the response of the polynomial itself.
By the formula for $\Omega_N$ in the proof of Theorem~\ref{th:envelope} and the definition of $\gamma_N$, for every polynomial $P$
\[
\gamma_N\sqrt{m^0(t)}\,P(X(t))=\varpi_N(t)\,\Omega_N(t)X(t)^{-N}P(X(t)),\qquad\varpi_N(t)=\Bigl(\frac{U'(\mathcal A_N)}{U'(z)}\Bigr)^{1/2}\frac{\Re\mathsf U_N(z)}{\Re\mathsf U_N(\mathcal A_N)}.
\]
With $\tilde Q(1/y)=y^{-N}\tilde p_N(y)$ this gives $\Omega_N\tilde Q(1/X)=\mathsf e_N/\varpi_N$, and in the same way $\Omega_NQ(1/X)=\mathsf e^0_N/\varpi_N$.
Since~\eqref{eq:envelope} is exact for $Q$, the error term of the proposition is $(\mathsf e_N-\mathsf e^0_N)/\varpi_N$.

\emph{Global bounds.}
For every index $i$ put $\mathbf y_i=e^{-N\ell\sigma_3/2}\sqrt{W_i}\,Y_1(z_i)$, with $W_i$ and $Y_1$ from Subsection~\ref{a:su:rhp}.
Near the edge $\mathbf y_i=\mathbf y(z_i)$ in the notation of Proposition~\ref{pr:projection}.
By~\eqref{eq:qN} and the definition of $\gamma_N$, $F_i$ equals $N^{-1/6}\mathbf y_{i,1}$ times $(-1)^N\sqrt{U'(\mathcal A_N)}/\Re\mathsf U_N(\mathcal A_N)$, which is bounded by Lemma~\ref{a:le:UV}.
We show
\begin{equation}\label{eq:addglobal}
\sum_i\|\mathbf y_i\|^2\le CN,\qquad\|F\|\le CN^{1/3}.
\end{equation}
Fix $z_0$ between the two vertical lines of Subsection~\ref{a:su:lens} and so high in the upper half-plane that it lies outside the strips and at uniformly positive distance from $\Sigma$.
There $\mathbf T=\mathbf R\mathbf O$ is bounded by Lemma~\ref{a:le:error}.
For $r=1,2$ the polynomial $Y_{r1}$ is orthogonal for the masses $W_i$ to its divided difference at $z_0$, which has lower degree.
With~\eqref{a:eq:Y} and~\eqref{a:eq:T} this gives
\[
\sum_i\frac{\mathbf y_{i,r}^2}{z_0-z_i}=-2\pi iN\,\mathbf T_{r1}(z_0)\mathbf T_{r2}(z_0),
\]
since the diagonal factors relating $Y$ and $\mathbf T$ cancel in the product.
The squares $\mathbf y_{i,1}^2$ are nonnegative and the squares $\mathbf y_{i,2}^2$ are nonpositive.
The imaginary part of $(z_0-z_i)^{-1}$ has a fixed sign and modulus comparable to $(1+z_i^2)^{-1}$.
Taking imaginary parts row by row gives $\sum_i\|\mathbf y_i\|^2/(1+z_i^2)\le CN$.
For $cN<i\le KN$, with $K$ fixed, the points $z_i$ are bounded by~\eqref{s:eq:T7}, so these indices obey the first bound of~\eqref{eq:addglobal}.

For the indices beyond $KN$ we use an interpolation estimate.
Let $Q$ be a polynomial of degree at most $N$ with $\sqrt{m^0_i}\,|Q(z_i)|\le e^{C_0N}$ for $N\le i\le2N$.
We claim that there is $K$, depending only on $C_0$ and the data, with
\begin{equation}\label{eq:addtail}
\sqrt{m^0_j}\,|Q(z_j)|\le e^{-\beta j/4}\qquad(j>KN).
\end{equation}
Indeed the masses on $[N,2N]$ are at least $e^{-CN}$, so $|Q(z_i)|\le e^{C_1N}$ there.
These nodes are bounded and have gaps at least $c_1/N$ by~\eqref{s:eq:spacing}.
So the Lagrange denominator of the node $z_{N+r}$ is at least $(c_1/N)^Nr!\,(N-r)!\ge(c_1/(2e))^N$, and Lagrange interpolation gives $|Q(z)|\le e^{C_2N}(1+|z|)^N$.
By~\eqref{s:eq:T7}, $\log(1+|z_j|)\le C_3(1+\log(j/N))$ for $j>N$, and $\log\sqrt{m^0_j}\le-3\beta j/8$ for large $j$.
Since $N(1+\log(j/N))/j\to0$ as $j/N\to\infty$, this proves~\eqref{eq:addtail}.
Each component of $\mathbf y_i$ is $\sqrt{m^0_i}$ times a polynomial of degree at most $N$ in $z_i$, and it is $O(\sqrt N)$ on $[N,2N]$ by the weighted bound.
So~\eqref{eq:addtail} makes the indices $j>KN$ contribute $O(e^{-\kappa N})$ to $\sum_i\|\mathbf y_i\|^2$.

For the head, the vector $(\mathbf y_{i,1})_i$ is a multiple of $(\sqrt{m^0_i}\,q_N(z_i))_i$, which is orthogonal to the range of $\cP$.
The vector $(\mathbf y_{i,2})_i$ is a multiple of $(\sqrt{m^0_i}\,q_{N-1}(z_i))_i$, which is orthogonal to the range of the projection $\cP'$ defined as $\cP$ with degree less than $N-1$.
The masses do not depend on $N$, so $\cP'$ is the background projection at degree $N-1$, and Lemma~\ref{le:deephead} applies to it with $\epsilon=(a-c)/2$.
A vector $v$ orthogonal to the range of $\cP$ satisfies $|v_i|\le(1-\cP_{ii})^{1/2}\|v\|$, and similarly for $\cP'$.
The weighted bound and Lemma~\ref{s:le:grid}(4) give $\|(\mathbf y_{i,r})_i\|\le CN^{p+2}$.
So the indices $i\le cN$ contribute $O(e^{-\kappa N})$, which proves the first bound of~\eqref{eq:addglobal}.
The second follows from the relation between $F$ and the first components.

\emph{Local bounds.}
Put $\varrho_i=1+|i-C_N|N^{-1/3}$.
Choose a fixed $\delta_0>0$ so small that $\mathcal M_N=\{i:|i-C_N|\le2\delta_0N\}$ lies in $\{i>cN\}$ and that $z_i$ lies, for $i\in\mathcal M_N$, in the disk on which~\eqref{eq:column} holds with $M=M_0N^{\sigma_3/6}$.
Let $\mathcal T_M$ be the set of complex $t$ at distance less than a fixed small $r_0$ from the real interval $|t-C_N|\le(M+1)N^{1/3}$, with $r_0$ so small that~\eqref{eq:sinckernel} holds there.
For $t\in\mathcal T_M$ put $\varrho_t=1$, $z(t)=Z_N(\frac{t-1/2}N)$ and $\mathbf y(t)=\mathbf y(z(t))$.
At a node $\cos(\pi t)=(-1)^i$ and $\sin(\pi t)=0$, so by~\eqref{eq:column}, for $i\in\mathcal M_N$,
\[
\mathbf y_i=(-1)^{N+i}(-i)\,U'(z_i)^{-1/2}M_0(z_i)\mathbf v_i,\qquad\mathbf v_i=\bigl(N^{1/6}\Ai(\zeta_i),\,N^{-1/6}\Ai'(\zeta_i)\bigr)^t,
\]
where $\zeta_i=N^{2/3}f_A(z_i)$ is real.
Since $f_A(z)/(\mathcal A_N-z)$ is bounded above and below on the real diameter, $1+|\zeta_i|$ is comparable to $\varrho_i$.
On the real line $|\Ai(x)|\le C(1+|x|)^{-1/4}$ and $|\Ai'(x)|\le C(1+|x|)^{1/4}$, with an extra factor $e^{-\frac23x^{3/2}}$ for $x\ge0$~\cite[\S9.7]{DLMF}.
With $\varrho_i\le CN^{2/3}$ this gives, for $i\in\mathcal M_N$,
\begin{equation}\label{eq:addsizes}
|\mathbf v_{i,1}|\le CN^{1/6}\varrho_i^{-1/4},\quad|\mathbf v_{i,2}|\le CN^{-1/6}\varrho_i^{1/4},\quad\|\mathbf y_i\|\le CN^{1/6}\varrho_i^{-1/4},\quad|F_i|\le C\varrho_i^{-1/4}.
\end{equation}
For $i<C_N$, on the filled side, all four bounds may be multiplied by $Ce^{-c_2((C_N-i)N^{-1/3})^{3/2}}$.
For $t\in\mathcal T_M$ the Airy argument and the trigonometric factors in~\eqref{eq:column} are bounded, so the same bounds hold for $\mathbf y(t)$ with $\varrho_t=1$.

The Christoffel--Darboux formula in the proof of Proposition~\ref{pr:projection} holds for every $j$, with the actual $W_j$ in $\mathbf y_j$:
\begin{equation}\label{eq:addCD}
\cP(t,j)=\frac{\det[\mathbf y(t),\mathbf y_j]}{-2\pi iN(z(t)-z_j)}\quad(t\in\mathcal T_M),\qquad\cP_{ij}=\frac{\det[\mathbf y_i,\mathbf y_j]}{-2\pi iN(z_i-z_j)}\quad(i\ne j).
\end{equation}
For $i,j\in\mathcal M_N$ with $i\ne j$, factor $M_0(z_i)$ out of the determinant.
The leading term $\det[\mathbf v_i,\mathbf v_j]$ pairs one component of each size in~\eqref{eq:addsizes}.
Since $M_0'$ and $M_0^{-1}$ are bounded, the correction is at most $C|z_i-z_j|\,\|\mathbf v_i\|\|\mathbf v_j\|$.
With $N|z_i-z_j|\ge c|i-j|$ from~\eqref{s:eq:spacing} this gives
\begin{equation}\label{eq:addrow}
|\cP_{ij}|\le\frac C{|i-j|}\Bigl[\Bigl(\frac{\varrho_j}{\varrho_i}\Bigr)^{1/4}+\Bigl(\frac{\varrho_i}{\varrho_j}\Bigr)^{1/4}\Bigr]+CN^{-2/3}(\varrho_i\varrho_j)^{-1/4}.
\end{equation}
The same bound holds for $\cP(t,j)$ with $t\in\mathcal T_M$, $j\in\mathcal M_N$ and $|t-j|\ge1$, with $|t-j|$ in place of $|i-j|$.
Indeed $\Re Z_N'$ is bounded below near $a_N$, so $|z(t)-z_j|\ge c|t-j|/N$.
For $|t-j|<1$,~\eqref{eq:sinckernel} gives $|\cP(t,j)|\le C$, and $|\cP_{ii}|\le1$.
For $j<C_N$ the off-diagonal bound~\eqref{eq:addrow} and its evaluation version for $|t-j|\ge1$ keep the filled-side factor of $j$.
We claim that, uniformly for $i\in\mathcal M_N$ and for $i=t\in\mathcal T_M$,
\begin{equation}\label{eq:addlog}
\sum_{j\in\mathcal M_N}\varrho_i^{1/4}\,|\cP(i,j)|\,\varrho_j^{-1/4}\le C\log N .
\end{equation}
After weighting, the first term of~\eqref{eq:addrow} becomes $C(1+(\varrho_i/\varrho_j)^{1/2})/|i-j|$.
The harmonic sum over $\mathcal M_N$ is $O(\log N)$, and so is the part with $\varrho_j\ge\varrho_i/2$.
If $\varrho_j<\varrho_i/2$, then $|i-j|\ge N^{1/3}\varrho_i/2$, while $\sum_{\varrho_j<\varrho_i/2}\varrho_j^{-1/2}\le CN^{1/3}\varrho_i^{1/2}$, so this part is bounded.
The second term contributes $CN^{-2/3}\sum_{j\in\mathcal M_N}\varrho_j^{-1/2}=O(1)$.
For $i=t$ the factor $(\varrho_t/\varrho_j)^{1/2}$ is at most one.
The different sizes of the two components in~\eqref{eq:addsizes} are what make~\eqref{eq:addlog} hold with only a logarithmic loss.

\emph{Closing the estimate.}
The polynomial $\tilde p_N$ minimizes $\sum_iw_ix_i^nP(x_i)^2$ among monic $P$ of degree $N$.
So $\sum_iD_{ii}\tilde F_i^2\le\sum_iD_{ii}F_i^2$, and $\|\tilde F\|\le C\|F\|\le CN^{1/3}$.
The vector $D\tilde F$ is orthogonal to the range of $\cP$, so Lemma~\ref{le:deephead} gives $\|\mathbf 1_{\{i\le cN\}}\tilde F\|=O(e^{-\kappa N})$.
Hence
\begin{equation}\label{eq:addforce}
\|\mathsf E\tilde F\|\le C\epsilon_NN^{1/3}+Ce^{-\kappa N}.
\end{equation}
Let $\psi_i=1$ for $|i-C_N|\le\delta_0N$, $\psi_i=0$ outside $\mathcal M_N$, and let $\psi_i$ be linear in $i$ in between.
For $i\in\mathcal M_N$ and every $j$ we have $|\psi_i-\psi_j|\le C|z_i-z_j|$.
The piecewise linear cutoff is Lipschitz in the site coordinate with constant $1/(\delta_0N)$. For $i,j\in\mathcal M_N$, use~\eqref{s:eq:spacing}. For $j$ outside $\mathcal M_N$, compare with the continuous endpoint $t=C_N\pm2\delta_0N$ on the side of $j$, where the cutoff is zero, and use the lower bound for $Z_N'$ inside the interval and monotonicity beyond it.
Put $\psi_t=1$ for $t\in\mathcal T_M$.
Then $|\psi_t-\psi_j|\le C|z(t)-z_j|$, because $\psi_j\ne1$ forces $|z(t)-z_j|$ to be bounded below.
In~\eqref{eq:addCD} the factor $\psi_i-\psi_j$ cancels the denominator, and the diagonal term vanishes.
So~\eqref{eq:addsizes}, \eqref{eq:addglobal} and~\eqref{eq:addforce} give, for $i\in\mathcal M_N$ and for $i=t\in\mathcal T_M$,
\begin{equation}\label{eq:addcomm}
\varrho_i^{1/4}\Bigl|\sum_j(\psi_i-\psi_j)\cP(i,j)\mathsf E_{jj}\tilde F_j\Bigr|\le\frac{C\varrho_i^{1/4}\|\mathbf y_i\|}N\Bigl(\sum_j\|\mathbf y_j\|^2\Bigr)^{1/2}\|\mathsf E\tilde F\|\le C(\epsilon_N+e^{-\kappa N}).
\end{equation}
Let $S=\max_{i\in\mathcal M_N}\varrho_i^{1/4}|\psi_i\tilde F_i|$.
Multiply the first identity of~\eqref{eq:addexact} by $\psi_i$ and write $\psi_i=\psi_j+(\psi_i-\psi_j)$ inside the sum.
The terms with $\psi_j$ involve only $j\in\mathcal M_N$, where $|\mathsf E_{jj}|\le C\epsilon_N$.
By~\eqref{eq:addsizes}, \eqref{eq:addlog} and~\eqref{eq:addcomm},
\[
S\le C+C\epsilon_N\log N\,S+C(\epsilon_N+e^{-\kappa N}).
\]
Since $\epsilon_N\log N\to0$, this gives $S=O(1)$.
The same split in the second identity of~\eqref{eq:addexact} gives
\[
|\mathsf e_N(t)-\mathsf e^0_N(t)|\le C(\epsilon_N\log N+e^{-\kappa N})\qquad(t\in\mathcal T_M).
\]

\emph{Conclusion.}
The function $\Re\mathsf U_N$ continues analytically to a fixed complex disk about $\mathcal A_N$ by reflection, $\varpi_N(C_N)=1$, and $\varpi_N$ has bounded derivative in $z$ there by Lemma~\ref{a:le:UV}.
Since $z(t)-\mathcal A_N=O(N^{-2/3})$ on $\mathcal T_M$, we have $\varpi_N=1+O(N^{-2/3})$ there.
So the error term $(\mathsf e_N-\mathsf e^0_N)/\varpi_N$ is $O(\epsilon_N\log N+e^{-\kappa N})$ on $\mathcal T_M$.
Cauchy's estimate on disks of radius $r_0/2$ about the real points with $|t-C_N|\le MN^{1/3}$ gives the same bound for every fixed derivative.
Under $\log w_j-\log w^0_j=O(j^{-\alpha})$ we have $\epsilon_N=O(N^{-\alpha})$, which gives the last two assertions.
\end{proof}

Closeness of the weights to an analytic reference at the rate $o(j^{-1/3})$ is not necessary for the additive formula.

\begin{proposition}\label{pr:quarter}
Let $x_j=1/j$, $\beta>0$ and $\log w_j=-\beta j+(-1)^jj^{-1/4}$.
For every fixed $n\ge0$ the conclusion of Proposition~\ref{pr:additive} holds with the affine reference.
For no $n\ge0$ is there an analytic reference $w^0$ on these nodes with $\log w_j-\log w^0_j=o(j^{-1/3})$.
\end{proposition}

\begin{proof}
The affine weights $e^{-\beta j}$ on $x_j=1/j$ are analytic data, and $|\log w_j+\beta j|=j^{-1/4}=o(1/\log j)$.
So Proposition~\ref{pr:additive} applies.
Suppose that $(x_j,w^0_j)$ are analytic data for the shift $n$, and put $\ell(t)=\log(w^0(t)X(t)^n)$.
By~\eqref{eq:ZV}, $\ell(t)=-NV_N(u)+N\varkappa_N$ with $t=Nu+\frac12$.
Take $N=j$.
Since $V_N$ is holomorphic and bounded on a fixed neighborhood of $u=1$, Cauchy's estimate gives $\ell''(t)=-V_N''(u)/N=O(1/j)$ for $|t-j|\le2$.
So the second forward difference of $\ell$ at $j$ is $O(1/j)$.
The second forward difference of $n\log x_j$ is $O(j^{-2})$, and that of $\log w_j$ is
\[
(-1)^j\bigl((j+2)^{-1/4}+2(j+1)^{-1/4}+j^{-1/4}\bigr)=(-1)^j\bigl(4+o(1)\bigr)j^{-1/4}.
\]
Since $\ell(j)=\log(w^0_jx_j^n)$ for large $j$, the second forward difference of $\log w_j-\log w^0_j$ has modulus $(4+o(1))j^{-1/4}$.
A sequence that is $o(j^{-1/3})$ has second differences $o(j^{-1/3})$, which is a contradiction.
\end{proof}

The condition of Proposition~\ref{pr:additive} is sharp among conditions on the size of the perturbation.
The failure at the boundary is seen at the half-integers, between the sites.

\begin{proposition}\label{pr:logsharp}
Let $(x_j,w^0_j)$ be analytic data for the shift $n$, with $C_N$ and $\Omega_N$ as in Theorem~\ref{th:envelope}, and let $\tilde Q$ be the Pad\'e denominator for weights $w$.
\begin{enumerate}
\item For every $\eta>0$ there are weights $w_j=w^0_je^{\delta_j}$, with $\delta_j>0$ nonincreasing and $\eta/2\le\delta_j\log j\le2\eta$ for large $j$, degrees $N_k\to\infty$ and integers $m_k$ with $|m_k-C_{N_k}|\le1$, such that at $t_k=m_k+\frac12$
\[
\Omega_{N_k}(t_k)^2\,\tilde Q\bigl(1/X(t_k)\bigr)^2\longrightarrow\Bigl(\Bi(0)+\frac{\eta\Ai(0)}{3\pi}\Bigr)^2,
\]
whereas the square of the right side of the formula of Proposition~\ref{pr:additive} at $t_k$ tends to $\Bi(0)^2$.
In particular the additive formula fails for these weights.
\item Let $h_j\ge0$ be nonincreasing.
The additive formula holds for every positive sequence $w$ with $|\log w_j-\log w^0_j|\le h_j$ for all large $j$ if and only if $h_j\log j\to0$.
\end{enumerate}
\end{proposition}

So the optimal power threshold is zero.
Perturbations $O(j^{-\alpha})$ keep the additive formula for every $\alpha>0$, and perturbations $o(1)$ need not keep it, even when they are positive and nonincreasing.

\begin{proof}
We keep the notation of the proof of Proposition~\ref{pr:additive}.
For a vector $v$ let $v_{\le m}$ be its restriction to the indices $j\le m$, and let $\cP_{\le m}$ be the compression of $\cP$ to these indices.

\emph{One step.}
Let $m=m_N$ be integers with $|m-C_N|\le1$ and put $t=m+\frac12$.
Consider the weights $w^0_je^u$ for $j\le m$ and $w^0_j$ for $j>m$, with real $u=u_N$ and $|u|\le\frac12$.
Write $\mathsf e_{N,u}$ for the corresponding function $\mathsf e_N$, and put $\tau=e^u-1$, so that $\mathsf E_{jj}=\tau$ for $j\le m$ and $\mathsf E_{jj}=0$ otherwise.
We claim that, uniformly in $u$,
\begin{equation}\label{eq:stepresponse}
(-1)^m\bigl(\mathsf e_{N,u}(t)-\mathsf e^0_N(t)\bigr)=-\frac{\Ai(0)}{3\pi}\,u\log N+O\bigl(|u|+u^2\log N\bigr).
\end{equation}
By~\eqref{eq:addsizes} with the filled-side factor, and by the head estimate in the proof of~\eqref{eq:addglobal}, $\|F_{\le m}\|\le CN^{1/6}$.
Restricting the first identity of~\eqref{eq:addexact} gives $\tilde F_{\le m}=(I+\tau\cP_{\le m})^{-1}F_{\le m}$.
Since $0\le\cP_{\le m}\le I$ and $\tau\ge e^{-1/2}-1$, the inverse has norm at most $e^{1/2}$, so $\|\tilde F_{\le m}\|\le CN^{1/6}$.
For $j\le m$ the same identity reads
\[
(1+\tau)\tilde F_j=F_j+\tau\sum_{i\le m}(I-\cP)_{ji}\tilde F_i .
\]
If $m-j\le N^{1/3}$, then $\xi_j$ lies in a fixed compact set, and Proposition~\ref{pr:projection} gives $\sum_i(I-\cP)_{ji}^2=(I-\cP)_{jj}=H_{jj}=O(N^{-1/3})$.
By the Cauchy--Schwarz inequality, $\tilde F_j=F_j+O(|u|)$ for these $j$.

For $0\le k=m-j\le N^{1/3}$, \eqref{eq:sinckernel} and Proposition~\ref{pr:projection} give
\[
\cP(t,j)=\frac{(-1)^k}{\pi(k+\frac12)}+O(N^{-1/3}),\qquad F_j=(-1)^j\bigl(\Ai(0)+O((k+1)N^{-1/3})\bigr),
\]
the second by~\eqref{eq:mesh} and the bounded derivative of $\Ai$.
The products of the leading terms all have the sign $(-1)^m$, and $\sum_{0\le k\le N^{1/3}}(k+\frac12)^{-1}=\frac13\log N+O(1)$.
The error of the kernel, the variation of $\Ai$ and the change $\tilde F_j-F_j=O(|u|)$ contribute $O(1)$, $O(1)$ and $O(|u|\log N)$.
So
\[
\sum_{0\le m-j\le N^{1/3}}\cP(t,j)\tilde F_j=(-1)^m\frac{\Ai(0)}{3\pi}\log N+O(1+|u|\log N).
\]
For the other $j\le m$ in $\mathcal M_N$, the bound~\eqref{eq:addrow} for $\cP(t,j)$ with the filled-side factor gives $\sum_j|\cP(t,j)|^2=O(N^{-1/3})$.
With $\|\tilde F_{\le m}\|\le CN^{1/6}$ these indices contribute $O(1)$.
For $j\le m$ outside $\mathcal M_N$, orthogonality of $D\tilde F$ to the range of $\cP$ and Lemma~\ref{le:deephead} make the sum of $|\tilde F_j|^2$ exponentially small, uniformly in $u$, while $\|\cP(t,\cdot)\|=\|b(t)\|=O(1)$ by~\eqref{eq:sinckernel}.
Inserting the three parts into the second identity of~\eqref{eq:addexact}, which carries the factor $-\tau$, and using $\tau=u+O(u^2)$, proves~\eqref{eq:stepresponse}.

\emph{A fixed staircase.}
Let $N_k\to\infty$ and $m_k=\lfloor C_{N_k}\rfloor$ with $m_{k-1}/N_k\to0$ and $m_{k+1}/N_k\to\infty$.
Let $d_k$ be bounded, positive and nonincreasing, with $(d_k-d_{k+1})\log N_k\to\eta>0$.
For some $k_0$ put $\delta_j=d_k$ for $m_{k-1}<j\le m_k$ and $k>k_0$, and $\delta_j=d_{k_0+1}$ for $j\le m_{k_0}$.
We claim that, for the weights $w^0_je^{\delta_j}$ and $t_k=m_k+\frac12$,
\begin{equation}\label{eq:staircase}
(-1)^{m_k}\mathsf e_{N_k}(t_k)\to-\Bi(0)-\frac{\eta\Ai(0)}{3\pi},\qquad(-1)^{m_k}\mathsf e^0_{N_k}(t_k)\to-\Bi(0).
\end{equation}
Fix $k$, put $N=N_k$, and divide all weights by $e^{d_{k+1}}$, which changes neither $\tilde p_N$ nor $\mathsf e_N$.
The new relative diagonal $D$ agrees with the diagonal $D_u$ of the step with $m=m_k$ and $u=d_k-d_{k+1}$, except at $j\le m_{k-1}$ and $j>m_{k+1}$.
Both are bounded above and below uniformly in $k$.
Let $\tilde F^u$ be the samples for the step.
Then $\tilde F-\tilde F^u=V\mathsf v$ for a vector $\mathsf v$, and subtracting $V^tD_u\tilde F^u=0$ from $V^tD\tilde F=0$ gives
\[
(V^tDV)\mathsf v=-V^t(D-D_u)\tilde F^u .
\]
For large $k$, $m_{k-1}<cN$, so the indices $j\le m_{k-1}$ contribute $O(e^{-\kappa N})$ to the right side by Lemma~\ref{le:deephead}, as above.
Also $m_{k+1}>KN$, so the indices $j>m_{k+1}$ contribute $O(e^{-\kappa N})$ by~\eqref{eq:addtail} applied to $\tilde F^u$, whose norm is $O(N^{1/3})$ by extremality.
Hence $\|\mathsf v\|=O(e^{-\kappa N})$, and $\mathsf e_N(t_k)-\mathsf e_{N,u}(t_k)=b(t_k)^t\mathsf v=O(e^{-\kappa N})$.
Since $u\to0$ and $u\log N\to\eta$, \eqref{eq:stepresponse} gives the first limit in~\eqref{eq:staircase} once the second is known.
For the second, Theorem~\ref{th:envelope} and the identity for $\varpi_N$ give $\mathsf e^0_N=\varpi_N$ times the right side of~\eqref{eq:envelope}.
At $t=m+\frac12$ we have $\cos(\pi t)=0$, $\sin(\pi t)=(-1)^m$ and $\zeta=O(N^{-1/3})$, so the right side of~\eqref{eq:envelope} is $(-1)^{m+1}\Bi(0)+o(1)$, and $\varpi_N\to1$.

\emph{Proof of~(1).}
Take $N_k=2^{2^k}$ and $d_k=2\eta/\log m_k$.
Since $C_N/N\to a$, we have $m_k\sim aN_k$, so $m_{k+1}/m_k\to\infty$ and $\log m_{k+1}/\log m_k\to2$.
Hence $(d_k-d_{k+1})\log N_k=2\eta(1-\log m_k/\log m_{k+1})\log N_k/\log m_k\to\eta$.
For $m_{k-1}<j\le m_k$ we have $\delta_j\log j\le2\eta$ and $\delta_j\log j\ge2\eta\log m_{k-1}/\log m_k\to\eta$.
By~\eqref{eq:staircase} and $\Omega_N\tilde Q(1/X)=\mathsf e_N/\varpi_N$, after multiplication by $(-1)^{m_k}$ the left side at $t_k$ tends to $-\Bi(0)-\eta\Ai(0)/(3\pi)$ and the reference profile tends to $-\Bi(0)$.
Since $\Ai(0)$ and $\Bi(0)$ are positive, the squares have different limits.

\emph{Proof of~(2).}
If $h_j\log j\to0$, every such $w$ satisfies the hypothesis of Proposition~\ref{pr:additive}.
Otherwise there are $\eta_0>0$ and integers $J_k\to\infty$ with $h_{J_k}\log J_k\ge\eta_0$, and after thinning $\log J_{k+1}/\log J_k\to\infty$.
Take $N_k=\lfloor J_k/(2a)\rfloor$ and $d_k=\eta_0/(2\log J_k)$.
Then $m_k\sim J_k/2$, so $m_{k-1}/N_k\to0$, $m_{k+1}/N_k\to\infty$ and $(d_k-d_{k+1})\log N_k\to\eta_0/2$.
For $m_{k-1}<j\le m_k$ we have $j<J_k$, so $h_j\ge h_{J_k}\ge\eta_0/\log J_k>\delta_j$ by monotonicity.
By~\eqref{eq:staircase} the additive formula fails for the weights $w^0_je^{\delta_j}$, as in~(1).
\end{proof}

\begin{remark}\label{re:smoothlog}
The logarithm in the rate of Proposition~\ref{pr:additive} is attained.
The heights $d_k=m_k^{-\alpha}$ with $\alpha>0$ give $0<\delta_j\le j^{-\alpha}$.
By~\eqref{eq:stepresponse} and the comparison above, $|\mathsf e_{N_k}(t_k)-\mathsf e^0_{N_k}(t_k)|=(\Ai(0)/(3\pi)+o(1))\,m_k^{-\alpha}\log N_k$.
On the other hand, the failure in Proposition~\ref{pr:logsharp} comes from the jumps of the staircase, not from the size of the perturbation.
Let $\log w_j-\log w^0_j=\eta/\log(j+1)+o(1/\log j)$.
At each degree subtract the constant $\eta/\log(N+1)$ from $\log w_j$, which does not change $\tilde p_N$.
The estimate~\eqref{eq:addtail} applied to $\tilde F$ controls the indices $j>KN$ in~\eqref{eq:addforce}.
So the proof of Proposition~\ref{pr:additive} applies with $\epsilon_N$ replaced by $\max_{cN<j\le KN}|\log w_j-\log w^0_j-\eta/\log(N+1)|=o(1/\log N)$, and these weights keep the additive formula.
\end{remark}

Multiplying all weights by a positive constant does not change the monic orthogonal polynomials.
So not even $\log w_j-\log w^0_j\to0$ is necessary.
The next theorem characterizes the weights that keep the additive formula, by a test on a mesh of eighth-integers and one sign per degree.

\begin{theorem}\label{th:additivecriterion}
Let $(x_j,w^0_j)$ be analytic data for the shift $n$, with interpolants $X$ and $w^0$, and put $m^0(t)=w^0(t)X(t)^n$.
Let $C_N$, $\lambda_N$, $F_N$, $d_N$, $\Omega_N$ and $\gamma_N$ be those of Theorem~\ref{th:envelope} and Subsection~\ref{su:projection} for the reference weights, and $\hbar=\lambda_NN^{-1/3}$.
Allow every positive sequence $w_j$ with $\sum_jm_j<\infty$, where $m_j=w_jx_j^n$.
For these data define $\tilde p_N$ as the degree-$N$ monic orthogonal polynomial for $\sum_jm_j\delta_{x_j}$ and put $\tilde Q(z)=z^N\tilde p_N(1/z)$.
If $\sum_jw_j<\infty$, this is the normalized Pad\'e denominator of $[n+N-1/N]_F$.
In the larger class the additive formula means the formula of Proposition~\ref{pr:additive} with additive error $o(1)$ and with this reversed monic polynomial.
Let $\Delta_l[g]$ be the Hankel determinants of Subsection~\ref{su:padeprelim} for the functional $\mathcal L(g)=\sum_jm_jg(x_j)$, and put
\[
\begin{gathered}
\mathsf Q_N(y)=\gamma_N^2\Bigl(\frac{\Delta_N[(y-s)^2]}{\Delta_N}-\frac{\Delta_{N+1}\,\Delta_{N-1}[(y-s)^2]}{\Delta_N^2}\Bigr),\\
\mathsf W_N(t)=\cos(\pi t)\Ai\bigl(\hbar(C_N-t)\bigr)-\sin(\pi t)\Bi\bigl(\hbar(C_N-t)\bigr).
\end{gathered}
\]
For each $N$ let $j_N$ be an integer nearest to $C_N$.
Then the additive formula with error $o(1)$ holds, uniformly for $(t-C_N)/N^{1/3}$ in each compact set and with any fixed number of derivatives in $t$, if and only if the following two conditions hold.
\begin{enumerate}
\item For every $M>0$, uniformly for $t\in\frac18\Z$ with $|t-C_N|\le MN^{1/3}$,
\[
m^0(t)\,\mathsf Q_N(X(t))=\mathsf W_N(t)^2+o(1).
\]
\item For all large $N$, $\operatorname{sgn}\bigl(\gamma_N\Delta_N[X(j_N)-s]\bigr)=(-1)^{j_N}$.
\end{enumerate}
\end{theorem}

By the Cauchy--Binet formula, $\Delta_k$ is the sum over $k$-element sets $S$ of indices of $\prod_{i<l\in S}(x_i-x_l)^2\prod_{i\in S}m_i$.
The determinant $\Delta_{k-1}[(y-s)^2]$ is the same sum with the masses $(y-x_i)^2m_i$.
So condition~(1) concerns positive sums of the masses on the mesh.
Condition~(2) is one sign per degree. After accounting for the sign of $\gamma_N$, it prescribes the parity of the negative index of the matrix $(\sum_im_i(X(j_N)-x_i)x_i^{k+l})_{k,l<N}$, whose determinant is $\Delta_N[X(j_N)-s]$.
Squared values on a mesh do not determine an arbitrary analytic function, since adding $\sin(8\pi t)$ is invisible on the mesh.
The proof uses instead that $\tilde p_N$ has real zeros separated by the nodes.
These force normality and exponential type $\pi$ for every local limit, and the mesh then determines the limit up to sign.

\begin{proof}
\emph{The statistic.}
The moments of $\mathcal L$ are finite, since the nodes are bounded, and the Hankel matrices $\mathbb H_k=(\mathcal L(s^{i+l}))_{i,l<k}$ are positive definite, since the support is infinite.
Let $\phi_l$ be the orthonormal polynomials of $\mathcal L$.
Then $\tilde p_N=\|\tilde p_N\|\phi_N$ with $\|\tilde p_N\|^2=\mathcal L(s^N\tilde p_N(s))=\Delta_{N+1}/\Delta_N$, by Lemma~\ref{le:hankel}(a), whose proof uses only $\Delta_N\ne0$.
Add a point mass $\varepsilon$ at a real point $y$, as a new atom even if $y$ is a node.
The new Hankel matrix is $\mathbb H_k+\varepsilon vv^t$ with $v=(y^i)_{i<k}$, so its determinant is $\Delta_k(1+\varepsilon v^t\mathbb H_k^{-1}v)=\Delta_k(1+\varepsilon\sum_{l<k}\phi_l(y)^2)$.
By the Cauchy--Binet formula, applied to finite truncations, the same determinant is $\Delta_k+\varepsilon\Delta_{k-1}[(y-s)^2]$.
Here the second term collects the sets that contain the new atom.
Hence $\Delta_{k-1}[(y-s)^2]/\Delta_k=\sum_{l<k}\phi_l(y)^2$.
The difference of the cases $k=N+1$ and $k=N$, multiplied by $\gamma_N^2\|\tilde p_N\|^2$, gives $\gamma_N^2\tilde p_N(y)^2=\mathsf Q_N(y)$.
Put
\[
\mathsf e_N(t)=\gamma_N\sqrt{m^0(t)}\,\tilde p_N(X(t)).
\]
Then $m^0(t)\mathsf Q_N(X(t))=\mathsf e_N(t)^2$.
Since $\Delta_N[y-s]=\Delta_N\tilde p_N(y)$ by Lemma~\ref{le:hankel}(a), condition~(2) says that $\mathsf e_N(j_N)\ne0$ has the sign $(-1)^{j_N}$.

\emph{Reduction.}
By the identity for $\varpi_N$ in the proof of Proposition~\ref{pr:additive}, $\Omega_N(t)\tilde Q(1/X(t))=\mathsf e_N(t)/\varpi_N(t)$.
On the window $|t-C_N|\le MN^{1/3}$ we have $z-\mathcal A_N=O(N^{-2/3})$ and $dz/dt=O(1/N)$.
Since $\varpi_N(C_N)=1$ and $\varpi_N$ has bounded derivatives in $z$ on a fixed disk, by the bounds for $U'$ and $\Re\mathsf U_N$ in Section~\ref{se:edge}, $\varpi_N=1+O(N^{-2/3})$ on the window, and its $t$-derivatives of positive order are $O(N^{-1})$.
With $u-a_N=(t-C_N)/N$, $F_N(a_N)=0$ and $F_N'(a_N)=-\lambda_N$, we have $\zeta=N^{2/3}F_N(u)=\hbar(C_N-t)+O(N^{-2/3})$ on the window and on fixed complex neighborhoods of its points.
Since $d_N$ is bounded, the right side of the additive formula without its error term is $\mathsf W_N(t)+O(N^{-1/3})$, with every fixed $t$-derivative, by Cauchy's estimate.
As $\mathsf W_N$ and its derivatives are bounded on the window, the additive formula is equivalent to
\begin{equation}\label{eq:additivereduced}
\mathsf e_N(t)=\mathsf W_N(t)+o(1)
\end{equation}
uniformly on each window, with every fixed number of $t$-derivatives.

\emph{Necessity.}
If~\eqref{eq:additivereduced} holds, then $\mathsf e_N^2-\mathsf W_N^2=o(1)$ on each window, which is~(1).
Since $|j_N-C_N|\le\frac12$, $\mathsf W_N(j_N)=(-1)^{j_N}\Ai(\hbar(C_N-j_N))$ equals $(-1)^{j_N}(\Ai(0)+o(1))$, and $\Ai(0)>0$, which gives~(2).

\emph{Sufficiency: the local form.}
Assume~(1) and~(2), fix $M$, and let $l=l_N$ be integers with $|l-C_N|\le MN^{1/3}$.
Pass to a subsequence along which the parity of $l$ is constant and $\hbar(C_N-l)\to\xi_*$.
Then, uniformly on compact subsets of $\C$,
\[
\mathsf W_N(l+\upsilon)\to\mathsf w_*(\upsilon)=\pm\bigl(\Ai(\xi_*)\cos\pi\upsilon-\Bi(\xi_*)\sin\pi\upsilon\bigr),
\]
and the two coefficients do not both vanish, by the Wronskian $\Ai\Bi'-\Ai'\Bi=1/\pi$~\cite[(9.2.7)]{DLMF}.
Use the local coordinate $v=(X(l+\upsilon)-X(l))/X'(l)$.
By Definition~\ref{de:H} and Cauchy's estimate, $v=\upsilon+O(1/N)$ on compact subsets of $\C$.
The first and second site derivatives of $\log m^0=-NV_N+N\varkappa_N$ are $O(1)$ and $O(1/N)$ there, so $\frac12\log(m^0(l+\upsilon)/m^0(l))=\mathsf b_Nv+o(1)$ with real bounded $\mathsf b_N$.
Let $\mathsf y_k=(\tilde y_k-X(l))/X'(l)$, where $\tilde y_k$ are the zeros of $\tilde p_N$.
Then, uniformly on compact sets,
\[
\mathsf e_N(l+\upsilon)=\mathsf F_N(v)\bigl(1+o(1)\bigr),\qquad\mathsf F_N(v)=\gamma_N\sqrt{m^0(l)}\,X'(l)^Ne^{\mathsf b_Nv}\prod_k(v-\mathsf y_k),
\]
a real polynomial with real zeros times a real exponential.

\emph{Separation of zeros.}
The zeros of $\tilde p_N$ are real and simple, as for every positive measure, and between two consecutive zeros $\tilde y_k>\tilde y_{k+1}$ there is a node.
Otherwise the polynomial $\tilde p_N(y)^2/((y-\tilde y_k)(y-\tilde y_{k+1}))$ would be nonnegative at every node and positive at some node.
But $\mathcal L$ vanishes on it, by orthogonality, since it is $\tilde p_N$ times a polynomial of degree $N-2$.
The images of the nodes in the coordinate $v$ have spacings $1+o(1)$ at bounded distance, spacings bounded below for $|\upsilon|\le\delta N$ with a small fixed $\delta>0$, by Definition~\ref{de:H}, and the other nodes lie at $v$-distance at least $c_1N$, by monotonicity.
So for each fixed $d$ and large $N$ an interval of length $d$ at bounded distance from $0$ contains at most $d+3$ of the points $\mathsf y_k$, and each unit interval within distance $c_1N$ contains at most $C$ of them.

\emph{Normality.}
At most four of the $32$ points $k/8$, $0\le k<32$, are zeros of $\mathsf w_*$.
At each other point, condition~(1) gives $|\mathsf e_N(l+k/8)|\to|\mathsf w_*(k/8)|>0$.
The images of these $32$ points span an interval of length less than $4$, which contains at most $6$ of the $\mathsf y_k$.
So one of the at most $7$ complementary components contains three good points.
After passing to a further subsequence these three are fixed, with images $v_-<v_0<v_+$ whose gaps are at least $\frac19$.
The values of $\log|\mathsf F_N|$ at $v_-,v_0,v_+$ are bounded.
For a zero $\mathsf y$ outside $[v_-,v_+]$, the function $\log|v-\mathsf y|$ is concave on $[v_-,v_+]$ with second derivative at most $-\max(|v_--\mathsf y|,|v_+-\mathsf y|)^{-2}$.
So its value at $v_0$ exceeds the linear interpolation from $v_\pm$ by at least $(v_0-v_-)(v_+-v_0)/(2\max(|v_--\mathsf y|,|v_+-\mathsf y|)^2)$.
The exponential factor and the constant contribute nothing to this deficit, and the total deficit of $\log|\mathsf F_N|$ is bounded.
Since $\max(|v_--\mathsf y|,|v_+-\mathsf y|)\le C|v_0-\mathsf y|$, this gives $\sum_k|v_0-\mathsf y_k|^{-2}\le C$.
By concavity of $\log|\mathsf F_N|$ on the component, its derivative $\mathsf b^*_N$ at $v_0$ lies between the two secant slopes, so it is bounded.
Now
\[
\mathsf F_N(v_0+z)=\mathsf F_N(v_0)\,e^{\mathsf b^*_Nz}\prod_k(1-\mathsf q_k)e^{\mathsf q_k},\qquad \mathsf q_k=\frac z{\mathsf y_k-v_0},
\]
and $|(1-q)e^q|\le e^{|q|^2/2}$, since $\log|1-q|^2\le|1-q|^2-1$.
So $\mathsf F_N(v_0+\cdot)$ is bounded on compact sets uniformly in $N$, and so is $\mathsf e_N(l+\cdot)$.
Applying this to every sequence of centers, for every $M$, shows that $\mathsf e_N$ is bounded on $|t-C_N|\le MN^{1/3}$ uniformly in $N$.

\emph{The local limit.}
Pass to a further subsequence along which $\mathsf e_N(l+\upsilon)\to\mathsf e_*(\upsilon)$ locally uniformly and $\mathsf b^*_N\to \mathsf b_*$.
Then $v_0\to \upsilon_0$, the point among $k/8$ chosen above, and $\mathsf e_*(\upsilon_0)\ne0$.
By the separation step, the zeros with $|\mathsf y_k-v_0|>L$ contribute at most $C/L+C/N$ to $\sum_k|v_0-\mathsf y_k|^{-2}$.
So for $L>2K$ the product of their factors is $1+O(K^2(L^{-1}+N^{-1}))$ on $|z|\le K$.
The finitely many zeros within distance $L$ converge along a further subsequence, with multiplicity by Hurwitz's theorem.
Letting $L\to\infty$,
\[
\mathsf e_*(\upsilon_0+z)=\mathsf e_*(\upsilon_0)\,e^{\mathsf b_*z}\prod_\rho\Bigl(1-\frac z{\rho-\upsilon_0}\Bigr)e^{z/(\rho-\upsilon_0)}
\]
with real zeros $\rho$ and real $\mathsf b_*$.
No zero lies within distance $\frac19$ of $\upsilon_0$, and the number $\mathsf N(t)$ of zeros with $|\rho-\upsilon_0|\le t$ is at most $2t+3$ for every $t>0$.
Each real point $l+\upsilon$ eventually lies in the window $|t-C_N|\le(M+1)N^{1/3}$, where $\mathsf e_N$ is uniformly bounded, so $\mathsf e_*$ is bounded on $\R$.

\emph{Exponential type.}
On $|z|=R\ge2$ bound $\log|(1-q)e^q|$ by $2|q|$ for the zeros with $|\rho-\upsilon_0|\le2R$ and by $|q|^2/2$ for the others.
With $\mathsf N(t)\le2t+3$ this gives $\log|\mathsf e_*(\upsilon_0+z)|\le CR\log R$.
On the line $z=iy$ the exponential factor has modulus one, and integration by parts gives
\[
\log\Bigl|\frac{\mathsf e_*(\upsilon_0+iy)}{\mathsf e_*(\upsilon_0)}\Bigr|=\frac12\sum_\rho\log\Bigl(1+\frac{y^2}{(\rho-\upsilon_0)^2}\Bigr)=\int_{1/9}^\infty\frac{\mathsf N(t)\,y^2}{t(t^2+y^2)}\,dt\le\pi|y|+O(\log(2+|y|)),
\]
since $\int_0^\infty2y^2/(t^2+y^2)\,dt=\pi|y|$.
Fix $0<\epsilon<1$ and $\eta>0$.
In the first quadrant consider $\mathsf e_*(\upsilon_0+z)e^{i(\pi+\epsilon)z}\exp(-\eta(e^{-i\pi/4}z)^{3/2})$ with the principal branch.
It is bounded on the two boundary rays, by the bound on $\R$ and the bound on the imaginary axis.
It tends to zero on large arcs, since $\Re(e^{-i\pi/4}z)^{3/2}\ge\cos(3\pi/8)|z|^{3/2}$ there.
The maximum principle and $\eta\downarrow0$ give $|\mathsf e_*(\upsilon_0+z)|\le C_\epsilon e^{(\pi+\epsilon)\Im z}$ in the first quadrant.
The second quadrant is treated in the same way, and the lower half-plane follows by reflection, since $\mathsf e_*$ is real on $\R$.
So $|\mathsf e_*(\upsilon_0+z)|\le C_\epsilon e^{(\pi+\epsilon)|\Im z|}$.

\emph{Identification.}
For each fixed $k$ the point $l+k/8$ eventually lies in the mesh window of~(1), so the entire function $\mathsf e_*^2-\mathsf w_*^2$ vanishes on $\frac18\Z$.
It is bounded by $C_\epsilon e^{(2\pi+2\epsilon)|\Im z|}$.
Suppose that it is not identically zero, and choose a real $\upsilon_1$ where it does not vanish.
The disk of radius $t$ about $\upsilon_1$ contains at least $16t-2$ points of $\frac18\Z$.
Jensen's formula on the circle of radius $R$ about $\upsilon_1$ then gives
\[
16R-O(\log R)\le\frac1{2\pi}\int_0^{2\pi}(2\pi+2\epsilon)R|\sin\phi|\,d\phi+O_\epsilon(1)=\Bigl(4+\frac{4\epsilon}\pi\Bigr)R+O_\epsilon(1),
\]
which is impossible for large $R$.
So $\mathsf e_*^2=\mathsf w_*^2$, and $\mathsf e_*=\mathsf w_*$ or $\mathsf e_*=-\mathsf w_*$.

\emph{Signs and derivatives.}
For integers $l$ with $|l-C_N|\le(M+1)N^{1/3}$ let $\delta_N(l)$ be the smaller of $\sup_{|\upsilon|\le1}|\mathsf e_N(l+\upsilon)\mp\mathsf W_N(l+\upsilon)|$, attained with the sign $\varsigma_l$.
Every sequence of centers has a subsequence along which $\delta_N(l)\to0$, so $\max_l\delta_N(l)\to0$.
For real $\upsilon$, $\mathsf W_N(l+\upsilon)=(-1)^l\bigl(\Ai(\hbar(C_N-l))\cos\pi\upsilon-\Bi(\hbar(C_N-l))\sin\pi\upsilon\bigr)+O(\hbar)$.
By the Wronskian, its maximum modulus on $[0,1]$ is at least a constant $c_2>0$ for all such $l$ and large $N$.
On the common interval $[l,l+1]$ this forces $\varsigma_l=\varsigma_{l+1}$ as soon as $2\max_l\delta_N(l)<c_2$.
At $l=j_N$, condition~(2) and $(-1)^{j_N}\mathsf W_N(j_N)\to\Ai(0)$ give $\varsigma_{j_N}=1$.
So $\mathsf e_N-\mathsf W_N\to0$ uniformly on $|t-C_N|\le(M+1)N^{1/3}$.
The functions $\mathsf e_N(l+\upsilon)-\mathsf W_N(l+\upsilon)$ are bounded on $|\upsilon|\le1$ uniformly in $l$ and $N$, by the normality step, and their local limits vanish on $[-1,1]$, hence identically.
Cauchy's estimate on $|\upsilon|\le\frac12$ then shows that every fixed $t$-derivative of $\mathsf e_N-\mathsf W_N$ tends to zero uniformly on $|t-C_N|\le MN^{1/3}$.
This is~\eqref{eq:additivereduced}.
\end{proof}
\section{Spacing, positivity and general data}\label{se:general}

The results above use two standing assumptions: the nodes follow a smooth profile, and the data are positive.
This section shows what is lost without each of them, and gives a test for the distance to the nearest pole that needs neither.
This section includes complete proofs of the general-data examples and tests carried over from Section~12 of the original combined Pad\'e paper (Hexagon 2612.05210v1).
They bound the question of this paper: Proposition~\ref{s:pr:gap} shows that a smooth profile alone does not give isolation at the scale of the local gap, and Theorem~\ref{th:W} is the place where positivity is shown to be necessary.

\emph{The contracting displacement formula fails on the grid $1/i$.}
On contracting grids the companion paper~\cite[Theorem~1]{PadeGeometric} proves that, along sequences with $N\to\infty$, $j\le N$, $d=N-j$ and $n+d\to\infty$, the polynomial $p_N$ has exactly one zero $y$ near $x_j$, and that
\begin{equation}\label{eq:contractingdisp}
y-x_j=-\frac{h^0}{m_j(x_j-x_{N+1})\pi_N'(x_j)^2}\,(1+o(1)),
\end{equation}
where $\pi_N(t)=\prod_{i=1}^N(t-x_i)$ and $h^0=m_{N+1}\pi_N(x_{N+1})^2$.
This formula does not transfer to slow grids, even for positive data.
Take $x_i=1/i$, $w_i=2^{-i}$, $n=1$, $d=\lfloor\sqrt N\rfloor$ and $j=N-d$, so $n+d\to\infty$.
With the cardinal polynomial $\ell_j(t)=\pi_N(t)/((t-x_j)\pi_N'(x_j))$ and $x_j-x_{N+1}=(d+1)/(j(N+1))$, a direct computation gives
\[
\frac{|h^0|}{x_j\,m_j\,|x_j-x_{N+1}|\,\pi_N'(x_j)^2}
=2^{-d-1}\Bigl(\frac j{N+1}\Bigr)^n\frac{d+1}{N+1}\,\ell_j(x_{N+1})^2,
\]
where $|\ell_j(x_{N+1})|=(j/(N+1))^{N-1}\binom N{d+1}$.
Since $\binom N{d+1}\ge(N/(d+1))^{d+1}$ and $\log(1-x)\ge-2x$ for $x\le\frac12$, $\log|\ell_j(x_{N+1})|\ge\frac{d+1}2(\log N-6)$, so the logarithm of the displayed quotient exceeds $\log N$ for large $N$.
But every zero $y$ of $p_N$ lies in $(0,1)$ by Proposition~\ref{s:pr:positive}, so $|y-x_j|/x_j<j<N$, and no zero satisfies~\eqref{eq:contractingdisp}.
So the hypothesis $n+N-j\to\infty$ alone does not give the displacement formula without contracting ratios.
This example first appeared in Section~12 of the original combined Pad\'e paper (Hexagon 2612.05210v1).

\subsection{Two adjacent misses}\label{su:gap}

The leading profile of a positive grid does not guarantee isolation on the scale of the local gap, even at indices $j$ with $j/N\to0$.

\begin{proposition}\label{s:pr:gap}
Let $w_i=2^{-i}$ and $n=1$.
Let $x_i=1/i$, except that $x_{\mathcal J+1}=1/\mathcal J-e^{-\mathcal J^6}$ for every $\mathcal J$ of the form $\mathcal J=2^{8^k}$ with $k\ge1$.
Then $x_i$ decreases, $x_i\sim1/i$ and $x_{i+1}/x_i\to1$.
For $j=\mathcal J$, $N=\mathcal J^3$ and all sufficiently large such $\mathcal J$, no reciprocal pole of $[N/N]_F$ lies within twice the gap $x_{\mathcal J}-x_{\mathcal J+1}=e^{-\mathcal J^6}$ of either $x_{\mathcal J}$ or $x_{\mathcal J+1}$.
\end{proposition}

\begin{proof}
The first claims are clear, and $x_{\mathcal J-1}=1/(\mathcal J-1)$, $x_{\mathcal J}=1/\mathcal J$ since $\mathcal J-1$ and $\mathcal J$ are not modified.
It suffices to show $y_{\mathcal J}\le x_{\mathcal J}-e^{-CN\log N}$ and $y_{\mathcal J-1}\ge x_{\mathcal J-1}-e^{-\mathcal J^2/3}$, since $e^{-CN\log N}>3e^{-\mathcal J^6}$ and $x_{\mathcal J-1}-x_{\mathcal J}>3e^{-\mathcal J^6}+e^{-\mathcal J^2/3}$.

For the first bound let $V=\{f\in\Pi_N:f(x_1)=\dots=f(x_{\mathcal J-1})=0\}$ and write $N_1=m_{\mathcal J}|f(x_{\mathcal J})|^2+m_{\mathcal J+1}|f(x_{\mathcal J+1})|^2$ and $N_2=\sum_{k\ge\mathcal J+2}m_k|f(x_k)|^2$.
The Rayleigh quotient on $V$ is at most $x_{\mathcal J}-(x_{\mathcal J}-x_{\mathcal J+2})N_2/(N_1+N_2)$.
Interpolating $f$ on the unmodified nodes with indices $\mathcal J+2,\mathcal J+4,\dots,\mathcal J+2N$, which are $2/(9N^2)$-separated, bounds the cardinal values at $x_{\mathcal J},x_{\mathcal J+1}$ by $(9N^2/2)^{N-1}$.
With $m_e\ge e^{-CN}$ for these nodes this gives $N_1\le e^{CN\log N}N_2$.
Since $x_{\mathcal J}-x_{\mathcal J+2}\ge1/N$, the Courant--Fischer principle gives $y_{\mathcal J}\le x_{\mathcal J}-e^{-C'N\log N}$.

For the second bound let $\lambda_i$, $i<\mathcal J$, be the cardinal polynomials on $x_1,\dots,x_{\mathcal J-1}$ and $U$ the span of $h_i=\lambda_i\,(x/x_i)^{N-\mathcal J+1}$.
The nodes below $\mathcal J$ are $c/\mathcal J^2$-separated except for the earlier modified pairs, whose separations multiply to at least $e^{-2\mathcal J^{3/4}}$, so $|\lambda_i(x_k)|\le e^{o(\mathcal J^2)}$.
For $k\ge\mathcal J$, $(x_k/x_i)^{N-\mathcal J+1}\le e^{-\mathcal J^2/2}$ since $N=\mathcal J^3$.
So $\sum_{k\ge\mathcal J}m_k|f(x_k)|^2\le e^{-2\mathcal J^2/5}\sum_i|c_i|^2$ for $f=\sum c_ih_i$, while $\sum_{i<\mathcal J}m_i|c_i|^2\ge(2^{-\mathcal J}/\mathcal J)\sum|c_i|^2$.
So the Rayleigh quotient on $U$ is at least $x_{\mathcal J-1}(1-e^{-\mathcal J^2/3})$, and the max-min principle gives the bound.
\end{proof}

The proposition makes no claim at a tolerance much larger than the local gap.
Proposition~\ref{s:pr:gap} first appeared as Proposition~12.26 of the original combined Pad\'e paper (Hexagon 2612.05210v1).

\subsection{The distance to the nearest pole}\label{su:S}

For general complex data the structure of Proposition~\ref{s:pr:positive} is not available.
The following tests use only the denominator.
Let $(P,Q)$ be any normalized pair in lowest terms, $h=\deg Q\ge1$ and $p_h(t)=t^hQ(1/t)$, whose zeros are the reciprocal poles, with $p_h(0)\ne0$.
Let $\mathcal C$ be any $h\times h$ matrix with characteristic polynomial $p_h$, for instance its companion matrix, and fix a point $x$ with $p_h(x)\ne0$, for example a node or the center of a tolerance disk.
Put
\[
\mathcal T=(\mathcal C-xI)^{-1},\qquad M=N^2,\qquad \det(I-v\mathcal T^M)=1+\sum_{l=1}^he_lv^l,\qquad \Lambda_*=\max_{1\le l\le h}|e_l|^{1/l}.
\]
These quantities require only the coefficients of $Q$ and matrix powers, at any shift.

\begin{theorem}[Distance to the nearest reciprocal pole]\label{th:S}
Let $\delta$ be the distance from $x$ to the nearest zero of $p_h$, and assume $h\le N$.
\begin{enumerate}
\item One has $\Lambda_*>0$ and
\begin{equation}\label{s:eq:S1}
(2\Lambda_*)^{-1/M}\le\delta\le(h/\Lambda_*)^{1/M}.
\end{equation}
In particular $\delta=\Lambda_*^{-1/M}\bigl(1+O(\log(2N)/N^2)\bigr)$, with no separation hypothesis.
\item Let $s=s_N>0$ be a scale.
Along a sequence of entries with $N\to\infty$, $\delta=o(s)$ if and only if $\log\Lambda_*/M+\log s\to+\infty$.
The quantity tends to $-\infty$ if and only if $\delta/s\to\infty$, and if it tends to a finite limit $v$, then $\delta/s\to e^{-v}$.
\item Fix $\epsilon>0$.
Along a sequence of entries with $N\to\infty$, suppose that the nearest zero $y$ is simple and that every other zero $\zeta$ of $p_h$ satisfies $|\zeta-x|\ge(1+\epsilon)\delta$.
Then for large $N$ the trace $\tr\mathcal T^{M+1}$ is nonzero and
\begin{equation}\label{s:eq:S3}
y-x=\frac{\tr(\mathcal T^M)}{\tr(\mathcal T^{M+1})}\Bigl(1+O\bigl(N(1+\epsilon)^{-M}\bigr)\Bigr).
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
(1) The eigenvalues of $\mathcal T$ are $\tau_i=(\zeta_i-x)^{-1}$, so $e_l=(-1)^l\sigma_l(\tau_1^M,\dots,\tau_h^M)$, not all zero.
Since $|\tau_i^M|\le\delta^{-M}$, $|e_l|^{1/l}\le h\delta^{-M}$, which is the upper bound.
The polynomial $1+\sum e_lv^l$ has no zero in $|v|<1/(2\Lambda_*)$ and vanishes at the numbers $\tau_i^{-M}$, one of which has modulus $\delta^M$, which is the lower bound.
(2) follows from (1).
(3) $\tr\mathcal T^M=(y-x)^{-M}(1+\varepsilon_1)$ and $\tr\mathcal T^{M+1}=(y-x)^{-M-1}(1+\varepsilon_2)$ with $|\varepsilon_1|,|\varepsilon_2|\le(h-1)(1+\epsilon)^{-M}\to0$.
\end{proof}

\begin{remark}\label{s:re:S3finite}
Part~(3) is asymptotic, and at an individual entry the trace in~\eqref{s:eq:S3} can vanish under the separation hypothesis.
Take $N=h=3$, $M=9$, $x=2$, and let $\mathcal T$ have the eigenvalues $1,\mathsf a,\mathsf a$ with $\mathsf a=2^{-1/10}e^{\pi i/10}$, from the reciprocal poles $3$ and $2+1/\mathsf a$, the latter double.
They occur for the rational germ $F=1/Q$ with $Q(z)=(1-3z)(1-(2+1/\mathsf a)z)^2$, whose entries $[n+2/3]_F$ equal $F$ for every $n\ge0$.
The nearest distance is $1$ and the next is $2^{1/10}$, but $\tr\mathcal T^{10}=1+2\mathsf a^{10}=0$.
\end{remark}

Two further tests are exact at every entry.
The argument principle for $p_h(x+sw)$ on circles $|w|=\varrho\uparrow1$ decides whether some zero lies in $|t-x|<s$.
If the count on a circle $|t-x|=s'$ is one, then $\frac1{2\pi i}\oint(t-x)p_h'(t)/p_h(t)\,dt$ equals the displacement of that zero.
For a node $x_j=g_j(1+\alpha j^{-\sigma}+o(j^{-\sigma}))$, part~(2) with $s=|g_j|j^{-\sigma}$ decides whether $\alpha$ is recovered.
Counting zeros in the disk with center $g_j(1+\alpha j^{-\sigma})$ and radius $\epsilon|g_j|j^{-\sigma}$ distinguishes a hit by any pole from a hit by a labeled pole and gives the exact number of unresolved slots.
Theorem~\ref{th:S} first appeared as Theorem~42 of the original combined Pad\'e paper (Hexagon 2612.05210v1).

\subsection{The same ratio limit with opposite behavior}\label{su:W}

The node ratio and the weights do not determine the behavior of the diagonal on slow grids.
Full-diagonal divergence in a region of holomorphy is classical, for instance for Wallin's entire functions~\cite{Wallin}.
The point here is that all data a ratio test could see are identical.

\begin{theorem}\label{th:W}
Let $w_i=2^{-i}$.
\begin{enumerate}
\item For $x_i=1/i$ the diagonal $[N/N]_F$ converges to $F$ uniformly on every compact set that avoids the poles $1/x_i$.
\item There are distinct complex numbers $x_i$ with $\Re x_i>0$, $|x_i|<1$, $x_i\to0$ and $x_{i+1}/x_i\to1$, such that $F$ is holomorphic on $|z+1|\le1/4$, while for infinitely many $N$ the normalized entry $[N/N]_F$ exists and has a pole in $|z+1|<1/4$.
\end{enumerate}
\end{theorem}

Part~(1) is Proposition~\ref{s:pr:positive}(3) with $n=1$.
For part~(2) put $\mathsf s_k=u_{k+1}$, $\Delta_N=\det(\mathsf s_{i+k})_{0\le i,k<N}$, and let $\mathcal Q_N(z)$ be the determinant of the $(N+1)\times(N+1)$ matrix with rows $(\mathsf s_i,\dots,\mathsf s_{i+N})$, $i<N$, and last row $(z^N,\dots,1)$.
By Lemma~\ref{le:hankel}, if $\Delta_N\ne0$ then $[N/N]_F$ exists with denominator $\mathcal Q_N/\Delta_N$.
This denominator is coprime to the numerator, by the uniqueness of the normalized pair in Lemma~\ref{le:hankel}(a) and the reduction property in Lemma~\ref{le:reduced}.
So every zero of $\mathcal Q_N$ is a pole of $[N/N]_F$.

\begin{lemma}\label{s:le:hankel}
Let the moments come from exactly $N+1$ distinct nonzero nodes $t_0,\dots,t_N$, $u_k=\sum_iw_i^*t_i^k$ with $w_i^*\ne0$.
Put $\mathcal P(t)=\prod_i(t-t_i)$, $D_*(z)=\prod_i(1-zt_i)$, $d_i=1/(w_i^*t_i\mathcal P'(t_i)^2)$, and let $\Delta_{N+1}$ be the Hankel determinant of order $N+1$.
Then $\Delta_{N+1}=\prod_iw_i^*t_i\cdot\prod_{i<k}(t_i-t_k)^2\ne0$ and
\begin{equation}\label{s:eq:W1}
\frac{\Delta_N}{\Delta_{N+1}}=\sum_id_i,\qquad\frac{\mathcal Q_N(z)}{\Delta_{N+1}}=D_*(z)\sum_i\frac{d_i}{1-zt_i}.
\end{equation}
\end{lemma}

\begin{proof}
The Hankel matrix of order $N+1$ is $V^T\operatorname{diag}(w_i^*t_i)V$ with $V=(t_i^a)$.
By the Cauchy--Binet formula $\Delta_N$ and $\mathcal Q_N(z)$ are sums over $N$-element subsets, and the term of the subset omitting $i$ is $\Delta_{N+1}d_i$, respectively $\Delta_{N+1}d_iD_*(z)/(1-zt_i)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:W}(2)]
Stage $k\ge1$ chooses finitely many nodes in $B_k=\{|t-X_k|<X_k^2/10\}$, $X_k=1/(k+2)$.
These disks are disjoint and lie in $\{\Re t>0,|t|<1\}$.
Suppose $L$ nodes have been chosen before stage $k$, and put $N=L+2$ and $X=X_k$.

\emph{The model measure.}
Let $a_1=w_{L+1}$, $b_1=w_{L+2}$, $c_1=\sum_{i>L+2}w_i$, and consider the $N+1$ nodes $x_1,\dots,x_L$, $X+\epsilon$, $X+\epsilon v$, $X$ with weights $w_1,\dots,w_L,a_1,b_1,c_1$.
The function $G(\epsilon,v)=\epsilon^4\sum_id_i/(1+t_i)$ extends holomorphically to $\epsilon=0$, with
\[
G(0,v)=\frac{v^2/a_1+1/b_1+(1-v)^2/c_1}{(1+X)X\mathcal P_0(X)^2v^2(1-v)^2},\qquad\mathcal P_0(t)=\prod_{i\le L}(t-x_i).
\]
The numerator is a real quadratic with negative discriminant, so it has a simple nonreal root $v_0$, and the implicit function theorem gives $v(\epsilon)\to v_0$ with $G(\epsilon,v(\epsilon))=0$.
On this branch $\sum_id_i=\sum_id_i(t_i-X)/(1+t_i)$, and $\epsilon^3\sum_id_i$ tends to a nonzero limit since $v_0\notin\{0,-a_1/b_1\}$.
By~\eqref{s:eq:W1} the model has $\Delta_N\ne0$ and $\mathcal Q_N(-1)=0$.

\emph{A robust choice.}
Choose $0<s<1/4$ with $\mathcal Q_N$ of the model zero-free on $|z+1|=s$.
At fixed $N$, $\Delta_N$ and $\mathcal Q_N$ depend continuously on $\mathsf s_0,\dots,\mathsf s_{2N-1}$, so moments within some $\eta$ of the model keep $\Delta_N\ne0$ and give a zero in $|z+1|<s$ by Rouch\'e's theorem.
Take $x_{L+1},x_{L+2}$ near $X+\epsilon$, $X+\epsilon v$ and $x_{L+3},\dots,x_{L'}$ distinct near $X$, all in $B_k$, with $L'$ large.
Later nodes of modulus less than one change the moments by less than $2^{-L'}$, so for close nodes and large $L'$ the final moments lie within $\eta$, and $[N/N]_F$ exists with a pole in $|z+1|<s$.

\emph{Conclusion.}
Repeat with $L'$ in place of $L$.
The degrees increase strictly, $x_i\to0$, consecutive ratios tend to one since $X_{k+1}/X_k\to1$, and the poles $1/x_i$ lie in the right half-plane.
\end{proof}

Theorem~\ref{th:W} first appeared as Theorem~43 of the original combined Pad\'e paper (Hexagon 2612.05210v1).
It shows that the positivity in Proposition~\ref{s:pr:positive} is not a technical convenience.
Without it the weights and the ratio limit of the nodes can be those of the reciprocal grid while the diagonal has poles in a disk of holomorphy.
\section{Growing shifts}\label{se:shifts}

Proposition~\ref{s:pr:shift} treats shifts $n=n_N$ that grow with the degree, to first order and on the scale $s_N$, which is $N$ for the power profile and $N\log N$ for the logarithmic profile.
This section gives the microscopic picture.
For $n/s_N\to\gamma<\infty$ the envelope formula persists with the field $\beta u+p\gamma\log u$.
For $n/s_N\to\infty$ every site below $(1-\epsilon)N$ is resolved, and the transition moves to the last sites.
A parameter computed from the data then decides between three behaviors: a widening Airy edge, a Bessel transition and locking of the last poles to the last sites.
Proposition~\ref{s:pr:shift}(2) does not distinguish these cases.

Throughout this section the nodes and the weights have interpolants $X$ and $w$ as in Definition~\ref{de:H} for the shift zero, and $n=n_N\ge0$.
The masses $m_j=w_jx_j^n$ and the field $V_N$ of~\eqref{eq:ZV} are formed with the actual $n_N$, and we write $g_N=n_N/s_N$.

\subsection{Finite ratio}\label{su:finiteshift}

\begin{theorem}\label{th:finiteshift}
Let $g_N\to\gamma\in[0,\infty)$.
Then Proposition~\ref{pr:moving} and Theorems~\ref{th:envelope} and~\ref{th:moving} hold, with the limiting field $\beta u$ replaced by $V_0(u)=\beta u+p\gamma\log u$, and with the edge equations~\eqref{eq:edge} and the correction~\eqref{eq:DN} formed with the actual field $V_N$.
\end{theorem}

\begin{proof}
Put $t_0=N+\frac12$.
Up to a constant the shift contributes $-\frac nN\log(X(Nu+\frac12)/X(t_0))$ to $V_N$.
On each compact complex neighborhood of Definition~\ref{de:H}, made slightly smaller, this tends to $p\gamma\log u$ holomorphically.
For the power profile this follows from $Z_N(u)\to-u^{-p}$.
For the logarithmic profile the ratio is $(1-pZ_N(u)/\log N)/(1-pZ_N(1)/\log N)$, and one multiplies its logarithm by $\log N$ before taking the limit.
So $V_N\to V_0$ holomorphically, with real branches on the diameter.
Theorem~\ref{th:reg} applies to $V_0$, by Proposition~\ref{s:pr:shift}(1), and gives regular ends and the strict inequalities.
In Proposition~\ref{pr:moving} the head moments depend only on the nodes, and the implicit inversion uses only the two nonzero square-root coefficients, so its proof applies.

In Section~\ref{se:edge} only the two residue estimates of Lemma~\ref{a:le:zero} are not compact complex interpolations.
After the normalization at $t_0$ the shift multiplies the mass of $j$ by $(x_j/X(t_0))^n$, which is at least one on the remote head and at most one on the remote tail.
So the lower bound for the filled potential as $j/N\to0$ and the summable upper bound on the remote tail persist.
At positive limiting sites the strict gaps come from Theorem~\ref{th:reg} for $V_0$.
These facts replace the use of $\varkappa_N=o(1)$ in the proof of Lemma~\ref{a:le:zero}, which is not available here.
The lattice residues, factorizations, conformal maps, outer factor and error bounds of Lemmas~\ref{a:le:Y}--\ref{a:le:UV} then apply directly, as does Proposition~\ref{a:pr:edge}.
This proves Theorem~\ref{th:envelope}.
The proof of Theorem~\ref{th:moving} uses Theorem~\ref{th:envelope}, Proposition~\ref{s:pr:positive} and Theorem~\ref{th:T}(2), which holds with the field $V_0$ by Proposition~\ref{s:pr:shift}(1).
\end{proof}

\subsection{The transition parameter}\label{su:shiftparameter}

Now let $g_N\to\infty$.
Write $z(t)=Z_N((t-\frac12)/N)$, $t_0=N+\frac12$, and measure the physical variable in local spacings,
\[
\mathsf Y(t)=\frac{N(z(t)-z(t_0))}{Z_N'(1)},\qquad\mathsf Y_i=\frac{N(z_i-z(t_0))}{Z_N'(1)},
\]
so that $\mathsf Y'(t_0)=1$.
With the interpolated mass $m(t)=w(t)X(t)^n$ define
\begin{equation}\label{eq:shiftR}
\begin{gathered}
\mathcal Q_i(t)=\frac{\mathsf Y(t)-\mathsf Y_i}{t-i},\qquad\mathcal B_j(t)=\sum_{i\le j}\log\mathcal Q_i(t),\\
\mathsf f(t)=\tfrac12\log m(t)+\mathcal B_N(t),\qquad\mathsf R_N=Ne^{\mathsf f'(t_0)},
\end{gathered}
\end{equation}
with removable divided differences and real branches.
These are quantities of the data.
For $0\le a<N$ and $b\ge0$ put $i=N-a$, $j=N+1+b$ and
\[
\mathsf h_a=\frac{e^{\mathsf f(t_0)}\Gamma(t_0)}{\sqrt{m_i}\prod_{l\le N,\,l\ne i}|\mathsf Y_i-\mathsf Y_l|},\qquad
\mathsf t_b=\frac{\sqrt{m_j}\prod_{l\le N}|\mathsf Y_j-\mathsf Y_l|}{e^{\mathsf f(t_0)}\Gamma(t_0)} .
\]

\begin{lemma}\label{le:shiftest}
Let $g_N\to\infty$.
\begin{enumerate}
\item $\mathsf f'(t_0)=-\frac12(p+o(1))g_N+O(1)$, so $\mathsf R_N=o(N)$ and $\Lambda_N=\log(N/\mathsf R_N)\sim pg_N/2$.
\item For $d=a+\frac12$, respectively $d=b+\frac12$, at most $cN$, with a small fixed $c>0$,
\[
\begin{aligned}
\log\mathsf h_a&=d\log\mathsf R_N-\log(a!)+O\bigl((1+g_N)d^2/N\bigr),\\
\log\mathsf t_b&=d\log\mathsf R_N-\log(b!)+O\bigl((1+g_N)d^2/N\bigr).
\end{aligned}
\]
\item There are $c_1,c_2>0$ with $\mathsf h_a\le e^{-c_1g_NN}$ for $d\ge cN$ and $\mathsf t_b\le e^{-c_1g_NN-c_2j}$ for $d\ge cN$.
\item There is $M$ with $\log\mathsf h_a,\log\mathsf t_b\le-\frac14d\log(d/\mathsf R_N)$ for $M\max(\mathsf R_N,1)\le d\le cN$.
If $\mathsf R_N\to r>0$, then $\mathsf h_m,\mathsf t_m\to\mathsf l_m=r^{m+1/2}/m!$ for each fixed $m$, and if $\mathsf R_N\to0$ they tend to zero.
For bounded $\mathsf R_N$ both sequences have uniformly summable tails with every fixed polynomial weight, so these limits hold in $\ell^1$ and $\ell^2$ with such weights.
\end{enumerate}
\end{lemma}

\begin{proof}
On $|t-t_0|\le cN$, $\mathsf Y'=Z_N'(u)/Z_N'(1)$ is bounded and close to one after shrinking $c$, and $\mathsf Y''=O(1/N)$, with Cauchy estimates for higher derivatives.
For nearby indices $\mathcal Q_i(t)=\int_0^1\mathsf Y'(i+\theta(t-i))\,d\theta$, and for the other $i\le N$ both $|\mathsf Y(t)-\mathsf Y_i|$ and $|t-i|$ are at least a constant times $N$.
Hence $(\log\mathcal Q_i)^{(k)}=O_k(N^{-k})$ for $k\ge1$, uniformly in $i$, so $\mathcal B_N'=O(1)$ and $\mathcal B_N''=O(1/N)$.
At $t_0$, $(\log w)'=-\beta+o(1)$ by Definition~\ref{de:H} and $(\log X)'=-(p+o(1))/s_N$, and $(\log m)''=O((1+g_N)/N)$ on the disk.
This proves~(1).

For~(2), at $i=N-a$ write $\prod_{l\ne i}|\mathsf Y_i-\mathsf Y_l|=\prod_{l\ne i}|i-l|\,\mathcal Q_l(i)=\Gamma(i)\,a!\,e^{\mathcal B_N(i)}/\mathsf Y'(i)$, since $\mathcal Q_i(i)=\mathsf Y'(i)$.
So $\log\mathsf h_a=\mathsf f(t_0)-\mathsf f(i)+\log\Gamma(t_0)-\log\Gamma(i)-\log(a!)+\log\mathsf Y'(i)$.
With $t_0-i=d$, Taylor expansion gives $\mathsf f(t_0)-\mathsf f(i)=d\,\mathsf f'(t_0)+O((1+g_N)d^2/N)$ and $\log\Gamma(t_0)-\log\Gamma(i)=d\log N+O(d^2/N)$, and $\log\mathsf Y'(i)=O(d/N)$.
Since $\mathsf f'(t_0)+\log N=\log\mathsf R_N$, this gives the first formula.
At $j=N+1+b$, $\prod_{l\le N}(\mathsf Y_j-\mathsf Y_l)=\Gamma(j)e^{\mathcal B_N(j)}/b!$, and the same expansion gives the second.

For~(3), put $Z^*_l=1+\mathsf Y_l/N$, a nonsingular affine image of $z_l$ with bounded coefficients.
Since $\prod_{l\le N}(\mathsf Y(t_0)-\mathsf Y_l)=e^{\mathcal B_N(t_0)}\Gamma(t_0)/\Gamma(\frac12)$, we have $e^{\mathsf f(t_0)}\Gamma(t_0)=\sqrt{\pi m(t_0)}\,N^N\prod_{l\le N}(1-Z^*_l)$, and so
\[
\mathsf h_a=\sqrt\pi\,N\sqrt{\frac{m(t_0)}{m_i}}\,\frac{\prod_{l\le N}|1-Z^*_l|}{\prod_{l\ne i}|Z^*_i-Z^*_l|},\qquad
\mathsf t_b=\sqrt{\frac{m_j}{\pi m(t_0)}}\,\frac{\prod_{l\le N}|Z^*_j-Z^*_l|}{\prod_{l\le N}|1-Z^*_l|}.
\]
By~\eqref{s:eq:T7} the logarithmic moment $\sum_{l\le N}\log(1+|Z^*_l|)$ is $O(N)$, so $\prod|1-Z^*_l|\le e^{CN}$.
By~\eqref{s:eq:spacing} and the two factorials, $\prod_{l\le N}|1-Z^*_l|\ge e^{-CN}$ and $\prod_{l\ne i}|Z^*_i-Z^*_l|\ge e^{-CN}$.
For $j>N$, $\log\prod_{l\le N}|Z^*_j-Z^*_l|\le CN(1+\log(j/N))$.
For $i\le N-cN+1$, respectively $j\ge N+cN-1$, monotonicity of $X$ and the compact limit of the logarithmic ratio give $(X(t_0)/x_i)^{n/2}$, respectively $(x_j/X(t_0))^{n/2}$, at most $e^{-c_3g_NN}$.
The ratios of the weights cost $e^{O(N)}$ on the left and at most $e^{CN-\beta j/3}$ on the right.
Since $g_N\to\infty$, the factor $e^{-c_3g_NN}$ absorbs all factors $e^{O(N)}$, and part of the linear decay in $j$ absorbs the growth of the logarithm.

For~(4), Stirling's formula and~(2) bound $\log\mathsf h_a$ and $\log\mathsf t_b$ by $-d\log(d/\mathsf R_N)+Cd+C'(1+g_N)d^2/N$.
For $d\le\sqrt{N\mathsf R_N}$ the last term is $o(d)$, since $(1+g_N)\sqrt{\mathsf R_N/N}=(1+g_N)e^{-\Lambda_N/2}\to0$.
For larger $d$ we have $\log(d/\mathsf R_N)\ge\Lambda_N/2$, so for $d\le cN$ the last term is at most $\frac12d\log(d/\mathsf R_N)$ after reducing $c$.
For $d\ge M\max(\mathsf R_N,1)$ with $M$ large the remaining term $Cd$ is absorbed as well.
If $\mathsf R_N\to r>0$, then $\Lambda_N=\log N+O(1)$, so $g_N=O(\log N)$ by~(1) and the error in~(2) tends to zero for fixed $d$.
If $\mathsf R_N\to0$, then on indices with $g_N\le C\log N$ the error again tends to zero and $d\log\mathsf R_N\to-\infty$.
Choose $C$ large enough that on the remaining indices $\log\mathsf R_N=\log N-\Lambda_N\le-pg_N/8$ by~(1).
For fixed $d$ the error in~(2) is then $o(g_N)$ and the same logarithms tend to $-\infty$.
Parts~(3)--(4) give the claimed uniform weighted summability and hence convergence in the stated spaces.
\end{proof}

Let $G_r(s)=\sum_{k\ge0}(-r^2)^k/(k!\,\Gamma(s+k))$, so that $G_r(s)=r^{1-s}J_{s-1}(2r)$ for $r>0$, with the Bessel function $J$, and $G_0=1/\Gamma$.
Let $q_N$ be the denominator written as a monic polynomial in the variable $1+\mathsf Y$.
It is a constant multiple of $p_N$, because the change of variable is affine.

\begin{theorem}\label{th:divergingshift}
Let $g_N\to\infty$.
Along any subsequence on which $\mathsf R_N$ converges in $[0,\infty]$, the corresponding conclusion below holds.
Every subsequence has a further subsequence of this kind.
\begin{enumerate}
\item If $\mathsf R_N\to r<\infty$, then in the site variable $s=t-N$, uniformly on compact subsets of $\C$,
\[
\frac{q_N\bigl(1+\mathsf Y(N+s)\bigr)}{\Gamma(s)\prod_{i\le N}\bigl(\mathsf Y(N+s)-\mathsf Y_i\bigr)}\longrightarrow G_r(s).
\]
The normalizing factor is analytic and without zeros on each compact set for large $N$.
The zeros of $G_r$ are real and simple and bounded above, and the site coordinates of the last poles, minus $N$, converge in decreasing order to the zeros of $G_r$, starting from the largest.
For $r=0$ the last poles lock to the sites $N,N-1,\dots$.
\item If $\mathsf R_N\to\infty$, put $\mathsf K=\lfloor10\mathsf R_N\rfloor$ and $\bar N=N-\mathsf K$, and use the coordinate $v=(t-\bar N-\frac12)/\mathsf K$ with the physical map $Z_*(v)=1+\mathsf Y(\bar N+\frac12+\mathsf Kv)/\mathsf K$.
Then the conclusions of Theorem~\ref{th:envelope} hold with the large parameter $\mathsf K$ in place of $N$, the map $Z_*$ in place of $Z_N$, the effective field $V_*$ of~\eqref{eq:effectivefield} below, and the lattice phase $\pi(t-\bar N)$.
The phase equation~\eqref{a:eq:phase} and the cell statements of Theorem~\ref{th:moving}(ii) hold on the scale $\mathsf K^{1/3}$.
The limiting effective band is $(\frac45,\frac65)$, the edge in sites is $N-2\mathsf R_N+o(\mathsf R_N)$, and the Airy scale in sites is asymptotic to $\mathsf R_N^{1/3}$.
\end{enumerate}
\end{theorem}

For example on $x_j=1/j$ with $w_j=e^{-\beta j}$ one finds $\mathsf Y(t)=t_0(t-t_0)/t$, $\mathcal Q_i(t)=t_0^2/(ti)$, and
\[
\mathsf R_N=N\exp\Bigl(-\frac\beta2-\frac{N+n/2}{t_0}\Bigr).
\]
Shifts $n=2N\log N+cN+o(N)$ give $r=e^{-1-(\beta+c)/2}$.
Shifts $n\sim N\log N$ and $n\sim3N\log N$ give the widening Airy edge and locking.

\subsection{The Bessel transition}\label{su:bessel}

\begin{proof}[Proof of Theorem~\ref{th:divergingshift}(1)]
Write $Z^*=1+\mathsf Y$, $Z^*_l=1+\mathsf Y_l$, $P_N(z)=\prod_{l\le N}(z-Z^*_l)$ and $D_*=e^{\mathsf f(t_0)}\Gamma(t_0)$.
Then $\mathsf h_a^2=D_*^2/(m_iP_N'(Z^*_i)^2)$ and $\mathsf t_b^2=m_jP_N(Z^*_j)^2/D_*^2$ for $i=N-a$ and $j=N+1+b$.
Put $\mathsf d_{ba}=\mathsf Y_j-\mathsf Y_i$, which is bounded below by a positive constant and tends to $a+b+1$ at fixed offsets, and $\mathsf C_{ba}=\mathsf t_b\mathsf h_a/\mathsf d_{ba}$.
The partial fraction expansion
\[
\frac{q_N(z)}{P_N(z)}=1+\sum_{a<N}\frac{\mathsf h_a\mathsf x_a}{z-Z^*_{N-a}},\qquad\mathsf x_a=\frac{q_N(Z^*_{N-a})}{\mathsf h_aP_N'(Z^*_{N-a})},
\]
defines the vector $\mathsf x$.
Orthogonality of $q_N$ to the cardinal polynomial $P_N(z)/((z-Z^*_i)P_N'(Z^*_i))$ reads
\[
m_iq_N(Z^*_i)+\sum_{b\ge0}\frac{m_jP_N(Z^*_j)^2}{\mathsf d_{ba}P_N'(Z^*_i)}\,\frac{q_N(Z^*_j)}{P_N(Z^*_j)}=0 .
\]
Multiplying by $\mathsf h_aP_N'(Z^*_i)/D_*^2$ and inserting the partial fractions at $Z^*_j$ gives
\begin{equation}\label{eq:cardinal}
\mathsf x=-\mathsf C^t(\mathsf t+\mathsf C\mathsf x),\qquad\text{so}\qquad\mathsf x=-(I+\mathsf C^t\mathsf C)^{-1}\mathsf C^t\mathsf t.
\end{equation}
By Lemma~\ref{le:shiftest}, $\mathsf C$ converges in Hilbert--Schmidt norm to $\mathsf C_\infty=[\mathsf l_b\mathsf l_a/(a+b+1)]$ and $\mathsf t\to\mathsf l$ in $\ell^2$.
The inverses are contractions, so $\mathsf x$ converges in $\ell^2$ to $\mathsf x_\infty=-(I+\mathsf C_\infty^t\mathsf C_\infty)^{-1}\mathsf C_\infty^t\mathsf l$.
At $z=1+\mathsf Y(N+s)$ the denominators $\mathsf Y(N+s)-\mathsf Y_{N-a}$ tend to $s+a$ at fixed offsets and are at least a constant times $a$ for large $a$.
So, off the points $0,-1,-2,\dots$,
\[
\frac{q_N}{P_N}\bigl(1+\mathsf Y(N+s)\bigr)\longrightarrow1+\sum_{a\ge0}\frac{\mathsf l_a\mathsf x_{\infty,a}}{s+a}.
\]
Divide by $\Gamma(s)$.
On a compact set and for large $N$, $\Gamma(s)P_N(1+\mathsf Y(N+s))$ is analytic without zeros, since the zeros $s=i-N$ of the second factor are simple and match the poles of the first.
So the normalized denominator is analytic, and the convergence extends across the points $0,-1,\dots$ by the maximum principle.

To identify the limit expand $\Gamma(s)G_r(s)=\sum_k(-r^2)^k/(k!(s)_k)$ with $(s)_k=s(s+1)\cdots(s+k-1)$.
The partial fractions of $1/(s)_k$ have the coefficients $(-1)^a/(a!(k-1-a)!)$ at $s=-a$, $0\le a<k$, and the factorial bounds justify summing in $k$ first.
So $\Gamma(s)G_r(s)=1+\sum_ac_a/(s+a)$ with $c_a=-r^{a+1}J_{a+1}(2r)/a!$, and $(c_a/\mathsf l_a)\in\ell^2$.
At $s=b+1$ the quotient equals $\Gamma(b+1)G_r(b+1)=b!\,r^{-b}J_b(2r)$.
Therefore the vector $(c_a/\mathsf l_a)$ satisfies the limit of~\eqref{eq:cardinal} if and only if
\[
\sum_{b\ge0}\frac{r^{b+1}J_b(2r)}{b!\,(a+b+1)}=a!\,r^{-a}J_{a+1}(2r)\qquad(a\ge0).
\]
To prove this identity, sum the series with $x^b$ in place of $1/(a+b+1)$.
Expanding $J_b$ and grouping the terms with $m+b=j$, the binomial theorem gives $r\sum_{j\ge0}r^{2j}(x-1)^j/(j!)^2$.
Integrating against $x^a$ over $[0,1]$ with the beta integral gives $a!\,r\sum_j(-1)^jr^{2j}/(j!\,(a+j+1)!)=a!\,r^{-a}J_{a+1}(2r)$.
Uniqueness in~\eqref{eq:cardinal} identifies the limit with $G_r$.
For $r=0$ both $\mathsf C_\infty$ and $\mathsf l$ vanish, and the limit is $1/\Gamma(s)$.

\emph{The zeros of $G_r$.}
For $r>0$ the series gives $G_r(s)=sG_r(s+1)-r^2G_r(s+2)$.
Let $w_k=r^kG_r(s+k+1)$, $k\ge0$, and let $\mathcal T$ be the Jacobi matrix on $\ell^2(\{0,1,\dots\})$ with diagonal $-k$ and off-diagonal entries $r$.
The recurrence gives $(s-\mathcal T)w=G_r(s)e_0$.
The vector $w$ and its derivative in $s$ decay factorially, by the series and Stirling's formula, so they lie in the domain of $\mathcal T$.
The diagonal part is self-adjoint with compact resolvent, and the bounded off-diagonal part preserves both properties.
At a zero of $G_r$ the vector $w$ is not zero, by the large-$k$ behavior of the series, so the zero is an eigenvalue and hence real.
Differentiating in $s$ and pairing with $w$ gives $G_r'(s)w_0=\|w\|^2>0$, so the zero is simple.
Conversely every eigenvector has a nonzero first coordinate, by the recurrence, and pairing $(\lambda-\mathcal T)w=G_r(\lambda)e_0$ with it shows that every eigenvalue is a zero.
So the zeros form a simple sequence bounded above by $2r$ and tending to $-\infty$.
This is a classical theorem of Coulomb~\cite{Coulomb}, since $G_r(s)=r^{1-s}J_{s-1}(2r)$. The matrix $\mathcal T$ is the Jacobi matrix of the Lommel polynomials, and we include the short argument for completeness.

\emph{No pole escapes.}
By cardinal interpolation the subspace $\{(\sqrt{m_l}f(Z^*_l))_l:\deg f<N\}$ is the graph, over the first $N$ coordinates, of the matrix $\mathsf C$ with the column signs $(-1)^a$ of $P_N'(Z^*_{N-a})$.
The compressed form of multiplication by $Z^*$ on this subspace is therefore at most $Z^*_N$ on the head coordinates plus the tail contribution.
The norm of the tail contribution is at most $\sum_{a,b}(Z^*_j)_+\mathsf C_{ba}^2=O(1)$, since $\mathsf Y_j=O(1+b)$ for $b\le cN$ and the remaining growth is absorbed by Lemma~\ref{le:shiftest}(3).
With $Z^*_N=1+\mathsf Y_N=O(1)$, the variational characterization bounds every zero of $q_N$ above by a constant in the variable $Z^*$.
Since $\mathsf Y(N+s)=s-\frac12+o(1)$ locally and $\mathsf Y$ is increasing, the site coordinates of all poles are at most $N+O(1)$.
Compact convergence, the simplicity of the limiting zeros and this upper bound give convergence in order, starting from the largest.
\end{proof}

The same graph describes the holes of the orthogonal polynomial ensemble near the site $N$.
As in Section~\ref{se:defects}, the ensemble with the masses $m_j$ is the probability measure on $N$-element sets $S$ of indices proportional to $\prod_{i<k\in S}(x_i-x_k)^2\prod_{i\in S}m_i$, and its holes are the indices not in $S$.
We place the hole $j$ at $x=j-N\in\Z$.

\begin{theorem}\label{th:besselholes}
Let $g_N\to\infty$, and let $\mathsf R_N\to r\in[0,\infty)$ along a subsequence.
Along it the holes converge in law, as random subsets of $\Z$, to the determinantal process with kernel
\[
\mathsf T_r(x,y)=\sum_{k\ge1}J_{x-k}(2r)J_{y-k}(2r)
\]
with respect to counting measure.
For $r=0$ the limit is the deterministic set $\{1,2,\dots\}$.
For $r>0$ put $\mathsf j_r(x)=r^{x-1}G_r(x)=J_{x-1}(2r)$. Then
\[
\mathsf T_r(x,y)=\sum_{k\ge0}\mathsf j_r(x-k)\mathsf j_r(y-k),\qquad\mathsf T_r(x,y)-\mathsf T_r(x-1,y-1)=\mathsf j_r(x)\mathsf j_r(y).
\]
\end{theorem}

The kernel is classical.
Borodin, Okounkov and Olshanski showed that the poissonized Plancherel measure with parameter $\theta$ gives a determinantal process on $\Z$ with the discrete Bessel kernel $\sum_{s\ge1}J_{x+s}(2\sqrt\theta)J_{y+s}(2\sqrt\theta)$, and they gave the corresponding rank-one difference identity~\cite[Theorem~2, Proposition~2.9 and (2.16)]{BOO}.
Johansson obtained this process as a limit of Charlier ensembles~\cite[Theorems~1.2--1.3 and Lemma~3.7]{Johansson}.
Completeness of the Bessel basis below gives $\mathsf T_r(x,y)=\delta_{xy}-\sum_{s\ge1}J_{x-1+s}(2r)J_{y-1+s}(2r)$.
So the limit in Theorem~\ref{th:besselholes} is the complement of the discrete Bessel process with $\theta=r^2$, translated by one site.
What is new is the convergence for the slowly receding grids with growing shifts.

\begin{proof}
At each degree the holes form the determinantal process with kernel $I-\cP$, where $\cP$ is the orthogonal projection in $\ell^2$ onto $\{(\sqrt{m_l}f(Z^*_l))_l:\deg f<N\}$.
This is the generating function identity in the proof of Lemma~\ref{le:change}(2) with all multipliers equal to one, which is algebraic and holds for any positive masses.
Conjugating the hole kernel in the proof of Lemma~\ref{le:change}(2) by its diagonal sign matrix gives the stated kernel in the ungauged basis.
The principal minors are invariant under that conjugation.
By the no-escape step of the proof of Theorem~\ref{th:divergingshift}(1), the range of $\cP$ is the graph, over the head coordinates $x=-a$, $0\le a<N$, of the matrix $\mathsf C^\pm_N=[(-1)^a\mathsf C_{ba}]$ with values in the tail coordinates $x=1+b$.
Extend $\mathsf C^\pm_N$ by zero columns for $a\ge N$.
This adds the coordinate vectors of the sites $x\le-N$ to the range, so they are never holes, and each fixed site is an actual site for large $N$.
By Lemma~\ref{le:shiftest} and the proof of Theorem~\ref{th:divergingshift}(1), $\mathsf C^\pm_N$ converges in Hilbert--Schmidt norm to
\[
\mathsf C^\pm_\infty=\Bigl[\frac{(-1)^ar^{a+b+1}}{a!\,b!\,(a+b+1)}\Bigr]_{b,a\ge0}.
\]
For a bounded $T$ the projection onto its graph is $B(I+T^*T)^{-1}B^*$ with $B=\binom IT$, and it depends continuously on $T$ in operator norm, by the resolvent identity.
So $I-\cP$ converges in operator norm to the projection onto the orthogonal complement of the graph of $\mathsf C^\pm_\infty$.
All finite principal minors converge, hence all finite-dimensional distributions of the holes, by inclusion--exclusion, and the holes converge in law in the product topology.

It remains to identify the limiting graph.
Identify the site $x$ with $e^{ix\theta}$ in $L^2([-\pi,\pi],d\theta/2\pi)$, and let $L^2_-$ be the closed span of the $e^{ix\theta}$ with $x\le0$.
Multiplication by $U(\theta)=e^{2ir\sin\theta}=e^{re^{i\theta}}e^{-re^{-i\theta}}$ is unitary.
The bounded functions $e^{\mp re^{-i\theta}}$ have Fourier coefficients only at $x\le0$, so they map $L^2_-$ into itself, and $UL^2_-=e^{re^{i\theta}}L^2_-$.
For $a\ge0$ the vector
\[
\psi_a=e^{re^{i\theta}}e^{-ia\theta}\sum_{q=0}^a\frac{(-re^{i\theta})^q}{q!}
\]
lies in $e^{re^{i\theta}}L^2_-$.
Its coefficient at $e^{i(m-a)\theta}$ is $\frac{r^m}{m!}\sum_{q\le\min(a,m)}(-1)^q\binom mq$.
For $m\le a$ this is $\delta_{m0}$, so the part of $\psi_a$ at $x\le0$ is exactly $e^{-ia\theta}$.
For $m=a+b+1$ the alternating sum is $(-1)^a\binom{a+b}a$, so the coefficient at $x=1+b$ is the entry $(b,a)$ of $\mathsf C^\pm_\infty$.
Hence $\psi_a$ is the vector of the graph over the head vector at $x=-a$.
The trigonometric polynomials $e^{-ia\theta}\sum_{q\le a}(-re^{i\theta})^q/q!$ are triangular with respect to $1,e^{-i\theta},\dots,e^{-ia\theta}$ with unit diagonal, so they span a dense subspace of $L^2_-$.
Multiplication by $e^{re^{i\theta}}$ is bounded and invertible, so the $\psi_a$ span a dense subspace of $UL^2_-$.
They also span a dense subspace of the graph, since $\mathsf C^\pm_\infty$ is bounded.
Both spaces are closed, so the limiting graph is $UL^2_-$.
Its orthogonal complement has the orthonormal basis $Ue^{ik\theta}$, $k\ge1$.
By the generating function of the Bessel functions~\cite[(10.12.1)]{DLMF}, $U(\theta)=\sum_{n\in\Z}J_n(2r)e^{in\theta}$, so the coefficient of $Ue^{ik\theta}$ at $x$ is $J_{x-k}(2r)$, with $J_{-n}=(-1)^nJ_n$.
This gives $\mathsf T_r$.
For $r=0$, $U=1$ and the complement is spanned by the $e^{ik\theta}$, $k\ge1$.
For $r>0$, $J_{x-1}(2r)=r^{x-1}G_r(x)$ by the definition of $G_r$, which gives the two formulas.
The sum over all $k\in\Z$ of $J_{x-k}(2r)J_{y-k}(2r)$ is $\delta_{xy}$, because the $Ue^{ik\theta}$, $k\in\Z$, form an orthonormal basis of the whole space.
\end{proof}

\subsection{The widening edge}\label{su:widening}

Let $\mathsf R_N\to\infty$, and let $\mathsf K$, $\bar N$, $v$ and $Z_*$ be as in Theorem~\ref{th:divergingshift}(2).
Put $\tau_0=\frac1{10}$, $Z^*_i=1+\mathsf Y_i/\mathsf K$, $P_k(z)=\prod_{i\le k}(z-Z^*_i)$ and $D_*=e^{\mathsf f(t_0)}\Gamma(t_0)\mathsf K^{-N}$.
In the scale $\mathsf K$ the quantities of Lemma~\ref{le:shiftest} read $\mathsf h_a=D_*/(\mathsf K\sqrt{m_i}|P_N'(Z^*_i)|)$ and $\mathsf t_b=\sqrt{m_j}|P_N(Z^*_j)|/D_*$, since the powers of $\mathsf K$ cancel.
The effective problem has mass one on $v>0$ and the field
\begin{equation}\label{eq:effectivefield}
V_*(v)=-\frac2{\mathsf K}\log\Bigl(\frac{\sqrt{m(t)}\,P_{\bar N}(Z_*(v))}{D_*}\Bigr),\qquad t=\bar N+\tfrac12+\mathsf Kv .
\end{equation}
We use the edge equations~\eqref{eq:edge} with $Z_*$, $V_*$ and the large parameter $\mathsf K$, whose discrete head consists of the points $Z^*_{\bar N+i}$ for $1\le i\le\lfloor c\mathsf K\rfloor$, $0<c<1-2\tau_0$.
Denote their solution by $\mathcal A_*,\mathcal D_*$, the site endpoints by $a_*,b_*$, and the slope, level and logarithmic transform by $\lambda_*$, $\ell_*$ and $g_*$.
These equations involve the data and finite products, and no pole.

\emph{The effective field.}
On fixed complex neighborhoods of compact subsets of $\R$, respectively of $(0,\infty)$,
\begin{equation}\label{eq:effectivelimit}
Z_*(v)\to v,\qquad V_*(v)\to V_\infty(v)=2v\log(v/\tau_0)-2v-2\log(1/\tau_0).
\end{equation}
Indeed $|t-t_0|=O(\mathsf K)$ and $\mathsf K/N=O(e^{-\Lambda_N})$, so $Z_*'=\mathsf Y'(t)=1+O(\mathsf K/N)$, even across $v=0$.
The logarithmic derivative of $P_{\bar N}(Z_*(v))$ in $t$ is $\sum_{i\le\bar N}(t-i)^{-1}+\mathcal B_{\bar N}'(t)=\log(N/\mathsf K)-\log v+\mathcal B_N'(t_0)+O(1/\mathsf K+\mathsf K/N)$, by the digamma function and the proof of Lemma~\ref{le:shiftest}.
Replacing $(\log m)'(t)$ by its value at $t_0$ costs $O((1+g_N)\mathsf K/N)=o(1)$.
So $V_*'=2\log(\mathsf K/\mathsf R_N)+2\log v+o(1)$, and $\mathsf K/\mathsf R_N\to1/\tau_0$.
At $v=1$ the logarithm in~\eqref{eq:effectivefield} equals $\mathsf K\log\mathsf K-\log\Gamma(\mathsf K+\frac12)+\mathcal B_{\bar N}(t_0)-\mathcal B_N(t_0)=\mathsf K+o(\mathsf K)$, since the $\mathsf K$ omitted divided differences have logarithms $O(\mathsf K/N)$.
This gives the constant in~\eqref{eq:effectivelimit}.

\emph{The limit problem.}
Let $\sigma_0$ be the arcsine distribution on $(1-2\tau_0,1+2\tau_0)$, of mean one, and $\rho_\infty(v)=\sigma_0((v,\infty))$ for $v>0$.
So $\rho_\infty=1$ on $(0,1-2\tau_0]$, $\rho_\infty(v)=\pi^{-1}\arccos((v-1)/(2\tau_0))$ on the band, and $\rho_\infty=0$ beyond, with $\int\rho_\infty=1$.
Integrating $\log|v-w|$ first against $\mathbf 1_{0<w<s}$, the derivative of $2\int\log|v-w|\rho_\infty(w)\,dw-V_\infty(v)$ is $2\log\tau_0-2\int\log|v-s|\,d\sigma_0(s)$.
The arcsine logarithmic potential equals $\log\tau_0$ on the band and exceeds it outside, by integrating~\eqref{a:eq:arcsine} from infinity.
So the band relation holds, with both strict inequalities, and the potential has a positive margin at $v=0$.
Both ends are regular, and the expansion of $\arccos$ at $1-2\tau_0$ gives $\lambda_\infty=\tau_0^{-1/3}$.
The effective head is bounded and $Z_*$ converges across zero, so the proof of Proposition~\ref{pr:moving} applies.
It gives existence, local uniqueness and convergence of the endpoints, the level, the band density and the conformal maps.
In sites the edge is $\bar N+\mathsf Ka_*+\frac12=N-2\mathsf R_N+o(\mathsf R_N)$, and the Airy scale is $\mathsf K^{1/3}/\lambda_*\sim\mathsf R_N^{1/3}$.

For the head sites at or before $\bar N$ we extend the relative potential.
For real $v$ put
\begin{equation}\label{eq:extendedpotential}
\mathsf H(v)=2v\log\tau_0-2v\log|v|+2v+2\log(1/\tau_0)+2\int_0^\infty\log|v-w|\,\rho_\infty(w)\,dw,
\end{equation}
with $v\log|v|=0$ at $v=0$.
For $v>0$ this is $2\int\log|v-w|\rho_\infty(w)\,dw-V_\infty(v)$.
The same computation gives the same derivative off the band and off zero, so $\mathsf H$ decreases on $(-\infty,1-2\tau_0)$, and $\mathsf H>\ell_\infty$ there, including negative $v$.

\begin{proof}[Proof of Theorem~\ref{th:divergingshift}(2)]
\emph{The full denominator.}
Deleting $\bar N$ sites from the equations does not delete them from the polynomial.
In this proof $q_N$ and $q_{N-1}$ are monic in the widening physical variable $Z^*=1+\mathsf Y/\mathsf K$.
We use the degree-$N$ matrix of Lemma~\ref{a:le:Y} in the variable $Z^*$, with the masses $W_i=m_i/D_*^2$, the Cauchy column constant $-1/(2\pi i\mathsf K)$ and the polynomial column $(q_N,-2\pi i\mathsf Kq_{N-1}/s_{N-1})^t$.
Its determinant and its behavior at infinity are as in Lemma~\ref{a:le:Y}.
In~\eqref{a:eq:T} use the exponent $\mathsf K$, the level $\ell_*$ and
\[
g_{\rm tot}(z)=\frac1{\mathsf K}\sum_{i\le\bar N}\log(z-Z^*_i)+g_*(z),
\]
so that $e^{\mathsf Kg_{\rm tot}}=P_{\bar N}e^{\mathsf Kg_*}\sim z^N$ at infinity.
On the regular strip $2g_{\rm tot}+\mathsf K^{-1}\log W=2g_*-V_*$, with real logarithms continued from the right of the added charges.
These charges lie to the left and have integral multiplicities.
So the jump and phase identities, the residues and the factorizations of Section~\ref{se:edge} hold with $\mathsf K$, $Z_*$, $V_*$ and $g_*$ in the local formulas, and the lattice of midpoints is $t-\bar N=\mathsf Kv+\frac12$.

\emph{The two half-planes.}
Choose $0<c<d<l<1-2\tau_0$ and $e>1+2\tau_0$, rounded down to multiples of $1/\mathsf K$.
The left product of Subsection~\ref{a:su:zero} is now $P_k$ with $k=\bar N+\mathsf Kl$, and $g_R$ is the transform of the part of the effective equilibrium beyond $l$, of mass $1-l$.
On the left line the $\bar N$ added factors cancel from $\Psi$ exactly.
The two transformations across the vertical lines are exact as before.
It remains to bound the sums of the residues on both sides by $O(e^{-\epsilon\mathsf K})$, with no loss of a power of $N$.

On the left, for $i\le\bar N+\mathsf Kd$, the residue modulus is $2\pi\mathsf K$ times the inverse square of
\begin{equation}\label{eq:leftres}
\frac{\sqrt{m_i}\,|P_k'(Z^*_i)|}{D_*}\,e^{\mathsf K(\Re g_R(Z^*_i)-\ell_*/2)} .
\end{equation}
The first factor equals
\[
\mathsf K^{N-k+1}\,\frac{\Gamma(i)\Gamma(k-i+1)}{\Gamma(N+\frac12)}\,\frac{\exp\bigl(\frac12\log m_i+\mathcal B_k(i)-\mathsf f(t_0)\bigr)}{\mathsf Y'(i)} .
\]
Let $v_i=(i-\bar N-\frac12)/\mathsf K$, bounded and at most $d$.
Use $\log\Gamma(i)-\log\Gamma(t_0)=(i-t_0)\log N+O(\mathsf K^2/N)$, $\mathsf f(i)-\mathsf f(t_0)=(i-t_0)\log(\mathsf R_N/N)+O((1+g_N)\mathsf K^2/N)$, and $\mathcal B_N(i)-\mathcal B_k(i)=O(\mathsf K^2/N)$, the omitted divided differences being local.
Stirling's formula at $k-i+1=\mathsf K(l-v_i)+\frac12$ cancels the remaining terms in $\log\mathsf K$, with $i-t_0=\mathsf K(v_i-1)$, up to $O(\log\mathsf K)$.
So the logarithm of the first factor divided by $\mathsf K$ is, uniformly,
\[
(v_i-1)\log\tau_0+(l-v_i)\log(l-v_i)-(l-v_i)+o(1).
\]
With $\int_0^l\log|v-w|\,dw=v\log|v|+(l-v)\log(l-v)-l$ for $v<l$, the logarithm of~\eqref{eq:leftres} divided by $\mathsf K$ is $(\mathsf H(v_i)-\ell_\infty)/2+o(1)$, uniformly positive on each bounded range.
On the right, for $j>\bar N+\mathsf Ke$ with bounded $v_j$, the residue modulus is
\[
(2\pi\mathsf K)^{-1}\Bigl(\frac{\sqrt{m_j}\,|P_{\bar N}(Z^*_j)|}{D_*}\,e^{\mathsf K(\Re g_*(Z^*_j)-\ell_*/2)}\Bigr)^2 ,
\]
and by~\eqref{eq:effectivefield} and~\eqref{eq:effectivelimit} the logarithm of the parenthesis divided by $\mathsf K$ tends uniformly to $(\mathsf H(v_j)-\ell_\infty)/2<0$.
These bounded ranges contain $O(\mathsf K)$ sites.

For $N-i>M\mathsf K$, respectively $j-N>M\mathsf K$, with a large fixed $M$, compare with $\mathsf h$ and $\mathsf t$.
The removed factors $Z^*_l$, $k<l\le N$, respectively $\bar N<l\le N$, and the effective measures in $g_R$ and $g_*$ lie in a common bounded interval.
The remote argument is separated from it by a fixed distance, by spacing on the left and monotonicity on the right.
The masses match exactly: $N-k=\mathsf K(1-l)$ on the left and $N-\bar N=\mathsf K$ on the right.
So the exponential of the logarithmic transform divided by the product of the removed factors lies between $e^{-C\mathsf K}$ and $e^{C\mathsf K}$, uniformly for large $M$.
Hence~\eqref{eq:leftres} is at least $e^{-C\mathsf K}/(\mathsf K\mathsf h_{N-i})$, and the right parenthesis is at most $e^{C\mathsf K}\mathsf t_{j-N-1}$.
By Lemma~\ref{le:shiftest}(3)--(4), with $M$ chosen large before $N$, the squared tails are summable with exponential room to absorb $e^{2C\mathsf K}$ and every fixed power of $\mathsf K$.
In Lemma~\ref{le:shiftest}(3), $g_NN/\mathsf K\to\infty$ absorbs the number of remote head sites, and the right tail absorbs every fixed power of $N$ from the remote physical coordinates.
This proves the residue bounds.

\emph{The error.}
The two vertical lines are at distance at least $c'/\mathsf K$ from all sites, so the residue sums give triangular factors $I+O(e^{-\epsilon\mathsf K})/(1+|\Im z|)$ on them.
The Gamma function comparison of Lemma~\ref{a:le:zero} involves only the regular segment $c\le v\le l$ and gives $O(\mathsf K^{-1})/(1+|\Im z|)$.
All other contours, after scaling, have the fixed regular geometry of~\eqref{eq:effectivelimit} with strict margins, so the lens signs, the parametrices and the matching of Section~\ref{se:edge} hold with the effective field, and Lemma~\ref{a:le:error} gives $I+O(\mathsf K^{-1})$ with derivatives on smaller disks.
For each fixed $N$ the bounds at infinity and at the junctions follow from the degree-$N$ normalization and the exact transformations above.

\emph{The formula.}
In the first-row identity of Proposition~\ref{a:pr:edge} replace $q_N$ by the quotient of the actual degree-$N$ monic $q_N(Z^*)$ by $P_{\bar N}(Z^*)$, holomorphic on the edge disk and of order $z^{\mathsf K}$ at infinity, since the extra part of $e^{\mathsf Kg_{\rm tot}}$ is $P_{\bar N}$.
This factor has no zeros on the edge disk.
The conversion $Q(1/x)=x^{-N}p_N(x)$ uses the affine leading coefficient of $Z^*$ as a function of $x$.
This gives the nonvanishing multiplier and the two braces of Theorem~\ref{th:envelope} with $\mathsf K$ in place of $N$, and~\eqref{eq:DN} for the effective data with the error $O(\mathsf K^{-1})$.
The arguments for the phase equation and the crossings in the proof of Theorem~\ref{th:moving} are local, so they apply on the scale $\mathsf K^{1/3}$.
No estimate of order $N^{-1}$ on a collapsing band has been used.
\end{proof}

\section*{Use of AI}
The author posed the problem, directed the work and is responsible for the
results. The project used Claude Opus 5.5, Claude Sonnet 5.5, Claude Haiku 5.5
and Claude Fable 5.2 from Anthropic in Claude Code. It also used GPT-6.2 Sol and GPT-6.3 Astra from OpenAI in Codex.

\makeatletter
\let\@biblabel\@defaultbiblabelstyle
\makeatother
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}


\begin{thebibliography}{10}

\bibitem{ABMS}
A.~I. Aptekarev, V.~I. Buslaev, A.~Mart\'inez-Finkelshtein, and S.~P. Suetin,
  \emph{{Pad\'e approximants, continued fractions, and orthogonal
  polynomials}}, Russian Math. Surveys \textbf{66} (2011), no.~6, 1049--1131.

\bibitem{BKMM}
J.~Baik, T.~Kriecherbauer, K.~T.-R. McLaughlin, and P.~D. Miller, \emph{Uniform
  asymptotics for polynomials orthogonal with respect to a general class of
  discrete weights and universality results for associated ensembles:
  announcement of results}, Int. Math. Res. Not. (2003), no.~15, 821--858.

\bibitem{BKMMbook}
\bysame, \emph{Discrete orthogonal polynomials: Asymptotics and applications},
  Annals of Mathematics Studies, vol. 164, Princeton University Press, 2007.

\bibitem{BakerGM}
George~A. Baker, Jr. and Peter Graves-Morris, \emph{{Pad\'e Approximants}}, 2
  ed., Encyclopedia of Mathematics and its Applications, vol.~59, Cambridge
  University Press, 1996.

\bibitem{BleherLiechty}
Pavel Bleher and Karl Liechty, \emph{Uniform asymptotics for discrete
  orthogonal polynomials with respect to varying exponential weights on a
  regular infinite lattice}, Int. Math. Res. Not. IMRN (2011), no.~2, 342--386.

\bibitem{BCI}
A.~Bogatskiy, T.~Claeys, and A.~Its, \emph{Hankel determinant and orthogonal
  polynomials for a {G}aussian weight with a discontinuity at the edge}, Comm.
  Math. Phys. \textbf{347} (2016), no.~1, 127--162.

\bibitem{BorodinBoyarchenko}
Alexei Borodin and Dmitriy Boyarchenko, \emph{Distribution of the first
  particle in discrete orthogonal polynomial ensembles}, Comm. Math. Phys.
  \textbf{234} (2003), no.~2, 287--338.

\bibitem{BOO}
Alexei Borodin, Andrei Okounkov, and Grigori Olshanski, \emph{Asymptotics of
  {P}lancherel measures for symmetric groups}, J. Amer. Math. Soc. \textbf{13}
  (2000), no.~3, 481--515.

\bibitem{CGRT}
Tom Claeys, Gabriel Glesner, Giulio Ruzza, and Sofia Tarricone, \emph{J\'anossy
  densities and {D}arboux transformations for the {S}tark and cylindrical
  {K}d{V} equations}, Comm. Math. Phys. \textbf{405} (2024), no.~5, Paper No.
  113.

\bibitem{ClaeysSilva}
Tom Claeys and Guilherme L.~F. Silva, \emph{Deformations of biorthogonal
  ensembles and universality}, Electron. J. Probab. \textbf{30} (2025), 1--35.

\bibitem{Coulomb}
Jean Coulomb, \emph{Sur les z{\'e}ros des fonctions de {B}essel
  consid{\'e}r{\'e}es comme fonction de l'ordre}, Bull. Sci. Math. (2)
  \textbf{60} (1936), 297--302.

\bibitem{DaiYao}
Dan Dai and Luming Yao, \emph{Uniform asymptotics for the discrete {L}aguerre
  polynomials}, Anal. Appl. (Singap.) \textbf{20} (2022), no.~5, 1025--1067.

\bibitem{DKMVZ}
P.~Deift, T.~Kriecherbauer, K.~T.-R. McLaughlin, S.~Venakides, and X.~Zhou,
  \emph{Uniform asymptotics for polynomials orthogonal with respect to varying
  exponential weights and applications to universality questions in random
  matrix theory}, Comm. Pure Appl. Math. \textbf{52} (1999), no.~11,
  1335--1425.

\bibitem{Deift}
P.~A. Deift, \emph{Orthogonal polynomials and random matrices: a
  {R}iemann--{H}ilbert approach}, Courant Lecture Notes in Mathematics, vol.~3,
  American Mathematical Society, 1999.

\bibitem{DFPP}
Antonia~M. Delgado, Lidia Fern\'andez, Teresa~E. P\'erez, and Miguel~A.
  Pi\~nar, \emph{Multivariate orthogonal polynomials and modified moment
  functionals}, SIGMA Symmetry Integrability Geom. Methods Appl. \textbf{12}
  (2016), Paper 090, 25 pp.

\bibitem{DLMF}
\emph{{NIST} digital library of mathematical functions},
  \url{https://dlmf.nist.gov/}, Release 1.2.9 of 2026-12-15, 2026.

\bibitem{DragnevSaff}
Peter~D. Dragnev and Edward~B. Saff, \emph{Constrained energy problems with
  applications to orthogonal polynomials of a discrete variable}, J. Anal.
  Math. \textbf{72} (1997), 223--259.

\bibitem{ELW}
Benjamin Eichinger, Milivoje Luki\'c, and Harald Woracek, \emph{Necessary and
  sufficient conditions for universality limits}, Invent. Math. (2026),
  Published online; arXiv:2409.18045.

\bibitem{FIK}
A.~S. Fokas, A.~R. Its, and A.~V. Kitaev, \emph{The isomonodromy approach to
  matric models in {2D} quantum gravity}, Comm. Math. Phys. \textbf{147}
  (1992), no.~2, 395--430.

\bibitem{GhosalSilva}
Promit Ghosal and Guilherme L.~F. Silva, \emph{The stochastic six vertex model
  and discrete orthogonal polynomial ensembles}, arXiv preprint 2512.22544,
  2025.

\bibitem{Gonchar75}
A.~A. Gonchar, \emph{On convergence of {P}ad\'e approximants for some classes
  of meromorphic functions}, Math. USSR-Sb. \textbf{26} (1975), no.~4,
  555--575.

\bibitem{Gonchar82}
\bysame, \emph{On uniform convergence of diagonal {P}ad\'e approximants}, Math.
  USSR-Sb. \textbf{46} (1983), no.~4, 539--559, Russian original: Mat. Sb.
  118(160) (1982), no. 4, 535--556.

\bibitem{GuionnetHuang}
Alice Guionnet and Jiaoyang Huang, \emph{Rigidity and edge universality of
  discrete {$\beta$}-ensembles}, Comm. Pure Appl. Math. \textbf{72} (2019),
  no.~9, 1875--1982.

\bibitem{Haynsworth}
Emilie~V. Haynsworth, \emph{Determination of the inertia of a partitioned
  {H}ermitian matrix}, Linear Algebra Appl. \textbf{1} (1968), 73--81.

\bibitem{Johansson}
Kurt Johansson, \emph{Discrete orthogonal polynomial ensembles and the
  {P}lancherel measure}, Ann. of Math. (2) \textbf{153} (2001), no.~1,
  259--296.

\bibitem{KuijlaarsRakhmanov}
A.~B.~J. Kuijlaars and E.~A. Rakhmanov, \emph{Zero distributions for discrete
  orthogonal polynomials}, J. Comput. Appl. Math. \textbf{99} (1998), no.~1-2,
  255--274.

\bibitem{PadeGeometric}
Sean Litsey, \emph{{Strong asymptotics for the whole Pad\'e table of functions
  with geometrically receding poles}}, In preparation, companion paper, 2026.

\bibitem{Liu}
Wenkui Liu, \emph{Mesoscopic edge universality of orthogonal polynomial
  ensembles}, arXiv preprint 2501.14422, 2025.

\bibitem{Lubinsky09}
D.~S. Lubinsky, \emph{A new approach to universality limits involving
  orthogonal polynomials}, Ann. of Math. (2) \textbf{170} (2009), no.~2,
  915--939.

\bibitem{Rakhmanov}
E.~A. Rakhmanov, \emph{On the convergence of {P}ad\'e approximants in classes
  of holomorphic functions}, Math. USSR-Sb. \textbf{40} (1981), no.~2,
  149--155, Russian original: Mat. Sb. 112(154) (1980), no. 2.

\bibitem{Rakhmanov96}
\bysame, \emph{Equilibrium measure and the distribution of zeros of the
  extremal polynomials of a discrete variable}, Sb. Math. \textbf{187} (1996),
  no.~8, 1213--1228.

\bibitem{Soshnikov}
A.~Soshnikov, \emph{Determinantal random point fields}, Russian Math. Surveys
  \textbf{55} (2000), no.~5, 923--975.

\bibitem{StahlTotik}
Herbert Stahl and Vilmos Totik, \emph{General orthogonal polynomials},
  Encyclopedia of Mathematics and its Applications, vol.~43, Cambridge
  University Press, 1992.

\bibitem{TracyWidom}
Craig~A. Tracy and Harold Widom, \emph{Level-spacing distributions and the
  {A}iry kernel}, Comm. Math. Phys. \textbf{159} (1994), no.~1, 151--174.

\bibitem{Uvarov}
V.~B. Uvarov, \emph{The connection between systems of polynomials orthogonal
  with respect to different distribution functions}, USSR Comput. Math. Math.
  Phys. \textbf{9} (1969), no.~6, 25--36.

\bibitem{VanAsscheVanBaelen}
Walter Van~Assche and Quinten Van~Baelen, \emph{Zero distribution of orthogonal
  polynomials on a {$q$}-lattice}, Constr. Approx. \textbf{54} (2021),
  117--144, arXiv:1910.12518.

\bibitem{Wallin}
Hans Wallin, \emph{The convergence of {P}ad\'e approximants and the size of the
  power series coefficients}, Applicable Anal. \textbf{4} (1974), no.~3,
  235--251.

\bibitem{WangWong}
Xiao-Sheng Wang and Roderick Wong, \emph{Global asymptotics of the {M}eixner
  polynomials}, Asymptot. Anal. \textbf{75} (2011), 211--231.

\bibitem{WLXZ}
Xiao-Bo Wu, Yu~Lin, Shuai-Xia Xu, and Yu-Qiu Zhao, \emph{Uniform asymptotics
  for discrete orthogonal polynomials on infinite nodes with an accumulation
  point}, Anal. Appl. (Singap.) \textbf{14} (2016), no.~5, 705--737.

\end{thebibliography}
\end{document}